\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}\tableofcontents}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\DeclareMathOperator{\Bun}{Bun}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\Shv}{Shv}
\DeclareMathOperator{\IndCoh}{IndCoh}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\newcommand{\Vaut}{V^{\mathrm{aut}}_\varphi}
\newcommand{\Vspec}{V^{\mathrm{spec}}_\varphi}

\newcommand{\dual}[1]{\widehat{#1}}
\newcommand{\cE}{\mathcal{E}}
\renewcommand{\Vaut}{V^{\mathrm{aut}}}
\renewcommand{\Vspec}{V^{\mathrm{spec}}}
\newcommand{\Vautz}{V^{\mathrm{aut},0}}
\newcommand{\Vspecz}{V^{\mathrm{spec},0}}
\newcommand{\br}[1]{[#1]}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\orb}{\mathfrak{o}}
\newcommand{\bq}{\mathbf{q}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Eis}{Eis}
\DeclareMathOperator{\CT}{CT}
\DeclareMathOperator{\ev}{ev}
\newcommand{\Dec}{\mathrm{Dec}}
\newcommand{\coact}{\mathrm{coact}}
\newcommand{\opalg}{\mathfrak{A}}
\newcommand{\Css}{\mathcal{C}}
\newcommand{\Vss}[1]{V^{\mathrm{ss}}_{#1}}
\newcommand{\transl}[1]{\mathsf{t}_{#1}}
\renewcommand{\papercontents}{{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}}
\usepackage{tikz}
\usepackage{array}
\theoremstyle{plain}
\sharedtheorem{conjecture}{Conjecture}
\crefname{conjecture}{Conjecture}{Conjectures}
\title[Classical 3d Langlands duality for torus bundles]{Classical 3d Langlands duality for torus bundles and $\mathrm{GL}_n$}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{January 4, 2027}
\begin{document}
\begin{abstract}
The classical 3d Langlands conjecture is an analogue for 3-manifolds of Langlands reciprocity over number fields.
For a closed 3-manifold $M$, it relates automorphic forms on $M$ to functions of local systems $\rho$ on $M$, and it matches the Hecke operator along a loop $\gamma$ in $M$ with multiplication by $\operatorname{tr}\rho(\gamma)$.
Such a correspondence is expected to follow from the geometric Langlands correspondence for surfaces.
In this paper, we ask what determines it, for the groups $\mathrm{GL}_n$ and orientable torus bundles over the circle.
For a fixed $n$, the Hecke operators and a normalization determine the correspondence for some torus bundles, but not for the 3-torus and $n\ge2$.
We prove that there is exactly one normalized correspondence if we consider all $n$ together and require compatibility with parabolic induction.
This holds in all cohomological degrees, where we also use families of line bundles and of loops.
We compute both sides explicitly, using recent results in Betti geometric Langlands, but no equivalence of categories.
\end{abstract}
\maketitle
\papercontents
\section{Introduction}\label{sec:introduction}

Langlands reciprocity for $\GL_n$ over a number field relates automorphic representations to $n$-dimensional Galois representations, and it expresses the Hecke eigenvalues at a prime through the Frobenius at this prime.
In the analogy between primes and knots \cite{Mor24}, the ring of integers of a number field corresponds to a 3-manifold, and its primes correspond to knots.
This suggests a statement for a closed 3-manifold $M$ itself.
On one side there should be a space of automorphic forms on $M$ with a Hecke operator for every knot in $M$ \cite[Remark~1.3.1]{BZSV24}.
On the other side, there are the local systems on $M$ with their holonomy along every knot.

Two independent proofs of reciprocity for $\GL_n$ over number fields were announced in December 2026 \cite{TCVIII,GLn}.
We do not use these results, but they motivated us to ask what the corresponding statement for 3-manifolds says and how much of it can be computed.

Much of the work on Langlands duality for 3-manifolds concerns a quantum version of this statement.
In the gauge theory of Kapustin and Witten \cite{KW07}, the duality depends on a parameter $\Psi$, and generic values of $\Psi$ correspond to the quantum geometric Langlands correspondence.
For such values, Ben-Zvi, Gunningham, Jordan and Safronov conjecture that the skein modules of $M$ for a semisimple group $G$ and for its dual group $G^\vee$ are isomorphic \cite[Conjecture~1.1]{Jor23}.

Both sides of this conjecture are of the same kind.
We consider instead the classical statement, for the special values $\Psi=0$ and $\Psi=\infty$, which compares Hecke operators with traces of holonomy and so seems closer to Langlands reciprocity over number fields.

Ben-Zvi \cite[Section~6.2]{BZ26} explains that the proof of the geometric Langlands conjecture gives a vector space of automorphic forms on $M$.
Langlands duality identifies it with a derived version of the functions on the stack $\Loc_{G^\vee}(M)$ of local systems.
Very little is known about these spaces directly (loc.\ cit.), and Jordan \cite[Question~1.4]{Jor23} asks for the space at $\Psi=0$.
We call the identification of the two spaces, together with the operators of knots, the \emph{classical 3d Langlands conjecture}.

We study the conjecture for the groups $\GL_n$ and torus bundles over the circle.
We compute both spaces with their operators, and we ask what determines the isomorphism between them.
For a fixed $n$, the Hecke operators and a normalization determine the isomorphism for some torus bundles, but not for the 3-torus and $n\ge2$.
If we consider all $n$ together and require compatibility with parabolic induction, then there is exactly one normalized isomorphism.

\subsection{The conjecture}\label{subsec:conjecture}

Let $G$ be a reductive group and $M$ a closed oriented 3-manifold.
We write $\cA_G(M)$ for the space of ``automorphic forms on $M$'' at $\Psi=0$, following Ben-Zvi \cite[Section~6.2]{BZ26}.
We know of no direct definition of this space with its Hecke operators for general $M$, and we return to a proposal of Safronov in \cref{subsec:earlier}.

On the other side, let $\omega$ be the dualizing complex of the derived stack $\Loc_{G^\vee}(M)$, and let $R\Gamma_{\cN}(\Loc_{G^\vee}(M),\omega)$ be its sections with nilpotent support.
This is a derived version of the functions on $\Loc_{G^\vee}(M)$, and the functions act on it by multiplication.
For general $M$, the nilpotent condition also needs a definition, so that the following conjecture is not yet precise.

\begin{conjecture}[Classical 3d Langlands conjecture]\label{conj:classical}
There is an isomorphism
\[
\cA_G(M)\simeq R\Gamma_{\cN}\bigl(\Loc_{G^\vee}(M),\omega\bigr)
\]
that carries, for every knot $\kappa$ in $M$ and every representation $V$ of $G^\vee$, the Hecke operator of $V$ along $\kappa$ to the multiplication by the function $\rho\mapsto\tr_V\rho(\kappa)$.
\end{conjecture}

This is our formulation of the duality described by Ben-Zvi \cite[Section~6.2]{BZ26}.
In a report on joint work in progress with Ben-Zvi, Gunningham and Jordan, Safronov \cite[p.~8]{Saf21} stated a conjecture of the same form for $G=\mathrm{SL}_2$, without the operators of knots.
Its automorphic side is the homology of a space of connections on $M$, with a nilpotent condition.
The case where $G$ is a torus is announced there as a theorem, and the conjecture for $\mathrm{SL}_2$ is said to hold for the 3-sphere, without proofs.

If we use that the categories below are locally constant in families of curves, then both sides have a definition if $M$ is the mapping torus of a mapping class $\varphi$ of a closed oriented surface $C$.
Betti geometric Langlands \cite{BZN16} attaches two categories to $C$.
The automorphic one is the category $\Shv_{\cN}(\Bun_G(C))$ of sheaves with nilpotent singular support on the moduli stack of $G$-bundles, for a complex structure on $C$.
The spectral one is the category $\IndCoh_{\cN}(\Loc_{G^\vee}(C))$ of ind-coherent sheaves with nilpotent singular support \cite{AG15} on the stack of local systems.

Following \cite[Section~D.5.5]{BZSV24}, we define the two spaces attached to $M$ as the traces of $\varphi$ on these categories.
The action of $\varphi$ on the automorphic category comes from the local constancy of these categories in families of curves, which Nadler and Yun conjectured \cite[Conjecture~4.4.3]{NY21} (\cref{subsec:earlier}).
The local systems on $C$ that are fixed by $\varphi$ are the local systems on $M$, so that the spectral trace is a space on $\Loc_{G^\vee}(M)$, like the right-hand side of \cref{conj:classical}.
We do not prove that the two spaces agree, even for torus bundles.

Hecke operators on the automorphic trace are defined for \emph{closed braids}, that is, for closed curves in $M$ that are transverse to the fibers.
Each trace also has a distinguished element, given by the Whittaker sheaf on one side and by the structure sheaf on the other.
The Whittaker sheaf depends on a square root of the canonical bundle of $C$, and we choose one that $\varphi$ fixes, and the trivial one for an elliptic curve.

\begin{conjecture}[The case of mapping tori]\label{conj:mapping-tori}
Let $M$ be the mapping torus of a mapping class $\varphi$ of a closed oriented surface $C$.
There is an isomorphism
\[
\Tr\bigl(\varphi;\Shv_{\cN}(\Bun_G(C))\bigr)\simeq\Tr\bigl(\varphi;\IndCoh_{\cN}(\Loc_{G^\vee}(C))\bigr)
\]
with the following properties.
\begin{enumerate}
\item\label{it:conj-loops} For every closed braid $\kappa$ in $M$ and every representation $V$ of $G^\vee$, it carries the Hecke operator of $V$ along $\kappa$ to the multiplication by the function $\rho\mapsto\tr_V\rho(\kappa)$.
\item\label{it:conj-whittaker} It carries the class of the Whittaker sheaf to the class of the structure sheaf.
\end{enumerate}
\end{conjecture}

\Cref{conj:mapping-tori} would follow from an equivalence of the two categories that is compatible with the actions of mapping classes and with Hecke functors at moving points, and that matches the two sheaves.
We do not use such an equivalence (\cref{subsec:earlier}).
In both conjectures, knots and braids are oriented, and if $\kappa$ has several components, then $\tr_V\rho(\kappa)$ is the product over the components.

Instead, we compute the two traces explicitly for torus bundles, together with the operators of loops, and compare the results.
Unlike an equivalence of categories by itself, this also shows what the two spaces look like and which operators determine the isomorphism.

\subsection{Results}\label{subsec:results}

Let $M$ be an orientable torus bundle over the circle, that is, the mapping torus of a matrix $\varphi\in\SL_2(\Z)$ that acts on an elliptic curve $E$ as a real torus.
For $n\ge0$, we write $\Vaut_n$ and $\Vspec_n$ for the cohomology of the automorphic and the spectral trace in \cref{conj:mapping-tori} for $G=\GL_n$, and $\Vautz_n$ and $\Vspecz_n$ for their parts of cohomological degree zero.

All our theorems depend on results from the literature that we list in \cref{subsec:inputs}, including recent preprints.
Nadler and Yun \cite{NY21,NY26} study the nilpotent cone and the Hecke functors in families of curves, and Bu, P\u{a}durariu and Toda \cite{BPT26} decompose the spectral categories.

\subsubsection*{Degree zero}
The sum over all $n$ is an algebra on each side.
On the automorphic side, the product of classes for $\GL_{n_1}$ and $\GL_{n_2}$ is given by parabolic induction to $\GL_{n_1+n_2}$, that is, by extensions of bundles.
On the spectral side, it is given by extensions of local systems.
\Cref{tab:dictionary} lists the structures on the two sides.
Elements of these algebras have a rank $n$ and a degree, and a homomorphism of graded algebras preserves both.
The word \emph{degree} without an addition always means the cohomological degree.

\begin{table}[tb]
\centering
\caption{The structures on the two sides.}
\label{tab:dictionary}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Automorphic side $\Vaut_n$ & Spectral side $\Vspec_n$\\
\midrule
sheaves on the stack of & vector bundles on $E$ & local systems on $E$\\
distinguished class & Whittaker sheaf & structure sheaf\\
product & extensions of bundles & extensions of local systems\\
closed braid $\kappa$ & modifications of bundles along $\kappa$ & multiplication by $\tr\rho(\kappa)$\\
family of line bundles & tensor products & function of $\det\rho$\\
family of closed braids & modifications along the braids & integral of $\tr\rho$\\
\bottomrule
\end{tabular}
\end{table}

Let $n=1$.
Then $\Vautz_1$ and $\Vspecz_1$ are both the group ring of $H_1(M;\Z)$.
On the spectral side, this is the ring of functions on the local systems of rank one.
A closed braid acts on both sides as the multiplication by its homology class, and the distinguished elements are $1$.

We consider the Hecke operators for the standard representation of $\GL_n$.
A closed braid is \emph{connected} if it is a single closed curve, and it can go around the base in the positive or in the negative direction.
The operator of a closed braid with several components is the composite of the operators of its components (\cref{prop:braids}).
\begin{theorem}[Degree zero]\label{thm:degree-zero}
There is a unique homomorphism of graded algebras
\[
\Theta^0\colon\bigoplus_{n\ge0}\Vautz_n\longrightarrow\bigoplus_{n\ge0}\Vspecz_n
\]
that sends the class of the Whittaker sheaf to the class of the structure sheaf for every $n$, and carries the Hecke operator along every connected closed braid $\kappa$, in either direction, to multiplication by $\tr\rho(\kappa)$.
It is an isomorphism.
\end{theorem}

For a fixed $n$, the operators and the distinguished elements do not always determine the map.

\begin{theorem}[A fixed rank]\label{thm:fixed-rank}
Let $s_0$ be the smallest integer $s\ge1$ with $\tr\varphi^s=2$, and let $s_0=\infty$ if there is none.
The Hecke operators along connected closed braids and the class of the Whittaker sheaf determine $\Theta^0$ among the linear maps $\Vautz_n\to\Vspecz_n$ if and only if $n<2s_0$.
\end{theorem}

The number $s_0$ depends only on the trace of $\varphi$, and \cref{tab:cases} gives its values.
The table also shows which of Thurston's geometries $M$ has \cite[Theorem~1.18 and Table~1]{AFW15}.

\begin{table}[tb]
\centering
\caption{The cases for $\varphi$, with the geometry of the torus bundle $M$. The fourth column gives the numbers $n$ for which the operators and the class of the Whittaker sheaf determine $\Theta^0$ (\cref{thm:fixed-rank}). The last column says whether families of closed braids are needed in \cref{thm:all-degrees} (\cref{thm:families}).}
\label{tab:cases}
\small
\begin{tabular}{@{}llccc@{}}
\toprule
$\varphi$ & Geometry of $M$ & $s_0$ & Determined for & Families needed\\
\midrule
$\lvert\tr\varphi\rvert>2$ & Sol & $\infty$ & all $n$ & no\\
$\varphi=1$ & Euclidean & $1$ & $n=1$ & no\\
$\tr\varphi=2$, $\varphi\ne1$ & Nil & $1$ & $n=1$ & no\\
$\varphi=-1$ & Euclidean & $2$ & $n\le3$ & yes\\
$\tr\varphi=-2$, $\varphi\ne-1$ & Nil & $2$ & $n\le3$ & yes\\
$\tr\varphi=-1,0,1$ (order $3,4,6$) & Euclidean & $3,4,6$ & $n\le2s_0-1$ & yes\\
\bottomrule
\end{tabular}
\end{table}

For the 3-torus and $n=2$, the space $\Vautz_2$ has a basis of the products $\br{1,x}\br{1,y}$ for unordered pairs $\{x,y\}$ and further elements $\br{2,x}$, with $x,y\in\Z^3=H_1(M;\Z)$, where $\br{1,x}\in\Vautz_1$ is the element of $x$.
The linear map that fixes the $\br{2,x}$ and sends $\br{1,x}\br{1,y}$ to $\br{2,x+y}$ commutes with the operators of closed braids, and it sends the class of the Whittaker sheaf to zero.
So adding a small multiple of it to the identity gives further isomorphisms with the same properties (\cref{subsec:ex-torus}).
They do not preserve the products $\br{1,x}\br{1,y}$.

\Cref{thm:fixed-rank} concerns linear maps.
For $n\ge2s_0$, there is another isomorphism with these properties, except in some cases with $2s_0\le n<3s_0$, which we determine in \cref{cor:other-isomorphisms}.

\subsubsection*{All degrees}
In negative degrees, there are further operators.
A family of line bundles on $M$, parametrized by a closed oriented manifold $Z$, acts on $\Vaut_n$ by tensor products, and this gives an operator of degree $-\dim Z$, a \emph{twist}.
In the same way, a family of closed braids that is parametrized by $Z$ gives a Hecke operator of degree $-\dim Z$.
They are constructed with the formalism of traces of \cite{GKRV}.
On $\Vspec_n$, a family of closed braids acts by the integral of the function $\tr\rho$ over the family, and the twists act by the corresponding functions of $\det\rho$ (\cref{subsec:derived-functions}).
Here, a \emph{family of closed braids} is a continuous map $f\colon Z\times S^1\to M$ whose composite with the projection of $M$ to the base circle $\mathbb R/\Z$ is $(z,s)\mapsto ks$ for some $k\ge1$.
The strands of the closed curves $f(z,\cdot)$ may meet (\cref{def:families-of-braids}).

\begin{theorem}[All degrees]\label{thm:all-degrees}
There is a unique homomorphism of graded algebras
\[
\Theta\colon\bigoplus_{n\ge0}\Vaut_n\longrightarrow\bigoplus_{n\ge0}\Vspec_n
\]
with the properties of \cref{thm:degree-zero} that also intertwines the twists by families of line bundles and the Hecke operators along families of closed braids.
It is an isomorphism, and it equals $\Theta^0$ in degree zero.
\end{theorem}

The Hecke operator of any other representation of $\GL_n$ along a closed braid is a polynomial in the operators of the standard representation along closed braids (\cref{prop:representations}), and $\Theta$ is also compatible with it (\cref{cor:representations}).
So on cohomology, \cref{conj:mapping-tori} holds for $\GL_n$ and all orientable torus bundles.

The proof gives an explicit description of the two algebras.
Besides the rank and the degree, there is a third grading, by an integer $e$ that we call the \emph{index} (\cref{tab:gradings}).
On the automorphic side, it is the degree of the vector bundles.
All three numbers are additive under products, and only the degree enters the signs for the exchange of two factors.

\begin{table}[!ht]
\centering
\caption{The three gradings. The last column shows how the operator of a closed braid changes them. The braid goes $m$ times around the base, with $m<0$ for the negative direction.}
\label{tab:gradings}
\small
\begin{tabular}{@{}llll@{}}
\toprule
 & Automorphic side & Spectral side & Closed braid\\
\midrule
rank $n$ & rank of the bundles & rank of the local systems & $n\mapsto n$\\
index $e$ & degree of the bundles & minus the weight of the scalars in $\GL_n$ & $e\mapsto e+m$\\
degree & cohomological degree & cohomological degree & unchanged\\
\bottomrule
\end{tabular}
\end{table}

For $k\ge1$, let $A_k=\Z^2/(\varphi^k-1)\Z^2$, and let $K_k$ be the kernel of $\varphi^k-1$ on $\C^2$.
We write $(\cdot)_\varphi$ for the coinvariants of $\varphi$.

\begin{theorem}[The two algebras]\label{thm:structure}
Both algebras in \cref{thm:all-degrees} are zero in positive degrees.
Each is isomorphic to the symmetric algebra, with signs given by the degree, on a space $\bigoplus_{r\ge1,\,e\in\Z}Q_{r,e}$ of generators, where $Q_{r,e}$ has the rank $r$ and the index $e$.
With $k=\gcd(r,e)$, there is an isomorphism of graded vector spaces
\[
Q_{r,e}\simeq\bigl(\C[A_k]\otimes\Lambda[K_k]\bigr)_\varphi\otimes\Lambda[\zeta]\otimes\C[u],
\]
where $A_k$ has the degree $0$, $K_k$ and $\zeta$ have the degree $-1$, and $u$ has the degree $-2$.
\end{theorem}

In degree zero, $Q_{r,e}$ is therefore $\C[A_k]_\varphi$, which has the set $A_k/\varphi$ of orbits as a basis.
For $n=1$, we have $r=1$ and $k=1$, and $\varphi$ is the identity on $A_1$, because $\varphi-1$ is zero there.
So the part of degree zero is $\bigoplus_{e\in\Z}\C[A_1]=\C[\Z\oplus A_1]$, the group ring of $H_1(M;\Z)$ from above, and the index $e$ counts how often a loop goes around the base.

For $n=2$, consider the hyperbolic matrix $\varphi=\bigl(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\bigr)$.
Here, $A_1=0$, and $A_2$ is cyclic of order $5$ with the three orbits $\{0\}$, $\{\pm1\}$ and $\{\pm2\}$ of $\varphi$.
So in degree zero, there is one generator of rank $1$ for every index $e$, and there are one or three generators of rank $2$ for odd or even $e$.
The orbits on the characters of $A_2$ have the same lengths, and they correspond to the three families of semisimple local systems of rank two on $M$.
These are the sums of two local systems of rank one, for the trivial character, and two families of irreducible ones.
In \cref{subsec:ex-hyperbolic}, we write down $\Theta^0$ for this example.

In general, the factors $\Lambda[\zeta]$ and $\C[u]$ come from twists, and the classes from $K_k$ come from twists or from families of closed braids.

\begin{theorem}[Families of closed braids]\label{thm:families}
The following statements are equivalent.
\begin{enumerate}
\item\label{it:fam-s} $s_0\in\{1,\infty\}$.
\item\label{it:fam-generation} Under products, twists and the operators along single closed braids, the classes of degree zero generate each of the two algebras.
\item\label{it:fam-unique} $\Theta$ is the only homomorphism of graded algebras that has the properties in \cref{thm:all-degrees} except possibly the compatibility with families of closed braids.
\end{enumerate}
If they do not hold, then there is also an isomorphism different from $\Theta$ with the properties in \ref{it:fam-unique}.
\end{theorem}

\emph{What is new.}
To our knowledge, the following results are new: the existence of the isomorphism for $\varphi$ of infinite order and $n\ge2$, the uniqueness for the two traces in \cref{thm:degree-zero,thm:all-degrees}, the criterion in \cref{thm:fixed-rank}, and \cref{thm:structure,thm:families} with the description of the operators.
The idea of comparing all $\GL_n$ at once, with a unique isomorphism of algebras, appears in the work of Schiffmann and Vasserot in a related setting (\cref{subsec:earlier}).

For the 3-torus and for $\varphi$ of finite order, a large part of the isomorphism should follow from the proof of the geometric Langlands conjecture (\cref{subsec:earlier}).
Our proof does not use an equivalence of categories.

\subsection{Method of proof}\label{subsec:method}

We compute the two traces separately and compare the results, without comparing the categories.
As algebras, both sides turn out to be symmetric algebras with the same generators, but there are many isomorphisms between two such algebras.
The main difficulty is to find one that respects the operators, first in degree zero and then in all degrees.

\emph{The two algebras.}
The two categories consist of sheaves on different stacks, and we first need a description that they share.
Both decompose by slopes: by Harder--Narasimhan types on the automorphic side, and by the decomposition of Bu, P\u{a}durariu and Toda \cite{BPT26} on the spectral side.
For the rank $r$ and the index $e$, the part of one slope behaves like sheaves on the space of $k=\gcd(r,e)$ unordered points.
On the automorphic side, these are locally constant sheaves for points on $E$, and on the spectral side, quasi-coherent sheaves for points on the torus of characters of $\pi_1(E)$.
In the trace of $\varphi$, the points are permuted, and every cycle contributes one factor.
For $k$ points on $E$, a cycle of length $k$ has a total displacement in $A_k$.
For $k$ characters, it is given by a character fixed by $\varphi^k$, that is, by a character of $A_k$.
The displacements give a basis of $\C[A_k]_\varphi$, and the functions on the characters of $A_k$ give the same space, which explains the form of \cref{thm:structure} in degree zero.
On the spectral side, the decomposition does not say what the category of one slope contains.
We construct one object from $k$ points that move freely, and a count shows that it generates the whole category (\cref{thm:one-slope}).

\emph{The operators in degree zero.}
The operators along connected closed braids are derivations for the product (\cref{thm:product-rule,thm:spectral-product-rule}), so that it is enough to compare them on the generators.
On the spectral side, they multiply by traces.
Near an orbit of $\nu$ characters with $\tr\varphi^\nu\ne2$, the generators become explicit symmetric functions of the eigenvalues of $\rho(t^\nu)$, for a loop $t$ around the base.
On the automorphic side, most of the spaces of modifications of a bundle are too complicated for a direct computation.
Over a field with $q$ elements, however, it is enough to count their points, and the numbers are structure constants of the Hall algebra of an elliptic curve.
They are polynomials in $q^{\pm1}$ and in traces of powers of the Frobenius, which has the determinant $q$.
Closed braids and Frobenius elements act on the cohomology of the same spaces through one fundamental group, in which the Frobenius elements are dense.
So the polynomials also give the operators for $\varphi$, which has the determinant one, if we put $q=1$ (\cref{thm:all-loops}).
For hyperbolic $\varphi$, relations in the Hall algebra show that the automorphic generators are represented by the same symmetric functions as the spectral ones, up to a factor that depends only on the rank and is compatible with the products.
So the coefficients of the operators agree for hyperbolic $\varphi$, and hence for all $\varphi$, because they are polynomials in the traces.

\emph{Uniqueness.}
The classes of the Whittaker sheaves for all $n$ generate the whole algebra under products and operators (\cref{thm:generation}), so that there is no freedom left.
For a fixed $n$, products are not available.
If $n<2s_0$, then an orbit of length $s_0$ occurs at most once, and the operators and the class of the Whittaker sheaf still suffice, because this class generates everything at general local systems.
If $n\ge2s_0$, then such an orbit can occur twice.
A product of two generators there can be replaced by a single generator.
This commutes with the operators, and it can be corrected on the single generators such that it respects the class of the Whittaker sheaf.
So uniqueness fails, as for the 3-torus.

\emph{Existence in all degrees.}
With twists and families of closed braids, everything is still generated from degree zero (\cref{thm:all-generation}).
So there is only one candidate for $\Theta$, and the question is whether it is well defined, that is, whether every relation on the automorphic side also holds on the spectral side.
We do not know all relations, because we do not have explicit formulas for all operators.
But functions of the restriction of $\rho$ to the fiber act on both sides, so that we can check a relation near one $\varphi$-stable multiset of $n$ characters at a time.
If the multiset contains at least two different orbits, then every element near it is a product, and we use induction on $n$.
If it is a single orbit, or a multiple of an orbit that can be deformed, then we replace $\varphi$ by a power and reduce to $n=1$ or to trace $2$, where the operators are explicit.
Only finitely many multisets remain.
There, a polynomial in the operators turns all generators of rank $n$ into products, so that the relation holds after the multiplication by it.
Since elements at these multisets are determined by their values, as in degree zero, this factor can be cancelled.

\emph{Families of closed braids.}
If $2\le s_0<\infty$, then the orbits of length $s_0$ can be deformed, and this gives classes of degree $-1$ that do not come from twists.
Without families, no operator reaches them from degree zero, and we construct an automorphism that changes them and preserves the rest of the structure (\cref{prop:families-all-ranks}).
The strands in such a family can meet, and to define its operator, we extend the exchange of Hecke functors to points that coincide (\cref{thm:exchange}).

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{The geometric Langlands equivalence.}
The Betti version of the geometric Langlands conjecture was formulated by Ben-Zvi and Nadler \cite{BZN16}.
Gaitsgory and Raskin showed that it follows from the de Rham version \cite[Theorem~3.5.2]{GR24}.
They and their coauthors proved the latter in a series of preprints \cite{GLC4,GLC5}, also for curves of genus one \cite[Section~3]{GLC5}.
For the 3-torus, and for $\varphi$ of finite order, where $\varphi$ is an automorphism of a suitable elliptic curve, we expect that this gives an isomorphism $\Vaut_n\simeq\Vspec_n$ for each $n$ that has the properties in \cref{thm:all-degrees}, except for the products.
For the products, one also needs the compatibility with Eisenstein series, which Gaitsgory and Raskin state for other categories of sheaves \cite[Theorem~1.4.6 and Remark~9.0.1]{GR25}.

If $\varphi$ has infinite order, then one needs in addition that the equivalence is compatible with the action of the mapping class group that comes from the moduli of curves.
Nadler and Yun expect this \cite[Section~1.3]{NY26}, but we know of no proof.

\emph{State spaces of 3-manifolds at the classical point.}
Ben-Zvi, Sakellaridis and Venkatesh \cite[Section~D.5.5]{BZSV24} regard the trace of an automorphism of a curve as the state space of its mapping torus, and we follow them.
Ben-Zvi \cite[Section~6.2]{BZ26} describes the spaces for general $M$ and states that they and the duality follow from the proof of the geometric Langlands conjecture, without giving details.
Safronov \cite{Saf21} proposes the homology of a space of connections on $M$ as the automorphic side.
We do not know how this proposal is related to the trace that we compute.

\emph{Betti geometric Langlands in families of curves.}
Nadler and Yun \cite[Conjecture~4.4.3]{NY21} conjectured that the categories of sheaves with nilpotent singular support are locally constant in families of curves, and F\ae rgeman and Kj\ae rsgaard \cite[Theorem~1.2.5.1]{FK26} proved this in a recent preprint, for genus at least one and groups with a simply connected commutator subgroup.
They point out that it does not follow from the Betti geometric Langlands conjecture.
For $\GL_n$ and genus one, we give a direct proof (\cref{prop:local-constancy}), and we use the action of mapping classes that it gives.
The Hecke functors at moving points, from which we obtain the operators of closed braids, are those of Nadler and Yun \cite[Section~4.4]{NY21}, \cite[Section~5.3]{NY26}.
On a fixed curve, Hecke functors at moving points give analogues of the excursion operators of V.~Lafforgue \cite{Laf18}, which Nadler and Yun \cite{NY16} constructed for sheaves with nilpotent singular support.

\emph{Traces of categories, and the Frobenius in place of $\varphi$.}
The formalism of traces that we use is that of Gaitsgory, Kazhdan, Rozenblyum and Varshavsky \cite{GKRV}.
For a curve over a finite field, Gaitsgory and Raskin take the trace of the Frobenius on an equivalence of categories, and they identify the space of unramified automorphic functions with finite support with the sections of the dualizing complex on a stack of local systems \cite[Theorems~0.1.7 and~0.2.2]{GR25}.
Integrals of holonomy over families of loops, by which families of closed braids act, also occur in string topology, in the work of Abbaspour and Zeinalian \cite[Section~6]{AZ07}.

\emph{The quantum side.}
Conjectures for the stacks of local systems that are parallel to that on skein modules are due to Kaubrys \cite[Conjecture~1]{Kau24} for cohomological Donaldson--Thomas invariants and to Safronov for BPS cohomology, stated by Bu, Davison, Ib\'a\~nez N\'u\~nez, Kinjo and P\u{a}durariu \cite[Conjecture~10.3.33]{BDINKP25}.
These conjectures do not compare Hecke eigenvalues with traces of holonomy.
For curves, Campbell, Dhillon and Raskin \cite[Section~1.2]{CDR19} note that the Hecke eigensheaf condition is empty at irrational levels.
Gunningham and Safronov \cite[Theorem~A]{GS26} expressed a completed form of skein modules of 3-manifolds by the cohomology of a sheaf of vanishing cycles on the stack of local systems.

For torus bundles and generic parameter, the dimensions of skein modules were computed by Kinnear \cite[Theorem~1.2]{Kin25} for $\SL_2$ and by Bierent, Jordan, Vancraeynest and Vazirani \cite[Theorem~1.2]{BJVV25} for $\GL_N$, and for hyperbolic $\varphi$, Kaya \cite{Kay26} treated the summand for $\SL_N$ that contains the empty skein.
At generic parameter, the $\GL_n$-skein modules of $M$ are finite-dimensional, whereas the spaces $\Vautz_n$ with $n\ge1$ are infinite-dimensional.
We compare our basis with the dimensions for $\GL_n$ in \cref{subsec:skein}.

\emph{All ranks together.}
Schiffmann and Vasserot \cite{SV12} compared the two sides of the Langlands correspondence for curves for all $\GL_n$ at once, with products given by extensions.
Between suitable algebras that are generated in rank one, they prove that there is a unique isomorphism or anti-isomorphism that restricts to class field theory in rank one.
They also state that it intertwines the Hecke and the Wilson operators \cite[Section~0.4]{SV12}.
In our case, rank one does not generate the algebras, and the classes of the Whittaker sheaves for all $n$ have this role.
Kapranov, Schiffmann and Vasserot described the algebra of all unramified automorphic functions for all $\GL_n$ over a function field in terms of Galois representations \cite[Corollary~3.15]{KSV12}.
They also showed that the product of the Hall algebra is a morphism of modules over the Hecke algebra \cite[Proposition~2.7]{KSV12}.
For the modifications of length one at a point, this is a product rule.
Braverman and Gaitsgory \cite[Theorem~2.3.7]{BG02} proved that the geometric Eisenstein series functors are compatible with Hecke functors in the same way.
Here, we prove the product rule for the operators along closed braids (\cref{thm:product-rule}), which are traces over compositions of Hecke functors.
For an elliptic curve, Bezrukavnikov, Losev and Ma expect an equivalence of categories for all ranks together that is compatible with parabolic induction \cite[Section~1]{BLM26}, and Li, Nadler and Yun deduce the Betti geometric Langlands conjecture from a conjecture on the affine Hecke category \cite[Section~1.5]{LNY24}.

\emph{Uniqueness.}
For $p$-adic fields, the local correspondences for $\GL_n$ for all $n$ are characterized together, by class field theory and the factors of pairs \cite[Theorem~1.8]{Hen02}.
In the work of Ben-Zvi, Chen, Helm and Nadler \cite[Theorem~1.12]{BZCHN} and of Hellmann \cite[Theorem~1.6 and Section~4.7]{Hel23}, compatibility with parabolic induction and a normalization are also known or expected to determine categorical forms of the local correspondence.
In Hellmann's conjecture \cite[Conjecture~1.2]{Hel23}, the normalization also relates a Whittaker object to the structure sheaf.
These results concern representations or functors, and we have not found a uniqueness statement for the traces that we consider.

\emph{Hall algebras and symmetric algebras.}
The decomposition by orbits of characters corresponds to Fr\u{a}\c{t}il\u{a}'s decomposition of the Hall algebra of an elliptic curve \cite[Theorem~5.2]{Fra11}.
For the operators, we use the relations of Burban and Schiffmann \cite{BS12} in the Hall algebra of an elliptic curve over a finite field, and they also show that their algebra specializes to a polynomial algebra \cite[Proposition~6.3]{BS12}.
At generic parameter, Bierent, Jordan, Vancraeynest and Vazirani expect that the derived skein modules of a closed 3-manifold for all $\GL_n$ also form a symmetric algebra, with a product given by parabolic induction \cite[p.~4]{BJVV25}.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:setting} fixes the conventions and lists the results from the literature that we use.
\Cref{sec:basis} constructs the basis of $\Vautz_n$, and \cref{sec:hecke} computes the class of the Whittaker sheaf and the operators of closed braids.
\Cref{sec:slopes} computes the spectral trace by slopes, and \cref{sec:spectral-operators} describes the product and the operators on it.
\Cref{sec:degree-zero} proves \cref{thm:degree-zero,thm:fixed-rank}.
\Cref{sec:negative-automorphic,sec:negative-spectral} treat the two sides in all degrees, and \cref{sec:all-degrees} proves \cref{thm:all-degrees,thm:structure}.
\Cref{sec:examples} proves \cref{thm:families} and contains examples.
\Cref{sec:number-theory} compares the results with number theory and with skein modules.
\Cref{sec:questions} contains open questions.

\subsection{Notation}\label{subsec:notation}

All sheaves, stacks and categories are over $\C$, and sheaves are for the analytic topology.
Categories are $\C$-linear stable $\infty$-categories, and functors are derived.
The degree of an element of a trace is its cohomological degree, and the degree of a vector bundle is always called the degree of the bundle.
The rank and the index of an element are those of \cref{tab:gradings}.
A character of a group is a homomorphism to $\C^\times$.
We write $\Tr$ for the trace of an endofunctor and $\tr$ for the trace of a matrix.

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The text, the comparison with the literature and checks of the arguments were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research and is responsible for the submission.

\section{Setting and inputs}\label{sec:setting}

We define the two traces, their products and the operators, and we list the results from the literature that we use.

\subsection{The torus bundle and its loops}\label{subsec:bundle}

We fix a matrix $\varphi\in\SL_2(\Z)$ and write $\tau_k=\tr\varphi^k$ for $k\ge1$, and $\tau=\tau_1$.
It acts on the elliptic curve $E$ as a real torus, and $M$ is its mapping torus.
We write the group $\pi_1(E)=\Z^2$ additively.
The group $\pi_1(M)$ is generated by $\Z^2$ and by the class $t$ of the loop that goes once around the base through the origins of the fibers.
A product of loops is read from right to left.
We orient $t$ such that
\begin{equation}\label{eq:relation}
t\gamma t^{-1}=\varphi(\gamma)\qquad\text{for }\gamma\in\Z^2 .
\end{equation}

For $k\ge1$, we put
\[
A_k=\Z^2/(\varphi^k-1)\Z^2,\qquad A=A_1 .
\]
These groups are finite if and only if $\tau_k\ne2$.
The matrix $\varphi$ acts on $A_k$, and we write $A_k/\varphi$ for the set of orbits.
Let $\dual E=\Hom(\Z^2,\C^\times)$ be the torus of characters of the fiber.
For $\chi\in\dual E$, we write $\varphi\chi=\chi\circ\varphi$.
The fixed points $\dual E^{\varphi^k}$ of $\varphi^k$ are the characters of $A_k$.

The free homotopy classes of the loops $\gamma t^k$ with $k\ge1$ correspond to the elements of $A_k/\varphi$.
Indeed, by \eqref{eq:relation}, conjugation by $\gamma'\in\Z^2$ replaces $\gamma$ by $\gamma+\gamma'-\varphi^k(\gamma')$, and conjugation by $t$ replaces $\gamma$ by $\varphi(\gamma)$.

\subsection{The two traces}\label{subsec:traces}

Let $\Bun_n$ be the moduli stack of vector bundles of rank $n$ on $E$, and let $\Loc_n$ be the derived stack of local systems of rank $n$ on $E$.
For $n=0$, both are a point.
We write
\[
\Vaut_n=H^\bullet\Tr\bigl(\varphi;\Shv_{\cN}(\Bun_n)\bigr),\qquad
\Vspec_n=H^\bullet\Tr\bigl(\varphi;\IndCoh_{\cN}(\Loc_n)\bigr),
\]
and $\Vautz_n$, $\Vspecz_n$ for the parts of cohomological degree zero.
So $\Vaut_0=\Vspec_0=\C$.
On both categories, $\varphi$ acts by push-forward.

\subsubsection*{The automorphic side}
A complex of sheaves is \emph{weakly constructible} if its cohomology sheaves are locally constant on the strata of a locally finite subanalytic stratification.
We require neither that the complex is bounded nor that its stalks are finite-dimensional.
As in \cite[Section~A.1.3]{NY21}, the objects of $\Shv_{\cN}(\Bun_n)$ are the complexes on $\Bun_n$ that are weakly constructible on smooth charts and have nilpotent singular support.
Since $\varphi$ need not be holomorphic, its action on sheaves is the transport along a path $E_b$, $0\le b\le1$, of elliptic curves whose ends are glued by $\varphi$.
It exists by \cref{prop:local-constancy}, and we give the details in \cref{subsec:strata}.

The Whittaker sheaf is defined by a functional.
Consider the stack of bundles with a full flag whose graded pieces are identified with $\cO$, and let $i$ be its map to $\Bun_n$.
Let $f$ be the function on it that is the sum of the $n-1$ extension classes of neighboring pieces in $H^1(E,\cO)\simeq\C$.
The \emph{Whittaker functional} sends $\cF$ to the stalk of $R\Gamma_{\{\operatorname{Re}f\ge0\}}(i^!\cF)$ at the split bundle \cite[(3.8)]{NT22}.
In the source, the flag depends on a square root of the canonical bundle of $E$.
We take the trivial one, which is the only one that every element of $\SL_2(\Z)$ fixes.
For the mapping classes of a general surface in \cref{conj:mapping-tori}, a fixed square root exists, because an oriented 3-manifold has a spin structure.
On a chart, nilpotent sheaves are weakly constructible for one fixed stratification.
So the functional is a finite limit of stalks, it preserves limits and colimits, and it is corepresented by a compact object of $\Shv_{\cN}(\Bun_n)$, the \emph{Whittaker sheaf}.
The functional commutes with $\varphi$, because the construction applies to the family of the curves $E_b$ (\cref{lem:whittaker-stalk} and the proof of \cref{prop:whittaker-class}).
To fix the isomorphism, one has to choose a square root of the number by which the gluing multiplies a trivialization of the canonical bundle, and the class of the Whittaker sheaf does not depend on this choice (\cref{prop:whittaker-class}).
We write $v_n\in\Vautz_n$ for this class.

\subsubsection*{The spectral side}
The category $\IndCoh_{\cN}(\Loc_n)$ is defined in \cite[Sections~8.2 and~11.1]{AG15}.
The singular support of an object is a set of pairs of a local system and an endomorphism of it, and it is nilpotent if all these endomorphisms are nilpotent.
The structure sheaf of $\Loc_n$ has the singular support zero.
We write $\one_n\in\Vspecz_n$ for its class, with the canonical isomorphism to its image under $\varphi$.

Let $\Loc_n(M)$ be the derived stack of local systems of rank $n$ on $M$, and let $\cO(\Loc_n(M))$ be the algebra of its functions of degree zero.
These are the $\GL_n$-invariant functions on the scheme of representations of $\pi_1(M)$.
The stack $\Loc_n(M)$ is the fixed stack of $\varphi$ on $\Loc_n$.
Indeed, by \eqref{eq:relation}, a local system on $M$ is a local system on $E$ with an isomorphism from its image under $\varphi$ to itself, and this isomorphism is $\rho(t)$.
So $\cO(\Loc_n(M))$ acts on $\Vspec_n$ by \ref{in:qcoh}, and we call this action multiplication.

\subsection{Products and operators}\label{subsec:operators}

We define the two products, by parabolic induction, and the operators along closed braids.

\subsubsection*{Products}
Let $n=n_1+n_2$.
Let $\Bun_P$ be the stack of extensions $0\to\cE_1\to\cE\to\cE_2\to0$ of bundles of the ranks $n_1$ and $n_2$, with the maps $p$ to $\cE$ and $q$ to $(\cE_1,\cE_2)$.
For fixed degrees of $\cE_1$ and $\cE_2$, the \emph{constant term} is the functor $\CT=q_*p^!$.
We show in \cref{sec:hecke} that it preserves nilpotent sheaves, commutes with colimits of nilpotent sheaves, and commutes with $\varphi$.
It also preserves limits, and nilpotent sheaves are closed under limits.
So it has a left adjoint
\[
\Eis\colon\Shv_{\cN}(\Bun_{n_1}\times\Bun_{n_2})\longrightarrow\Shv_{\cN}(\Bun_n),
\]
which preserves compact objects and commutes with $\varphi$.
This is our definition of \emph{parabolic induction} on the automorphic side, without a shift.
By \cite[Proposition~4.1.0.1]{FK26}, $\Eis$ is the functor $p_!q^*$, but we do not use this.
The external product of sheaves also preserves compact objects.
We show this in the proof of \cref{thm:product}, with the generators of \cref{sec:basis}.
Its composite with $\Eis$ induces on traces, summed over the degrees, the product
\[
*\colon\Vaut_{n_1}\otimes\Vaut_{n_2}\longrightarrow\Vaut_n .
\]

On the spectral side, let $\Loc_P$ be the derived stack of extensions $0\to\rho_1\to\rho\to\rho_2\to0$ of local systems of the ranks $n_1$ and $n_2$ on $E$, with the maps $p\colon\Loc_P\to\Loc_n$ and $q\colon\Loc_P\to\Loc_{n_1}\times\Loc_{n_2}$.
The external product with $p_*q^*$ induces the product $*$ on $\bigoplus_n\Vspec_n$, by the following lemma.

\begin{lemma}\label{lem:hall-functor}
The functor $p_*q^*$ from $\Loc_{n_1}\times\Loc_{n_2}$ to $\Loc_n$ preserves coherent objects and nilpotent singular support, and it commutes with $\varphi$.
\end{lemma}

\begin{proof}
The relative tangent complex of $q$ at a point is the cohomology of $E$ with coefficients in a local system, in degrees from $-1$ to $1$.
So $q$ is quasi-smooth, $q^*$ preserves coherent objects, and it agrees with $q^!$ up to the tensor product with a shifted line bundle.
The map $p$ is schematic and proper, since its fibers are closed in Grassmannians, so that $p_*$ preserves coherent objects.
The diagram of $p$ and $q$ depends only on the torus $E$, and hence it commutes with $\varphi$.

For the singular support, we identify the dual of $H^2(E,\End(\rho))$ with $\End(\rho)$ by Poincar\'e duality and the trace.
In the same way, the dual for $\Loc_P$ consists of the sections of the quotient of the sheaf of endomorphisms of $\rho$ by those that map $\rho$ to $\rho_1$ and $\rho_1$ to $0$.
The pull-back of covectors along $q$ sends a pair of endomorphisms of $\rho_1$ and $\rho_2$ to its image in this quotient.
By \ref{in:support}, $q^!$ of a nilpotent object has its singular support in the image of the pairs of nilpotent endomorphisms.
Also by \ref{in:support}, a covector $y\in\End(\rho)$ in the singular support of the push-forward along $p$ has its image in this set for some point of $\Loc_P$ over $\rho$.
Then $y$ preserves $\rho_1$ and is nilpotent on $\rho_1$ and $\rho_2$, and hence it is nilpotent.
\end{proof}

Both products are associative.
On the spectral side, base change \ref{in:basechange} identifies the two composites for three factors with the functor for filtrations with three pieces. It applies to $q^*$, because $q$ is quasi-smooth with a trivial relative canonical bundle (\cref{subsec:spectral-slopes}), so that $q^*$ and $q^!$ agree up to a shift.
On the automorphic side, base change does the same for the constant terms, and we pass to the left adjoints.
In degree zero, \cref{thm:product} computes the automorphic product.

\subsubsection*{Hecke functors}
For a point $x$ of a curve $E_b$ and $0\le i\le n$, we consider the stack of pairs $\cE\subset\cE'$ of bundles of rank $n$ with $\cE'/\cE\simeq\cO_x^{\oplus i}$.
We write $H^i_x$ for the pull-back of sheaves along $(\cE\subset\cE')\mapsto\cE$, followed by the push-forward along $(\cE\subset\cE')\mapsto\cE'$, without a shift.
For $i=1$, we omit the index $i$.
The \emph{dual} Hecke functor is defined with the two maps exchanged.
Both maps are bundles of Grassmannians.
So the right adjoint of a Hecke functor is the dual Hecke functor for the same $i$, up to an even shift.
By \ref{in:hecke}, both preserve nilpotent sheaves, also for a point that moves with $b$.
In particular, Hecke functors preserve compact objects.
They commute with the restriction to one curve by proper base change, because the relative stack of pairs restricts to that of the curve.

\subsubsection*{Operators along closed braids}
Let $m\ge1$.
A closed braid that goes $m$ times around the base is given by $m$ points $x_1(b),\dots,x_m(b)$ of $E_b$ that are different for every $b$ and depend piecewise analytically on $b$.
Moreover, $\varphi$ maps the set of the $x_i(1)$ to the set of the $x_i(0)$.
Hecke functors at different points commute, so that the composite of the functors $H_{x_i(b)}$ does not depend on the order of the points.
These composites form a family over the path.
At its two ends, they are related by the gluing, so that the composite for $b=0$ commutes with $\varphi$ up to an isomorphism that the path determines.
By the functoriality of traces, we obtain an operator on $\Vaut_n$.
For $m=1$, we define the operator for $H^i_{x_1(b)}$ in the same way.

If the closed braid is connected and, traversed in the direction of increasing $b$, belongs to the class of $\gamma t^m$, then we write $T_{m,\gamma}$ for this operator.
To find $\gamma$, we number the points such that $\varphi(x_i(1))=x_{i+1}(0)$, with the indices modulo $m$.
Then $\gamma$ is given by the formula of \cref{def:displacement} for lifts of the paths $x_i(b)$ to $\mathbb R^2$.
For $m<0$, let $T_{m,\gamma}$ be the operator that is defined by the dual Hecke functors along a connected closed braid in the class of $(\gamma t^m)^{-1}$, which goes $\lvert m\rvert$ times around the base in the positive direction.
By \cref{prop:braids} for $m\ge1$ and \eqref{eq:duality} for $m<0$, $T_{m,\gamma}$ depends only on the free homotopy class of $\gamma t^m$, and not on the choice of the braid.
We write $T_\gamma=T_{1,\gamma}$ and $T=T_0$, and $\Lambda^i_\gamma$ for the operator of the functors $H^i$ along $\gamma t$.

On $\Vspec_n$, the operator $T_{m,\gamma}$ is the multiplication by $\tr\rho(\gamma t^m)$ for $m\ne0$, and $\Lambda^i_\gamma$ is the multiplication by $\tr\Lambda^i\rho(\gamma t)$.

\subsubsection*{Normalization}
Two choices enter these definitions.
First, the modifications $\cE\subset\cE'$ along $\gamma t^m$ with $m>0$ correspond to $\rho$, and not to the dual of $\rho$.
So $T_\gamma$ raises the degree of the bundles by one, and $\tr\rho(\gamma t)$ has to raise the corresponding index on the spectral side.
Second, the Hecke functors are not shifted.
The shift by $n-1$ that makes $H_x$ correspond to a perverse sheaf would introduce signs that depend on $n$, and the operators would not be derivations.

\subsection{Inputs from the literature}\label{subsec:inputs}

We use the following results, besides general facts from the literature that we cite where they are needed.
\Cref{tab:inputs} shows where each of them enters.
The first list concerns the automorphic side, except for \ref{in:additivity}, which we use on both sides.
\begin{enumerate}[label=\textup{(Aut\arabic*)},leftmargin=*,widest=7]
\item\label{in:definitions} \emph{Definition of the category.} The category of sheaves with nilpotent singular support can be defined by the singular support alone, as in \cite{FK26}, or with weakly constructible complexes, as in \cite{NY21}. The two definitions agree, also for unbounded complexes. Indeed, both are defined on smooth charts, and the conditions are compatible with smooth pull-back \cite[Section~A.3.6]{NY21}. On a chart, the nilpotent cone is a closed conic subanalytic Lagrangian, also for the relative cone in \ref{in:lift} \cite[Theorem~4.2.6, Section~4.3.10 and Lemma~A.2.12]{NY21}. So it is contained in the union of the conormal bundles of the strata of a locally finite subanalytic stratification \cite[Corollary~8.3.22]{KS90}. This remains true for a refinement, and hence we can assume that the stratification satisfies the conditions of Whitney \cite[Section~2.1]{GPS23}. By a theorem of Ganatra, Pardon and Shende, a complex of sheaves has its singular support in this union if and only if it is locally constant on the strata \cite[Proposition~4.8]{GPS23}. They use complexes of abelian groups, and \cite{NY21} uses complexes of rational vector spaces, but all these conditions can be tested on the underlying complexes. A complex on a manifold is locally constant if and only if its cohomology sheaves are, because the cohomological dimension of a manifold is finite. In particular, one stratification suffices for all nilpotent sheaves on the chart, and nilpotent sheaves are closed under limits and colimits \cite[Section~A.1.3]{NY21}. For a single curve, the nilpotent cone is algebraic, so that on a chart of finite type it lies in the union of the conormal bundles of finitely many smooth algebraic subvarieties \cite[Lemma~2.1.2]{NY26}. By \cite[Th\'eor\`eme~2.2]{Ver76}, the stratification can then be chosen finite and algebraic.
\item\label{in:lift} \emph{The relative nilpotent cone.} For a family of curves, the covectors that vanish along some full flag, in the sense of \cref{subsec:strata}, form a closed conic Lagrangian that is non-characteristic over the base. It is the cone that defines the category of the relative stack, and it restricts to the nilpotent cone of each curve \cite[Theorem~4.4.3]{NY26}. For the base change of an algebraic family to a real analytic base, see \cite[Section~4.3.10]{NY21}.
\item\label{in:hecke} \emph{Hecke functors.} They preserve nilpotent singular support \cite[Theorem~4.4.6]{NY21}. This also holds for a point that moves with the base, over an algebraic base \cite[Theorem~5.3.1]{NY26} and over a real analytic base with a real analytic map to the universal curve, for a family that is pulled back from an algebraic one \cite[Theorem~4.4.9]{NY21}. For points that move piecewise analytically, we apply this on each analytic piece, which extends to an open interval.
\item\label{in:semistable} \emph{Semistable bundles.} We use the classification of Atiyah \cite{Ati57} and the following criterion of Bondal and Orlov, in the form of Bridgeland \cite[Theorems~5.1 and~5.4]{Bri99}. Consider an integral functor between the derived categories of two smooth projective varieties with trivial canonical bundles. Suppose that the images of two different points have no morphisms in any degree, and that the image of one point has only scalar endomorphisms and no self-extensions in degrees outside the interval from $0$ to the dimension. Then the functor is an equivalence. We treat families of curves in \cref{lem:stable}.
\item\label{in:whittaker} \emph{The Whittaker sheaf.} We use the definition of the Whittaker functional in \cite[(3.8)]{NT22}, in the form of \cref{subsec:traces}. We do not use the theorems of that paper.
\item\label{in:frobenius} \emph{Hall algebras over finite fields.} Consider the Hall algebra of an elliptic curve over a finite field and its subalgebra generated by the sums of all semistable sheaves of given classes. Generators and relations of the subalgebra are in \cite[Definition~5.2, Theorem~5.4 and Lemma~5.6]{BS12}, and the whole algebra is described in \cite[Theorem~5.2]{Fra11}. The latter depends on the unramified Langlands correspondence for $\GL_\nu$ over function fields, through \cite[Theorem~6.5 and Corollary~6.6]{Fra11}. For orbits of characters of even length, we correct its proof in \cref{lem:eigenform}. To pass from finite fields to closed braids, we use the trace formula of Grothendieck and Lefschetz and the density theorem of Chebotarev for schemes of finite type over $\Z$ \cite[Theorem~9.11]{Ser14}.
\item\label{in:additivity} \emph{Additivity of traces.} Traces are functorial for functors whose right adjoints preserve colimits \cite[Sections~3.2 and~3.4]{GKRV}, and a localization sequence of categories gives a cofiber sequence of traces, for endofunctors that are compatible with the functors of the sequence and with their right adjoints \cite[Theorem~3.4]{HSS17}. For autoequivalences, the second condition follows from the first. The categories have to be dualizable, which holds if they are compactly generated.
\end{enumerate}
The second list concerns the spectral side.
\begin{enumerate}[label=\textup{(Spec\arabic*)},leftmargin=*,widest=4]
\item\label{in:qcoh} \emph{Quasi-coherent sheaves.} The trace of $\varphi$ on quasi-coherent sheaves on $\Loc_n$ is the space of functions on the fixed stack $\Loc_n(M)$, in all degrees. The class of a vector bundle with a map to its image under $\varphi$ is the trace of the induced endomorphism of its restriction to the fixed stack \cite[Section~3.5.3 and Proposition~3.5.7]{GKRV}. This isomorphism is compatible with the algebra structures \cite[Theorem~3.8.5 and Remark~3.8.7]{GKRV}. The source treats pull-backs, and we apply it to the inverse of $\varphi$. This trace acts on the trace of every subcategory of $\IndCoh(\Loc_n)$ that is defined by a $\varphi$-invariant closed conical set of singular supports. The class of a vector bundle acts by the map that the tensor product with it induces \cite[Section~3.4.4 and Proposition~3.4.6]{GKRV}. The source assumes that the subcategory is dualizable and that the multiplication and the action have right adjoints that preserve colimits. Here, the subcategory is stable under the action \cite[Corollary~8.2.4]{AG15}, all categories are compactly generated \cite[Corollary~9.2.7]{AG15}, and the tensor products of compact objects are compact. The same statements hold for the stack $\Loc_P$ of \cref{subsec:operators}, which is also a quotient of a quasi-smooth affine scheme by an algebraic group.
\item\label{in:support} \emph{Singular support.} If $g$ is quasi-smooth, then the singular support of $g^!F$ is contained in the image of that of $F$ under the pull-back of covectors. If $g$ is schematic and proper, then every covector in the singular support of $g_*F$ has its pull-back in the singular support of $F$ at some point of the fiber of $g$ \cite[Lemmas~8.4.2 and~8.4.5 and Section~8.4.18]{AG15}. An object on a quasi-smooth affine scheme has the singular support zero if and only if it comes from a quasi-coherent complex \cite[Theorem~4.2.6]{AG15}. The category $\IndCoh_{\cN}(\Loc_n)$ is compactly generated by its coherent objects \cite[Corollary~9.2.8]{AG15}. This result is for global complete intersections, and $\Loc_n$ is the quotient by $\GL_n$ of the derived fiber of the commutator map $\GL_n\times\GL_n\to\GL_n$ at $1$.
\item\label{in:basechange} \emph{Base change.} For schematic maps $g$ of finite type between the stacks of \cref{subsec:operators}, the push-forward $g_*$ of ind-coherent sheaves satisfies base change with respect to the pull-backs $(-)^!$ \cite[Section~8.4.4]{AG15}.
\item\label{in:slopes} \emph{Decomposition by slopes.} The category of coherent objects in $\IndCoh_{\cN}(\Loc_n)$ has a semiorthogonal decomposition whose pieces are products of window categories for $\Loc_{d_1},\dots,\Loc_{d_k}$ with $\sum_id_i=n$. They are embedded by the functors of \cref{lem:hall-functor} and indexed by the weights $w_1,\dots,w_k\in\Z$ of the scalars with $w_1/d_1<\dots<w_k/d_k$ \cite[Theorem~4.3.3 and Example~4.4.5]{BPT26}.
\item\label{in:koszul} \emph{Koszul duality.} Ind-coherent sheaves on $\Loc_n$ and on its local models are equivalent to graded matrix factorizations, and the singular support becomes the support, for closed conical sets of singular supports that are invariant under the group \cite[Theorem~2.3.3, Proposition~2.3.9 and Lemma~2.3.10]{Tod21}. For $\Loc_n$, the equation $x_1x_2x_1^{-1}x_2^{-1}-1=0$ is regarded as a section of the vector bundle with the fiber $\mathfrak{gl}_n$ on $\GL_n\times\GL_n$. The equivalence is a tensor product with a Koszul factorization, so that it is an equivalence of differential graded categories.
\item\label{in:one-slope} \emph{Categories of one slope.} For the window categories of pairs of commuting matrices, we use the decomposition and the local structure from \cite[Theorem~1.1]{PT22a} and \cite[Theorem~3.1 and~(3.8)]{PT22b}. Further inputs are the cohomology of the Hilbert schemes of points on $\C^3$ with coefficients in vanishing cycles \cite[Corollary~6.7]{Dav16}, and its relation to periodic cyclic homology \cite[Theorem~1.1]{Efi12}. We also use the results on matrix factorizations, modules of covariants and the degeneration of the Hodge-to-de Rham spectral sequence in \cite[Theorem~8.1.1]{Pre11}, \cite[Theorem~1.6.1 and Proposition~4.4.4]{SVdB15} and \cite[Theorem~5.4]{Kal16}.
\end{enumerate}

\begin{table}[tb]
\centering
\caption{Where the inputs are used. An input also enters all results that depend on the statements in its row.}
\label{tab:inputs}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Input & Status & Used for\\
\midrule
\ref{in:lift} & recent preprint & all statements on $\Vaut_n$\\
\ref{in:definitions} & quoted & all statements on $\Vaut_n$\\
\ref{in:hecke} & quoted & operators (\cref{subsec:operators}, \cref{prop:braids})\\
\ref{in:semistable} & quoted & \cref{prop:local-constancy,thm:basis}\\
\ref{in:whittaker} & definition & class $v_n$ (\cref{prop:whittaker-class})\\
\ref{in:frobenius} & quoted, signs corrected & operators on single cycles (\cref{thm:all-loops})\\
\ref{in:additivity} & quoted & products, operators and bases on both sides\\
\midrule
\ref{in:qcoh} & quoted & action of functions on $\Vspec_n$\\
\ref{in:support}, \ref{in:basechange} & quoted & product on $\bigoplus_n\Vspec_n$\\
\ref{in:slopes} & recent preprint & decomposition of $\Vspec_n$ (\cref{sec:slopes})\\
\ref{in:koszul} & quoted & categories of one slope (\cref{sec:slopes})\\
\ref{in:one-slope} & quoted & trace of one slope (\cref{sec:slopes})\\
\bottomrule
\end{tabular}
\end{table}

The statements on $\Vaut_n$ in \cref{sec:basis,sec:hecke,sec:negative-automorphic} do not use the inputs of the second list.
The statements on $\Vspec_n$ in \cref{sec:slopes,sec:spectral-operators,sec:negative-spectral} use only \ref{in:additivity} from the first list.

\subsection{Singular support of unbounded complexes}\label{subsec:microlocal}

The calculus of singular support in \cite{KS90} is stated for bounded complexes.
The definition makes sense for all complexes, by the work of Robalo and Schapira \cite{RS18}.
We collect the estimates that we use and prove them without a bound.

Let $F$ be a complex of sheaves on a real analytic manifold $X$.
A covector $\xi$ at a point of $X$ does not belong to the \emph{singular support} $\mathrm{SS}(F)$ if it has a neighborhood $\Omega\subset T^*X$ with the following property.
If $f$ is a continuously differentiable function that is defined near a point $y$, with $f(y)=0$ and $df(y)\in\Omega$, then the stalk of $R\Gamma_{\{f\ge0\}}F$ at $y$ is zero.

\begin{lemma}\label{lem:estimates}
Let $F$ be a weakly constructible complex on a real analytic manifold $X$.
\begin{enumerate}
\item\label{it:est-proper} Let $g\colon X\to X'$ be a real analytic map that is proper on the support of $F$. If $\xi\in\mathrm{SS}(g_*F)$ is a covector at $y$, then $g^*\xi\in\mathrm{SS}(F)$ at some point of $g^{-1}(y)$.
\item\label{it:est-product} Let $B$ be an open ball and $\mathrm{pr}\colon B\times X\to X$ the projection. Then $\mathrm{SS}(\mathrm{pr}^*F)$ consists of the pull-backs of the elements of $\mathrm{SS}(F)$. Conversely, a weakly constructible complex on $B\times X$ whose singular support contains only pull-backs of covectors of $X$ is isomorphic to $\mathrm{pr}^*F'$ for a complex $F'$ on $X$.
\item\label{it:est-halfline} If a covector $(\beta,c)$ of $X\times\mathbb R$ at $(x,0)$ belongs to the singular support of $F\boxtimes\C_{(0,\infty)}$ or of $F\boxtimes\C_{[0,\infty)}$, then $\beta\in\mathrm{SS}(F)$.
\item\label{it:est-fourier} Let $X$ be a vector space, and let $F$ be conic. Then the Fourier--Sato transform $F^\wedge$ of $F$ is supported on the set of the covectors in $\mathrm{SS}(F)$ at the origin. For the inclusion $i_\xi$ of a point $\xi$ of the dual space, $i_\xi^!F^\wedge$ is the stalk of $R\Gamma_{\{\xi\ge0\}}F$ at $0$, up to a shift by the dimension of $X$. For a linear map $g$ with dual map $g^\vee$, the transform exchanges, up to shifts, $g_*$ with $(g^\vee)^!$ and $g^!$ with $(g^\vee)_*$. Up to shifts, the transform on vector bundles over smooth stacks commutes with smooth pull-back and proper push-forward along maps of the base.
\end{enumerate}
\end{lemma}

\begin{proof}
For bounded complexes, see \cite[Propositions~5.4.4, 5.4.5, 5.4.1, 3.7.13 and~3.7.14, Theorem~5.5.5]{KS90}.
In (b) and (c), we use the following criterion \cite[Section~A.1.3]{NY21}, \cite[Propositions~4.8 and~4.10]{GPS23}.
Let $F$ be weakly constructible for a subanalytic Whitney stratification, and let $\Lambda$ be a closed conic Lagrangian in the union of the conormal bundles of the strata.
If the stalks of $R\Gamma_{\{f\ge0\}}F$ vanish for generic conormal vectors $df$ outside $\Lambda$, where the graph of $df$ is transverse to the conormal bundle of the stratum, then $\mathrm{SS}(F)\subset\Lambda$.
Up to a shift, such a stalk depends only on the covector $df$.
The stratification of a weakly constructible complex can be refined to a Whitney stratification.
Products of its strata with a ball or with the strata of $\mathbb R$ given by $0$ and the two half-lines satisfy the conditions of Whitney again.

(a) For a function $f$ on $X'$ with $f(y)=0$, proper base change gives
\[
\bigl(R\Gamma_{\{f\ge0\}}g_*F\bigr)_y=R\Gamma\bigl(g^{-1}(y),R\Gamma_{\{f\circ g\ge0\}}F\bigr).
\]
If $g^*\xi\notin\mathrm{SS}(F)$ at all points of $g^{-1}(y)$, then by compactness, the right side vanishes for all $f$ with $df$ near $\xi$, and $\xi\notin\mathrm{SS}(g_*F)$.

(b) For $\mathrm{pr}^*F$, we can use the strata $B\times S$ for the strata $S$ of $F$, and the functions $f(x)+\lvert b\rvert^2$ near $b=0$, which satisfy the condition on the graph if $f$ does.
The set where this function is negative is a family of balls over $\{f<0\}$.
Hence the stalk is that for $F$ and $f$.
This proves the first statement, because the singular support is the closure of the generic covectors with nonzero stalks.

For the second, let $F$ be a complex on $B\times X$ as in the statement, and let $b_0\in B$ and $x\in X$.
We choose a coordinate $x'$ on $X$ centered at $x$, and radii $0<r_0<t_0<t_1$ such that the closed ball of radius $t_1$ about $b_0$ lies in $B$.
For $t_0\le t\le t_1$, let $k_t$ be a smooth function with negative derivative on $(0,t]$ and $k_t(t)=0$.
We choose $k_t$ continuous and increasing in $t$ and independent of $t$ on $[0,r_0]$.
For small $\varepsilon>0$, we consider the open sets
\[
U_t=\{(b,x')\mid\lvert b-b_0\rvert<t,\ \lvert x'\rvert^2<\varepsilon^2k_t(\lvert b-b_0\rvert)\}.
\]
At the boundary points that move with $t$, we have $b\ne b_0$, and the conormal has a nonzero component along $B$.
So it is not in $\mathrm{SS}(F)$, and the non-characteristic deformation lemma \cite[Theorem~2.3]{RS18} shows that $R\Gamma(U_t,F)$ does not depend on $t$.
For fixed $t$, the sets $U_{t'}$ with $t'>t$ and small $\varepsilon$ form a basis of the neighborhoods of the closed ball of radius $t$ about $b_0$ in $B\times\{x\}$.
So the sections of $F$ over this closed ball are the colimit of the $R\Gamma(U_{t'},F)$ for $t'\to t$ and $\varepsilon\to0$, and they do not depend on $t$.
Since $t_0$ is arbitrary, this holds for all radii.
For a point $b_1$ near $b_0$, we choose closed balls $D_1\subset D_0\subset D_1'\subset D_0'$ with the centers $b_1,b_0,b_1,b_0$.
The restrictions from $D_0'$ to $D_0$ and from $D_1'$ to $D_1$ are isomorphisms on sections, and hence so is that from $D_0$ to $D_1$.
So $F$ is locally constant along $B\times\{x\}$, and it is constant, because $B$ is contractible.
By proper base change, the push-forward to $X$ of the restriction of $F$ to $D\times X$, for a closed ball $D\subset B$, has the stalk $R\Gamma(D\times\{x\},F)$ at $x$.
These push-forwards are the same for all $D$ with a given center, and so their limit, the push-forward of $F$, has the same stalks.
Hence the natural map from $\mathrm{pr}^*\mathrm{pr}_*F$ to $F$ is an isomorphism.

(c) We use the strata $S\times\{0\}$, $S\times(0,\infty)$ and $S\times(-\infty,0)$ for the strata $S$ of $F$.
Let $\Lambda$ be the set of the covectors $(\beta,c)$ at $(x,0)$ and $(\beta,0)$ at $(x,r)$, $r>0$, with $\beta\in\mathrm{SS}(F)$ at $x$.
It is closed and conic, and we show that it contains both singular supports.
For $r\ne0$, this follows from (b).
At $(x,0)$, it suffices to consider generic covectors, and we test them with the functions $f(x')+cr$, where $df(x)=\beta$ and $c\ne0$, which satisfy the condition on the graph if $f$ does.
We show that the stalk of $R\Gamma_{\{f+cr\ge0\}}$ of the two complexes at $(x,0)$ is zero or, up to a shift, that of $R\Gamma_{\{f\ge0\}}F$ at $x$.

Let $\varepsilon>0$, and let $B\subset X$ be a small ball around $x$ on which $\lvert f\rvert<\varepsilon\lvert c\rvert$.
Let $U$ be the part of $B\times(-\varepsilon,\varepsilon)$ where $f+cr<0$, and let $U_+$ be its part with $r\ge0$.
The part with $r=0$ is $B_-=B\cap\{f<0\}$.
If $c>0$, then $U_+$ is a family of intervals $0\le r<r'$ over $B_-$, and it contracts to $B_-$ along these intervals.
If $c<0$, then $U_+$ is a family of nonempty intervals over $B$.
Hence the sections of $F\boxtimes\C_{[0,\infty)}$ over $U$, which are the sections of the pull-back of $F$ over $U_+$, are $R\Gamma(B_-,F)$ for $c>0$ and $R\Gamma(B,F)$ for $c<0$.
The stalk of this complex at $(x,0)$ is $F_x$.
So the stalk of $R\Gamma_{\{f+cr\ge0\}}$ is that of $R\Gamma_{\{f\ge0\}}F$ for $c>0$, and it is zero for $c<0$.
The sections of $F\boxtimes\C_{(0,\infty)}$ over $U$ are the fiber of the restriction from $R\Gamma(U_+,-)$ to $R\Gamma(B_-,F)$, and its stalk at $(x,0)$ is zero.
So we obtain zero for $c>0$ and the stalk of $R\Gamma_{\{f\ge0\}}F$, up to a shift, for $c<0$.

(d) Let $X^*$ be the dual space.
Up to a shift, $F^\wedge=p_{2*}R\Gamma_{\{\langle x,\xi\rangle\ge0\}}p_1^!F$ for the two projections $p_1,p_2$ of $X\times X^*$.
It is weakly constructible, because $F$ is conic and the push-forward can be computed on a compactification of the cones.
By base change, $i_\xi^!F^\wedge=R\Gamma_{\{\xi\ge0\}}(X,F)$ up to a shift, and since $F$ is conic, this is the stalk of $R\Gamma_{\{\xi\ge0\}}F$ at $0$.
Hence $i_\xi^!F^\wedge=0$ for all $\xi$ in the open set of the covectors that are not in $\mathrm{SS}(F)$ at $0$.
A weakly constructible complex with this property vanishes on the open set, since at the points of a stratum of maximal dimension in its support, $i_\xi^!$ is the stalk up to a shift.

For a linear map $g\colon X\to X'$, base change shows that the transform of $g_*F$ and $(g^\vee)^!F^\wedge$ are, up to shifts, both the push-forward to the dual space of $X'$ of $F$ from the set of all $(x,\xi)$ with $\langle g(x),\xi\rangle\ge0$.
The transform is an equivalence on conic complexes, and its inverse has the same form \cite[Theorem~3.7.9]{KS90}.
This also holds for unbounded complexes, because both functors are given by bounded kernels on $X\times X^*$ and their composition is computed on the kernels.
Hence the second exchange follows from the first, applied to $g^\vee$.
For vector bundles, the same formula defines the transform.
It commutes with smooth pull-back, where $(-)^!$ and $(-)^*$ agree up to a shift, and with proper push-forward, by base change.
\end{proof}
\section{A basis of the automorphic trace}\label{sec:basis}

In this section, we compute the automorphic trace in degree zero as a vector space, for every $n$ and every $\varphi$.
We use the convention $\gcd(r,0)=r$.

\begin{theorem}\label{thm:basis}
The space $\Vautz_n$ has a basis indexed by the finite multisets of triples $(r,e,c)$ with $r\ge1$, $e\in\Z$, $c\in A_{\gcd(r,e)}/\varphi$ and $\sum r=n$.
\end{theorem}
We write $\br{r,e,c}\in\Vautz_r$ for the basis element of a single triple.
The number $\sum e$ is the degree of the bundles on which the basis element lives.
By \cref{thm:basis}, there is an isomorphism of graded vector spaces
\[
\bigoplus_{n\ge0}\Vautz_n\simeq\Sym\Bigl(\bigoplus_{r\ge1}\bigoplus_{e\in\Z}\C[A_{\gcd(r,e)}/\varphi]\Bigr),
\]
which sends a multiset to the product of its elements.
In \cref{sec:hecke}, we show that it is an isomorphism of algebras for the product $*$.

The proof has three steps.
First, the trace is the sum of the traces of the Harder--Narasimhan strata (\cref{subsec:strata}).
Second, a semistable bundle of rank $n$ and degree $e$ behaves like a set of $h=\gcd(n,e)$ points on $E$.
The sheaves on the stack of these bundles are the modules over an algebra $\Lambda_h$, and $H^0(\Lambda_h)$ is the group algebra of the wreath product of $\Z^2$ with the symmetric group of degree $h$ (\cref{subsec:semistable,subsec:no-cuspidal}).
Third, the trace of $\varphi$ on these modules has a basis of twisted conjugacy classes, and these are multisets of cycles (\cref{subsec:twisted}).
\Cref{fig:strata} shows the result for $n=3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\newcommand{\polygonaxes}{\draw[gray] (0,0)--(2.25,0);\foreach \x in {0,0.75,1.5,2.25}{\draw[gray] (\x,-0.05)--(\x,0.05);}}
\newcommand{\braidbox}{\draw[gray] (0,-0.1)--(0,1.1);\draw[gray] (2.2,-0.1)--(2.2,1.1);}
\node at (1.125,1.75) {polygon};
\node at (7.7,1.75) {closed braids of stable bundles};
\begin{scope}[yshift=0cm]
\begin{scope}[yshift=0.35cm]\polygonaxes\draw[thick] (0,0)--(2.25,0);\fill (0,0) circle (1.5pt) (2.25,0) circle (1.5pt);\end{scope}
\node at (1.125,-0.55) {$(3,0)$};
\begin{scope}[xshift=3.2cm]\braidbox
\draw[thick] (0,0) to[out=0,in=180] (2.2,0.5) (0,0.5) to[out=0,in=180] (2.2,1) (0,1) to[out=0,in=180] (2.2,0);
\node at (1.1,-0.55) {$\{(3,0,c)\}$};\end{scope}
\begin{scope}[xshift=6.6cm]\braidbox
\draw[thick] (0,0) to[out=0,in=180] (2.2,0.5) (0,0.5) to[out=0,in=180] (2.2,0) (0,1)--(2.2,1);
\node at (1.1,-0.55) {$\{(2,0,c),(1,0,c')\}$};\end{scope}
\begin{scope}[xshift=10.9cm]\braidbox
\draw[thick] (0,0)--(2.2,0) (0,0.5)--(2.2,0.5) (0,1)--(2.2,1);
\node at (1.1,-0.55) {$\{(1,0,c),(1,0,c'),(1,0,c'')\}$};\end{scope}
\end{scope}
\begin{scope}[yshift=-2.4cm]
\begin{scope}[yshift=0.2cm]\polygonaxes\draw[thick] (0,0)--(0.75,0.45);\draw[thick,dashed] (0.75,0.45)--(2.25,0);\fill (0,0) circle (1.5pt) (0.75,0.45) circle (1.5pt) (2.25,0) circle (1.5pt);\end{scope}
\node at (1.125,-0.55) {$(1,1),(2,-1)$};
\begin{scope}[xshift=3.2cm]\braidbox
\draw[thick] (0,0.75)--(2.2,0.75);\draw[thick,dashed] (0,0.25)--(2.2,0.25);
\node at (1.1,-0.55) {$\{(1,1,c),(2,-1,c')\}$};\end{scope}
\end{scope}
\begin{scope}[yshift=-4.8cm]
\begin{scope}[yshift=0.1cm]\polygonaxes\draw[thick] (0,0)--(0.75,0.9);\draw[thick,dashed] (0.75,0.9)--(2.25,0);\fill (0,0) circle (1.5pt) (0.75,0.9) circle (1.5pt) (2.25,0) circle (1.5pt);\end{scope}
\node at (1.125,-0.55) {$(1,2),(2,-2)$};
\begin{scope}[xshift=3.2cm]\braidbox
\draw[thick] (0,1)--(2.2,1);\draw[thick,dashed] (0,0) to[out=0,in=180] (2.2,0.5) (0,0.5) to[out=0,in=180] (2.2,0);
\node at (1.1,-0.55) {$\{(1,2,c),(2,-2,c')\}$};\end{scope}
\begin{scope}[xshift=7.6cm]\braidbox
\draw[thick] (0,1)--(2.2,1);\draw[thick,dashed] (0,0)--(2.2,0) (0,0.5)--(2.2,0.5);
\node at (1.1,-0.55) {$\{(1,2,c),(1,-1,c'),(1,-1,c'')\}$};\end{scope}
\end{scope}
\end{tikzpicture}
\caption{Three of the strata of the stack of bundles of rank $3$ and degree $0$, and the basis elements that they contribute (schematic). A stratum is given by a polygon, whose edges are the pairs (rank, degree) of the semistable pieces, in the order of decreasing slopes. A piece $(n,e)$ contributes $\gcd(n,e)$ strands, drawn solid for the first piece and dashed for the second. A strand is a stable bundle that moves once around the base, from the left to the right, and the two ends are glued by the monodromy. A cycle of $k$ strands is a triple $(r,e,c)$ with $\gcd(r,e)=k$, and $c$ records how far the strands move on $E$. Crossings carry no information.}
\label{fig:strata}
\end{figure}

All statements of this section depend on the inputs \ref{in:definitions}, \ref{in:lift}, \ref{in:semistable} and \ref{in:additivity}.

\subsection{Strata and additivity}\label{subsec:strata}

We cut the stack of bundles into strata and show that the trace is the sum of the contributions of the strata.
We need this for the curves in a family, because $\varphi$ acts on sheaves by transport along a path of curves.

\subsubsection*{The family of curves}
We choose a real analytic family of elliptic curves $E_b$ with origin over an open interval that contains $[0,1]$, with an isomorphism $E_1\simeq E_0$.
We take it as a pull-back of the universal curve over a modular curve with level structure.
As real tori, we write all $E_b$ as $\mathbb R^2/\Z^2$, and we choose the path such that the isomorphism is the linear map $\varphi$.
The \emph{relative} version of a stack is its version for this family, which is a stack over the interval.

Let $\Bun_{n,e}$ be the part of $\Bun_n$ of the bundles of degree $e$.
By \cref{prop:local-constancy} below, the restriction from the relative version of $\Bun_{n,e}$ to the stack of one curve $E_b$ is an equivalence on sheaves with nilpotent singular support.
Its proof does not use the action of $\varphi$.
The action of $\varphi$ is the composite of the inverse of the restriction to $E_0$, the restriction to $E_1$, and the push-forward along $E_1\simeq E_0$.

\subsubsection*{The nilpotent cone}
We fix a trivialization of the canonical bundles of the curves.
By Serre duality and the trace pairing, the covectors of the stack of bundles on one curve at a bundle $\cE$ are the elements of $\End(\cE)$.
A covector $\xi$ of the relative stack at $\cE$ restricts to the deformations of $\cE$ on the fixed curve.
This restriction is an element $y\in\End(\cE)$, which we call the \emph{relative part} of $\xi$.

A \emph{flag} of $\cE$ is a filtration by subbundles, and it is \emph{full} if the graded pieces are line bundles.
An endomorphism is \emph{strictly triangular} for a flag if it maps each term to the previous one.
We say that $\xi$ \emph{vanishes along} a flag if it vanishes on all first-order deformations of the curve and $\cE$ to which the flag extends.
The relative nilpotent cone is the set of the covectors that vanish along some full flag.
By \ref{in:lift}, it is closed and Lagrangian, and it is the cone that defines $\Shv_{\cN}$ on the relative stack.

\begin{lemma}\label{lem:cone}
Let $\cE$ be a bundle on a curve of the family, and let $y\in\End(\cE)$.
\begin{enumerate}
\item\label{it:cone-lift} For every flag for which $y$ is strictly triangular, there is exactly one covector with the relative part $y$ that vanishes along the flag. Conversely, the relative part of a covector that vanishes along a flag is strictly triangular for it.
\item\label{it:cone-unique} If $y$ is nilpotent, then the covector in \ref{it:cone-lift} is the same for all flags for which $y$ is strictly triangular.
\item\label{it:cone-flags} A covector that vanishes along some flag, full or not, belongs to the relative nilpotent cone. A covector in this cone vanishes along every flag for which its relative part is strictly triangular. The only covector in the cone that is pulled back from the interval is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider the first-order deformations to which a given flag extends.
They map onto the deformations of the curve, because the obstructions lie in an $H^2$ on a curve.
Those on the fixed curve are the image of $H^1$ of the sheaf of endomorphisms that preserve the flag.
By Serre duality, the elements of $\End(\cE)$ that vanish on this image are the strictly triangular ones.
Hence the relative part identifies the covectors that vanish along the flag with the strictly triangular endomorphisms.

(b) If $y$ is strictly triangular for a flag, then it is so for every refinement of the flag.
A covector that vanishes along the flag also vanishes along the refinement.
By the uniqueness in \ref{it:cone-lift}, the two flags give the same covector.
So it suffices to join any two full flags by steps in which only one term of the flag changes.
If $F$ and $F'$ are the changed terms, and $F_-\subset F_+$ are their neighbors in the flag, then $y(F_+)\subset F\cap F'=F_-$.
Hence $y$ is strictly triangular for the flag without this term, which both flags refine.

To join two full flags, we consider the generic fiber of $\cE$, a vector space over the function field of the curve.
Flags of $\cE$ correspond to flags of this vector space.
We use induction on its dimension.
If the two flags have the same first term, then we apply the induction to the quotient by it.
Otherwise, the two first terms lie in the kernel of $y$, and so does their sum, a plane.
We choose a full flag of the quotient by this plane for which $y$ is strictly triangular.
It defines two flags that start with the first terms of the given ones, continue with the plane, and differ in one term.
By the first case, each of them can be joined with the given flag with the same first term.

(c) The first statement follows by refining the flag, and the second one from \ref{it:cone-unique}.
A covector pulled back from the interval has the relative part $0$.
By the second statement, applied to the flag with the single term $\cE$, it vanishes on all deformations if it is in the cone.
\end{proof}

\subsubsection*{The strata}
Let $\cE_1$ and $\cE_2$ be semistable bundles, and assume that the slope of $\cE_1$ is larger than that of $\cE_2$.
Since the canonical bundle of $E$ is trivial,
\begin{equation}\label{eq:vanishing}
\Hom(\cE_1,\cE_2)=0,\qquad\mathrm{Ext}^1(\cE_2,\cE_1)\simeq\Hom(\cE_1,\cE_2)^\vee=0 .
\end{equation}
Hence the Harder--Narasimhan filtration of every bundle on $E$ splits, and every bundle is a direct sum $\bigoplus_i\cE_i$ of semistable bundles $\cE_1,\dots,\cE_l$ with decreasing slopes.
The ranks and degrees $(n_1,e_1),\dots,(n_l,e_l)$ of the $\cE_i$ form the \emph{type} of the bundle.
We draw the type as the concave polygon with these edges.
The bundles of one type form a locally closed substack $\Sigma$ of $\Bun_{n,e}$, which we call a \emph{stratum}.

Let $\Bun^{\mathrm{ss}}_{n,e}\subset\Bun_{n,e}$ be the open substack of semistable bundles, and let $Y=\prod_i\Bun^{\mathrm{ss}}_{n_i,e_i}$.
The direct sum defines a map $Y\to\Sigma$, and the graded object defines a map $\Sigma\to Y$.
The fibers of $\Sigma\to Y$ are classifying spaces of unipotent groups, which are built from the spaces $\Hom(\cE_j,\cE_i)$ with $i<j$.
So the pull-back along $\Sigma\to Y$ is an equivalence on sheaves, and its inverse is the pull-back along $Y\to\Sigma$.
We define $\Shv_{\cN}(\Sigma)$ as $\Shv_{\cN}(Y)$, where the nilpotent cone of $Y$ is the product of the cones of the factors.
In the relative case, \cref{lem:cone} also holds for $Y$, with flags of all $\cE_i$.

To study sheaves near a stratum, we use a chart in which the stratum is the zero section of a vector bundle.
Let $X$ be the stack of bundles with a filtration whose graded pieces are semistable with the ranks and degrees $(n_l,e_l),\dots,(n_1,e_1)$, from the first subbundle to the last quotient.
So the slopes increase, in contrast to the Harder--Narasimhan filtration.
Let $p\colon X\to\Bun_{n,e}$ be the underlying bundle, $q\colon X\to Y$ the graded object, and $i_0\colon Y\to X$ the split filtration.

\begin{lemma}\label{lem:chart}
Let $\Sigma$ be a stratum, for one curve or for the family, and let $X$, $Y$, $p$, $q$ and $i_0$ be the stacks and maps defined for it in \cref{subsec:strata}.
\begin{enumerate}
\item\label{it:chart-smooth} The map $p$ is smooth, and $p^{-1}(\Sigma)=i_0(Y)$. The polygon of every bundle in the image of $p$ lies on or below that of $\Sigma$.
\item\label{it:chart-bundle} Locally on a smooth chart of $Y$, the map $q$ is a vector bundle with a linear action of $\C^\times$ with positive weights, and $i_0$ is its zero section. The pull-back along $p$ of every sheaf on an open substack of $\Bun_{n,e}$ is equivariant for the subgroup $\mathbb R_{>0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The obstructions to the smoothness of $p$ lie in a space that is built from the groups $\mathrm{Ext}^1(\cE_j,\cE_i)$ with $i<j$.
They vanish by \eqref{eq:vanishing}.

Let $\cE$ be a point of $X$ of the same type as $\Sigma$, let $\cE\to\cE_1$ be the last quotient, and let $\cE'$ be its kernel.
Let $\cF_1\subset\cE$ be the first term of the Harder--Narasimhan filtration, and let $\mu$ be the slope of $\cF_1$ and of $\cE_1$.
All slopes of the graded pieces of $\cE'$ are smaller than $\mu$.
So if $\cF_1\cap\cE'$ is not zero, then its slope is smaller than $\mu$.
In this case, the image of $\cF_1$ in $\cE_1$ is not zero and has a slope larger than $\mu$, in contradiction to the semistability of $\cE_1$.
Hence $\cF_1\to\cE_1$ is injective, and it is an isomorphism, because both bundles have the same rank and degree.
So $\cE=\cF_1\oplus\cE'$, and $\cE'\simeq\cE/\cF_1$ has the type $(n_2,e_2),\dots,(n_l,e_l)$.
By induction on $l$, the filtration splits.
Since $p$ is smooth, $p^{-1}(\Sigma)$ is smooth and is determined by its points, so that it is $i_0(Y)$.
Finally, every $\cE\in X$ degenerates to the direct sum of its graded pieces, and the polygon does not become smaller in a degeneration.

(b) By \eqref{eq:vanishing}, there are no nonzero maps from $\cE_i$ to $\cE_j$ for $i<j$.
Hence $X\to Y$ is an iterated torsor under the vector bundles with the fibers $\mathrm{Ext}^1(\cE_i,\cE_j)$, $i<j$, and it is smooth and affine.
We let $\varepsilon\in\C^\times$ act on $X$ over $Y$ by multiplying the identification of the $i$-th graded piece with $\cE_i$ by $\varepsilon^{w_i}$, for integers $w_1<\dots<w_l$.
In the limit $\varepsilon\to0$, the action contracts $X$ to $i_0(Y)$.
Over an affine chart of $Y$, the algebra of functions on $X$ is therefore graded with nonnegative weights, and its part of weight zero consists of the functions on the chart.
Let $\mathcal I$ be the ideal of $i_0(Y)$.
Homogeneous lifts of a basis of $\mathcal I/\mathcal I^2$ define an equivariant isomorphism of $X$ with a vector bundle.
The action does not change the underlying bundle, so that the pull-backs along $p$ are equivariant.
\end{proof}

The next lemma bounds the singular support of extensions from the complement of the zero section.
It is a variant of the contraction principle for monodromic sheaves.

\begin{lemma}\label{lem:contraction}
Let $q\colon X\to Y$ be a real vector bundle with a linear action of $\mathbb R_{>0}$ with positive integral weights, and let $i_0$ be the zero section and $j$ the inclusion of its complement.
Let $F$ be a weakly constructible equivariant complex on the complement, and let $F'$ be one on $X$.
\begin{enumerate}
\item\label{it:contr-ext} If $\zeta$ is a covector at $i_0(x)$ in the singular support of $j_!F$ or $j_*F$, then $q^*i_0^*\zeta$ is in the singular support of $F$ at some point of $q^{-1}(x)\smallsetminus\{0\}$.
\item\label{it:contr-res} If $\beta$ is a covector at $x$ in the singular support of $i_0^*F'$ or $i_0^!F'$, then $q^*\beta$ is in the singular support of $F'$ at some point of $q^{-1}(x)$.
\item\label{it:contr-base} The functors $i_0^*j_*$, $i_0^*$ and $i_0^!$ on equivariant complexes commute with the restriction to closed submanifolds of $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is to replace the zero section by the product of a sphere bundle with the end point of a half-line.
Let $y_a$ be linear coordinates on the fibers of $q$, of weights $w_a$.
Let $S\subset X$ be the unit sphere bundle of a homogeneous norm that has a power which is a polynomial in the $y_a$, and let
\[
\theta\colon S\times\mathbb R\to X,\qquad\bigl((y_a)_a,\varepsilon\bigr)\mapsto(\varepsilon^{w_a}y_a)_a .
\]
This map is real analytic and proper.
By equivariance, $F$ is the pull-back of a complex $F_S$ on $S$.
Hence $j_!F=\theta_*(F_S\boxtimes\C_{(0,\infty)})$ and $j_*F=\theta_*(F_S\boxtimes\C_{[0,\infty)})$.

(a) By \cref{lem:estimates}~\ref{it:est-proper}, there is a point $(y,0)$ over $i_0(x)$ at which $\theta^*\zeta$ is in the singular support of $F_S\boxtimes\C_{(0,\infty)}$ or $F_S\boxtimes\C_{[0,\infty)}$.
By \cref{lem:estimates}~\ref{it:est-halfline}, its component along $S$ is in the singular support of $F_S$.
On $S\times\{0\}$, the map $\theta$ is $i_0\circ q$, so that this component is the restriction of $q^*i_0^*\zeta$ to $S$.
Since $q$ is constant along the action, \cref{lem:estimates}~\ref{it:est-product} shows that $q^*i_0^*\zeta$ is in the singular support of $F$ at $y$.

(b) The covector $q^*\beta$ is in the singular support of $i_{0*}i_0^*F'$ or $i_{0*}i_0^!F'$ at $i_0(x)$.
By the triangles $j_!j^*F'\to F'\to i_{0*}i_0^*F'$ and $i_{0*}i_0^!F'\to F'\to j_*j^*F'$, it is in the singular support of $F'$ at $i_0(x)$, or of $j_!j^*F'$ or $j_*j^*F'$.
In the second case, we apply \ref{it:contr-ext}.

(c) The complex $i_0^*j_*F$ is the push-forward of $F_S$ along the proper map $S\to Y$, which commutes with restrictions.
So does $i_0^*$, and for $i_0^!$, we use the triangle $i_0^!F'\to i_0^*F'\to i_0^*j_*j^*F'$.
\end{proof}

\begin{lemma}\label{lem:cone-chart}
Let $\Sigma$ be a stratum, with $X$, $Y$, $p$, $q$ and $i_0$ as in \cref{lem:chart} for the family.
\begin{enumerate}
\item\label{it:cc-down} Let $\beta$ be a covector of $Y$. If $q^*\beta=p^*\xi$ at a point of $X$ for a covector $\xi$ in the relative nilpotent cone, then $\beta$ is in the relative nilpotent cone of $Y$.
\item\label{it:cc-up} Let $\xi$ be a covector of the relative stack at a bundle $\bigoplus_i\cE_i$ in $\Sigma$. If the restriction of $\xi$ to $Y$ is in the relative nilpotent cone of $Y$, then $\xi$ is in the relative nilpotent cone.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\cE$ be the underlying bundle, and let $y$ be the relative part of $\xi$.
The equation $q^*\beta=p^*\xi$ says that $y$ preserves the filtration of $\cE$ and induces the relative part of $\beta$ on the graded pieces.
Since $y$ is nilpotent, it induces nilpotent endomorphisms of the graded pieces.
So there is a full flag of $\cE$ that refines the filtration and for which $y$ is strictly triangular.
By \cref{lem:cone}~\ref{it:cone-flags}, $\xi$ vanishes along it.
Every deformation of the graded pieces with their induced flags lifts to a deformation of $\cE$ with the flag, because $H^1$ is right exact on a curve.
Hence $\beta$ vanishes along the induced flags.

(b) Let $\beta$ be the restriction of $\xi$ to $Y$, and $y$ the relative part of $\xi$.
By \eqref{eq:vanishing}, $y$ is block triangular for the Harder--Narasimhan filtration, and its diagonal part is the relative part of $\beta$.
We choose full flags of the $\cE_i$ along which $\beta$ vanishes, and we refine the Harder--Narasimhan filtration by them.
Since the groups $\mathrm{Ext}^1(\cE_j,\cE_i)$ with $i<j$ vanish, every deformation of $\bigoplus_i\cE_i$ with this flag comes from a deformation of the $\cE_i$ with their flags.
Hence $\xi$ vanishes along the flag.
\end{proof}

For a given polygon, there are only finitely many polygons of types below it with the same end points.
So the types of rank $n$ and degree $e$ can be numbered such that every polygon comes after the polygons below it.
Let $\Sigma_0,\Sigma_1,\dots$ be the strata in this order, and let $U_a$ be the union of $\Sigma_0,\dots,\Sigma_a$.
Since the polygon is semicontinuous \cite[Corollary to Proposition~10]{Sha77}, also in families of curves \cite[Remark~1]{Nit11}, $U_a$ is open and $\Sigma_a$ is closed in $U_a$.

\begin{proposition}\label{prop:six-functors}
Let $i\colon\Sigma_a\to U_a$ and $j\colon U_{a-1}\to U_a$ be the inclusions, for one curve or for the family.
The functors $i^*$, $i^!$, $i_*$, $j^*$, $j_!$ and $j_*$ preserve nilpotent singular support.
They commute with the restriction from the family to one curve.
The same holds for the functors $j_!$ and $j_*$ of the inclusion $U_a\to\Bun_{n,e}$.
\end{proposition}

\begin{proof}
We pull back along the smooth map $p$ of \cref{lem:chart}, whose image lies in $U_a$.
A covector $\beta$ of $i^*\cF$ or $i^!\cF$ on $Y$ satisfies $q^*\beta=p^*\xi$ at some point, where $\xi$ is a covector of $\cF$, by \cref{lem:contraction}~\ref{it:contr-res}.
So $\beta$ is in the cone of $Y$ by \cref{lem:cone-chart}~\ref{it:cc-down}.
Let $\xi$ be a covector of $j_!\cF$ or $j_*\cF$ at a point of $\Sigma_a$, and let $\beta$ be its restriction to $Y$.
By \cref{lem:contraction}~\ref{it:contr-ext}, $q^*\beta=p^*\xi'$ at some point for a covector $\xi'$ of $\cF$.
So $\beta$ is in the cone of $Y$, and $\xi$ is in the cone by \cref{lem:cone-chart}~\ref{it:cc-up}.
A covector of $i_*\cF$ restricts to one of $\cF$, and we use \cref{lem:cone-chart}~\ref{it:cc-up} again.
The case of one curve is the same, without deformations of the curve.

For $i^*$, $i_*$, $j^*$ and $j_!$, the compatibility with the restriction to a curve is proper base change.
For $j_*$ and $i^!$, it is \cref{lem:contraction}~\ref{it:contr-base}.
For the inclusion of $U_a$ into $\Bun_{n,e}$, we apply the results to the finitely many steps from $U_a$ to $U_{a'}$, for every $a'>a$.
\end{proof}

It follows that $\varphi$ acts on the categories $\Shv_{\cN}(U_a)$ and $\Shv_{\cN}(\Sigma_a)$ and commutes with the functors of \cref{prop:six-functors}.
Indeed, the restriction to one curve is also an equivalence for these categories (\cref{prop:local-constancy}).

We recall how objects define elements of a trace.
For a bundle $\cE$, let $i_\cE$ be the corresponding map from a point to the stack.
On a smooth chart, the objects of $\Shv_{\cN}$ are weakly constructible for one fixed stratification, by \ref{in:definitions}.
Hence the functor $i_\cE^!$ on $\Shv_{\cN}$ is given by finite limits of stalks and preserves limits and colimits.
So it is corepresented by a compact object $\Pi_\cE$, that is,
\[
\Hom(\Pi_\cE,\cF)=i_\cE^!\cF .
\]
If $\cF\ne0$, then $i_\cE^!\cF\ne0$ for some point $\cE$ in an open part of the support of $\cF$.
Thus the objects $\Pi_\cE$ generate, and $\Shv_{\cN}$ is dualizable on $\Bun_{n,e}$, on the $U_a$ and on the strata.

Let $\Phi$ be an endofunctor of a dualizable category.
A compact object $\mathcal P$ with a map $\mathcal P\to\Phi(\mathcal P)$ has a \emph{class} in the trace of $\Phi$ \cite[Section~3.4.3]{GKRV}.
Classes are compatible with functors that have a right adjoint that preserves colimits, and the shift of $\mathcal P$ by $1$ changes the sign of the class.

\begin{proposition}\label{prop:additivity}
The space $\Vautz_n$ is the direct sum of the spaces $H^0\Tr(\varphi;\Shv_{\cN}(\Sigma))$ over all strata $\Sigma$ of $\Bun_n$.
For $\cE\in\Sigma$, the inclusion of the summand of $\Sigma$ sends the classes of $\Pi_\cE$ on $\Sigma$ to those of $\Pi_\cE$ on $\Bun_n$.
\end{proposition}

\begin{proof}
We use the notation of \cref{prop:six-functors}.
The functors $j_!$ and $i^*$ form a localization sequence, and their right adjoints $j^*$ and $i_*$ preserve colimits.
All functors commute with the equivalence $\varphi$, and so do their right adjoints.
By the additivity of traces \cite[Theorem~3.4]{HSS17}, the traces of $\varphi$ on $\Shv_{\cN}(U_{a-1})$, $\Shv_{\cN}(U_a)$ and $\Shv_{\cN}(\Sigma_a)$ form a cofiber sequence.
The functor $i_*$ has the right adjoint $i^!$, which preserves colimits, and $i^*i_*$ is the identity.
So $i_*$ induces a section, and the sequence splits.

The identity of $\Shv_{\cN}(\Bun_{n,e})$ is the colimit of the functors $j_!j^*$ for the inclusions $j$ of the $U_a$.
The trace preserves colimits in the endofunctor, and by cyclicity, the trace of $\varphi j_!j^*$ is that of $\varphi$ on $\Shv_{\cN}(U_a)$.
So the trace on $\Shv_{\cN}(\Bun_{n,e})$ is the colimit of these traces, and that on $\Shv_{\cN}(\Bun_n)$ is the sum over $e$.
The last statement holds because $\Hom(i_*\Pi_\cE,\cF)=i_\cE^!i^!\cF$ and $\Hom(j_!\Pi_\cE,\cF)=i_\cE^!j^*\cF$.
\end{proof}

\subsection{Semistable bundles of one slope}\label{subsec:semistable}

We describe the category of a stratum by a generator and its endomorphism algebra.
We use that semistable bundles of one slope correspond to torsion sheaves on an elliptic curve.

\begin{lemma}\label{lem:stable}
Let $r\ge1$ and $e$ be coprime integers, and let $h\ge1$.
The following statements hold for one curve and for the family.
\begin{enumerate}
\item\label{it:stable-det} The determinant is an isomorphism from the moduli space of stable bundles of rank $r$ and degree $e$ to the Picard variety of degree $e$. The latter is identified with $E$ by sending $x$ to the line bundle of the divisor $x$ plus $e-1$ times the origin. On $\pi_1(E)=\Z^2$, the monodromy acts by the matrix $\varphi$ for all $(r,e)$.
\item\label{it:stable-torsion} There is an equivalence between the stack of torsion sheaves of length $h$ on this moduli space and $\Bun^{\mathrm{ss}}_{hr,he}$. It sends the sheaves of length one to the stable bundles, and it sends complete flags of torsion sheaves to the flags of bundles with stable graded pieces of rank $r$ and degree $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An indecomposable bundle on $E$ is semistable, because the Harder--Narasimhan filtration splits.
So for coprime $r$ and $e$, the stable bundles are the indecomposable ones, and by Atiyah's theorem, the determinant is a bijection on them \cite[Theorem~7]{Ati57}.
A bijective map of smooth curves over $\C$ is an isomorphism, and so is a map between smooth families that is an isomorphism on all fibers.
The origins of the curves are preserved by the gluing, and $\varphi$ acts on $E=\mathbb R^2/\Z^2$ linearly.

(b) The automorphisms of a stable bundle are the scalars.
On the stack of stable bundles, the determinant of the fiber of $\cE$ at the origin and the determinant of the cohomology of $\cE$ are line bundles of the weights $r$ and $e$ for the scalars.
Since $r$ and $e$ are coprime, there is a line bundle of weight one, and hence a universal bundle on the product of the curve and the moduli space.
The integral functor with this kernel sends points to stable bundles of rank $r$ and degree $e$.
Between two different ones, $\Hom$ and $\mathrm{Ext}^1$ vanish, and for a single one, both have dimension one.
Hence the functor is an equivalence of derived categories by the criterion in \ref{in:semistable}.
The torsion sheaves of length $h$ are the $h$-fold extensions of points.
The semistable bundles of rank $hr$ and degree $he$ are the $h$-fold extensions of stable bundles of the same slope, which have rank $r$ and degree $e$.
This gives the claim on every curve.
In families, the functor and its inverse are given by kernels that commute with base change, and they send flat families to flat families by Nakayama's lemma and the local criterion of flatness.
\end{proof}

The equivalence in \cref{lem:stable}~\ref{it:stable-torsion} depends on the universal bundle, which is unique up to a line bundle on the moduli space, and $\varphi$ need not preserve it.
We use it only to find local charts.
All objects below are defined by bundles and flags, on which $\varphi$ acts.

\subsubsection*{Local charts}
Let $Y=\prod_i\Bun^{\mathrm{ss}}_{n_i,e_i}$, where the slopes $e_i/n_i$ are pairwise different, and let $h_i=\gcd(n_i,e_i)$.
By \cref{lem:stable}, a point of $Y$ is a family of torsion sheaves, the $i$-th one of length $h_i$.
Each of them is the sum of its parts at the points of its support.
Let $d_a$ be the lengths of all these parts, where $a$ runs through a finite set, and let $L=\prod_a\GL_{d_a}$ with Lie algebra $\mathfrak l$.
We choose discs around the points of the supports, with coordinates.
Near the given point, $Y$ is the quotient by $L$ of the open set of the $y_0=(y_{0,a})\in\mathfrak l$ whose eigenvalues lie in the discs.
The covectors at $y_0$ are the $y\in\mathfrak l$ with $[y_0,y]=0$.
The nilpotent cone is
\begin{equation}\label{eq:local-cone}
\{(y_0,y)\mid[y_0,y]=0,\ y\text{ nilpotent}\}.
\end{equation}
Indeed, covectors are endomorphisms of the bundles by Serre duality.
The equivalence in \cref{lem:stable} identifies them with endomorphisms of torsion sheaves, compatibly with Serre duality up to a scalar, because both curves have trivial canonical bundles.
For torsion sheaves, Serre duality is the trace pairing on $\mathfrak l$, up to multiplication by an invertible function of $y_0$ that compares the invariant differential with those of the coordinates.
This factor commutes with $y$, so that it does not change whether $y$ is nilpotent.
For the family, $Y$ is locally the product of this chart and the interval, and the relative nilpotent cone is the product of \eqref{eq:local-cone} and the zero section of the interval.
To see this, let $\xi$ be a covector in the cone with relative part $y$.
The image of an endomorphism of a semistable bundle is a quotient and a subsheaf of it and has the same slope.
Hence the image and the kernel are zero or semistable of this slope.
So the kernels of the powers of $y$ can be refined to a flag with stable graded pieces, for which $y$ is strictly triangular.
By \cref{lem:cone}~\ref{it:cone-flags}, $\xi$ vanishes along this flag.
The stack of these flags is locally the product of the interval and a stack of flags of torsion sheaves, so that $\xi$ has no component along the interval.

On \eqref{eq:local-cone}, $\tr(y_a)=0$ and $\tr(y_{0,a}y_a)=0$ for every $a$, because $y_{0,a}y_a$ is nilpotent.
By \cref{lem:estimates}~\ref{it:est-product}, nilpotent sheaves are therefore locally constant along translations by the center $\mathfrak z$ of $\mathfrak l$ and along scalings of each factor.
So they extend uniquely to conic $L$-equivariant sheaves on $\mathfrak l$ that are constant along $\mathfrak z$.
In particular, they are locally constant along the sets of the points of $Y$ with a given number of points in each support and given Jordan types, and along the interval.

Let $\mathfrak b\subset\mathfrak l$ be the Lie algebra of a Borel subgroup, $\mathfrak t$ its quotient by the nilpotent radical, and $\mathfrak l^{\mathrm{nil}}\subset\mathfrak l$ the set of nilpotent elements.
We identify $\mathfrak l$ with its dual by the trace, and we call an element of $\mathfrak t$ \emph{regular} if its eigenvalues in every factor of $\mathfrak l$ are different.

\begin{lemma}\label{lem:constant-restriction}
Let $F$ be a conic $L$-equivariant weakly constructible complex on $\mathfrak l$ or on $[\mathfrak l,\mathfrak l]$ whose Fourier--Sato transform is supported on $\mathfrak l^{\mathrm{nil}}$.
Let $\iota$ be the inclusion of the triangular elements and $\mathrm{pr}$ their projection to the diagonal part.
Then $\mathrm{pr}_*\iota^!F$ is constant, and its stalk at a regular element is that of $F$ up to a shift.
The assumption holds if all covectors of $F$ at $0$ are nilpotent.
\end{lemma}

\begin{proof}
By \cref{lem:estimates}~\ref{it:est-fourier}, the transform of $F$ is supported on the covectors of $F$ at $0$, which proves the last statement.
We write the proof for $\mathfrak l$.
Up to shifts, the transform exchanges $\iota^!$ with the push-forward along $\mathfrak l\to\mathfrak b^*$, and $\mathrm{pr}_*$ with the functor $(-)^!$ of $\mathfrak t^*\to\mathfrak b^*$.
The preimage of $\mathfrak t^*$ in $\mathfrak l$ is $\mathfrak b$.
By base change, the transform of $\mathrm{pr}_*\iota^!F$ is $\mathrm{pr}_*\iota^!$ of the transform of $F$, up to a shift.
It is supported on $\mathrm{pr}(\mathfrak b\cap\mathfrak l^{\mathrm{nil}})=\{0\}$.
Hence $\mathrm{pr}_*\iota^!F$ is constant.
The fiber of $\mathrm{pr}$ over a regular element is one orbit of the unipotent radical, along which $F$ is constant.
This gives the stalk.
\end{proof}

\subsubsection*{The generator}
For $h\ge1$, let $W_h$ be the group of the affine maps of $(\mathbb R^2)^h$ that is generated by the translations in $(\Z^2)^h$ and the permutations of the $h$ factors.
This is the wreath product of $\Z^2$ with the symmetric group of degree $h$.
Its elements are $g=(\gamma_1,\dots,\gamma_h;\sigma)$ with $\gamma_j\in\Z^2$ and a permutation $\sigma$, and
\begin{equation}\label{eq:wreath-action}
g(\ell)_j=\ell_{\sigma^{-1}(j)}+\gamma_j\qquad\text{for }\ell=(\ell_1,\dots,\ell_h)\in(\mathbb R^2)^h .
\end{equation}

Let $Y$ and $h_i$ be as above, and let $J$ be the product over $i$ of the stacks of $h_i$-tuples of stable bundles of rank $n_i/h_i$ and degree $e_i/h_i$.
Let $\mathcal B$ be the stack of the points of $Y$ with a flag of every $\cE_i$ whose graded pieces are $h_i$ stable bundles.
Let $p\colon\mathcal B\to Y$ be the map that forgets the flags, and $q\colon\mathcal B\to J$ the map to the graded pieces.
We put $\Ind=p_!q^*$.
Let $Y^{\mathrm{rs}}\subset Y$ be the open substack where every $\cE_i$ is a sum of pairwise nonisomorphic stable bundles.
By \cref{lem:stable}~\ref{it:stable-det}, such a sum is given by a set of $h_i$ different points of $E=\mathbb R^2/\Z^2$.
So a loop in $Y^{\mathrm{rs}}$ lifts to a path $\ell$ in $\prod_i(\mathbb R^2)^{h_i}$ that ends at $g(\ell(0))$ for an element $g\in\prod_iW_{h_i}$.
We call $g$ the element of the loop.

\begin{theorem}\label{thm:generator}
Let $Y=\prod_i\Bun^{\mathrm{ss}}_{n_i,e_i}$, where the slopes $e_i/n_i$ are pairwise different, and let $h_i=\gcd(n_i,e_i)$.
Let $\mathcal G=\Ind(\mathcal U)$ for the universal local system $\mathcal U$ on $J$ at the point whose determinants correspond to the origin of $E$.
\begin{enumerate}
\item\label{it:gen-compact} The object $\mathcal G$ is a compact generator of $\Shv_{\cN}(Y)$. For $\cE\in Y^{\mathrm{rs}}$, it is isomorphic to $\Pi_\cE$ up to an even shift.
\item\label{it:gen-algebra} The algebra $\End(\mathcal G)$ has no cohomology in positive degrees, and its $H^0$ is the group algebra $\C[\prod_iW_{h_i}]$. The transport of $\Pi_\cE\simeq\mathcal G$ along a loop in $Y^{\mathrm{rs}}$ is the inverse of the element of the loop.
\item\label{it:gen-monodromy} The monodromy fixes $\mathcal G$, and it acts on $W_h$ by applying $\varphi$ to the entries $\gamma_1,\dots,\gamma_h\in\Z^2$ and fixing the permutation $\sigma$.
\end{enumerate}
\end{theorem}
For bundles of degree zero, Ben-Zvi and Nadler embedded the finite-dimensional representations of $W_h$ into the nilpotent perverse sheaves, for more general groups \cite[Theorem~1.6]{BZN13e}.
For a single stack $\Bun^{\mathrm{ss}}_{n,e}$ with $h=\gcd(n,e)$, we write $\Lambda_h$ for $\End(\mathcal G)$.

\begin{proof}
The right adjoint of $\Ind$ is $q_*p^!$.
We show that it takes nilpotent sheaves to local systems and can be computed on $Y^{\mathrm{rs}}$.
The essential point, \cref{prop:no-cuspidal} below, is that a nilpotent sheaf is zero if it vanishes on $Y^{\mathrm{rs}}$.

(a) By \cref{lem:stable}~\ref{it:stable-torsion}, $p$ is proper, and $\mathcal B$, $Y$ and $J$ are smooth of dimension zero.
By \cref{lem:estimates}~\ref{it:est-proper}, a covector of $\Ind$ of a local system vanishes along some flag with stable graded pieces.
So $\Ind$ sends local systems to nilpotent sheaves, by \cref{lem:cone}~\ref{it:cone-flags}.

Let $\cF\in\Shv_{\cN}(Y)$.
Near a point of $J$, let $a$ run through the different stable bundles that occur in it, with the multiplicities $d_a$.
A torsion sheaf is the sum of its parts at different points, and so are its subsheaves.
Hence $q$ is locally the map from triangular to diagonal elements for $L=\prod_a\GL_{d_a}$, and $q_*p^!\cF$ is locally constant by \cref{lem:constant-restriction}.
At a point of $J$ whose components are pairwise different, its stalk is that of $\cF$ at the direct sum, because $p$ is étale there and $q$ is locally an isomorphism.
Since $J$ is connected, $q_*p^!\cF$ is determined by this stalk, which preserves colimits in $\cF$.
If it is zero, then $\cF$ vanishes on $Y^{\mathrm{rs}}$, and $\cF=0$ by \cref{prop:no-cuspidal}.

By adjunction, $\Hom(\mathcal G,\cF)$ is the stalk of $q_*p^!\cF$ at the chosen point of $J$.
So $\mathcal G$ is a compact generator.
By transport in $J$, $\Hom(\mathcal G,\cF)$ is the stalk of $\cF$ at any $\cE\in Y^{\mathrm{rs}}$, which is $i_\cE^!\cF$ up to an even shift.

(b) For $\cF=\mathcal G$, we obtain that $\End(\mathcal G)$ is the stalk of $\mathcal G$ at $\cE$.
This is the sum of the stalks of $\mathcal U$ at the points of $J$ that are given by the orderings of the summands of $\cE$.
These stalks are the chains on the loop space of $J$.
The homotopy type of $J$ is a product of tori $E$ and of classifying spaces of $\C^\times$.
So there is no cohomology in positive degrees, and $H^0$ is free of rank $\prod_ih_i!$ over $\C[\pi_1(J)]$, where $\pi_1(J)=\prod_i(\Z^2)^{h_i}$.

The group $\pi_1(Y^{\mathrm{rs}})$ at the point $\cE$ acts on $\cF_\cE=\Hom(\mathcal G,\cF)$, naturally in $\cF$.
By the Yoneda lemma, the transport along a loop is the composition with an element of $H^0(\End(\mathcal G))$, which is the inverse of the transport of the object $\mathcal G\simeq\Pi_\cE$.
This defines an antihomomorphism from $\pi_1(Y^{\mathrm{rs}})$ to the units of $H^0(\End(\mathcal G))$.
The element of a loop also defines an antihomomorphism $\pi_1(Y^{\mathrm{rs}})\to\prod_iW_{h_i}$, because the lift that starts at $g(\ell(0))$ is the image under $g$ of the lift that starts at $\ell(0)$.
Over $Y^{\mathrm{rs}}$, the sheaf $H^0(\mathcal G)$ is the push-forward of $H^0(\mathcal U)$ along the covering by the orderings.
Hence the transports of the identity of $\mathcal G$ form a basis of its stalk, and $\pi_1(Y^{\mathrm{rs}})$ permutes them through the map to $\prod_iW_{h_i}$.
This map is surjective, because the diagonals have real codimension two and a half turn of two nearby points gives a transposition.
So the two antihomomorphisms induce an isomorphism $\C[\prod_iW_{h_i}]\simeq H^0(\End(\mathcal G))$.

(c) The chosen points of $J$ for the curves $E_b$ form a section, which the gluing preserves.
Since $Y$ and its cone are locally products with the interval, the proofs of (a) and (b) apply to the family.
They give a generator of the relative category that restricts to $\mathcal G$ on every curve and has the same endomorphisms (\cref{prop:local-constancy}).
Hence $\varphi$ fixes $\mathcal G$, and it acts on $H^0(\End(\mathcal G))$ through its action on loops.
Here, we take a bundle $\cE$ whose points all lie in a small disc around the origin, and we choose $\ell(0)$ in the corresponding disc in $\mathbb R^2$.
The linear map $\varphi$ carries this choice to another one of this kind.
The isomorphism in (b) is the same for all these choices, because the space of the ordered tuples of different points in the disc is connected.
On $\Z^2$, this is the matrix $\varphi$.
A permutation is given by a braid of points in a small disc around the origin.
The linear map $\varphi$ sends it to a braid in a small disc with the same permutation, whose lift has no translation part.
\end{proof}

\subsection{No cuspidal objects}\label{subsec:no-cuspidal}

We prove the statement that the proof of \cref{thm:generator} uses.
For bounded constructible sheaves, it follows from Lusztig's theorem that $\GL_h$ with $h\ge2$ has no cuspidal pairs \cite[Sections~10.1 and~10.3]{Lus84}, \cite[Section~1]{AHJR16}.
We give a proof for unbounded complexes.

\begin{proposition}\label{prop:no-cuspidal}
Let $Y=\prod_i\Bun^{\mathrm{ss}}_{n_i,e_i}$, where the slopes $e_i/n_i$ are pairwise different.
A sheaf in $\Shv_{\cN}(Y)$ that vanishes on $Y^{\mathrm{rs}}$ is zero.
\end{proposition}

\begin{proof}
Let $\cF$ be such a sheaf.
We count the points of the supports of the torsion sheaves that correspond to a point of $Y$, and we show by descending induction on this number that $\cF$ vanishes near the point.
The maximal number belongs to $Y^{\mathrm{rs}}$.
In the local chart $\mathfrak l$ of a point, the elements outside $\mathfrak z+\mathfrak l^{\mathrm{nil}}$ have a larger number.
So we can assume that $\cF$ is supported on $\mathfrak z+\mathfrak l^{\mathrm{nil}}$.
Since $\cF$ is constant along $\mathfrak z$, it is the pull-back of a conic $L$-equivariant complex $F$ on $\mathfrak l'=[\mathfrak l,\mathfrak l]$ that is supported on $\mathfrak l^{\mathrm{nil}}$.
If $L$ is a torus, then the point is in $Y^{\mathrm{rs}}$.
So we assume that $L$ is not a torus, and we show that $F=0$.
We write $F^\wedge$ for the Fourier--Sato transform of $F$.
By \eqref{eq:local-cone} and \cref{lem:estimates}~\ref{it:est-fourier}, $F^\wedge$ is also supported on $\mathfrak l^{\mathrm{nil}}$.
The idea is that $F$ is then orthogonal to all sheaves that are induced from parabolic subgroups, and that these generate the sheaves supported on $\mathfrak l^{\mathrm{nil}}$.

\emph{Step 1.}
We show that $\mathrm{pr}_*\iota^!F^\wedge=0$, with the notation of \cref{lem:constant-restriction}.
The transform of $F^\wedge$ is $F$ up to a shift and the sign of the coordinates, and it is supported on $\mathfrak l^{\mathrm{nil}}$.
By \cref{lem:constant-restriction}, $\mathrm{pr}_*\iota^!F^\wedge$ is constant.
Its stalk at a regular element is zero, because such an element is not nilpotent.

\emph{Step 2.}
Let $P\subset L$ be a parabolic subgroup with nilpotent radical $\mathfrak n_P$ and Levi quotient $L_P$, and let $\mathfrak p'$ and $\mathfrak l_P'$ be the intersection of its Lie algebra with $\mathfrak l'$ and the image of $\mathfrak p'$ in the Lie algebra of $L_P$.
Let $\Ind_P$ be the pull-back from $\mathfrak l_P'/L_P$ to $\mathfrak p'/P$, followed by the proper push-forward to $\mathfrak l'/L$.
We show that $\Hom(\Ind_P(\C),F^\wedge)=0$.
For a Borel subgroup, this is Step 1 and adjunction.
In general, consider the map from the stack of triangular elements of $\mathfrak l_P'$ to $\mathfrak l_P'/L_P$.
It is a proper map between smooth stacks of the same dimension, and its degree is the order of the Weyl group of $L_P$.
So the constant sheaf on $\mathfrak l_P'/L_P$ is a direct summand of its push-forward, and $\Ind_P(\C)$ is a direct summand of the induction of $\C$ from a Borel subgroup.

\emph{Step 3.}
Let $\C_0$ be the constant sheaf at the origin of $\mathfrak l_P'$, and $\mathcal R_P=\Ind_P(\C_0)$, which is the push-forward of the constant sheaf along $\mathfrak n_P/P\to\mathfrak l'/L$.
Up to shifts, the transform exchanges $\C_0$ with the constant sheaf and commutes with $\Ind_P$, by \cref{lem:estimates}~\ref{it:est-fourier} for vector bundles over classifying stacks.
Since it is an equivalence, Step 2 gives $\Hom(\mathcal R_P,F)=0$.

\emph{Step 4.}
We show that the $\mathcal R_P$ generate the sheaves on $\mathfrak l^{\mathrm{nil}}$ that we need.
Let $O\subset\mathfrak l^{\mathrm{nil}}$ be an orbit of $L$, and let $y\in O$.
Let $P$ be the stabilizer of the flag that the kernels of the powers of $y$ form in every factor of $L$.
If $y$ is strictly triangular for a flag of the same dimensions, then the $j$-th term of the flag is contained in $\ker y^j$, and hence equal to it.
So the proper map $L\times_P\mathfrak n_P\to\mathfrak l^{\mathrm{nil}}$ is an isomorphism over $O$, and its image is the union of $O$ and of orbits of smaller dimension.
The restriction of $\mathcal R_P$ to $O$ is the constant sheaf, and its restrictions to the other orbits are bounded with finite-dimensional stalks.

The stabilizer $Z_O$ of $y$ in $L$ is the group of units of an algebra, and it is connected.
So $O/L$ is the classifying stack of $Z_O$ and is simply connected, and the same holds for all orbits.
Let $i_O$ be the inclusion of $O/L$.
Then $\mathcal R_P$ is an extension of $i_{O!}\C$ by finitely many shifts of sheaves $i_{O'!}\C$ for orbits $O'$ of smaller dimension.
By induction on the dimension, $i_{O!}\C$ is obtained from the $\mathcal R_P$ by finitely many shifts and cones.
By Step 3, $\Hom(\C,i_O^!F)=\Hom(i_{O!}\C,F)=0$ for every $O$.

\emph{Step 5.}
The sheaves on $O/L$ are the modules over the algebra of chains on $Z_O$.
Since $Z_O$ is connected and has finite-dimensional homology, this algebra, as a module over itself, is a finite extension of shifts of the trivial module.
Hence a module that receives no maps from the shifts of the trivial module is zero, and $i_O^!F=0$ for every $O$.
Since $\mathfrak l^{\mathrm{nil}}$ consists of finitely many orbits, $F=0$.
\end{proof}

\subsection{Local constancy}\label{subsec:local-constancy}

We show that the categories of nilpotent sheaves for the curves of the family are identified by restriction.
Nadler and Yun conjectured this for all connected reductive groups and curves of every genus \cite[Conjecture~4.4.3]{NY21}, and F\ae rgeman and Kj\ae rsgaard proved it for genus at least one and groups with a simply connected commutator subgroup \cite[Theorem~1.2.5.1]{FK26}.
For $\GL_n$ and genus one, the strata give a direct proof, which does not use their result.

\begin{proposition}\label{prop:local-constancy}
Let $B$ be an open ball in a Euclidean space, and let $E_b$, $b\in B$, be a family of elliptic curves that is the pull-back of the universal curve over a modular curve under a real analytic map.
For every $b$, the restriction to the curve $E_b$ is an equivalence from the nilpotent sheaves on the relative version of $\Bun_{n,e}$ over $B$ to $\Shv_{\cN}(\Bun_{n,e})$ for the curve $E_b$.
The same holds for the open unions of strata $U_a$, for the strata, for the products of stacks of semistable bundles in \cref{thm:generator}, and for finite products of stacks $\Bun_{n_i,e_i}$.
\end{proposition}

\begin{proof}
Let $r_b$ be the restriction to $E_b$.
The statements of \cref{subsec:strata,subsec:semistable} on the family hold over $B$ with the same proofs, where $B$ replaces the interval.
Indeed, they concern deformations in all directions of the base, an action along the fibers of a vector bundle, and local charts that are products with the base.
We write $\Hom$ for complexes of morphisms, so that all identifications below are in all degrees.

\emph{Semistable bundles.}
Let $Y$ be as in \cref{thm:generator}.
The relative version of $Y$ is locally the product of $B$ and the stack for one curve, and its nilpotent cone is the product of the zero section of $B$ and the cone for one curve (\cref{subsec:semistable}).
So by \cref{lem:estimates}~\ref{it:est-product}, $r_b$ maps nilpotent sheaves to nilpotent sheaves, and the proofs of parts \ref{it:gen-compact} and \ref{it:gen-algebra} of \cref{thm:generator} and of \cref{prop:no-cuspidal} apply to the relative version.
They show that $\mathcal G_{\mathrm{rel}}=\Ind(\mathcal U_{\mathrm{rel}})$ is a compact generator of the relative category, where $\mathcal U_{\mathrm{rel}}$ is the universal local system on the relative version of $J$.
The ball $B$ is contractible, so that $\mathcal U_{\mathrm{rel}}$ restricts to the universal local system $\mathcal U$ for $E_b$.
By proper base change, $r_b\mathcal G_{\mathrm{rel}}=\mathcal G$.
The endomorphisms of $\mathcal G_{\mathrm{rel}}$ and of $\mathcal G$ are the stalks of the local systems $q_*p^!\mathcal G_{\mathrm{rel}}$ and $q_*p^!\mathcal G$ at the same point of $J$.
We can move this point to one with pairwise different components.
There, $p$ is \'etale and $q$ is locally an isomorphism, so that both stalks are the stalk of $\mathcal G_{\mathrm{rel}}$ at the corresponding point of $Y^{\mathrm{rs}}$, and $r_b$ induces the identity on it.
Since $r_b$ preserves colimits and maps a compact generator to a compact generator with the same endomorphisms, it is an equivalence.
This gives the claim for the strata, because $\Shv_{\cN}(\Sigma)$ is defined as $\Shv_{\cN}(Y)$.
The proof of \cref{thm:generator} does not use that the slopes are different, so that it also gives the claim for the strata of a product of stacks $\Bun_{n_i,e_i}$.

\emph{Unions of strata.}
We use induction on $a$, with the inclusions $i\colon\Sigma_a\to U_a$ and $j\colon U_{a-1}\to U_a$.
By \cref{prop:six-functors}, all functors between the nilpotent sheaves on $U_{a-1}$, $U_a$ and $\Sigma_a$ commute with $r_b$.
Every nilpotent sheaf $\cF$ on $U_a$ is an extension of $i_*i^*\cF$ by $j_!j^*\cF$, in the relative case and for one curve.
In particular, $r_b$ preserves nilpotent sheaves on $U_a$ by induction.
Let $\cF$ and $\cF'$ be nilpotent sheaves on the relative version of $U_a$.
Since
\[
\Hom(j_!j^*\cF,\cF')=\Hom(j^*\cF,j^*\cF'),\qquad\Hom(i_*i^*\cF,\cF')=\Hom(i^*\cF,i^!\cF'),
\]
the induction and the case of the strata show that $r_b$ is fully faithful on $U_a$.
A nilpotent sheaf for the curve $E_b$ is the cone of a map from $i_*\cF_1$ to $j_!\cF_2$ with nilpotent sheaves $\cF_1$ and $\cF_2$.
By the case of the strata and the induction, $\cF_1$ and $\cF_2$ are in the image of $r_b$, and since $r_b$ is fully faithful, so is the map.
So $r_b$ is an equivalence on $U_a$.

\emph{The whole stack.}
The stack $\Bun_{n,e}$ is the union of the increasing sequence of the open substacks $U_a$, and the condition on the singular support is local.
So its nilpotent sheaves are the limit of the categories for the $U_a$ under restriction, in the relative case and for one curve, and $r_b$ is compatible with these limits.
For a product of stacks $\Bun_{n_i,e_i}$, the strata are the products of strata.
We order them by the sums of their indices, so that the union of every initial part is open and its last stratum is closed in it.
The charts of \cref{lem:chart} and the cones are products, and the proof is the same.
\end{proof}

We apply this to the upper half-plane, which parametrizes the elliptic curves $\mathbb R^2/\Z^2$ with a complex structure and is isomorphic to an open ball.
The nilpotent sheaves for all these curves are identified with those of the universal family.
So the transport along a path of curves depends only on the ends of the path in the upper half-plane.
Another path that defines $\varphi$ gives a conjugate action, by the transport between the curves at which the paths begin.

We can also move loops of bundles together with the curves.
Indeed, consider a homotopy of loops of sums of pairwise nonisomorphic stable bundles on moving curves.
We lift the curves to the upper half-plane and the positions to $\mathbb R^2$.
The permutation and the translations at the end of a loop are locally constant along the homotopy, so that the displacements do not change.
The identification of the traces preserves the basis of \cref{thm:basis}, because the generator $\mathcal G$ and the elements of $\prod_iW_{h_i}$ among its endomorphisms come from the universal family, and the functors $i_*$ and $j_!$ for the strata commute with restriction.
So by \cref{prop:loops} below, the class of the loop does not change either.
For closed braids, see \cref{subsec:braids}.

\subsection{Twisted conjugacy classes and the basis}\label{subsec:twisted}

We compute the trace on a category with a generator as in \cref{thm:generator} and prove \cref{thm:basis}.

\begin{lemma}\label{lem:cocenter}
Let $\Phi$ be an autoequivalence of a category with a compact generator $\mathcal P$ and an isomorphism $\mathcal P\simeq\Phi(\mathcal P)$, and let $\Lambda=\End(\mathcal P)$.
Assume that $H^i(\Lambda)=0$ for $i>0$.
Then the trace of $\Phi$ has no cohomology in positive degrees, and its $H^0$ is the quotient of $H^0(\Lambda)$ by the span of the elements $\Phi(a')a-aa'$ for $a,a'\in H^0(\Lambda)$.
The image of $a$ is the class of $\mathcal P$ with the composite of $a$ and $\mathcal P\simeq\Phi(\mathcal P)$.
If $H^0(\Lambda)$ is the group algebra of a group $G$ and $\Phi$ is induced by an automorphism of $G$, then the classes of the relation $g\sim\Phi(g')gg'^{-1}$ on $G$ form a basis of this quotient.
\end{lemma}

\begin{proof}
The category is that of $\Lambda$-modules, and the trace is the tensor product over $\Lambda\otimes\Lambda^{\mathrm{op}}$ of $\Lambda$ with $\Lambda$, where $\Phi$ twists one of the two actions on the second factor \cite[Section~3.5.1]{GKRV}.
All terms are in degrees at most zero, so that $H^0$ of the tensor product is the tensor product of the $H^0$.
This is the quotient in the lemma.
For $a'=g'$ and $a=gg'^{-1}$ in $G$, the relation identifies $\Phi(g')gg'^{-1}$ with $g$, and these relations span all others.
\end{proof}

We determine the classes for the group $W_h$ and the automorphism $\varphi$.

\begin{proposition}\label{prop:twisted-classes}
The classes of the relation $g\sim\varphi(g')gg'^{-1}$ on $W_h$ correspond to the multisets of pairs $(k,c)$ with $k\ge1$, $c\in A_k/\varphi$ and $\sum k=h$.
The element $(\gamma_1,\dots,\gamma_h;\sigma)$ has one pair for every cycle $j_1,\dots,j_k$ of $\sigma$ with $j_{a+1}=\sigma^{-1}(j_a)$, where the indices $a$ are taken modulo $k$, and
\begin{equation}\label{eq:displacement}
c=\gamma_{j_k}+\varphi(\gamma_{j_{k-1}})+\dots+\varphi^{k-1}(\gamma_{j_1})\in A_k/\varphi .
\end{equation}
The same holds with $(\Z/N)^2$ in place of $\Z^2$ and $A_k/NA_k$ in place of $A_k$, for every $N\ge1$.
\end{proposition}

\begin{proof}
A permutation commutes with $\varphi$.
Taking for $g'$ a permutation, we see that the relation contains the renumbering of the entries.
So the cycle type of $\sigma$ is an invariant, and we can treat the cycles separately.
It remains to consider translations along a cycle, and the choice of its first element.

For the translation $g'=(\gamma_1',\dots,\gamma_h';1)$, \eqref{eq:wreath-action} shows that $\gamma_j$ is replaced by $\gamma_j+\varphi(\gamma_j')-\gamma'_{\sigma^{-1}(j)}$.
We number a cycle as $1,\dots,k$ with $\sigma^{-1}(a)=a+1$, where $k+1$ stands for $1$.
The sum in \eqref{eq:displacement} then changes by
\[
\sum_{a=1}^k\varphi^{k-a}\bigl(\varphi(\gamma_a')-\gamma_{a+1}'\bigr)=\varphi^k(\gamma_1')-\gamma_1' .
\]
So its class in $A_k$ does not change.
Choosing $\gamma_2',\dots,\gamma_k'$ one after the other, we reach $\gamma_1=\dots=\gamma_{k-1}=0$.
Then $\gamma_k$ is the sum in \eqref{eq:displacement}, and it can be changed exactly by the elements of $(\varphi^k-1)\Z^2$.
Hence the class of the sum in $A_k$ is a complete invariant for translations.

If the numbering of the cycle starts at its second element, then the sum is
\[
\gamma_1+\varphi(\gamma_k)+\dots+\varphi^{k-1}(\gamma_2)=\varphi\bigl(\gamma_k+\varphi(\gamma_{k-1})+\dots+\varphi^{k-1}(\gamma_1)\bigr)-(\varphi^k-1)(\gamma_1),
\]
and its class in $A_k$ is replaced by its image under $\varphi$.
The proof for $(\Z/N)^2$ is the same.
\end{proof}

\begin{proposition}\label{prop:strata-basis}
Let $\Sigma$ be the stratum of type $(n_1,e_1),\dots,(n_l,e_l)$.
The space $H^0\Tr(\varphi;\Shv_{\cN}(\Sigma))$ has a basis indexed by the multisets of triples $(r,e,c)$ with $c\in A_{\gcd(r,e)}/\varphi$ that satisfy two conditions.
Every slope $e/r$ is one of the slopes $e_i/n_i$, and the triples of slope $e_i/n_i$ have the total rank $n_i$ for every $i$.
\end{proposition}

\begin{proof}
Let $h_i=\gcd(n_i,e_i)$.
By \cref{thm:generator,lem:cocenter}, the classes of the relation $g\sim\varphi(g')gg'^{-1}$ on $\prod_iW_{h_i}$ form a basis.
No sign occurs, because $\varphi$ permutes the elements of this group.
By \cref{prop:twisted-classes}, the classes are the families of multisets of pairs $(k,c)$ with $\sum k=h_i$, one multiset for every $i$.
We assign to a pair $(k,c)$ in the $i$-th multiset the triple $(kn_i/h_i,ke_i/h_i,c)$.
Since $n_i/h_i$ and $e_i/h_i$ are coprime, this is a bijection to the triples of slope $e_i/n_i$, with $k=\gcd(r,e)$, and the ranks have the sum $n_i$.
\end{proof}

\begin{proof}[Proof of \cref{thm:basis}]
A multiset of triples with $\sum r=n$ is the union of its parts of a given slope.
The total ranks and degrees of these parts form the type of exactly one stratum of $\Bun_n$.
So the claim follows from \cref{prop:additivity,prop:strata-basis}.
\end{proof}

\subsection{The basis elements as loops of bundles}\label{subsec:loops}

We describe the basis element of a multiset by bundles that move once around the base.
By \cref{lem:stable}~\ref{it:stable-det}, a stable bundle on $E_b$ has a \emph{position} in $E_b=\mathbb R^2/\Z^2$, which is given by its determinant.

Let $\Sigma$ be a stratum, and let $Y^{\mathrm{rs}}$ be as in \cref{thm:generator}.
Consider a path of bundles $\cE(b)$ on the curves $E_b$ over $[0,1]$.
We assume that they come from $Y^{\mathrm{rs}}$ and that there is an isomorphism $\varphi(\cE(1))\simeq\cE(0)$.
On the relative version of $Y^{\mathrm{rs}}$, nilpotent sheaves are locally constant, as we saw in \cref{subsec:semistable}.
So the objects $\Pi_{\cE(b)}$ are identified along the path, and the gluing gives an isomorphism $\varphi(\Pi_{\cE(0)})\simeq\Pi_{\cE(0)}$.
The \emph{class of the loop} $\cE(b)$ is the class of $\Pi_{\cE(0)}$ with the inverse of this isomorphism.
It is an element of $\Vautz_n$ that depends only on the homotopy class of the loop.

\begin{definition}\label{def:displacement}
Let $\cE_1(b),\dots,\cE_k(b)$ be paths of stable bundles of the same rank and degree with $\varphi(\cE_j(1))\simeq\cE_{j+1}(0)$, where the indices are taken modulo $k$.
Let $\ell_j(b)\in\mathbb R^2$ be lifts of their positions, and define $\gamma_j\in\Z^2$ by $\varphi(\ell_j(1))=\ell_{j+1}(0)+\gamma_j$.
The \emph{displacement} of the cycle is the class of $\gamma_k+\varphi(\gamma_{k-1})+\dots+\varphi^{k-1}(\gamma_1)$ in $A_k/\varphi$.
\end{definition}

By \cref{prop:twisted-classes}, the displacement does not depend on the lifts or on the element of the cycle with which the numbering starts.

\begin{proposition}\label{prop:loops}
Let $(r_i,e_i,c_i)$ be the triples of a finite multiset as in \cref{thm:basis}, and let $k_i=\gcd(r_i,e_i)$.
There is a loop
\[
\cE(b)=\bigoplus_i\bigoplus_{j=1}^{k_i}\cE_{i,j}(b)
\]
of pairwise nonisomorphic stable bundles $\cE_{i,j}(b)$ of rank $r_i/k_i$ and degree $e_i/k_i$, such that $\cE_{i,1},\dots,\cE_{i,k_i}$ form a cycle with the displacement $c_i$ (\cref{def:displacement}) for every $i$.
The class of every such loop is the basis element of the multiset.
\end{proposition}

\begin{proof}
Let $\Sigma$ be the stratum of the multiset.
By \eqref{eq:wreath-action} and \cref{prop:twisted-classes}, the loops in the statement are the loops in $Y^{\mathrm{rs}}$ whose positions have lifts with $\varphi(\ell(1))=g(\ell(0))$ for an element $g\in\prod_iW_{h_i}$ in the class of the multiset.
They exist, because $\pi_1(Y^{\mathrm{rs}})\to\prod_iW_{h_i}$ is surjective.
By \cref{thm:generator}~\ref{it:gen-algebra} and~\ref{it:gen-monodromy}, the transport along such a loop is the inverse of $g$.
By the definition of the class of a loop and \cref{lem:cocenter}, its class is the image of $g$.
\end{proof}

Hence a basis element is a closed braid whose strands are stable bundles.
Strands of the same slope can cross without changing the class, because the class depends only on the element $g$.
The determinant of a cycle of bundles with the triple $(r,e,c)$ is a loop of line bundles of degree $e$.
Its displacement is the image of $c$ in $A$, since $\varphi$ acts on $A$ as the identity.

\subsection{Linear forms}\label{subsec:linear-forms}

We find linear forms on the contribution of a stratum that separate its elements.
They are used in \cref{sec:hecke} to compute the coefficients of Hecke operators.

\begin{proposition}\label{prop:linear-forms}
Let $\Sigma$ be the stratum of type $(n_1,e_1),\dots,(n_l,e_l)$, and let $h_i=\gcd(n_i,e_i)$.
Let $G$ be the group generated by $\prod_iW_{h_i}$ and an element $t$ with the relations $tgt^{-1}=\varphi(g)$.
Let $V$ be a finite-dimensional representation of $G$ that factors through a finite quotient.
There is a linear form on $H^0\Tr(\varphi;\Shv_{\cN}(\Sigma))$ that sends the class of $g\in\prod_iW_{h_i}$ to $\tr(t^{-1}g\mid V)$.
These linear forms, for all $V$, separate the elements of this space.
\end{proposition}

\begin{proof}
For $g,g'\in\prod_iW_{h_i}$, the relation in $G$ gives
\begin{equation}\label{eq:coset}
g'(t^{-1}g)g'^{-1}=t^{-1}\varphi(g')gg'^{-1} .
\end{equation}
So $\tr(t^{-1}g\mid V)$ depends only on the class of $g$, and the linear form exists.

Consider finitely many different classes.
By \cref{prop:twisted-classes}, they are given by different multisets of pairs $(k,c)$ with $c\in A_k/\varphi$.
The groups $A_k$ are finitely generated and abelian, and the orbits of $\varphi$ on $A_k$ are finite, because $\varphi^k$ is the identity on $A_k$.
So there is an integer $N\ge1$ such that the finitely many orbits $c$ that occur have different images in the sets of orbits on $A_k/NA_k$.
Let $G_N$ be the quotient of $G$ in which $\Z^2$ is replaced by $(\Z/N)^2$ and $t^o=1$, where $o$ is the order of $\varphi$ on $(\Z/N)^2$.
This group is finite.
By \cref{prop:twisted-classes} for $(\Z/N)^2$, the images of the given classes are different classes of the relation $g\sim\varphi(g')gg'^{-1}$.
By \eqref{eq:coset}, the corresponding elements $t^{-1}g$ are not conjugate under the image of $\prod_iW_{h_i}$ in $G_N$.
They are not conjugate in $G_N$ either, because conjugation by $t$ replaces $g$ by $\varphi(g)$, and $\varphi(g)=\varphi(g)gg^{-1}\sim g$.
The characters of a finite group separate its conjugacy classes.
\end{proof}

The side of $t$ matters.
The function $\tr(gt\mid V)$ is invariant under the relation $g\sim g'g\varphi(g')^{-1}$, which differs from that of \cref{prop:twisted-classes} for cycles of length at least three.

The linear form of $V$ comes from a sheaf.
By \cref{thm:generator}, there is a sheaf $\cF_V\in\Shv_{\cN}(\Sigma)$ with $\Hom(\mathcal G,\cF_V)^\vee=V$, on which $H^0(\End(\mathcal G))$ acts through the functor $\Hom(-,\cF_V)^\vee$.
An isomorphism $\varphi(\cF_V)\simeq\cF_V$ gives an isomorphism of this functor with its composite with $\varphi$.
On $V$, it is an automorphism $\eta$ with $\eta\varphi(g)=g\eta$, and we choose the isomorphism such that $\eta=t^{-1}$.
Hence the functor sends $\mathcal G$ with the map $g$ to $V$ with the endomorphism $t^{-1}g$, and the induced map on traces is the linear form of $V$.

\subsection{The 3-torus}\label{subsec:three-torus}

For $\varphi=1$, the manifold $M$ is the 3-torus, and the greatest common divisors disappear from the index set of \cref{thm:basis}.

\begin{corollary}\label{cor:three-torus}
Let $\varphi=1$.
Then $\bigoplus_n\Vautz_n$ has a basis indexed by the finite multisets of pairs $(r,x)$ with $r\ge1$ and $x\in\Z^3$, where $(r,x)$ with $x=(e,c)$ stands for the triple $(r,e,c)$.
Hence
\[
\Vautz_n\simeq\bigoplus_{\boldsymbol\pi}\bigotimes_{r\ge1}\Sym^{d_r}\C[\Z^3],
\]
where $\boldsymbol\pi$ runs through the partitions of $n$ and $d_r$ is the number of parts of $\boldsymbol\pi$ that are equal to $r$.
The group $\GL_3(\Z)$ acts on $\Vautz_n$ by the permutations $(r,x)\mapsto(r,gx)$ of the basis.
\end{corollary}

\begin{proof}
For $\varphi=1$, we have $A_k/\varphi=\Z^2$ for all $k$, so that the first statement is \cref{thm:basis}.
The pairs with a given $r$ form a multiset of $d_r$ elements of $\Z^3$, which is a basis element of $\Sym^{d_r}\C[\Z^3]$.
\end{proof}

Here, $x=(e,c)$ consists of the degree and the displacement of the determinant of the cycle, and $\Z^3=\Z\oplus A$ is isomorphic to $H_1(M;\Z)$.
The action of $\GL_3(\Z)$ in \cref{cor:three-torus} is defined by the index set, and the corollary does not identify it with an action of diffeomorphisms of $M$.
\section{The Whittaker class and Hecke operators}\label{sec:hecke}

In this section, we determine the product and the operators on the basis of \cref{thm:basis}.
The first two theorems reduce everything to the operators on a single class $\br{r,e,c}$.

\begin{theorem}\label{thm:product}
For all $n_1,n_2\ge0$, parabolic induction sends the classes of a multiset of triples of total rank $n_1$ and a multiset of triples of total rank $n_2$ to the class of their union.
This holds for both orders of the two factors.
Hence $\bigoplus_n\Vautz_n$ with the product $*$ is the commutative polynomial algebra on the classes $\br{r,e,c}$.
\end{theorem}

\begin{theorem}\label{thm:product-rule}
For $m\ne0$, the operators $T_{m,\gamma}$ are derivations of the algebra $\bigoplus_n\Vautz_n$, and they commute with each other.
\end{theorem}

For modifications of length one at a fixed point of a curve over a finite field, a product rule of this kind follows from \cite[Proposition~2.7]{KSV12}.
For the operators along closed braids, we have to compare traces.

Both theorems are proved by geometry.
A family of bundles over a variety has a class in the trace (\cref{subsec:families}), and the product and the operators send loops of bundles to such families.
\Cref{subsec:constant-terms,subsec:product} treat parabolic induction, and \cref{subsec:braids,subsec:exterior,subsec:representations,subsec:direct-sums} the operators.
In \cref{prop:values}, we compute the operators of one strand on those single classes for which the geometry is simple.
The second part of the section computes the remaining values by a different method.

The results of this part depend on the inputs of \cref{sec:basis} and on \ref{in:hecke}.
The results of \cref{sec:basis} for $\Bun_n$ also hold for products $\Bun_{n_1}\times\dots\times\Bun_{n_l}$, with the same proofs, where flags, strata and types are taken in each factor.
We say that two complexes agree \emph{up to an even shift} if one is a shift of the other by an even number.
Even shifts do not change classes.

\subsection{Classes of families}\label{subsec:families}

We define the class of a family of bundles that closes up after one turn around the base, and we show that it is additive.
The curves $E_b$ with $0\le b\le1$ are those of \cref{subsec:strata}.

Let $\cE$ be a bundle on $E_b$, written as the sum of semistable bundles $\cE_i$ with different slopes.
By \cref{lem:stable}, each $\cE_i$ corresponds to a torsion sheaf.
We call the points of its support, with their lengths and Jordan types, the \emph{support points} of $\cE$ of the given slope.

\begin{definition}\label{def:families}
A \emph{family of bundles} consists of complex algebraic varieties $Z(b)$ for $0\le b\le1$ with maps $i_Z\colon Z(b)\to\Bun_n(E_b)$ and of an isomorphism $Z(1)\simeq Z(0)$ that is compatible with $\varphi$.
The \emph{parts} of $Z(b)$ are the finitely many locally closed subsets on which the type of the bundle and, for every slope, the number of the support points with a given length and a given Jordan type are constant.
We require that the $Z(b)$ with their parts are locally trivial over $[0,1]$, and that the maps $i_Z$ are the restrictions of one piecewise real analytic map from the union of the $Z(b)$ to the relative stack.
The automorphism of $Z=Z(0)$ that results is the \emph{monodromy} of the family.
\end{definition}

Here, \emph{locally trivial} refers to homeomorphisms.
A loop of bundles as in \cref{subsec:loops} is a family of points.

On nilpotent sheaves, there is essentially only one restriction to a curve of the family.

\begin{lemma}\label{lem:curve-restriction}
For $\Bun_n$ and for products of stacks of semistable bundles, the restrictions of a nilpotent sheaf of the family to the curve $E_b$ by $(-)^*$ and by $(-)^!$ agree up to a shift by $1$.
\end{lemma}

\begin{proof}
Let $i_b$ be the inclusion of the curve, and let $\cF$ be a nilpotent sheaf of the family.
We show that the natural map $i_b^*\cF[-1]\to i_b^!\cF$ is an isomorphism.
Products of stacks of semistable bundles are locally products with the interval, and so are their nilpotent sheaves, by \cref{subsec:semistable} and \cref{lem:estimates}~\ref{it:est-product}.
So the claim holds for them, and hence for the strata.
On a finite union of strata, $\cF$ is a finite extension of the sheaves $i_*i^!\cF$ for the inclusions $i$ of the strata.
The functor $i_*$ commutes with $i_b^!$ by base change and with $i_b^*$ by \cref{prop:six-functors}.
\end{proof}

\begin{lemma}\label{lem:families}
Let $Z(b)$ be a family of bundles.
The functor $\cF\mapsto R\Gamma(Z,i_Z^!\cF)$ on $\Shv_{\cN}(\Bun_n)$ is corepresented by a compact object $\Pi_Z$, and the family defines an isomorphism $\varphi(\Pi_Z)\simeq\Pi_Z$.
The \emph{class of the family} is the class of $\Pi_Z$ with the inverse of this isomorphism.
It has the following properties.
\begin{enumerate}
\item\label{it:fam-add} Let $Z'(b)\subset Z(b)$ be closed algebraic subsets that the gluing preserves, and assume that the $Z(b)$ are locally trivial together with the $Z'(b)$ and the parts. Then the class of $Z$ is the sum of the classes of $Z'$ and $Z\smallsetminus Z'$.
\item\label{it:fam-swap} If $Z$ is the disjoint union of finitely many open subsets that the monodromy permutes without a fixed one, then the class of $Z$ is zero.
\item\label{it:fam-free} Let $\pi\colon Z(b)\to Z'(b)$ be principal bundles with the group $\C^\times$ over a family of bundles $Z'(b)$, such that $i_Z=i_{Z'}\circ\pi$ and the gluing commutes with $\C^\times$. Then the class of $Z$ is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
On a smooth chart, nilpotent sheaves are weakly constructible for one fixed stratification.
Hence $R\Gamma(Z,i_Z^!\cF)$ is a finite limit of stalks and commutes with limits and colimits in $\cF$, and the functor is corepresented by a compact object.

Let $\cF$ be a nilpotent sheaf on the relative stack.
Its restriction by $(-)^!$ to a stratum is nilpotent by \cref{prop:six-functors}.
By the local charts in \cref{subsec:semistable}, its restriction by $(-)^!$ to the locus of bundles that belongs to one part is locally constant, also along the interval.
So on a local trivialization of a part, $i_Z^!\cF$ is the tensor product of a locally constant complex and the dualizing complex of the part, up to a shift, and it is constant along the interval.
Complexes that are constant along the interval are closed under extensions and under push-forward from the parts.
Hence the $R\Gamma(Z(b),i_Z^!\cF)$ form a locally constant complex on $[0,1]$.
By base change and \cref{lem:curve-restriction}, the fiber of this complex at $b$ is $R\Gamma$ of $i_Z^!$ of the restriction of $\cF$ to $E_b$.
This identifies the objects $\Pi_{Z(b)}$ along the path, and the gluing gives $\varphi(\Pi_Z)\simeq\Pi_Z$.

We use the following two properties of classes, for the autoequivalence $\varphi$.
First, let $\mathcal P'\to\mathcal P\to\mathcal P''$ be a cofiber sequence of compact objects with compatible isomorphisms to their images under $\varphi$.
Then the class of $\mathcal P$ is the sum of the classes of $\mathcal P'$ and $\mathcal P''$.
This follows from the additivity of traces \cite[Theorem~3.4]{HSS17} on the category of morphisms of $\Shv_{\cN}(\Bun_n)$.
The functors source and cofiber split its trace into two copies of the trace of $\Shv_{\cN}(\Bun_n)$, by the objects $X\to X$ and $0\to X$, and the functor target is the sum of the two.
Second, if $\mathcal P$ is a finite direct sum whose summands are permuted without a fixed one, then its class is zero, by the cyclicity of classes \cite[Sections~3.2.3 and~3.2.4]{GKRV}.

\ref{it:fam-add} The sections of $i_Z^!\cF$ with support in $Z'$, on $Z$ and on $Z\smallsetminus Z'$ form a triangle, which is natural in $\cF$ and defined over the path.
So the three corepresenting objects form a cofiber sequence.

\ref{it:fam-swap} This is the second property.

\ref{it:fam-free} Let $K=i_{Z'}^!\cF$.
Then $i_Z^!\cF=\pi^*K[2]$, and the cohomology of $\C^\times$ with its complex orientation gives a triangle $K\to\pi_*\pi^*K\to K[-1]$.
It is natural and defined over the path, and the gluing preserves it, because it commutes with $\C^\times$.
So the class of $Z$ is the difference of two equal classes.
\end{proof}

If a family maps to one stratum $\Sigma$, then its class belongs to the summand of $\Sigma$ in \cref{prop:additivity}, because $i_Z^!\cF$ depends only on the restriction of $\cF$ to $\Sigma$ by $(-)^!$.
By \cref{prop:linear-forms}, the class is then determined by the values of the linear forms of the representations $V$ that occur there.
By the description of these forms after \cref{prop:linear-forms}, the value is the alternating trace
\begin{equation}\label{eq:form-family}
\sum_i(-1)^i\tr\bigl(H^i(Z,i_Z^!\cF_V)^\vee\bigr)
\end{equation}
of the endomorphism that is induced by the family and the isomorphism $\varphi(\cF_V)\simeq\cF_V$.
For a loop with the element $g$, it is $\tr(t^{-1}g\mid V)$.

Algebraic constructions give families after a small change of the loop.
We use this for the following data.
Let $\mathcal Q$ be the space of the tuples of an elliptic curve, a finite set of pairwise nonisomorphic stable bundles on it with given ranks and degrees, and a finite set of different points on it.

\begin{lemma}\label{lem:general-position}
Let $\mathcal Z\to\mathcal Q$ be an algebraic family of varieties with an algebraic map to the stack of bundles of rank $n$ on the curves, and consider finitely many locally closed algebraic subsets of $\mathcal Z$.
Every loop in $\mathcal Q$ over $\varphi$ is homotopic to a loop along which the fibers of $\mathcal Z$ are a family of bundles (\cref{def:families}) and are locally trivial together with the given subsets and their intersections with the parts.
\end{lemma}

\begin{proof}
The parts are algebraic.
An algebraic family with finitely many algebraic subsets is locally trivial over a dense Zariski open subset of the base.
This follows from the results of Verdier on a relative compactification with a stratification for which the subsets are unions of strata \cite[Theorems~2.2, 3.3 and~4.14 and the proof of Corollary~5.1]{Ver76}.
We pass to a finite covering of $\mathcal Q$ by a smooth variety, given by a level structure on the curve and by orderings, and choose the open subset invariant under its group.
There, universal stable bundles exist by the proof of \cref{lem:stable}.
The complement has real codimension at least two.
So a path in the quotient can be moved off it in its homotopy class, and it still closes up.
\end{proof}

This change does not affect the class of a loop of bundles, which depends only on the homotopy class, also if the curves move (\cref{subsec:local-constancy}).
We say that a loop is \emph{in general position} if it has the property in \cref{lem:general-position} for the finitely many families and subsets that occur in the argument.

\subsection{Constant terms of nilpotent sheaves}\label{subsec:constant-terms}

Parabolic induction is the left adjoint of the constant term functor $\CT=q_*p^!$ of \cref{subsec:operators}.
We show that the constant term preserves nilpotent sheaves, so that this adjoint exists.
This is stated without a detailed proof for curves of genus at least one and groups with a simply connected derived group in \cite[Remark~5.1.1.2]{FK26}.
For $\GL_n$ and an elliptic curve, it follows from \cref{sec:basis} by exchanging neighboring slopes.

More generally, let $\mathbf x=(x_1,\dots,x_l)$ be a sequence of vectors $x_i=(r_i,e_i)$ with $r_i\ge1$, in any order of the slopes.
Let $Y_{\mathbf x}=\prod_i\Bun^{\mathrm{ss}}_{x_i}$, and let $X_{\mathbf x}$ be the stack of bundles with a filtration whose graded pieces, from the first subbundle to the last quotient, are semistable of ranks and degrees $x_1,\dots,x_l$.
With the maps $p\colon X_{\mathbf x}\to\Bun_n$ and $q\colon X_{\mathbf x}\to Y_{\mathbf x}$, we put $\CT_{\mathbf x}=q_*p^!$.

\begin{proposition}\label{prop:constant-terms}
Let $\cF\in\Shv_{\cN}(\Bun_n)$.
The following statements hold for one curve and for the family.
\begin{enumerate}
\item\label{it:ct-nilpotent} The sheaves $\CT_{\mathbf x}(\cF)$ and $\CT(\cF)$ have nilpotent singular support, for all sequences $\mathbf x$ and for all ranks $n_1+n_2=n$ and all degrees in the definition of $\CT$.
\item\label{it:ct-colimits} On nilpotent sheaves, the functors $\CT_{\mathbf x}$ and $\CT$ commute with limits and colimits.
\item\label{it:ct-monodromy} On nilpotent sheaves, they commute with the restriction from the family to one curve. Hence they commute with $\varphi$.
\end{enumerate}
\end{proposition}

The following properties of these functors hold for all sheaves.
\begin{enumerate}[label=\textup{(CT\arabic*)},leftmargin=*,widest=3]
\item\label{it:ct-transitive} Replace two consecutive vectors $x_i,x_{i+1}$ of $\mathbf x$ by a sequence $\mathbf y$ with the same sum, and call the result $\mathbf x[\mathbf y]$. Then $\CT_{\mathbf x[\mathbf y]}$ is the composite of a functor $\CT$ with all bundles of rank $r_i+r_{i+1}$ and degree $e_i+e_{i+1}$ in the place of $x_i,x_{i+1}$, and of $\CT_{\mathbf y}$ on this factor. The first functor does not depend on $\mathbf y$. This is base change for $p^!$ and $q_*$.
\item\label{it:ct-decreasing} If the slopes of $\mathbf x$ decrease strictly, then $p$ is the inclusion $i$ of the stratum $\Sigma$ of type $\mathbf x$. So $\CT_{\mathbf x}=i^!$ under the equivalence of the sheaves on $\Sigma$ and on $Y_{\mathbf x}$.
\item\label{it:ct-ascent} Let $\mathbf x=(x_1,x_2)$ with $x_1$ of smaller slope than $x_2$, and let $i$ be the inclusion of the stratum of type $(x_2,x_1)$. Then $\CT_{\mathbf x}$ is $i^*$ up to an even shift, under the same equivalence. Indeed, $X_{\mathbf x}$ is the chart in \cref{lem:chart} for this stratum. The sheaf $p^!\cF$ is equivariant for the contraction of the vector bundle $q$ to its zero section $i_0$, so that $q_*p^!\cF=i_0^*p^!\cF$, and $p$ is smooth. The source for this equality \cite[Proposition~3.7.5]{KS90} treats the action with all weights $1$ and complexes that are bounded below. In linear coordinates $y_a$ of weights $w_a$ on the fibers, the homeomorphism $(y_a)_a\mapsto(\lvert y_a\rvert^{1/w_a-1}y_a)_a$ carries the action of $\mathbb R_{>0}$ to that with weights $1$. Unbounded complexes are covered, because $q_*$ has finite cohomological dimension and commutes with the limit of the truncations. This also holds with a further factor, on which the functor is the identity.
\end{enumerate}

We first treat the case of one slope, which \ref{it:ct-decreasing} and \ref{it:ct-ascent} do not cover.

\begin{lemma}\label{lem:one-slope-restriction}
If all vectors of $\mathbf x$ have the same slope, then $\CT_{\mathbf x}$ sends nilpotent sheaves on the stack of semistable bundles of this slope to nilpotent sheaves on $Y_{\mathbf x}$.
This also holds with further semistable factors, on which the functor is the identity.
\end{lemma}

\begin{proof}
We use the local charts of \cref{subsec:semistable}.
As in the proof of \cref{thm:generator}, near a point of $Y_{\mathbf x}$, the functor is $\mathrm{pr}_*\iota^!$ for the maps $\mathfrak l/L\leftarrow\mathfrak p/P\to\mathfrak l_P/L_P$.
Here, $P\subset L$ is a parabolic subgroup with the Lie algebra $\mathfrak p$ and the Levi quotient $L_P$, and $\mathfrak l_P$ is the Lie algebra of $L_P$.
We center the chart at a point of the stack of semistable bundles with one support point in every disc and with $y_0$ central in $\mathfrak l$, so that it contains all extensions of points near the given one.
A nilpotent sheaf is given by a conic $L$-equivariant complex $F$ on $\mathfrak l$ whose Fourier--Sato transform is supported on $\mathfrak l^{\mathrm{nil}}$.
As in the proof of \cref{lem:constant-restriction}, the transform of $\mathrm{pr}_*\iota^!F$ is, up to a shift, $\mathrm{pr}_*\iota^!$ of the transform of $F$.
It is supported on the image of $\mathfrak p\cap\mathfrak l^{\mathrm{nil}}$, which consists of nilpotent elements of $\mathfrak l_P$.

It remains to show that a conic $L$-equivariant complex $F$ on $\mathfrak l$ is nilpotent if its transform is supported on $\mathfrak l^{\mathrm{nil}}$.
We apply this to $L_P$.
By Steps 4 and 5 of the proof of \cref{prop:no-cuspidal}, the complexes supported on $\mathfrak l^{\mathrm{nil}}$ are generated under colimits and shifts by the push-forwards $\mathcal R_P$ of the constant sheaves along $\mathfrak n_P/P\to\mathfrak l/L$, for the parabolic subgroups $P$ with nilpotent radical $\mathfrak n_P$.
The inverse transform commutes with colimits and sends $\mathcal R_P$, up to a shift, to the push-forward of the constant sheaf along $\mathfrak p/P\to\mathfrak l/L$.
This map is proper.
By \cref{lem:estimates}~\ref{it:est-proper}, a covector of the push-forward vanishes on $\mathfrak p$ for some conjugate of $P$, and hence lies in $\mathfrak n_P$.
So the push-forward is nilpotent, and nilpotent sheaves are closed under colimits by \ref{in:definitions}.
In the family, the charts are products with the interval, and further factors enlarge $L$ and $P$ by the same group.
\end{proof}

\begin{proof}[Proof of \cref{prop:constant-terms}]
\ref{it:ct-nilpotent} We draw $\mathbf x$ as the path from $0$ to $(n,e)$ with the steps $x_1,\dots,x_l$.
If the slopes of $\mathbf x$ decrease weakly, then we add neighbors of equal slope.
By \ref{it:ct-transitive} and \ref{it:ct-decreasing}, $\CT_{\mathbf x}$ is the restriction $i^!$ to a stratum, followed by the functors of \cref{lem:one-slope-restriction}.
So it preserves nilpotent sheaves by \cref{prop:six-functors}.

Otherwise, there is an index $i$ such that $x_i$ has a smaller slope than $x_{i+1}$.
Let $K$ be the value at $\cF$ of the first functor in \ref{it:ct-transitive}, and let $i_{\mathbf y}$ denote the inclusion of the stratum of type $\mathbf y$ in the stack of all bundles of rank $r_i+r_{i+1}$ and degree $e_i+e_{i+1}$.
By \ref{it:ct-ascent}, $\CT_{\mathbf x}(\cF)$ is the restriction of $K$ to the stratum of type $(x_{i+1},x_i)$ by $(-)^*$, up to a shift.
This stratum has an open neighborhood that is a finite union of strata, whose polygons lie on or below that of $(x_{i+1},x_i)$.
There, $K$ is a finite extension of the complexes $i_{\mathbf y*}i_{\mathbf y}^!K$.
By \ref{it:ct-transitive} and \ref{it:ct-decreasing}, $i_{\mathbf y}^!K=\CT_{\mathbf x[\mathbf y]}(\cF)$.
By \cref{prop:six-functors}, the functors $i_{\mathbf y*}$ and the restriction by $(-)^*$ preserve nilpotent sheaves.
So it suffices to show that all $\CT_{\mathbf x[\mathbf y]}(\cF)$ are nilpotent.

We show that repeating this argument terminates.
The steps $x_i,x_{i+1}$ lie strictly below the segment between their end points, and the polygon $\mathbf y$ is concave and lies on or above it.
So the path of $\mathbf x[\mathbf y]$ lies above that of $\mathbf x$.
Consider the concave path with the same steps in the order of decreasing slopes.
Its height at a given rank is the maximal sum of the heights of the pieces over all ways to distribute the rank among them, so that it does not increase if $(x_{i+1},x_i)$ is replaced by a polygon below it.
Hence all paths that occur have their vertices at integral points between the path of $\mathbf x$ and this concave path.
There are finitely many such paths, and every replacement raises the path.

For $\CT$, let $(\mathbf y',\mathbf y'')$ be the type of a stratum of $\Bun_{n_1}\times\Bun_{n_2}$.
By \ref{it:ct-transitive} and \ref{it:ct-decreasing}, the restriction of $\CT(\cF)$ to it by $(-)^!$ is $\CT_{\mathbf x}(\cF)$, where $\mathbf x$ is $\mathbf y'$ followed by $\mathbf y''$.
So all these restrictions are nilpotent.
On every open union of finitely many strata, $\CT(\cF)$ is a finite extension of their images under the functors $i_*$, and we use \cref{prop:six-functors} again.

\ref{it:ct-colimits} The functors $q_*$ and $p^!$ commute with limits.
The restriction by $(-)^!$ to a point commutes with colimits of nilpotent sheaves, and these functors for all points detect isomorphisms, as we saw in \cref{subsec:strata}.
For $\CT$ and $\CT_{\mathbf x}$, the restriction of the value to a point by $(-)^!$ is the cohomology of $p^!\cF$ on the fiber of $q$.
This fiber is the quotient of an affine space by a unipotent group, and $p^!\cF$ is constructible on it for a finite stratification that does not depend on $\cF$.
So its cohomology commutes with colimits.

\ref{it:ct-monodromy} The restriction to one curve by $(-)^!$ commutes with $q_*$ and $p^!$.
By \cref{lem:curve-restriction}, it agrees with the restriction by $(-)^*$ up to a shift by $1$ on nilpotent sheaves of the family.
By \ref{it:ct-nilpotent}, this applies to $\cF$ and to its images.
\end{proof}

\subsection{Parabolic induction}\label{subsec:product}

We prove \cref{thm:product}.
By \cref{prop:constant-terms}, the functor $\Eis$ and the product $*$ of \cref{subsec:operators} are defined.
The idea is that the induced object of two bundles is given by the family of all extensions, and that only the split extension contributes to the trace.

\begin{proof}[Proof of \cref{thm:product}]
Let $\cE_1$ and $\cE_2$ be sums of pairwise nonisomorphic stable bundles.
On a product of two strata, the generator of \cref{thm:generator} is the external product of the generators, because the functors that define it commute with external products.
The objects $\Pi_\cE$ on $\Bun_n$ for bundles $\cE$ of this kind generate, and by the proof of \cref{prop:additivity}, they arise from those on the strata by the functors $i_*$ and $j_!$, which also commute with external products.
By \cref{thm:generator}~\ref{it:gen-compact}, $\Pi_{\cE_1}\boxtimes\Pi_{\cE_2}$ and $\Pi_{(\cE_1,\cE_2)}$ agree up to an even shift, compatibly with paths and with $\varphi$.
So the external product preserves compact objects, and it sends the classes of two loops $\cE_1(b)$ and $\cE_2(b)$ to the class of the loop $(\cE_1(b),\cE_2(b))$.

By \cref{prop:loops}, two given multisets are represented by loops $\cE_1(b)$ and $\cE_2(b)$.
By \cref{lem:general-position}, we can assume that the stable summands of $\cE_1(b)\oplus\cE_2(b)$ are pairwise nonisomorphic for all $b$, because a coincidence has real codimension two.
Let $N(b)=\mathrm{Ext}^1(\cE_2(b),\cE_1(b))$ and $N_0(b)=\Hom(\cE_2(b),\cE_1(b))$.
By adjunction and base change,
\[
\Hom\bigl(\Eis\Pi_{(\cE_1,\cE_2)},\cF\bigr)=R\Gamma\bigl(N/N_0,p^!\cF\bigr),
\]
where the vector group $N_0$ acts on $N$ by the identity.
Up to an even shift, this is $R\Gamma(N,i_N^!\cF)$ for the map $i_N\colon N\to\Bun_n$ to the extensions.
The dimensions of $N$ and $N_0$ depend only on the ranks and degrees of the stable summands.
So for loops in general position, the $N(b)$ form a family, and the product of the two classes is the class of this family.

We apply \cref{lem:families}~\ref{it:fam-add} to the point $0\in N$.
On $N\smallsetminus\{0\}$, the scalars $\C^\times$ in the automorphism group of $\cE_2$ act freely.
The family of extensions descends to the projective space of $N$, as the universal extension of $\cE_2$ by $\cE_1\otimes\cO(1)$.
The gluing commutes with $\C^\times$, so that the class of $N\smallsetminus\{0\}$ is zero by \cref{lem:families}~\ref{it:fam-free}.
The point $0$ gives the class of the loop $\cE_1(b)\oplus\cE_2(b)$, which is the basis element of the union of the two multisets by \cref{prop:loops}.
Nothing in this argument depends on the slopes, so that it applies to both orders of the factors.
The last statement follows from \cref{thm:basis}.
\end{proof}

From now on, we write $xy$ for the product of $x,y\in\bigoplus_n\Vautz_n$.

\subsection{Operators along closed braids}\label{subsec:braids}

We show that the operators $T_{m,\gamma}$ of \cref{subsec:operators} depend only on the loop $\gamma t^m$ and that they commute.
For this, we allow the strands of a braid to meet.

Let $m\ge1$.
For a tuple $x=(x_1,\dots,x_m)$ of points of $E$, we consider the chains $\cE=\cE_0\subset\cE_1\subset\dots\subset\cE_m$ of bundles for which $\cE_a/\cE_{a-1}$ has length one and is supported at $x_a$.
Let $q$ and $p$ be the maps from the stack of these chains to $\cE_0$ and $\cE_m$.
We write $H_x=p_!q^*$ for the composite of the Hecke functors at $x_1,\dots,x_m$.

Let $\mathcal C$ be the stack of pairs of a tuple $x\in E^m$ and such a chain.
Let $\mathcal H$ be the stack of pairs of a tuple $x$ and an inclusion $\cE\subset\cE'$ of bundles for which $\cE'/\cE$ has length $m$ and the support $x_1+\dots+x_m$, counted with multiplicity.
Let $\varpi\colon\mathcal C\to\mathcal H$ be the map that keeps only $\cE_0\subset\cE_m$.
So the sheaf $\varpi_*\C$ is the kernel of the functors $H_x$.
The symmetric group $S_m$ acts on $\mathcal H$ by permuting the $x_a$, and it does not act on $\mathcal C$.

We need the cohomology of the fibers of $\varpi$ as representations.
Let $y$ be a nilpotent matrix of size $h$, and let $\mathcal B_y$ be the variety of the full flags in $\C^h$ that $y$ preserves.
Consider the variety of the matrices with a full flag that they preserve, and its map to the matrices.
This map is small, and over the matrices with different eigenvalues it is the covering by the orderings of the eigenvalues.
So the group $S_h$ acts on the push-forward of the constant sheaf, and hence on $H^*(\mathcal B_y)$ and on the dual space $H_*(\mathcal B_y)$ \cite[Sections~2.6 to~2.8]{BM83}.

\begin{lemma}\label{lem:springer}
Let $y$ be a nilpotent matrix with the Jordan blocks of sizes $k_1,\dots,k_l$, and let $h=\sum_ik_i$.
\begin{enumerate}
\item\label{it:springer-rep} The homology $H_*(\mathcal B_y)$ is zero in odd degrees. Without the grading, it is the permutation representation of $S_h$ on $S_h/(S_{k_1}\times\dots\times S_{k_l})$.
\item\label{it:springer-sign} The sign character of $S_h$ occurs in $H^*(\mathcal B_y)$ if and only if $y=0$. In this case, it occurs once, in the top degree $h(h-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:springer-rep}
The odd homology vanishes by a theorem of De Concini, Lusztig and Procesi \cite{DLP88}.
For a composition $\mu$ of $h$ with the subgroup $S_\mu\subset S_h$, the part of the push-forward that is invariant under $S_\mu$ is the push-forward of the constant sheaf from the matrices with a partial flag of type $\mu$.
Indeed, both have this description over the matrices with different eigenvalues and both maps are small.
So $H_*(\mathcal B_y)^{S_\mu}$ is the homology of the variety of the partial flags of type $\mu$ that $y$ preserves.
It is zero in odd degrees, and its dimension is the Euler characteristic.
A torus acts on this variety by scaling the Jordan blocks, and a further one-parameter group acts on $\C^h$ such that $y$ is homogeneous and has one-dimensional weight spaces on each block.
The common fixed points are the flags of sums of $y$-stable subspaces of the blocks, and a block has exactly one such subspace of every dimension.
So the dimension is the number of matrices with nonnegative integral entries whose row sums are the $k_i$ and whose column sums are the parts of $\mu$.
This is the number of double cosets of $S_\mu$ and $\prod_iS_{k_i}$ in $S_h$, which is the dimension of the $S_\mu$-invariants of the permutation representation in the lemma.
A representation of $S_h$ is determined by the dimensions of its invariants under all $S_\mu$, because the permutation representations on the sets $S_h/S_\mu$ span the representation ring.

\ref{it:springer-sign} By \ref{it:springer-rep}, the multiplicity of the sign character is one if all $k_i$ are $1$, and zero otherwise.
For $y=0$, the top cohomology of the flag variety has dimension one.
It has no invariants under a transposition, because these are the cohomology of a partial flag variety of smaller dimension.
So it is the sign character.
\end{proof}

\begin{lemma}\label{lem:exchange}
There is exactly one action of $S_m$ on $\varpi_*\C$ that is compatible with the action on $\mathcal H$ and is the identity on the constant sheaf over the tuples of different points.
Over the tuples $(x,\dots,x)$, the part of $\varpi_*\C$ on which $S_m$ acts by the sign character is the constant sheaf on the closed substack where $\cE'/\cE\simeq\cO_x^{\oplus m}$, shifted by $-m(m-1)$.
Both statements also hold for a family of curves that is pulled back from an algebraic family.
\end{lemma}

\begin{proof}
It suffices to consider an algebraic family.
The map from $\mathcal H$ to the stack of pairs of a tuple $x$ and a torsion sheaf with the support $\sum_ax_a$, which sends $\cE\subset\cE'$ to $\cE'/\cE$, is smooth.
Indeed, $\Bun_n$ is smooth, and for a given bundle $\cE'$ and a given torsion sheaf, the surjections from $\cE'$ to the sheaf are open in the space of homomorphisms, whose dimension is constant.
A chain is a full flag of $\cE'/\cE$, and $x_a$ is the support of its $a$-th graded piece.
So in the local charts for torsion sheaves, $\varpi$ is the pull-back of products of maps of the following form.
Its source is the variety of the matrices of size $h$ with a full flag that they preserve.
Its target is the variety of the matrices with an ordering of their eigenvalues, and the map takes the eigenvalues on the graded pieces.
The source is smooth, and the map is an isomorphism over the matrices with different eigenvalues.
It is small, because its composite with the finite map to the matrices is small.
Hence $\varpi_*\C$ is, up to a shift, the intermediate extension of the constant sheaf on the open set of the tuples of different points \cite[Remark~4.2.4]{dCM09}.
Isomorphisms between such extensions are determined by their restrictions to this open set and exist for each isomorphism there.
This gives the action.

Over the tuple $(x,\dots,x)$, the finite map to the matrices is bijective.
So the action on the stalk of $\varpi_*\C$ at a point is the action on $H^*(\mathcal B_y)$ in \cref{lem:springer}, where $x+y$ is the matrix of the local coordinate on $\cE'/\cE$.
By \cref{lem:springer}~\ref{it:springer-sign}, the sign part is supported on the set $y=0$.
There, it is the top cohomology of the bundle of flag varieties, which is constant.
\end{proof}

A \emph{closed path} of $m$ points is a tuple $x(b)=(x_1(b),\dots,x_m(b))$ of piecewise real analytic paths with $x_a(b)\in E_b$ for $0\le b\le1$ and a permutation $\sigma\in S_m$ with
\[
\varphi(x_a(1))=x_{\sigma(a)}(0)\qquad\text{for all }a .
\]
It is a \emph{closed braid} with $m$ strands if $x_1(b),\dots,x_m(b)$ are different for every $b$, and the braid is connected if $\sigma$ is a single cycle.
We choose lifts $\ell_a(b)\in\mathbb R^2$ of the $x_a(b)$ and define $\gamma_a\in\Z^2$ by
\begin{equation}\label{eq:strand-lifts}
\varphi(\ell_a(1))=\ell_{\sigma(a)}(0)+\gamma_a .
\end{equation}
For a cycle $a_1,\dots,a_k$ of $\sigma$ with $a_{j+1}=\sigma(a_j)$, the strands form a closed curve in $M$.
It belongs to the loop $\gamma t^k$ with
\begin{equation}\label{eq:strand-class}
\gamma=\gamma_{a_k}+\varphi(\gamma_{a_{k-1}})+\dots+\varphi^{k-1}(\gamma_{a_1})\in A_k/\varphi ,
\end{equation}
as in \cref{def:displacement}.

By \ref{in:hecke}, applied to one point after the other, the functors $H_{x(b)}$ form a functor on the nilpotent sheaves of the family.
So they are identified along the path.
At the end, $\varphi$ carries $H_{x(1)}$ to the Hecke functor at the tuple $(x_{\sigma(a)}(0))_a$, and \cref{lem:exchange} identifies it with $H_{x(0)}$.
Altogether, we obtain an isomorphism between $\varphi\circ H_{x(0)}$ and $H_{x(0)}\circ\varphi$.

Since $H_x$ has a right adjoint that preserves colimits, this isomorphism induces an operator on $\Vaut_n$, in all cohomological degrees \cite[Section~3.4]{GKRV}.
We call it the operator \emph{along} the closed path $x(b)$.
For a connected closed braid in the class of $\gamma t^m$, this is the operator $T_{m,\gamma}$ of \cref{subsec:operators}.

\begin{proposition}\label{prop:braids}
Let $x(b)$ be a closed path of $m$ points whose closed curves belong to the loops $\gamma^{(1)}t^{k_1},\dots,\gamma^{(l)}t^{k_l}$.
The operator along $x(b)$ on $\Vaut_n$ depends only on the multiset of the free homotopy classes of these loops, and it is the product $T_{k_1,\gamma^{(1)}}\cdots T_{k_l,\gamma^{(l)}}$.
In particular, for $m\ge1$, the operator $T_{m,\gamma}$ depends only on the free homotopy class of $\gamma t^m$, and the operators $T_{m,\gamma}$ with $m\ge1$ commute with each other.
\end{proposition}

\begin{proof}
First, we consider two closed paths with the same $\sigma$ and lifts with the same $\gamma_a$.
The linear interpolation of the lifts satisfies \eqref{eq:strand-lifts}, so that it is a homotopy through closed paths, in which points can meet.
The square of the homotopy carries the pull-back of the family $E_b$, so that the Hecke functors are identified along it by \ref{in:hecke} and \cref{prop:local-constancy}.
The action in \cref{lem:exchange} is an isomorphism of sheaves over all tuples of points.
So it is compatible with the identification along the edge $b=0$ of the square.
Hence the isomorphisms $\varphi\circ H_{x(0)}\simeq H_{x(0)}\circ\varphi$ for the two paths correspond to each other under an isomorphism of the functors $H_{x(0)}$.
Such isomorphisms induce the same operator.

Next, we change the data.
If the points are renumbered by a permutation, then \cref{lem:exchange} gives an isomorphism of functors that is compatible with the isomorphisms for $\varphi$, and the operator does not change.
If the lifts are changed by elements of $\Z^2$, then the $\gamma_a$ change as in the proof of \cref{prop:twisted-classes}.
By that proof, two collections of the $\gamma_a$ are related by such changes if and only if they have the same classes \eqref{eq:strand-class}.
This proves the first statement.

For the product, let $x(b)$ and $x'(b)$ be closed paths.
Their union, as a tuple, is a closed path, and its Hecke functor is the composite of $H_{x'}$ and $H_x$.
By the uniqueness in \cref{lem:exchange}, the isomorphism for the union is the composite of those for $x$ and $x'$.
So the operator along the union is the product of the two operators, and by the first statement, it does not depend on the order.
Every closed path is, after a renumbering, the union of closed paths with one cycle.
After a homotopy, these are connected closed braids.
\end{proof}

The operators also do not change if the curves move together with the points.
To see this, we consider the universal family over the upper half-plane $\mathfrak H$, with the curves $\mathbb R^2/\Z^2$.
We apply \ref{in:hecke} to the base $\mathfrak H\times(\mathbb R^2/\Z^2)^m$, with the points as parameters.
If only the points move, then the curve, the bundle and its flags do not change, so that the nilpotent cone over this base is the product of the cone over $\mathfrak H$ and the zero section of the torus.
So the values of the Hecke functors are locally constant in the points by \cref{lem:estimates}~\ref{it:est-product}.
With \cref{prop:local-constancy} for the direction of $\mathfrak H$, the functors $H_x$ form a local system of functors over this base, for the categories of the universal family over $\mathfrak H$.
The isomorphisms of \cref{lem:exchange} and the gluing by $\varphi$ are compatible with base change, and hence with this local system.
Since $\mathfrak H$ is contractible, the operator along a closed path depends only on the path of the points in $(\mathbb R^2/\Z^2)^m$, up to homotopy through closed paths.

For $m\ge1$, the operator $T_{-m,\gamma}$ is given by the dual Hecke functors, that is, by the modifications $\cE'\subset\cE$, along the inverse loop of $\gamma t^{-m}$, which belongs to $(-\gamma)t^m$.
Let $\mathsf d$ be the operator on $\bigoplus_n\Vaut_n$ that is induced by the duality $\cE\mapsto\cE^\vee$.
This automorphism of the stacks $\Bun_n$ commutes with $\varphi$, and it preserves the nilpotent cones, because it preserves flags.
It inverts the determinant and maps loops of bundles to loops of bundles.
It also exchanges Hecke functors and dual Hecke functors, and hence the operators along a given closed braid for the two kinds.
So by \cref{prop:braids}, $T_{-m,\gamma}$ does not depend on the choice of the braid.
Hence, by \cref{prop:loops},
\begin{equation}\label{eq:duality}
\begin{aligned}
\mathsf d\prod_i\br{r_i,e_i,c_i}&=\prod_i\br{r_i,-e_i,-c_i},\\
T_{-m,\gamma}&=\mathsf d\,T_{m,-\gamma}\,\mathsf d .
\end{aligned}
\end{equation}

On classes of loops of bundles, the operators are given by families.

\begin{lemma}\label{lem:hecke-family}
Let $\cE(b)$ be a loop of sums of pairwise nonisomorphic stable bundles, and let $x(b)$ be a connected closed braid with $m$ strands in the class of $\gamma t^m$.
Let
\[
Z(b)=\prod_{a=1}^m\mathbb P\bigl(\cE(b)_{x_a(b)}\bigr)
\]
be the product of the spaces of lines in the fibers of $\cE(b)$, with the map to $\Bun_n$ that sends a tuple of lines to the modification $\cE'\supset\cE(b)$ along these lines.
If the $Z(b)$ form a family of bundles, then $T_{m,\gamma}$ sends the class of the loop $\cE(b)$ to the class of this family.
The monodromy maps the factor with the index $a$ to that with the index $\sigma(a)$.
\end{lemma}

\begin{proof}
An inclusion $\cE\subset\cE'$ with a quotient of length one at $x_a$ is determined by the kernel of the map between the fibers at $x_a$, which is a line in $\cE_{x_a}$.
For different points, the modifications are independent.
By adjunction and base change along $q$,
\[
\Hom\bigl(H_{x(b)}\Pi_{\cE(b)},\cF\bigr)=i_{\cE(b)}^!q_*p^!\cF=R\Gamma\bigl(Z(b),i_Z^!\cF\bigr).
\]
Both sides are defined over the path, and the action in \cref{lem:exchange} is the identity over different points.
So the isomorphism of $H_{x(0)}\Pi_{\cE(0)}$ with its image under $\varphi$ is that of the family.
\end{proof}

\subsection{Exterior powers}\label{subsec:exterior}

The operators of the exterior powers along $\gamma t$ are polynomials in the operators along the powers of this loop.
We obtain this identity by letting all strands of a closed path run together.

By definition, $\Lambda^i_\gamma$ is induced by the functors $H^i_{x(b)}$ for a closed braid $x(b)$ with one strand in the class of $\gamma t$, which are given by the inclusions $\cE\subset\cE'$ with $\cE'/\cE\simeq\cO_{x(b)}^{\oplus i}$.
\Cref{fig:collision} shows the closed paths that occur for $i=2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\newcommand{\fiberlines}{\draw[gray,very thick] (0,-0.3)--(0,1.5);\draw[gray,very thick] (3,-0.3)--(3,1.5);}
\begin{scope}
\fiberlines
\draw[thick] (0,0.3)--(3,0.3) (0,0.9)--(3,0.9);
\node at (1.5,-0.7) {$\sigma=1$, operator $T_\gamma T_\gamma$};
\end{scope}
\begin{scope}[xshift=4.5cm]
\fiberlines
\draw[thick,double,double distance=1.6pt] (0,0.6)--(3,0.6);
\node at (1.5,-0.7) {$x_1=x_2$};
\end{scope}
\begin{scope}[xshift=9cm]
\fiberlines
\draw[thick] (0,0.3) to[out=0,in=180] (3,0.9);
\begin{scope}\clip (1.25,0) rectangle (1.75,1.2);\draw[white,line width=4pt] (0,0.9) to[out=0,in=180] (3,0.3);\end{scope}
\draw[thick] (0,0.9) to[out=0,in=180] (3,0.3);
\node at (1.5,-0.7) {$\sigma=(1\,2)$, operator $T_{2,\gamma_2}$};
\end{scope}
\end{tikzpicture}
\caption{Closed paths of two points, drawn for $\gamma=0$ and $\varphi=1$. The vertical lines are the fibers $E_0$ and $E_1$. The left and the right path are homotopic to the path in the middle, where both points run along the same strand. There, the two operators come from the same functor and differ by the action of the transposition. Half of their difference is the operator of the second exterior power.}
\label{fig:collision}
\end{figure}

\begin{proposition}\label{prop:exterior-powers}
Let $\gamma\in\Z^2$, and define $\gamma_j\in\Z^2$ by $(\gamma t)^j=\gamma_jt^j$ for $j\ge1$.
On $\Vaut_n$, in all cohomological degrees,
\[
\sum_{i\ge0}\Lambda^i_\gamma w^i=\exp\sum_{j\ge1}\frac{(-1)^{j-1}}jT_{j,\gamma_j}w^j .
\]
Moreover, $\Lambda^i_\gamma=0$ for $i>n$, and $\Lambda^n_\gamma$ is induced by the twist $\cE\mapsto\cE\otimes\cO(x(b))$.
On a basis element of $\Vautz_n$ with the triples $(r_i,e_i,c_i)$ and $k_i=\gcd(r_i,e_i)$,
\[
\Lambda^n_\gamma\prod_i\br{r_i,e_i,c_i}=\prod_i\br{r_i,\,e_i+r_i,\,c_i+\tfrac{r_i}{k_i}\gamma_{k_i}} .
\]
\end{proposition}

\begin{proof}
Let $x(b)$ be a closed braid with one strand in the class of $\gamma t$, with the lift $\ell(b)$ that satisfies $\varphi(\ell(1))=\ell(0)+\gamma$.
Let $i\ge1$, and let $H_x$ be the composite of $i$ Hecke functors at the point $x(0)$.
For every $\sigma\in S_i$, the tuple $(x(b),\dots,x(b))$ with the permutation $\sigma$ is a closed path.
Let $\theta\colon\varphi\circ H_x\simeq H_x\circ\varphi$ be the isomorphism for $\sigma=1$.
The isomorphism for $\sigma$ is the composite of $\theta$ and the action of $\sigma^{\pm1}$ on $H_x$. We do not need to determine the exponent, because $\sigma$ and $\sigma^{-1}$ have the same sign and the same cycle type.

For a cycle of length $j$, all $\gamma_a$ in \eqref{eq:strand-lifts} are equal to $\gamma$, and \eqref{eq:strand-class} gives the sum $\gamma+\varphi(\gamma)+\dots+\varphi^{j-1}(\gamma)$.
By \eqref{eq:relation}, this is $\gamma_j$.
So by \cref{prop:braids}, the operator for $\sigma$ is the product of the operators $T_{j,\gamma_j}$ over the cycles of $\sigma$, where $j$ is the length of the cycle.

Let $\varepsilon=\frac1{i!}\sum_\sigma\mathrm{sgn}(\sigma)\sigma$ be the projection of $H_x$ to its sign part.
An operator is linear in the isomorphism that induces it, so that the operator $\frac1{i!}\sum_\sigma\mathrm{sgn}(\sigma)\prod_{\text{cycles}}T_{j,\gamma_j}$ is induced by the composite of $\theta$ and $\varepsilon$.
The action of $S_i$ is defined over the path and commutes with $\theta$.
Hence this operator is induced by the restriction of $\theta$ to the sign part of $H_x$.
By \cref{lem:exchange}, the sign part is $H^i_{x(0)}$, up to an even shift.
The identification is given by the top cohomology class of the flag varieties with the complex orientation, which is defined over the path and is preserved by the gluing.
So
\[
\Lambda^i_\gamma=\frac1{i!}\sum_{\sigma\in S_i}\mathrm{sgn}(\sigma)\prod_{\text{cycles of }\sigma}T_{j,\gamma_j} .
\]
A cycle of length $j$ has the sign $(-1)^{j-1}$, and the number of permutations with $d_j$ cycles of length $j$ for all $j$ is $i!/\prod_jj^{d_j}d_j!$.
Since the operators commute, this is the coefficient of $w^i$ in the exponential series.

The quotient $\cE'/\cE\simeq\cO_x^{\oplus i}$ is a quotient of the fiber of $\cE'$ at $x$.
So there are no such $\cE'$ for $i>n$, and $\cE'=\cE\otimes\cO(x)$ for $i=n$.
The twist maps a loop of bundles to a loop of bundles.
For a cycle of $k_i$ stable bundles of rank $r_i/k_i$ and degree $e_i/k_i$, it changes the degree by $r_i/k_i$ and adds $\frac{r_i}{k_i}\ell(b)$ to the lifts of all positions.
By \cref{def:displacement}, the displacement changes by $\frac{r_i}{k_i}\gamma_{k_i}$.
\end{proof}

\subsection{All representations}\label{subsec:representations}

The same argument gives the operators of all representations of $\GL_n$, also along closed braids that go around the base several times.

For a partition $\lambda$ of $h\ge0$, let $\chi_\lambda$ be the irreducible character of $S_h$ and $\mathbb S_\lambda$ the Schur functor, where $\chi_{(h)}$ is trivial and $\mathbb S_{(h)}$ is the symmetric power.
We write $M_\lambda$ for a representation with the character $\chi_\lambda$.
For $h=0$, the group $S_0$ is trivial, $\mathbb S_\lambda$ is the trivial representation, and the composite of no Hecke functors is the identity, so that all statements below are clear.
For $g\in\GL_n(\C)$,
\begin{equation}\label{eq:schur-trace}
\tr\mathbb S_\lambda(g)=\frac1{h!}\sum_{\tau\in S_h}\chi_\lambda(\tau)\prod_j\tr(g^j) ,
\end{equation}
where $j$ runs through the lengths of the cycles of $\tau$.
Indeed, $\tau g^{\otimes h}$ has the trace $\prod_j\tr(g^j)$ on $(\C^n)^{\otimes h}$, and $\mathbb S_\lambda(\C^n)$ is the multiplicity space of $M_\lambda$ in this representation.

\begin{lemma}\label{lem:representations}
Let $x\in E$.
Over the tuple $(x,\dots,x)$ of $h$ points, $\varpi_*\C=\bigoplus_\lambda M_\lambda\otimes\mathsf K_\lambda$, where the sum is over the partitions of $h$.
If $\lambda$ has more than $n$ parts, then $\mathsf K_\lambda=0$.
Otherwise, $\mathsf K_\lambda$ is, up to an even shift, the intermediate extension of the constant sheaf on the locus where $\cE'/\cE$ is isomorphic to $\bigoplus_i\cO/\mathfrak m_x^{\lambda_i}$, and $\mathsf K_\lambda$ is a constant sheaf of rank one in an even degree on this locus.
\end{lemma}

\begin{proof}
As in the proof of \cref{lem:exchange}, the restriction of $\varpi_*\C$ to this tuple is the pull-back, along a smooth map, of the push-forward $\mathsf A$ of the constant sheaf along the Springer resolution of the nilpotent matrices of size $h$.
The actions of $S_h$ agree.
By the theorem of Borho and MacPherson \cite[Section~2.2]{BM83}, the group ring of $S_h$ is the endomorphism ring of $\mathsf A$, and the multiplicity spaces of the different $M_\lambda$ in $\mathsf A$ are, up to a shift, different simple perverse sheaves.
The centralizers in $\GL_h$ are connected, so that each of them is the intermediate extension of the constant sheaf on an orbit.
By \cref{lem:springer}~\ref{it:springer-rep}, the stalk at a matrix with the Jordan type $\mu$ is not zero if and only if $M_\lambda$ occurs in the permutation representation on $S_h/\prod_iS_{\mu_i}$.
The multiplicity is a Kostka number, so that this holds if and only if $\mu\le\lambda$ in the dominance order, which is also the order of the closures of nilpotent orbits.
So the orbit for $\lambda$ is that of the Jordan type $\lambda$, and the stalk there has rank one and is in the degree $\sum_i2(i-1)\lambda_i$, twice the dimension of the variety of flags that a matrix of this orbit preserves.

The quotient $\cE'/\cE$ has at most $n$ summands, and $\mu\le\lambda$ implies that $\mu$ has at least as many parts as $\lambda$.
So $\mathsf K_\lambda=0$ if $\lambda$ has more than $n$ parts.
\end{proof}

Every irreducible representation of $\GL_n$ has the form $V=\mathbb S_\lambda(\C^n)\otimes\det^{-N}$, where $\lambda$ has at most $n$ parts and $N\ge0$, and where $\lambda$ has less than $n$ parts if $N>0$.
Then $\lambda$ and $N$ are unique.
Let $H^V_x$ be the functor with the kernel $\mathsf K_\lambda$, followed by the twist by $\cO(-Nx)$.
For a sum of irreducible representations, $H^V_x$ is the sum of the functors.
Under the geometric Satake equivalence, the intermediate extension for the type $\lambda$ corresponds to the representation with the highest weight $\lambda$ \cite[Theorem~5.3.2 and its proof]{Zhu16}.
So $H^V_x$ is the Hecke functor of $V$, in the normalization of \cref{subsec:operators}, where the shift by $n-1$ for every point is omitted.
Indeed, the orbit of the affine Grassmannian for $\lambda$ has the dimension $(n-1)h-\sum_i2(i-1)\lambda_i$, so that the perverse normalization differs from $\mathsf K_\lambda$ by the shift by $(n-1)h$.
Up to the twist, it is a direct summand of a composite of functors $H_x$.
So it preserves nilpotent sheaves, and its right adjoint preserves colimits.
The sheaf $\mathsf K_\lambda=\Hom_{S_h}(M_\lambda,\varpi_*\C)$ inherits from $\varpi_*\C$ the identification along a path and the isomorphism with its image under $\varphi$.
For $V=\C^n$, $\Lambda^i\C^n$ and the dual of $\C^n$, we obtain $H_x$, $H^i_x$ and the dual Hecke functor, up to even shifts.

Let $\kappa$ be a connected closed braid in the class of $\gamma t^k$ with $k\ge1$ and the strands $y_1(b),\dots,y_k(b)$.
The functors $H^V_y$ at different points $y$ commute, and as for the standard representation, the composite $H^V_{y_1(b)}\cdots H^V_{y_k(b)}$ gives an operator $T^V_\kappa$ on $\Vaut_n$.
For $j\ge1$, we write $T_{\kappa^j}$ for the operator $T_{jk,\gamma'}$ with $(\gamma t^k)^j=\gamma't^{jk}$.

\begin{proposition}\label{prop:representations}
Let $\lambda$ be a partition of $h$ with at most $n$ parts.
On $\Vaut_n$, in all cohomological degrees, the operator of $V=\mathbb S_\lambda(\C^n)$ along $\kappa$ is
\[
T^V_\kappa=\frac1{h!}\sum_{\tau\in S_h}\chi_\lambda(\tau)\prod_jT_{\kappa^j} ,
\]
where $j$ runs through the lengths of the cycles of $\tau$.
The operator of $\det$ is invertible, and $T^{V\otimes\det^{-N}}_\kappa=(T^{\det}_\kappa)^{-N}\,T^V_\kappa$ if $\lambda$ has less than $n$ parts.
\end{proposition}

\begin{proof}
We number the strands such that $\varphi(y_a(1))=y_{a+1}(0)$ for $a\in\Z/k$.
Consider the closed paths of $hk$ points $x_{a,i}=y_a$ with $1\le a\le k$ and $1\le i\le h$.
For $\tau\in S_h$, the points are permuted by $(a,i)\mapsto(a+1,i)$ for $a<k$ and by $(k,i)\mapsto(1,\tau(i))$.
A cycle of $\tau$ of length $j$ gives a cycle of $jk$ points, which runs $j$ times through $\kappa$.
So by \cref{prop:braids}, the operator for $\tau$ is $\prod_jT_{\kappa^j}$.

Let $H$ be the composite of the Hecke functors at the points $x_{a,i}(0)$, and let $\theta\colon\varphi\circ H\simeq H\circ\varphi$ be the isomorphism for $\tau=1$.
The isomorphism for $\tau$ is the composite of $\theta$ and the action of $\tau$ or $\tau^{-1}$ on the $h$ points at one of the $y_a$.
Since $\chi_\lambda(\tau)=\chi_\lambda(\tau^{-1})$, the right-hand side of the formula is induced by the composite of $\theta$ and $\varepsilon=\frac1{h!}\sum_\tau\chi_\lambda(\tau)\tau$, acting at this point.
The element $\varepsilon$ acts by $1/\dim M_\lambda$ on $M_\lambda$ and by zero on the other irreducible representations.

By \cref{lem:representations}, $H$ is the direct sum, over the tuples $(\lambda_1,\dots,\lambda_k)$ of partitions of $h$, of the functors
\[
M_{\lambda_1}\otimes\dots\otimes M_{\lambda_k}\otimes H^{\mathbb S_{\lambda_1}}_{y_1(0)}\cdots H^{\mathbb S_{\lambda_k}}_{y_k(0)} .
\]
This decomposition is defined over the path, because the action of $S_h$ at each strand is.
So $\theta$ permutes the summands by the cyclic shift of the tuples.
The summands that are not mapped to themselves contribute zero to the operator on the trace (\cref{lem:additive-functors}~\ref{it:add-permuted}).
Hence only the tuples with $\lambda_1=\dots=\lambda_k$ contribute, and $\varepsilon$ leaves only the tuple $(\lambda,\dots,\lambda)$.
On this summand, $\theta$ is the tensor product of the cyclic permutation of the factors of $M_\lambda^{\otimes k}$ and the isomorphism that defines $T^V_\kappa$.
Indeed, the decomposition is given by the evaluation maps $M_\lambda\otimes\Hom_{S_h}(M_\lambda,\varpi_*\C)\to\varpi_*\C$ at the strands.
They are defined over the path, and for $\tau=1$, the isomorphism at the end of the path permutes the blocks of $h$ equal points without changing their order, so that it commutes with the evaluation maps.
There are no signs, because the shifts are even.
The cyclic permutation has the trace $\dim M_\lambda$, as $k$ is the length of the cycle.
So the composite with $\varepsilon$ induces the operator $\frac1{\dim M_\lambda}\dim M_\lambda\,T^V_\kappa=T^V_\kappa$.

For the last claim, $H^{\det}_x$ is the twist by $\cO(x)$, up to an even shift.
It is an autoequivalence, and the inverse isomorphisms induce the inverse operator.
Twists at the strands commute with Hecke functors over the path, so that the operators are multiplicative.
\end{proof}

For $k=1$ and $\lambda=(1,\dots,1)$, this is \cref{prop:exterior-powers}.
A closed braid that goes around the base in the negative direction has, for the representation $V$, the operator of the dual representation $V^\vee$ along the inverse curve.
For the standard representation, this is the definition of $T_{m,\gamma}$ with $m<0$.
In particular, $(T^{\det}_\kappa)^{-1}$ is the operator of $\Lambda^n$ of the dual representation, and by \eqref{eq:duality}, it is a polynomial in the operators $T_{m,\gamma'}$ with $m<0$.
For a closed braid with several components, possibly in both directions, the operator is the product of those of its components, because Hecke functors at different points commute.

\subsection{Direct sums and the product rule}\label{subsec:direct-sums}

We prove \cref{thm:product-rule}.
A modification of a direct sum is in most cases not a direct sum of modifications, but the other ones are permuted or come in orbits of $\C^\times$.
So we have to compare the class of a family $\cE$ with that of the family $\cE\oplus\mathcal R$, where $\mathcal R$ is a fixed bundle.
The difficulty is that a summand of $\mathcal R$ can also occur in $\cE$ for some points of the family.
To treat it, we compute the sheaves of \cref{prop:linear-forms} at all bundles.

Let $\Sigma$ be a stratum of type $(n_1,e_1),\dots,(n_l,e_l)$, let $h_i=\gcd(n_i,e_i)$, and let $\cF_V$ be the sheaf on $\Sigma$ of a representation $V$ as in \cref{prop:linear-forms}.
For $\cE\in\Sigma$, let $a$ run through the support points of all slopes, with the length $h_a$ and the Jordan type $y_a$.
We choose an order of the $\sum_ih_i$ positions in which those of every $a$ are consecutive and are divided into groups of the sizes of the Jordan blocks of $y_a$.
Let $S_\cE\subset\prod_iS_{h_i}$ be the subgroup that preserves each of these groups.

\begin{lemma}\label{lem:costalks}
Up to an even shift,
\[
(i_\cE^!\cF_V)^\vee\simeq\Bigl(\bigotimes_aH^*(\mathcal B_{y_a})\otimes V\Bigr)^{\prod_aS_{h_a}} .
\]
It is zero in odd degrees, and without the grading, it is the space $V^{S_\cE}$ of invariants.
\end{lemma}

\begin{proof}
We use the notation of \cref{thm:generator}, and we write $S=\prod_iS_{h_i}$.
The restriction of $V$ to $\prod_i(\Z^2)^{h_i}$ defines a local system $\mathcal M$ on $J$ with the fiber $V^\vee$.
Over $Y^{\mathrm{rs}}$, the sheaf $\Ind(\mathcal M)$ is the push-forward of the pull-back of $\cF_V$ along the covering by the orderings of the stable summands.
So $S$ acts on it by deck transformations, and the invariant part is $\cF_V$.
By \cref{thm:generator}, the sheaves $\cF$ for which $\Hom(\mathcal G,\cF)$ is in degree zero are modules over a group algebra, and they are determined by their restrictions to $Y^{\mathrm{rs}}$.
Hence $S$ acts on $\Ind(\mathcal M)$, and $\cF_V=\Ind(\mathcal M)^S$.

Since $\mathcal B\to Y$ is proper and $\mathcal B$, $Y$ and $J$ are smooth of dimension zero, base change shows that $i_\cE^!\Ind(\mathcal M)$ is the homology of the fiber over $\cE$ with coefficients in $\mathcal M$, up to an even shift.
This fiber is the space of the flags of $\cE$ with stable graded pieces.
It is the disjoint union of copies of $\prod_a\mathcal B_{y_a}$ over the orders of the graded pieces, and $\prod_aS_{h_a}$ is the stabilizer of one order.
In the local chart at $\cE$, the local system $\mathcal M$ is constant, and the action of $\prod_aS_{h_a}$ is the tensor product of the action on $V^\vee$ and that on the homology in \cref{lem:springer}.
On an unstable stratum, sheaves are pulled back from $Y$, and the additional shift is even.
This gives the formula, after passing to the duals.

By \cref{lem:springer}~\ref{it:springer-rep}, $\bigotimes_aH^*(\mathcal B_{y_a})$ is without grading the permutation representation on $\prod_aS_{h_a}/S_\cE$.
Hence the invariants of its tensor product with $V$ are $V^{S_\cE}$.
\end{proof}

Let $Z(b)$ be a family of bundles, and let $\mathcal R(b)=\bigoplus_j\mathcal R_j(b)$ be a loop of sums of pairwise nonisomorphic stable bundles.
Let $Z\oplus\mathcal R$ be the family with the same varieties $Z(b)$ and the bundles $i_Z(z)\oplus\mathcal R(b)$ for $z\in Z(b)$.

\begin{proposition}\label{prop:direct-sum}
Assume that the $Z(b)$ are locally trivial over $[0,1]$ together with the parts and with the subsets of the $z$ for which $\mathcal R_j(b)$ corresponds to a support point of $i_Z(z)$, for all $j$.
Then the class of $Z\oplus\mathcal R$ is the product of the class of $Z$ and the class of the loop $\mathcal R$.
\end{proposition}

\begin{proof}
By \cref{lem:families}~\ref{it:fam-add}, we can replace $Z$ by a locally closed subset on which the type and the numbers of support points with given lengths and Jordan types are constant.
We can also assume that the set of the $j$ such that $\mathcal R_j$ corresponds to a support point of $i_Z(z)$ is constant.
The monodromy permutes these subsets, and by \cref{lem:families}~\ref{it:fam-swap}, those that are not fixed contribute zero to both classes.
The length and the Jordan type of the support point that belongs to $\mathcal R_j$ are locally constant on these subsets, and we can also fix them.
So we assume that $Z$ is one of these subsets and is fixed.

\emph{The groups.}
Let $W$ and $W'$ be the groups $\prod_iW_{h_i}$ for the strata of $i_Z(z)$ and of $i_Z(z)\oplus\mathcal R$.
For every slope, we put the positions of $\mathcal R$ after those of $i_Z(z)$.
This gives an inclusion of $W$ into $W'$, and the loop $\mathcal R$ has an element $g_0\in W'$ that commutes with $W$.
By \cref{prop:twisted-classes}, the product with the class of $\mathcal R$ sends the class of $g\in W$ to that of $gg_0$.

Let $V$ be a representation of the group generated by $W'$ and $t$ as in \cref{prop:linear-forms}.
Let $V_0$ be the same space, on which $W$ acts as before and $t^{-1}$ acts as $t^{-1}g_0$ does on $V$.
This is a representation of the group generated by $W$ and $t$, because $g_0$ commutes with $W$, and it factors through a finite quotient.
For $g\in W$,
\[
\tr(t^{-1}gg_0\mid V)=\tr(t^{-1}g_0g\mid V)=\tr(t^{-1}g\mid V_0) .
\]
So we have to show that the linear form of $V$ has the same value on the class of $Z\oplus\mathcal R$ as the linear form of $V_0$ on the class of $Z$.

\emph{The local systems for $Z$.}
Consider the cohomology sheaves of $i_Z^!\cF_{V_0}$, up to the tensor product with the dualizing complex of $Z$.
They are local systems on $Z$, and together with the isomorphism $\varphi(\cF_{V_0})\simeq\cF_{V_0}$, they are local systems on the total space of the family over the circle.
By \cref{lem:costalks}, the dual of their sum has the fiber $V_0^{S_\cE}$ at $\cE=i_Z(z)$.
We determine the action of a loop.
For every support point $a$ of length $h_a$, we take $h_a$ parallel strands with the same lift.
A loop permutes the support points and preserves their slopes, lengths and Jordan types.
We move the strands in parallel and keep their order at each support point.
The end points of the lifts define an element $\kappa$ of the group generated by $W$ and $t$, where one turn around the circle in the positive direction with $\varphi(\ell(1))=g(\ell(0))$ gives $\kappa=t^{-1}g$.
It normalizes $S_\cE$.
On the right side of the formula in \cref{lem:costalks}, the loop acts on $V_0$ by $\kappa$ and on $\bigotimes_aH^*(\mathcal B_{y_a})$ by the permutation of the factors.
Indeed, the local charts are products along the motion of the support points, and the group of automorphisms of $\cE$ is connected, so that it acts on the cohomology by the identity.
No sign occurs, because this cohomology is in even degrees.
We choose the isomorphisms in \cref{lem:springer}~\ref{it:springer-rep} equal for equal Jordan types.
Then the permutation of the factors fixes the unit coset in $\prod_aS_{h_a}/S_\cE$, so that the loop acts on $V_0^{S_\cE}$ by $\kappa$.

\emph{Comparison.}
The same applies to $Z\oplus\mathcal R$ and $V$.
At a support point of $i_Z(z)$, at most one $\mathcal R_j$ occurs, because the $\mathcal R_j$ are pairwise nonisomorphic.
It adds a Jordan block of size one.
The other $\mathcal R_j$ are new support points of length one.
We put the strand of $\mathcal R_j$ after the strands at the same support point.
Blocks of size one contribute nothing, so that the group $S_{\cE\oplus\mathcal R}$ is $S_\cE\subset W\subset W'$.
If the lift of the position of $\mathcal R_j$ that is used for $g_0$ differs from the common lift of the strands at its support point, then we conjugate by a translation of the position of $\mathcal R_j$.
This translation commutes with $W$, and hence it preserves $V^{S_\cE}$.
So we can assume that the lifts agree.
The element of a loop depends only on the end points of the lifts.
Therefore, the element for $Z\oplus\mathcal R$ is the image of $\kappa$ under the homomorphism that is the identity on $W$ and sends $t^{-1}$ to $t^{-1}g_0$.
It acts on $V^{S_\cE}$ as $\kappa$ acts on $V_0^{S_\cE}$.

Thus the cohomology sheaves for $Z\oplus\mathcal R$ and $V$ and for $Z$ and $V_0$ have isomorphic sums, compatibly with the monodromy, and all of them are in degrees of the same parity.
Hence the alternating traces \eqref{eq:form-family} agree.
\end{proof}

\begin{proof}[Proof of \cref{thm:product-rule}]
We first show that the operators commute.
By \cref{prop:braids,eq:duality}, it remains to consider $T_{m,\gamma}$ and $T_{-m',\gamma'}$ with $m,m'\ge1$.
We choose connected closed braids for $\gamma t^m$ and for the inverse of $\gamma't^{-m'}$ that do not meet, which is possible because their intersection is a condition of real codimension two.
Modifications at different points do not influence each other.
So the two functors commute, compatibly with the isomorphisms for $\varphi$, and the operators commute.

For the product rule, let $m\ge1$.
By \cref{thm:product}, we have to show that
\begin{equation}\label{eq:product-rule}
T_{m,\gamma}(\xi_1\cdots\xi_l)=\sum_iT_{m,\gamma}(\xi_i)\prod_{i'\ne i}\xi_{i'}
\end{equation}
for classes $\xi_1,\dots,\xi_l$ of single triples.
By \cref{prop:loops}, the left product is represented by a loop $\cE(b)=\bigoplus_{j=1}^k\cE_j(b)$ of pairwise nonisomorphic stable bundles, where the gluing permutes the indices $j$ by a permutation $\sigma'$ with $l$ cycles.
For a subset $I\subset\{1,\dots,k\}$, let $\cE_I=\bigoplus_{j\in I}\cE_j$.
Let $x(b)$ be a connected closed braid for $\gamma t^m$, numbered such that $\varphi(x_a(1))=x_{a+1}(0)$ with $a\in\Z/m$.
We choose the loop in general position.
By \cref{lem:hecke-family}, the left side of \eqref{eq:product-rule} is the class of the family $Z=\prod_a\mathbb P(\cE_{x_a})$.

For nonempty subsets $I_1,\dots,I_m$ of $\{1,\dots,k\}$, let $Z_{(I_a)}$ be the set of the tuples of lines such that the line at $x_a$ has nonzero components exactly in the $\cE_j$ with $j\in I_a$.
The class of $Z$ is the sum of the contributions of these subsets.
The monodromy maps $Z_{(I_a)}$ to $Z_{(I_a')}$ with $I_{a+1}'=\sigma'(I_a)$.
By \cref{lem:families}~\ref{it:fam-swap}, only the subsets with $I_{a+1}=\sigma'(I_a)$ for all $a$ contribute.

Assume that one of the sets $I_a$ meets two different cycles of $\sigma'$, and let $I$ be one of these cycles.
Since $\sigma'(I)=I$, every $I_a$ meets $I$ and its complement.
We let $\C^\times$ act on $\cE$ by scalars on $\cE_I$ and by the identity on the other summands.
It acts freely on $Z_{(I_a)}$, and the quotient exists, because the projections of the lines to $\cE_I$ and to the complement define a map to a product of projective spaces whose fibers are torsors under $(\C^\times)^m$.
The family of the modifications $\cE'$ descends to the quotient, because $\C^\times$ acts on it through automorphisms of $\cE$.
The gluing commutes with $\C^\times$.
So the contribution is zero by \cref{lem:families}~\ref{it:fam-free}.

There remain the subsets for which all $I_a$ lie in the same cycle $I$.
For a given cycle $I$, the union of the sets $Z_{(I_a)}$ with $I_a\subset I$ for all $a$ is $\prod_a\mathbb P(\cE_{I,x_a})$, and the sets in this union that we omitted contribute zero.
On it, $\cE'$ is the direct sum of a modification of $\cE_I$ and the bundle $\cE_{I'}$, where $I'$ is the complement of $I$.
By \cref{lem:hecke-family,prop:direct-sum}, the contribution is the product of $T_{m,\gamma}(\xi_i)$, where $\xi_i$ is the class of $\cE_I$, and the class of $\cE_{I'}$.
This proves \eqref{eq:product-rule}.

For $m\le-1$, the claim follows from \eqref{eq:duality}, because $\mathsf d$ is a homomorphism of algebras.
\end{proof}

By \cref{prop:exterior-powers}, the sum $\sum_i\Lambda^i_\gamma w^i$ is the exponential of a derivation.
Hence $\Lambda^i_\gamma(xy)=\sum_{j=0}^i\Lambda^j_\gamma(x)\Lambda^{i-j}_\gamma(y)$ for $x,y\in\bigoplus_n\Vautz_n$.

\subsection{Values for one strand}\label{subsec:values}

By \cref{thm:product-rule}, the operators are determined by their values on single classes.
We compute $T_\gamma$ on the classes of slope $d$ and of slope $d-\frac1n$, where the spaces of modifications are a torus and a quotient of a power of $E$.

For a partition of $n$ into parts $k_1,\dots,k_l$, let $d_r$ be the number of parts that are equal to $r$, and put
\[
a(k_1,\dots,k_l)=\frac{\prod_i(2-\tau_{k_i})}{2-\tau}\cdot\prod_{r\ge1}\frac1{r^{d_r}d_r!} .
\]
This is a polynomial in $\tau$, because $2-\tau_k=\det(1-\varphi^k)$ is divisible by $\det(1-\varphi)=2-\tau$.

\begin{proposition}\label{prop:values}
Let $n\ge1$, $d\in\Z$ and $\gamma\in\Z^2$.
We write elements of $A_n$ also for their images in $A$.
\begin{enumerate}
\item\label{it:value-zero} $T_\gamma\br{n,nd,c}=n\br{n,nd+1,c+\gamma}$ for $c\in A_n/\varphi$.
\item\label{it:value-minus} Let $n\ge2$ and $c\in A$. Then
\[
T_\gamma\br{n,nd-1,c}=\sum_{k_1,\dots,k_l}a(k_1,\dots,k_l)\,\mathrm{Av}\prod_{i=1}^l\br{k_i,k_id,c_i},
\]
where the sum is over the partitions of $n$ with $a(k_1,\dots,k_l)\ne0$, and $\mathrm{Av}$ is the average over the $(c_i)\in\prod_iA_{k_i}$ with $\sum_ic_i=c+\gamma$ in $A$. The set of these $(c_i)$ is finite.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $x(b)$ be a closed braid with one strand for $\gamma t$, in general position with the loops of bundles below.
If $\cE'$ is a modification of $\cE$ at $x(b)$, then $\det\cE'=\det\cE\otimes\cO(x(b))$.
So the displacement of the determinant increases by $\gamma$.

\ref{it:value-zero} The class is represented by a loop $\cE=\cE_1\oplus\dots\oplus\cE_n$ of pairwise nonisomorphic line bundles of degree $d$, which the gluing permutes in one cycle.
We use the decomposition of $\mathbb P(\cE_x)$ in the proof of \cref{thm:product-rule}.
No proper nonempty subset of $\{1,\dots,n\}$ is stable under the cycle.
So only the set $Z$ of the lines contributes that have nonzero components in all $\cE_j$.

For these lines, $\cE'$ is stable.
Otherwise, there is a subbundle $\mathcal S\subset\cE'$ of rank $s<n$ and degree at least $sd+1$.
Then $\mathcal S\cap\cE$ has degree at least $sd$.
Since $\cE$ is semistable, the degree is $sd$, and $\mathcal S\cap\cE$ is a partial sum of the $\cE_j$.
It is different from $\mathcal S$, so that the line in $\cE_x$ lies in the fiber of this partial sum, in contradiction to the choice of the line.

The automorphism group $(\C^\times)^n$ of $\cE$ acts transitively on $Z\simeq(\C^\times)^n/\C^\times$, and all $\cE'$ are isomorphic.
Automorphism groups of bundles are connected.
Hence the restriction of every local system on the stable stratum to $Z$ is trivial.
The gluing acts on $H^1(Z)$ as a permutation matrix of a cycle of length $n$ on the quotient of $\C^n$ by the invariant vectors, or its dual.
So its alternating trace on $H^*(Z)$ is the product of the numbers $1-\zeta$ over the roots of unity $\zeta\ne1$ with $\zeta^n=1$, which is $n$.
In \eqref{eq:form-family}, $i_Z^!\cF_V$ is the constant complex with the value at $\cE'$, up to an even shift that is given by the complex orientations.
The gluing preserves these orientations, because it is holomorphic.
The contribution is $n$ times the class of the loop of a bundle $\cE'$.

\ref{it:value-minus} Let $\cE(b)$ be a loop of stable bundles of rank $n$ and degree $nd-1$ whose determinants have the displacement $c$.

\emph{The modifications.}
A subbundle of $\cE$ of rank $s<n$ has degree at most $sd-1$.
So a subbundle of $\cE'$ of rank $s$ has degree at most $sd$, and $\cE'$ is semistable of degree $nd$.
Let $C$ be the space of the modifications $\cE'$ with a full flag whose graded pieces $\mathcal L_1,\dots,\mathcal L_n$ are line bundles of degree $d$.
We show that $(\mathcal L_j)_j$ defines a homeomorphism from $C$ to the space of the $n$-tuples of line bundles of degree $d$ with the product $\det\cE(x)$.

Let $\mathcal L_n$ be a line bundle of degree $d$.
By stability, $\mathrm{Ext}^1(\cE,\mathcal L_n)=0$, and $\Hom(\cE,\mathcal L_n)$ has the dimension $nd-(nd-1)=1$.
A nonzero map $\cE\to\mathcal L_n$ is surjective, because a quotient of $\cE$ of rank one has degree at least $d$.
Let $\cE_1$ be its kernel, of rank $n-1$ and degree $(n-1)d-1$.
A subbundle of $\cE_1$ of rank $s<n-1$ has degree at most $sd-1$, which is less than $s(d-\frac1{n-1})$.
So $\cE_1$ is stable.
The modifications $\cE'$ of $\cE$ that have $\mathcal L_n$ as a quotient correspond to the modifications of $\cE_1$ at $x$.
By induction on $n$, with $\mathcal L_1=\cE(x)$ for $n=1$, the map is bijective.
It is a homeomorphism, because $C$ is compact.

\emph{The linear forms.}
Let $V$ be a representation as in \cref{prop:linear-forms}, let $\mathcal M$ be the local system in the proof of \cref{lem:costalks}, and let $N=\{(\gamma_j)\in(\Z^2)^n\mid\sum_j\gamma_j=0\}$.
Then $C$ is the fiber product of $\mathbb P(\cE_x)$ and $\mathcal B$ over $Y$, and $\pi_1(C)=N$.
The space $C$ is a topological manifold, and the map $C\to\mathbb P(\cE_x)$ is finite.
The permutations of the $\mathcal L_j$ act on $C$ and preserve its orientation.
Since $\cF_V=\Ind(\mathcal M)^{S_n}$ and $\mathcal B\to Y$ is proper, base change gives, up to an even shift,
\[
R\Gamma\bigl(\mathbb P(\cE_x),i_Z^!\cF_V\bigr)=R\Gamma(C,\mathcal M|_C)^{S_n} .
\]
Here, $S_n$ acts through its action on $C$, because the two actions agree over the dense open set where $\cE'$ is a sum of different line bundles.
The dual space is the invariant part of the homology of $C$ with coefficients in $V$.
The group $N$ acts on $V$ through a finite quotient, and a nontrivial character of $N$ has no homology on the torus $C$.
So the homology is $H_*(C)\otimes V^N$, where $V^N$ is the space of invariants.
By the definition of the displacement, the gluing acts as $t^{-1}g$, where $g\in(\Z^2)^n$ is a translation whose entries have the sum $c+\gamma$ up to $(\varphi-1)\Z^2$.
Hence the value of the linear form is
\[
\frac1{n!}\sum_{\sigma\in S_n}\det\bigl(1-t^{-1}\sigma\mid N\bigr)\,\tr\bigl(t^{-1}g\sigma\mid V^N\bigr),
\]
where $t^{-1}\sigma$ acts on $N=H_1(C)$ by conjugation.

Let $k_1,\dots,k_l$ be the lengths of the cycles of $\sigma$.
On $(\Z^2)^n$, the determinant of $1-t^{-1}\sigma$ is $\prod_i\det(1-\varphi^{-k_i})=\prod_i(2-\tau_{k_i})$.
On the quotient $(\Z^2)^n/N=\Z^2$, it is $2-\tau$.
So on $N$, it is $\prod_i(2-\tau_{k_i})/(2-\tau)$, also for $\tau=2$, by continuity in $\varphi\in\SL_2(\C)$.
There are $n!\prod_r(r^{d_r}d_r!)^{-1}$ permutations of this cycle type.

\emph{Comparison.}
It remains to show for every $\sigma$ with $\det(1-t^{-1}\sigma\mid N)\ne0$ that $\tr(t^{-1}g\sigma\mid V^N)$ is the value of the linear form on the average in \ref{it:value-minus}.
Since $N$ acts through a finite group and is normal, $\tr(t^{-1}g\sigma\mid V^N)$ is the average of $\tr(t^{-1}\gamma'g\sigma\mid V)$ over $\gamma'\in N$.
By \cref{prop:twisted-classes}, $\gamma'g\sigma$ belongs to the multiset of the pairs $(k_i,c_i)$, where the $c_i\in A_{k_i}$ are given by \eqref{eq:displacement} and have the sum $c+\gamma$ in $A$.
As $\gamma'$ varies, $(c_i)$ changes by a homomorphism from $N$ to the kernel of $\prod_iA_{k_i}\to A$.

This homomorphism is surjective.
Let $(c_i')$ be in the kernel, with lifts $\gamma_i'\in\Z^2$.
Then $\sum_i\gamma_i'=(\varphi-1)(\delta)$ for some $\delta\in\Z^2$.
We take the translation with the entry $\gamma_i'$ at the last place of the $i$-th cycle and zero elsewhere.
Then we subtract the element with the entries $\varphi(\delta_j)-\delta_{j+1}$ along the first cycle, where $\sum_j\delta_j=\delta$.
By the proof of \cref{prop:twisted-classes}, this does not change the class in $A_{k_1}$, and the sum of the entries becomes zero.

The same proof shows that the homomorphism is zero on the elements of $N$ with the entries $\varphi(\delta_j)-\delta_{\sigma^{-1}(j)}$ for $(\delta_j)\in N$.
They form a subgroup of finite index, because the determinant is not zero.
So the kernel of $\prod_iA_{k_i}\to A$ is finite, and the average over $N$ is the average over the $(c_i)$.
\end{proof}
\subsection{The class of the Whittaker sheaf}\label{subsec:whittaker-class}

We compute the class $v_n$ of \cref{subsec:traces}, using the results of \cref{sec:basis} and the definition in \ref{in:whittaker}.

\begin{proposition}\label{prop:whittaker-class}
For every $\varphi$ and $n\ge0$,
\[
v_n=\frac1{n!}\sum_{\sigma\in S_n}\mathrm{sgn}(\sigma)\prod_{\text{cycles of }\sigma}\br{k,0,0},\qquad
\sum_{n\ge0}v_n=\exp\sum_{k\ge1}\frac{(-1)^{k-1}}k\br{k,0,0},
\]
where $k$ is the length of the cycle.
The class does not depend on the choice in the isomorphism between the Whittaker functional and its composite with $\varphi$.
\end{proposition}

The Whittaker functional is a stalk of the Fourier--Sato transform, and on the generator of \cref{thm:generator}, the symmetric group acts on this stalk by the sign.
We write $\mathrm{Wh}$ for the functional.
A bundle with a full flag whose graded pieces are $\cO$ is semistable of degree zero.
So $\mathrm{Wh}(\cF)$ depends only on the restriction of $\cF$ to $\Bun^{\mathrm{ss}}_{n,0}$.
Near the trivial bundle, this stack is an open part of $\mathfrak l/\GL_n$ with $\mathfrak l=\mathfrak{gl}_n$ (\cref{subsec:semistable}).
Let $\mathfrak n$ be the Lie algebra of the group $\exp(\mathfrak n)$ of the unipotent upper triangular matrices, and $\mathfrak b$ that of all upper triangular matrices.
Flags with the graded pieces $\cO$ correspond to points of $\mathfrak n/{\exp(\mathfrak n)}$, and the function $f$ of \cref{subsec:traces} becomes a linear form on $\mathfrak n$ that is zero on $[\mathfrak n,\mathfrak n]$ and nonzero on the entries next to the diagonal.
So $f(y')=\tr(yy')$ for a matrix $y$ whose only nonzero entries are those directly below the diagonal.

\begin{lemma}\label{lem:whittaker-stalk}
Let $\cF\in\Shv_{\cN}(\Bun^{\mathrm{ss}}_{n,0})$, and let $F$ be the conic equivariant complex on $[\mathfrak l,\mathfrak l]$ that gives $\cF$ near the trivial bundle.
Up to an even shift, $\mathrm{Wh}(\cF)$ is the stalk of $F^\wedge$ at $y$, naturally in $\cF$.
\end{lemma}

\begin{proof}
Let $\iota\colon\mathfrak n\to[\mathfrak l,\mathfrak l]$ be the inclusion.
By \cref{lem:estimates}~\ref{it:est-fourier}, $\mathrm{Wh}(\cF)$ is $i_y^!$ of the transform of $\iota^!F$, and this transform is the push-forward of $F^\wedge$ along $[\mathfrak l,\mathfrak l]\to[\mathfrak l,\mathfrak l]/\mathfrak b'$, where $\mathfrak b'=\mathfrak b\cap[\mathfrak l,\mathfrak l]$.
All shifts are even, because they are real dimensions of complex vector spaces.
By base change, $\mathrm{Wh}(\cF)$ is the cohomology of the restriction of $F^\wedge$ by $(-)^!$ to the affine space $y+\mathfrak b'$.

The transform $F^\wedge$ is supported on the nilpotent matrices.
We show that the nilpotent matrices in $y+\mathfrak b'$ form one free orbit of $\exp(\mathfrak n)$.
Let $y'$ be one of them, and let $\mathbf e$ be the first basis vector.
For $0\le i<n$, the vectors $y^i\mathbf e$ and $y'^i\mathbf e$ differ by a combination of the first $i$ basis vectors, and $y^i\mathbf e$ is a nonzero multiple of the next one.
So there is exactly one matrix that fixes $\mathbf e$ and conjugates $y$ to $y'$, namely that with $y^i\mathbf e\mapsto y'^i\mathbf e$, and it lies in $\exp(\mathfrak n)$.
An element of $\exp(\mathfrak n)$ fixes $\mathbf e$, which proves the claim.

The orbit of $y$ under $\exp(\mathfrak n)$ is a closed complex submanifold of $y+\mathfrak b'$ and is contractible.
It lies in the orbit of the regular nilpotent matrices, which is open in the nilpotent cone, and $F^\wedge$ is locally constant there.
So the restriction by $(-)^!$ to $y+\mathfrak b'$ is the push-forward of a constant sheaf on the orbit of $\exp(\mathfrak n)$, whose stalk is that of $F^\wedge$ at $y$ up to an even shift.
\end{proof}

Let $\mathcal G$ be the generator of $\Shv_{\cN}(\Bun^{\mathrm{ss}}_{n,0})$ in \cref{thm:generator}, and let $\Lambda_n=\End(\mathcal G)$.
The symmetric group $S_n\subset W_n$ acts on $\mathcal G$.

\begin{lemma}\label{lem:whittaker-object}
Let $j\colon\Bun^{\mathrm{ss}}_{n,0}\to\Bun_n$ be the inclusion, and let $\mathcal G^{\mathrm{sgn}}$ be the direct summand of $\mathcal G$ on which $S_n$ acts by the sign.
Up to an even shift, the Whittaker sheaf is $j_!\mathcal G^{\mathrm{sgn}}$.
\end{lemma}

\begin{proof}
We compute $\mathrm{Wh}(\mathcal G)$ as a module over $\Lambda_n$.
Let $\mathcal U$ be the universal local system on $J$ at the point $(\cO,\dots,\cO)$.
Near this point, $J$ is an open part of $\mathfrak t/T$ for the group $T$ of diagonal matrices, and $\mathcal U$ is pulled back from the classifying stack of $T$.
By \cref{lem:estimates}~\ref{it:est-fourier}, the transform of $\mathcal G=\Ind(\mathcal U)$ is, up to an even shift, the push-forward of the restriction of $\mathcal U$ to this classifying stack along the map from $\mathfrak n$ modulo the upper triangular group to $[\mathfrak l,\mathfrak l]/\GL_n$.
The matrix $y$ preserves exactly one full flag.
By \cref{lem:whittaker-stalk}, $\mathrm{Wh}(\mathcal G)$ is therefore the stalk of $\mathcal U$, a free module of rank one over $\End(\mathcal U)$.
Its highest nonzero cohomology is $\C[(\Z^2)^n]\,\eta$, where $\eta$ corresponds to the unit.

\emph{The group $S_n$ preserves $\C\eta$.}
On a product of discs around the chosen point, $\mathcal U$ is the direct sum of copies $\mathcal U_\gamma$ of the universal local system of the classifying stack of $T$, indexed by $\gamma\in(\Z^2)^n$.
So near the trivial bundle, $\mathcal G$ is the direct sum of the sheaves $\mathcal G_\gamma=\Ind(\mathcal U_\gamma)$, and $\eta$ belongs to $\mathcal G_0$.
The proof of \cref{thm:generator} also applies to this chart.
Hence $\mathcal G_0$ corepresents the stalk at a bundle $\cE$ in the chart that is a sum of different line bundles.
For $\sigma\in S_n$, the component $\mathcal G_0\to\mathcal G_\gamma$ of $\sigma$ is thus determined by the image of the unit in $H^0$ of the stalk of $\mathcal G_\gamma$ at $\cE$.
In $H^0(\mathcal G_\cE)=\C[W_n]$, this image is the component of $\sigma$.
The element $\sigma$ is obtained from $1$ by transport along a braid of points in a disc, and the transport in the chart preserves the summands.
So $\sigma$ belongs to the summand of $\gamma=0$, and it maps $\mathcal G_0$ to itself.

\emph{The character.}
So $S_n$ acts on $\C\eta$ by the trivial character or by the sign.
Let $n\ge2$.
The functional preserves colimits, and $\mathcal G$ is a compact generator, so that
\begin{equation}\label{eq:whittaker-tensor}
\mathrm{Wh}(\cF)=\Hom(\mathcal G,\cF)\otimes_{\Lambda_n}\mathrm{Wh}(\mathcal G) .
\end{equation}
For $\cF=\C$, the space $\Hom(\mathcal G,\C)$ is the trivial representation of $W_n$ up to a shift.
The highest cohomology of the right side is the tensor product of $\C$ and $\C[(\Z^2)^n]\eta$ over $\C[W_n]$, which is $\C\otimes_{\C[S_n]}\C\eta$.
On the other hand, the transform of the constant sheaf is supported at $0$, so that $\mathrm{Wh}(\C)=0$ by \cref{lem:whittaker-stalk}.
So the character is not trivial, and it is the sign.

\emph{Conclusion.}
Let $\varepsilon=\frac1{n!}\sum_\sigma\mathrm{sgn}(\sigma)\sigma$.
Since $\varepsilon\eta=\eta$, there is a map of $\Lambda_n$-modules $\Lambda_n\varepsilon\to\mathrm{Wh}(\mathcal G)$ with $\varepsilon\mapsto\eta$, up to an even shift.
By the proof of \cref{thm:generator}, the cohomology of $\Lambda_n$ is a free module over that of $\End(\mathcal U)$ with the basis $S_n$.
So the cohomology of $\Lambda_n\varepsilon$ is free with the basis $\varepsilon$, and the map is an isomorphism.
By \eqref{eq:whittaker-tensor}, $\mathrm{Wh}(\cF)=\Hom(\mathcal G,\cF)\varepsilon=\Hom(\mathcal G^{\mathrm{sgn}},\cF)$ on $\Bun^{\mathrm{ss}}_{n,0}$.
The claim for $\Bun_n$ follows, because $j_!$ is left adjoint to $j^*$ and preserves nilpotent sheaves by \cref{prop:six-functors}.
\end{proof}

\begin{proof}[Proof of \cref{prop:whittaker-class}]
The constructions above work for the family of the curves $E_b$, because nilpotent sheaves are locally constant along the interval in the chart.
The gluing changes the trivialization of the canonical bundle by a nonzero number, and hence $f$ by an element of $T$.
Two choices in the isomorphism between $\mathrm{Wh}$ and its composite with $\varphi$ differ by the action of an element of $T$ that fixes $f$, that is, of a scalar.
Since the group of scalars is connected, it acts on the cohomology of $\mathrm{Wh}$ as the identity.
So the choice does not matter.

We show that $\varphi$ fixes $\eta$.
The gluing preserves the chosen point of $J$ and the discs around it, and hence the line $\C\eta$.
The element $\eta$ is given by the unit of the stalk of $\mathcal U$ and by the identifications in the two lemmas.
These are the transform for complex vector spaces, base change, and the restriction to complex submanifolds, with the shifts given by the complex orientations.
The gluing is holomorphic in the fibers, so that it preserves these orientations and fixes $\eta$.

By \cref{thm:generator}~\ref{it:gen-monodromy}, $\varphi$ fixes $\varepsilon$.
So the isomorphism between $\mathcal G^{\mathrm{sgn}}$ and its image under $\varphi$ that the functional gives is the restriction of that of $\mathcal G$, because both fix $\eta$.
By \cref{lem:cocenter}, its class is the image of $\varepsilon$.
An element $\sigma\in S_n\subset W_n$ has zero translations, so that by \cref{prop:twisted-classes}, its class is the product of the classes $\br{k,0,0}$ over its cycles.
By \cref{prop:additivity}, $j_!$ induces the inclusion of the summand, and the first formula follows.
The number of permutations with $d_k$ cycles of length $k$ for all $k$ is $n!/\prod_kk^{d_k}d_k!$, which gives the second formula.
\end{proof}

\subsection{All loops: the statement}\label{subsec:all-loops}

We determine $T_{m,\gamma}$ on all single classes, for every $\varphi$.
Most of the spaces of modifications are too complicated for a direct computation.
We count their points over finite fields, where the counts are structure constants of the Hall algebra of an elliptic curve, and we transfer the result by Chebotarev's theorem.
In this comparison, a matrix in $\SL_2(\Z)$ is a limit of Frobenius elements, with the number of elements of the field replaced by $1$.

For a vector $x=(r,e)$, we write $\gcd(x)=\gcd(r,e)$, and for two vectors $x$ and $x'=(r',e')$, we write $\det(x,x')=re'-er'$.
For $N\ge1$, we identify two classes of multisets of triples if their displacements agree modulo $N$, that is, in the sets $(A_k/NA_k)/\varphi$.
We say that an identity holds \emph{modulo} $N$ if it holds after this identification.
For a multiset $p=\{x_1,\dots,x_l\}$ of vectors, a common divisor $\delta$ of their entries, and $a\in A_\delta$, let $\mathrm{Av}^\delta_p[a]$ be the average of $\prod_i\br{x_i,c_i}$ over the $(c_i)\in\prod_iA_{\gcd(x_i)}/N$ with $\sum_ic_i=a$ in $A_\delta/N$.
For a common divisor $\nu$ of $m$, $r$, $e$ and the entries of the $x_i=(r_i,e_i)$, we write $p/\nu$ for the multiset of the vectors $x_i/\nu$, and
\[
\varepsilon_\nu(p)=(-1)^{(\nu-1)\left(\frac m\nu+\frac e\nu(\frac r\nu+1)+\sum_i\frac{e_i}\nu(\frac{r_i}\nu+1)\right)} .
\]

\begin{theorem}\label{thm:all-loops}
Let $m\ne0$, and let $x=(r,e)$ with $r\ge1$.
For every multiset $p$ of vectors of positive rank with the sum $(r,e+m)$, there is a polynomial $\Gamma^{(m)}_p$ in one variable with rational coefficients such that the following holds.
Only finitely many of these polynomials are nonzero.
For all $\varphi\in\SL_2(\Z)$, $\gamma\in\Z^2$, $c\in A_{\gcd(x)}$ and $N\ge1$,
\begin{equation}\label{eq:loop-formula}
T_{m,\gamma}\br{r,e,c}=\sum_{p,\delta}\ \sum_\nu\mu\Bigl(\frac\nu\delta\Bigr)\frac\nu\delta\,\varepsilon_\nu(p)\,\Gamma^{(m/\nu)}_{p/\nu}(\tau_\nu)\sum_{j=0}^{\delta-1}\mathrm{Av}^\delta_p\bigl[c+\varphi^j(\gamma)\bigr]
\end{equation}
modulo $N$.
Here, $\delta$ runs through the common divisors of $m$, $r$, $e$ and the entries of the vectors in $p$, $\nu$ runs through the multiples of $\delta$ with the same property, $\mu$ is the M\"obius function, and $\Gamma^{(m/\nu)}_{p/\nu}$ is the polynomial for the vector $x/\nu$.
The polynomials for $-m$ and $(r,e)$ arise from those for $m$ and $(r,-e)$ by the exchange of $(r_i,e_i)$ and $(r_i,-e_i)$ in $p$.
\end{theorem}
In the average, $c$ and $\varphi^j(\gamma)$ stand for their images in $A_\delta$. The image of $c$ exists because $\delta$ divides $\gcd(x)$, and the sum over $j$ depends only on the class of $\gamma t^m$ because $\delta$ divides $m$.
The signs $\varepsilon_\nu(p)$ also depend on $m$ and $x$, and the averages depend on $N$, which we omit from the notation.

An element of $\bigoplus_n\Vautz_n$ is determined by its images modulo all $N$, because finitely many different orbits of $\varphi$ on the groups $A_k$ stay different modulo a suitable $N$.
So with the product rule (\cref{thm:product-rule}), the theorem determines all operators $T_{m,\gamma}$.
For $N=1$, the sum over $\delta$ of $\mu(\nu/\delta)$ is zero unless $\nu=1$, and the formula becomes
\begin{equation}\label{eq:no-displacements}
T_{m,\gamma}\br{r,e,c}=\sum_p\Gamma^{(m)}_p(\tau)\prod_i\br{x_i,0}\qquad\text{modulo }1 .
\end{equation}
For example, \cref{prop:values} gives $\Gamma^{(1)}_p=n$ for $x=(n,0)$ and $p=\{(n,1)\}$.

The theorem depends on \ref{in:frobenius} and on the inputs of \cref{thm:product-rule}.
By \eqref{eq:duality}, it suffices to prove it for $m\ge1$.
Indeed, if \eqref{eq:loop-formula} holds for $m$, $-\gamma$ and $\br{r,-e,-c}$, then the duality changes the signs of all $e_i$ and of all displacements, and $\varepsilon_\nu(p)$ does not change.
We fix $m\ge1$ and $x=(r,e)$, and put $d=\gcd(x)$.

\subsection{Monodromy and Frobenius}\label{subsec:frobenius}

We express the linear forms of \cref{prop:linear-forms} by traces on \'etale cohomology, treating closed braids and Frobenius elements alike.

\subsubsection*{The base}
Let $N\ge1$, and let $\langle\varphi\rangle_N\subset\SL_2(\Z/N)$ be the group generated by the image of $\varphi$.
We fix a prime number $\ell$.
Let $\zeta_N$ be a primitive $N$-th root of unity, which we embed into $\C$ as the Weil pairing of the standard basis.
We consider elliptic curves $E$ over $\Z[\frac1{N\ell},\zeta_N]$-algebras, with a class modulo $\langle\varphi\rangle_N$ of bases $\iota\colon(\Z/N)^2\simeq E[N]$ with the Weil pairing $\zeta_N$.
Let $\mathcal X$ be the space of such a curve together with a set of $d$ different positions of stable bundles of rank $r/d$ and degree $e/d$ and a set of $m$ different points of $E$.
As in \cref{lem:stable}, a position is a point of $E$.
Over $\C$, the topological fundamental group of the space of the curves with their bases is the preimage of $\langle\varphi\rangle_N$ in $\SL_2(\Z)$, which contains $\varphi$.

After passing to a dense open subset $\mathcal X^\circ$, the following holds.
The space $\mathcal X^\circ$ is an affine scheme, because a generic point of $\mathcal X$ has no automorphisms, and it is regular, connected and flat over $\Z$.
There is a bundle $\cE$ over $\mathcal X^\circ$ that is the sum of stable bundles with the given positions.
Indeed, let $K$ be the residue field of the generic point of $\mathcal X$, which has characteristic zero.
The construction of \cref{lem:stable} works over $K$, because it only uses the origin of the curve.
It gives a universal bundle on the product of the curve and the moduli space of stable bundles of rank $r/d$ and degree $e/d$, which is the curve itself by the position.
The $d$ positions form a divisor over $K$, and $\cE$ is the image of its structure sheaf under the integral functor of the universal bundle.
These data extend to a dense open subset.
Since stability is an open condition, we can choose the subset such that $\cE$ is, on every geometric fiber, the sum of $d$ stable bundles with the given positions.
Over finite fields, stable bundles and torsion sheaves correspond to each other as in \cref{lem:stable} by \cite[Theorem~1.1]{BS12}.
Let $Z\to\mathcal X^\circ$ be the space of the modifications $\cE\subset\cE'$ of length one at each of the $m$ points, and for a stratum $\Sigma$, let $Z_\Sigma\subset Z$ be the part where $\cE'$ has the type of $\Sigma$.
Over $\C$, $\mathcal X$ is a finite covering of the space $\mathcal Q$ of \cref{lem:general-position}, up to the level structure, and we choose $\mathcal X^\circ$ such that the conclusion of this lemma holds over $\mathcal X^\circ$ for the spaces $Z_\Sigma$.

An element $\varpi$ of the \'etale fundamental group $\pi_1(\mathcal X^\circ)$ acts on $E[N]$ through a matrix $\theta_\varpi\in\langle\varphi\rangle_N$, and on the $\ell$-adic Tate module of $E$ with a trace $a(\varpi)$ and a determinant $q(\varpi)$.
We use two kinds of elements.
\begin{itemize}
\item A connected closed braid in the class of $\gamma t^m$ and a loop of bundles for $\br{r,e,c}$ define a loop in $\mathcal X(\C)$. The complement of $\mathcal X^\circ(\C)$ has real codimension at least two, so that we can move the loop to $\mathcal X^\circ(\C)$. Let $\varpi$ be its image in $\pi_1(\mathcal X^\circ)$ \cite[Expos\'e~XII, Corollaire~5.2]{SGA1}. It acts on the coverings by transport along the loop, followed by the gluing. Here, $a(\varpi)=\tau$ and $q(\varpi)=1$.
\item A closed point of $\mathcal X^\circ$ with the residue field $\mathbb F_q$ defines the conjugacy class of its arithmetic Frobenius element, which acts on points by raising the coordinates to the power $q$. Here, $q(\varpi)=q$.
\end{itemize}

\subsubsection*{Labels}
Let $\Sigma$ be a stratum with the numbers $h_i$ as in \cref{prop:linear-forms}, let $h=\sum_ih_i$, and let $S=\prod_iS_{h_i}$.
Let $G_N$ be the finite group generated by $(\Z/N)^{2h}\rtimes S$ and elements $t_\theta$ for $\theta\in\langle\varphi\rangle_N$ with $t_\theta g t_\theta^{-1}=\theta(g)$.
Let $\cE'\in\Sigma$ be a sum of different stable bundles.
We consider the pairs $(\iota,Q)$ of a basis $\iota$ in the given class and a tuple $Q=(Q_1,\dots,Q_h)$ of points of $E$.
We require that the $NQ_j$ are the positions of the stable summands, in some order for every slope.
The group $G_N$ acts freely and transitively on these pairs.
Elements of $(\Z/N)^{2h}\rtimes S$ act on $Q$ by \eqref{eq:wreath-action}, where $(\Z/N)^2$ is identified with $E[N]$ by $\iota$, and $t_\theta$ acts by $\iota\mapsto\iota\circ\theta^{-1}$.

\begin{lemma}\label{lem:labels}
Let $\varpi$ be as above, and suppose that it fixes the isomorphism class of a bundle $\cE'\in\Sigma$ that is a sum of different stable bundles.
Then it maps a pair $(\iota,Q)$ to $t_\theta^{-1}g(\iota,Q)$ with $\theta=\theta_\varpi$ and some $g\in(\Z/N)^{2h}\rtimes S$.
\begin{enumerate}
\item\label{it:lab-loop} For a loop of bundles, $g$ is the image of the element of the loop.
\item\label{it:lab-frob} Let $\varpi$ be the Frobenius element at a point over $\mathbb F_q$, and consider a cycle of $k$ conjugate stable bundles with the position $P\in E(\mathbb F_{q^k})$. The displacement \eqref{eq:displacement} of this cycle of $g$ is $\varpi^k(Q_1)-Q_1$ in $E[N]/(\varpi^k-1)$, where $NQ_1=P$. This defines a surjective homomorphism $E(\mathbb F_{q^k})\to E[N]/(\varpi^k-1)$ with the kernel $NE(\mathbb F_{q^k})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\varpi\circ\iota=\iota\circ\theta$ and $\varpi$ permutes the positions, the image of $(\iota,Q)$ is $(\iota\circ\theta,g(Q))$ for some $g$, which is $t_\theta^{-1}g(\iota,Q)$.

\ref{it:lab-loop} Let $P(b)\in(\mathbb R^2)^h$ for $0\le b\le1$ be a lift of the loop of positions, with $\varphi(P(1))=g(P(0))$.
We take the standard basis $\iota$ and $Q=P(0)/N$.
The transport leads to $P(1)/N$ and the standard basis for $E_1$, and the gluing leads to $g(P(0))/N$ and $\iota\circ\varphi$.

\ref{it:lab-frob} Number the cycle as in \eqref{eq:displacement}.
From $\varpi(Q_{j_a})=Q_{j_{a+1}}+\gamma_{j_a}$, we obtain the first claim by applying $\varpi$ repeatedly.
For the second, let $s\in E[N]$.
The endomorphism $\varpi^k-1$ of $E$ is surjective on points over an algebraic closure, so that there is a point $Q_1$ with $\varpi^k(Q_1)-Q_1=s$, and then $NQ_1$ is rational over $\mathbb F_{q^k}$.
If $\varpi^k(Q_1)-Q_1=(\varpi^k-1)(s)$ with $s\in E[N]$, then $Q_1-s$ is rational and $NQ_1=N(Q_1-s)$.
\end{proof}

\subsubsection*{The sheaves}
Let $V$ be a representation of the finite group $G_N$ over a number field, which we embed both into $\C$ and into a finite extension of $\mathbb Q_\ell$.
With $t=t_\varphi$, it is a representation as in \cref{prop:linear-forms}.
By the proof of that proposition, these representations for all $N$ separate the elements of the summand of $\Sigma$, and for a fixed $N$, they separate them modulo $N$.

We define a sheaf on $\Sigma$, for all curves as above.
At a point of $J$ with the positions $(P_j)$, consider the functions $f$ with values in $V$ on the set of the pairs $(\iota,Q)$ with $NQ_j=P_j$ for all $j$.
We require that $f(g(\iota,Q))=gf(\iota,Q)$ for all $g$ in the group generated by $(\Z/N)^{2h}$ and the $t_\theta$.
They form a local system $\mathcal M_V$ on $J$, which is equivariant for $S$.
With the maps $p$ and $q$ of \cref{thm:generator}, let $K_V=(p_!q^*\mathcal M_V)^S$, pulled back to $\Sigma$.
Here, $S$ acts because $p$ is small and is the covering by the orderings over $Y^{\mathrm{rs}}$, as in the proof of \cref{lem:exchange}.
At a sum $\cE'$ of different stable bundles, the fiber of $K_V$ consists of the functions on all pairs for $\cE'$ that are equivariant for $G_N$.
An element $\varpi$ acts on functions by $f\mapsto f\circ\varpi^{-1}$.
So by \cref{lem:labels}, evaluation at a pair identifies the fiber with $V$ such that $\varpi^{-1}$ acts as $t_\theta^{-1}g$, and
\begin{equation}\label{eq:regular-trace}
\tr\bigl(\varpi^{-1}\mid(K_V)_{\cE'}\bigr)=\tr(t_\theta^{-1}g\mid V) .
\end{equation}

\begin{lemma}\label{lem:two-traces}
For $\varpi\in\pi_1(\mathcal X^\circ)$, let
\[
\vartheta_V(\varpi)=\sum_i(-1)^i\tr\bigl(\varpi^{-1}\mid H^i_c(Z_\Sigma,K_V)\bigr),
\]
with the cohomology of a geometric fiber of $Z_\Sigma\to\mathcal X^\circ$.
After a further restriction of $\mathcal X^\circ$, this is a continuous function on $\pi_1(\mathcal X^\circ)$ with the following values.
\begin{enumerate}
\item\label{it:tt-loop} For the element $\varpi$ of a closed braid and a loop of bundles, it is the value of the linear form of $V$ on the part of $T_{m,\gamma}\br{r,e,c}$ in the summand of $\Sigma$.
\item\label{it:tt-frob} For a Frobenius element over $\mathbb F_q$, it is the sum of $f_V(\cE')=\tr(\varpi^{-1}\mid(K_V)_{\cE'})$ over the modifications $\cE'\supset\cE$ in $Z_\Sigma(\mathbb F_q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The direct images with compact support of $K_V$ along $Z_\Sigma\to\mathcal X^\circ$ are constructible and commute with base change and with the comparison with the classical topology \cite[Expos\'e~XVII, Theorems~5.2.6, 5.3.3 and~5.3.6]{SGA4}.
The source treats torsion coefficients, and the statements for $\ell$-adic sheaves follow by passing to the limit.
So they are lisse over a dense open subset, which gives the continuity.

\ref{it:tt-loop} By \cref{lem:hecke-family} and \cref{lem:families}~\ref{it:fam-add}, the part in question is the class of the family $Z_\Sigma$, and the value of the linear form is \eqref{eq:form-family}.
The dual of $H^i(Z_\Sigma,i_Z^!\cF_V)$ is the cohomology with compact support of the Verdier dual of $\cF_V$.
By the proof of \cref{lem:costalks}, $\cF_V=\Ind(\mathcal M)^S$ for the local system $\mathcal M$ with the fiber $V^\vee$.
Since $p$ is proper and all stacks are smooth of dimension zero, the dual of $\cF_V$ is $K_V$ up to an even shift.
The gluing acts on the cohomology of a family as on a single bundle, in the same direction.
For a loop with the element $g$, the value is $\tr(t^{-1}g\mid V)$, which is the trace of $\varpi^{-1}$ by \eqref{eq:regular-trace}.
So \eqref{eq:form-family} is the alternating trace of $\varpi^{-1}$.
By the comparison theorem, it can be computed in \'etale cohomology.

\ref{it:tt-frob} The element $\varpi^{-1}$ is the geometric Frobenius element, and this is the trace formula of Grothendieck and Lefschetz \cite[(1.4.5.1)]{Del80}.
\end{proof}

\subsection{The Hall algebra of an elliptic curve}\label{subsec:hall}

We describe the sums in \cref{lem:two-traces}~\ref{it:tt-frob} by the Hall algebra.
Let $E$ be an elliptic curve over $\mathbb F_q$ with the origin $x_0$, let $\lambda_1,\lambda_2$ be the eigenvalues of Frobenius with $\lambda_1\lambda_2=q$, and let
\[
a=\lambda_1+\lambda_2,\qquad v=q^{-1/2},\qquad\beta_k=(1-\lambda_1^k)(1-\lambda_2^k).
\]
So $\beta_k$ is the number of points of $E$ over $\mathbb F_{q^k}$, and it is a polynomial in $a$ and $q$.
For $(a,q)=(\tau,1)$, its value is $2-\tau_k$.

\subsubsection*{Products and elements}
The Hall algebra has the isomorphism classes $[\cF]$ of the coherent sheaves on $E$ as a basis.
It has the product $*$, for which the coefficient of $[\cF]$ in $[\cF_1]*[\cF_2]$ is the number of subsheaves of $\cF$ that are isomorphic to $\cF_2$ and have a quotient isomorphic to $\cF_1$, and the product
\begin{equation}\label{eq:two-products}
[\cF_1][\cF_2]=v^{-\det(x_1,x_2)}[\cF_1]*[\cF_2],
\end{equation}
where $x_i$ is the vector of the rank and the degree of $\cF_i$.
The second product is that of \cite[Section~2]{BS12}.
We use the bilinear form with $([\cF],[\cF'])=0$ for $\cF\not\simeq\cF'$ and $([\cF],[\cF])=\lvert\mathrm{Aut}(\cF)\rvert^{-1}$.

Let $z$ be a closed point of $E$ of degree $\deg z$.
The torsion sheaves supported at $z$ span a subalgebra, which is the algebra of symmetric functions, such that $[\cO_z^{\oplus i}]$ corresponds to $q_z^{-i(i-1)/2}$ times the $i$-th elementary symmetric function, where $q_z=q^{\deg z}$ \cite[Proposition~4.1]{BS12}.
Let $\pi_{z,i}$ be the element of the $i$-th power sum.
It is primitive for the coproduct, and $(\pi_{z,i},\pi_{z,i})=i/(q_z^i-1)$.
For $k\ge1$ and $c\in E(\mathbb F_{q^k})$, let $z$ be the closed point below $c$, and put
\[
X_{(0,k),c}=(q^k-1)\,\pi_{z,k/\deg z} .
\]
The group $\SL_2(\Z)$ acts by automorphisms on the Drinfeld double of the Hall algebra \cite[Corollary~3.9]{BS12}.
Indeed, the twists along $\cO$ and $\cO_{x_0}$ satisfy the braid relation, and the square of the equivalence that corresponds to the matrix $-1$ is the shift by $2$ \cite[Proposition~1.2]{BS12}, which acts as the identity on the double.
We define $X_{y,c}$ for every $y\in\Z^2\smallsetminus\{0\}$ with $\gcd(y)=k$ as the image of $X_{(0,k),c}$ under a matrix that maps $(0,k)$ to $y$.
This does not depend on the matrix, because the twist by $\cO(x_0)$ fixes the torsion sheaves.
The matrix $-1$ acts as the shift by $1$, composed with the map $c\mapsto-c$ on the positions.
So for a character $\chi$, the elements for $-y$ and $\chi$ that we define below are the copies, in the other half of the double, of those for $y$ and $\chi^{-1}$.
If $y$ has positive rank and $c$ has the degree $k$ over $\mathbb F_q$, then
\begin{equation}\label{eq:single-bundle}
X_{y,c}=\lvert\mathrm{Aut}(\cE)\rvert\,[\cE]
\end{equation}
for the sum $\cE$ of the $k$ conjugate stable bundles with the vector $y/k$ and the positions conjugate to $c$.
Indeed, the matrix is realized by an equivalence of derived categories, which is generated by the twists along $\cO$ and $\cO_{x_0}$.
Both twists preserve positions, because the first one does not change the determinant, and the second one changes it by a multiple of the origin.
These act as the identity on line bundles of degree zero in the Grothendieck group and preserve the sheaves whose determinant is a multiple of $x_0$.
So they preserve positions.

For a character $\chi$ of $E(\mathbb F_{q^k})$, let $X^\chi_y$ be the average of $\chi(c)X_{y,c}$ over $c$, and let $X_y$ be that for the trivial character.
Then
\begin{equation}\label{eq:character-sum}
X_{y,c}=\sum_\chi\chi(c)^{-1}X^\chi_y .
\end{equation}

\subsubsection*{The relations}
For two vectors $x$ and $y$ that are not collinear, we call the triangle with the corners $0$, $x$ and $x+y$ \emph{empty} if it has no interior lattice point.
The elements $X_y$ for $y\in\Z^2\smallsetminus\{0\}$ satisfy the following relations \cite[Definition~5.2 and Theorem~5.4]{BS12}.
If $x$ and $y$ are collinear, then $X_xX_y=X_yX_x$.
If $\gcd(x)=1$ or $\gcd(y)=1$, and the triangle of $x$ and $y$ is empty, then
\begin{equation}\label{eq:hall-relation}
X_yX_x-X_xX_y=\pm\bigl(q^k-1\bigr)v^{k-1}\,\frac{\theta_{x+y}}{\beta_1},\qquad
\sum_{i\ge0}\theta_{iy_0}w^i=\exp\sum_{i\ge1}\frac{v^i\beta_i}iX_{iy_0}w^i,
\end{equation}
where $k=\gcd(x)\gcd(y)$, the sign is that of $\det(x,y)$, and $y_0$ is any vector with $\gcd(y_0)=1$.
In the source, the generators are $T_y$ with $X_y=\frac{(q^k-1)k}{\beta_k[k]}T_y$ for $k=\gcd(y)$ and $[k]=\frac{v^{-k}-v^k}{v^{-1}-v}$.

For other characters, we use the results of Fratila \cite{Fra11}, with signs.
Let $\chi$ be a character of $E(\mathbb F_{q^\nu})$ with exactly $\nu$ conjugates under Frobenius.
For $y\in\Z^2\smallsetminus\{0\}$ with $\gcd(y)=k$, let $X^{[\chi]}_y$ be the element $X^{\chi'}_{\nu y}$, where $\chi'$ is the composite of $\chi$ and the norm $E(\mathbb F_{q^{\nu k}})\to E(\mathbb F_{q^\nu})$.
It depends only on the orbit of $\chi$.
For even $\nu$, a sign is missing in \cite[Section~8.3]{Fra11}, which changes the formulas of the later steps there by the factor $(-1)^{(\nu-1)k}$ for $X^{[\chi]}_{(0,k)}$.
There, a cusp eigenform is assumed to be invariant under the twist by $\cO(x_0)$, but for the normalization in that source, the eigenvalue of this twist is $(-1)^{\nu-1}$ by \cite[Corollary~6.6]{Fra11}.
The next lemma contains the statements that we need, with a correct normalization.

\begin{lemma}\label{lem:eigenform}
Let $f_d=X^{[\chi]}_{(1,d)}$.
\begin{enumerate}
\item\label{it:eig-vanishing} Let $\sigma$ be a character of $E(\mathbb F_{q^N})$. The action of $X^\sigma_{(0,N)}$ on vector bundles maps $f_d$ to a multiple of $f_{d+N/\nu}$ if $\nu\mid N$ and $\sigma$ is the composite of the norm and a conjugate of $\chi$, and to zero otherwise.
\item\label{it:eig-coproduct} Up to the grading elements, the coproduct of $f_0$ is the sum of $f_0\otimes1$ and of the $\theta'_k\otimes f_{-k}$ for $k\ge0$, where $\sum_k\theta'_kw^k=\exp\sum_{k\ge1}\alpha_kX^{[\chi]}_{(0,k)}w^k$ for some numbers $\alpha_k$.
\item\label{it:eig-commute} For different orbits of characters, the elements $X^{[\chi]}_y$ commute.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow \cite[Section~8]{Fra11}, which is an induction on $\nu$, and we give the steps that depend on the normalization.
We assume that this lemma and \cref{lem:twisted-relations} hold for all orbits of length less than $\nu$.
For the length $\nu$, we prove \ref{it:eig-vanishing}, then \eqref{eq:twisted-action} in the proof of \cref{lem:twisted-relations}, which uses only \ref{it:eig-vanishing}, then \ref{it:eig-coproduct}, the numbers $\alpha_k$ and \ref{it:eig-commute}, and then the remaining relations in \cref{lem:twisted-relations}.
Then for these orbits, the products of the $X^{[\sigma]}_y$ over convex paths span the algebra that they generate \cite[Lemma~5.6]{BS12}.
By the decomposition by slopes and \eqref{eq:character-sum}, every bundle of rank less than $\nu$ is a combination of products of elements $X^{[\sigma]}_y$ of positive rank for these orbits.
So by \ref{it:eig-commute}, the part of a given finite slope of the algebra of bundles that is generated in rank less than $\nu$ consists of polynomials in the elements $X^{[\sigma]}_y$ of this slope for these orbits.
So by \cite[Sections~8.7 and~8.8]{Fra11}, there are no cusp forms of rank $\nu$ in the degrees that are not divisible by $\nu$, and the $X^{[\sigma]}_{(1,d)}$ for the orbits of length $\nu$ span those of degree $\nu d$.
Let $\epsilon=(-1)^{\nu-1}$.
We extend $\chi$ to a character $\hat\chi$ of the Picard group of $E$ over $\mathbb F_{q^\nu}$ with $\hat\chi(\cO(x_0))=\epsilon$.
Let $f$ be the cusp eigenform of rank $\nu$ that belongs to $\hat\chi$ \cite[Theorem~6.5]{Fra11}.
By \cite[Corollary~6.6]{Fra11} for the quotient $\cO_{x_0}^{\oplus\nu}$, the twist by $\cO(x_0)$ has the eigenvalue $\epsilon\,\hat\chi(\cO(-x_0))=1$ on $f$.
So $f$ is determined by its part of degree zero.

\emph{The eigenform.}
Let $x$ be a closed point whose degree divides $\nu$, and let $l=\nu/\deg x$.
In \cite[Section~8.3]{Fra11}, the eigenvalue of $\cO_x^{\oplus l}$ on $f$ is compared with its action on the elements $X^{[\sigma]}_{(1,d)}$ for all $\sigma$ with $\nu$ conjugates.
In the normalization of the source, this eigenvalue is the product of $A=(-1)^{l+1}q^{\nu(\nu-l)/2}$ and the sum of the values $\hat\chi(\cO(-z))=\epsilon\,\chi(z)^{-1}$ over the points $z\in E(\mathbb F_{q^\nu})$ above $x$ \cite[Corollary~6.6]{Fra11}.
On the other side, there are the corresponding sums for the $\sigma$ with the factor
\[
B=\frac{\prod_{i=1}^{l-1}(1-q^{i\deg x})}{\lvert\GL_l(\mathbb F_{q^{\deg x}})\rvert}=\frac{(-1)^{l-1}q^{-\nu(l-1)/2}}{q^\nu-1},
\]
up to factors that depend only on $\nu$.
The quotient $B/A=q^{-\nu(\nu-1)/2}/(q^\nu-1)$ and the sign $\epsilon$ do not depend on $x$.
So the argument of the source, which uses the linear independence of the functions $x\mapsto\sum_z\sigma(z)$, shows that the part of $f$ of degree $\nu d$ is a multiple of $f_d$, with a factor that does not depend on $d$.

\ref{it:eig-vanishing}
The eigenvalue of $X^\sigma_{(0,N)}$ on $f$ is zero if $\nu\nmid N$ \cite[Section~6.2]{Fra11}.
Let $N=\nu k$.
Then the eigenvalue is a multiple of the sum over the conjugates $\sigma'$ of $\sigma$ and over $z\in E(\mathbb F_{q^N})$ of the products of $\sigma'(z)$ and the value of $\hat\chi$ at the norm of $\cO(-z)$.
This value is $\epsilon^k\chi(\mathrm N z)^{-1}$, where $\mathrm N$ is the norm to $E(\mathbb F_{q^\nu})$.
So the eigenvalue is zero unless the characters agree.

\ref{it:eig-coproduct}
Since $f$ is a cusp form, the coproduct of $f_0$ is the sum of $f_0\otimes1$ and of terms $\theta^\sigma_k\otimes X^{[\sigma]}_{(1,-k)}$.
The form is compatible with the product and the coproduct.
So for an element $s$ of the algebra of torsion sheaves of length $\nu k$, the value of the form on $\theta^\sigma_k$ and $s$ is, up to a nonzero factor, that on $f_0$ and the image of $X^{[\sigma^{-1}]}_{(1,-k)}$ under $s$, because the form pairs $X^{[\sigma]}_{(1,-k)}$ only with $X^{[\sigma^{-1}]}_{(1,-k)}$.
This image is a multiple of $X^{[\sigma^{-1}]}_{(1,0)}$, on which the form with $f_0$ is zero if $\sigma$ and $\chi$ are not conjugate.
Hence only the orbit of $\chi$ occurs.
By coassociativity, the coproduct of the series $\sum_k\theta'_kw^k$ is its tensor square, so that the coefficients of its logarithm are primitive.
They are combinations of the $X^\sigma_{(0,N)}$.
The form is zero on a primitive element and a product of two elements of positive length, so that the value of the form on $\theta'_k$ and a primitive element is that on the coefficient of the logarithm.
Hence by \ref{it:eig-vanishing}, only the $X^{[\chi]}_{(0,k)}$ occur.

\ref{it:eig-commute}
By \cite[Lemma~8.2]{Fra11}, whose proof uses only \ref{it:eig-vanishing} with a nonzero multiple for the orbit of $\chi$, \ref{it:eig-coproduct} and $\alpha_k\ne0$, the $X^{[\chi]}_{(\pm1,0)}$ and the $X^{[\chi]}_{(0,k)}$ with $k\ne0$ generate the algebra of the $X^{[\chi]}_y$.
We compute the multiple in \eqref{eq:twisted-action} and $\alpha_k$ after it, without using \ref{it:eig-commute}, and both are not zero.
For two orbits, generators of the same kind commute, because semistable sheaves of one slope have a commutative Hall algebra, and for generators in different halves of the double by the relations of the double and \ref{it:eig-coproduct}.
Generators of different kinds commute by \ref{it:eig-vanishing} and duality.
\end{proof}

\begin{lemma}\label{lem:twisted-relations}
The elements $(-1)^{(\nu-1)(re+r+e)}X^{[\chi]}_{(r,e)}$ satisfy the relations of the $X_{(r,e)}$, with $\lambda_1^\nu$, $\lambda_2^\nu$, $q^\nu$ and $v^\nu$ in place of $\lambda_1$, $\lambda_2$, $q$ and $v$.
\end{lemma}

\begin{proof}
Let $\epsilon=(-1)^{\nu-1}$ and $\mathfrak q(r,e)=re+r+e$ modulo $2$.
Then $\mathfrak q(y)=0$ if and only if $y\in2\Z^2$, and $\mathfrak q(x+y)=\mathfrak q(x)+\mathfrak q(y)+\det(x,y)$ modulo $2$.

\emph{The action of torsion sheaves.}
Let $f_d=X^{[\chi]}_{(1,d)}$, which is a combination of bundles of rank $\nu$ and degree $\nu d$.
For an element $s$ of the algebra of torsion sheaves, let $s\cdot f_d$ be the part of the product $sf_d$ on vector bundles.
This is an action, and $s\cdot f_d=sf_d-f_ds$ if $s$ is primitive \cite[Lemma~2.10]{Fra11}.
At the point $x_0$, the element of the $i$-th elementary symmetric function acts as zero for $i>\nu$.
For $i=\nu$, the only modification of a bundle $\cE$ with the quotient $\cO_{x_0}^{\oplus\nu}$ is $\cE(x_0)$.
So by \eqref{eq:two-products}, this element maps $f_d$ to $q^{\nu(\nu-1)/2}v^{\nu^2}f_{d+1}=v^\nu f_{d+1}$.

By \eqref{eq:character-sum}, $(q^i-1)\pi_{x_0,i}$ is the sum of the elements $X^{\chi'}_{(0,i)}$ over the characters $\chi'$ of $E(\mathbb F_{q^i})$.
By \cref{lem:eigenform}~\ref{it:eig-vanishing}, such an element acts on $f_d$ as zero unless $\nu$ divides $i$ and $\chi'$ is the composite of a conjugate of $\chi$ and the norm.
So $\pi_{x_0,i}$ acts as zero if $\nu\nmid i$, and $(q^{\nu k}-1)\pi_{x_0,\nu k}$ acts as $\nu X^{[\chi]}_{(0,k)}$.
By Newton's identities, the elementary symmetric functions of index between $0$ and $\nu$ act as zero, and for that of index $\nu$, which we denote by $\mathbf e_\nu$,
\[
\sum_{i\ge1}\frac{(-1)^{i-1}}i\pi_{x_0,i}w^i=\log\bigl(1+\mathbf e_\nu w^\nu\bigr)
\]
as operators on the span of the $f_d$.
Hence $\pi_{x_0,\nu k}=\epsilon^k\nu\mathbf e_\nu^k$, and
\begin{equation}\label{eq:twisted-action}
X^{[\chi]}_{(0,k)}f_d-f_dX^{[\chi]}_{(0,k)}=\epsilon^k(q^{\nu k}-1)v^{\nu k}f_{d+k} .
\end{equation}

\emph{The relation for $x=(1,d)$ and $y=(0,k)$.}
Since $\theta_{(1,d+k)}=v^\nu\beta_\nu X_{(1,d+k)}$ in the relations with $\nu$, \eqref{eq:twisted-action} is the required relation up to the sign $\epsilon^k=\epsilon^{\det(x,y)}$.
The signs in the lemma change it by $\epsilon^{\mathfrak q(x)+\mathfrak q(y)+\mathfrak q(x+y)}=\epsilon^{\det(x,y)}$.

\emph{The relation for $x=(1,d)$ and $y=(-1,d')$ with $k=d+d'\ne0$.}
By the duality $(r,e)\mapsto(r,-e)$, we can assume that $k>0$.
We use the coproduct of $f_0$ in \cref{lem:eigenform}~\ref{it:eig-coproduct} and compute the numbers $\alpha_k$.
For the character $\chi'$ of $X^{[\chi]}_y$ and $k=\gcd(y)$, the definitions give
\[
\bigl(X^{[\chi^{-1}]}_y,X^{[\chi]}_y\bigr)=\frac{k(q^{\nu k}-1)}{\beta_{\nu k}},
\]
because the average over $E(\mathbb F_{q^{\nu k}})$ of the absolute square of the mean of the $\nu$ conjugates of $\chi'$ is $1/\nu$.
We pair the coproduct of $f_0$ with $X^{[\chi^{-1}]}_{(0,k)}\otimes X^{[\chi^{-1}]}_{(1,-k)}$, and we divide by the value of the form on the elements of rank $\nu$, which does not depend on $d$.
By the Hopf property \cite[Sections~2.1 and~3.1]{BS12} and \eqref{eq:twisted-action} for $\chi^{-1}$,
\[
\alpha_k\,\frac{k(q^{\nu k}-1)}{\beta_{\nu k}}=\epsilon^k(q^{\nu k}-1)v^{\nu k},\qquad\text{so that}\quad\alpha_k=\epsilon^k\,\frac{v^{\nu k}\beta_{\nu k}}k .
\]
Hence $\theta'_k$ is the element $\theta_{(0,k)}$ of the relations with $\nu$, formed with $\epsilon^kX^{[\chi]}_{(0,k)}$.
The element $X^{[\chi]}_{(-1,d')}$ is the copy of $X^{[\chi^{-1}]}_{(1,-d')}$ in the other half of the double.
So its commutator with $f_d$ is $\theta'_k$ times the value $(q^\nu-1)/\beta_\nu$ of the form on the elements of rank $\nu$.
This is the required relation, because $\mathfrak q(0,k)=k$ and $\mathfrak q(\pm1,\cdot)=1$.

\emph{All relations.}
Elements for collinear vectors commute, because they come from torsion sheaves.
By the proof of \cite[Theorem~5.4]{BS12}, all other relations follow from the two that we proved by the action of $\SL_2(\Z)$ and the duality.
The former maps $X^{[\chi]}_y$ to $X^{[\chi]}_{gy}$ for $g\in\SL_2(\Z)$ by definition, and the latter replaces $\chi$ by its inverse.
Both preserve $\mathfrak q$.
\end{proof}

\subsubsection*{The coefficients}
A \emph{convex path} is a sequence $p=(x_1,\dots,x_l)$ of vectors $x_i=(r_i,e_i)$ with $r_i\ge1$ in the order of weakly increasing slopes, where vectors of equal slope can be permuted.
So convex paths are the same as multisets of such vectors.
We put $X_p=X_{x_1}\cdots X_{x_l}$ and $\det(p)=\sum_{i<j}\det(x_i,x_j)\ge0$.

Let $\cA$ be the algebra over the field $\mathbb Q(a,v)$ with the generators $X_y$, $y\in\Z^2\smallsetminus\{0\}$, and the relations above, where $a$ and $v$ are variables and $q=v^{-2}$.
By \cite[Lemma~5.3]{BS12}, $\SL_2(\Z)$ acts on $\cA$ by $X_y\mapsto X_{gy}$.
The proof of \cite[Lemma~5.6]{BS12} also applies to variables \cite[Proposition~6.2]{BS12}.
It shows that every product of elements $X_y$ of positive rank is a linear combination of the $X_p$ for convex paths $p$.
Moreover, the commutator of $X_x$ and $X_y$ is a combination of paths in the triangle of $x$ and $y$.
The coefficients have denominators that are products of integers, of powers of $v$ and $q-1$, and of the $\beta_k$.
These are nonzero for every elliptic curve over a finite field, so that the same formulas hold in its Hall algebra.
There, the $X_p$ are linearly independent \cite[proof of Theorem~5.4]{BS12}.
The pairs $(a,q)$ of elliptic curves are Zariski dense \cite[Theorem~4.1]{Wat69}, and hence the $X_p$ are linearly independent in $\cA$.

\begin{lemma}\label{lem:coefficients}
Let $m\ge1$ and $x=(r,e)$ with $r\ge1$.
There are unique elements $\Gamma^{(m)}_p(a,q)\in\mathbb Q(a,q)$, which are zero for almost all convex paths $p$ with the sum $(r,e+m)$, such that in $\cA$,
\begin{equation}\label{eq:coefficients}
\frac{X_{(0,m)}X_x-X_xX_{(0,m)}}{q^m-1}=\sum_pv^{mr-\det(p)}\,\Gamma^{(m)}_p(a,q)\,X_p .
\end{equation}
\end{lemma}

\begin{proof}
In the Hall algebra of an elliptic curve, the left side is a combination of vector bundles, because $X_{(0,m)}$ is primitive \cite[Lemma~2.10]{Fra11}.
So only vectors of positive rank occur in $p$.
It remains to show that no odd powers of $v$ occur in $\Gamma_p^{(m)}$.
Let $*$ be the product on $\cA$ that is defined by \eqref{eq:two-products}.
For $\gcd(x)=1$ or $\gcd(y)=1$, $D=\det(x,y)>0$ and an empty triangle, \eqref{eq:hall-relation} becomes
\[
X_y*X_x-q^DX_x*X_y=\bigl(q^{\gcd(x)\gcd(y)}-1\bigr)\frac{\theta^*_{x+y}}{\beta_1},\qquad\sum_i\theta^*_{iy_0}w^i=\exp\sum_i\frac{\beta_i}iX_{iy_0}w^i .
\]
Indeed, $\theta_{x+y}=v^{\gcd(x+y)}\theta^*_{x+y}$, and by Pick's formula, $D=\gcd(x)+\gcd(y)+\gcd(x+y)-2$, so that all powers of $v$ cancel.
Since these relations have coefficients in $\mathbb Q(a,q)$, the substitution $v\mapsto-v$ extends to an automorphism for the product $*$ that fixes all $X_y$.
It fixes the products $X_p^*=v^{\det(p)}X_p$ of the $X_{x_i}$ with respect to $*$.
In terms of $*$, \eqref{eq:coefficients} reads
\[
\frac{X_{(0,m)}*X_x-q^{mr}X_x*X_{(0,m)}}{q^m-1}=\sum_pq^{\det(p)}\,\Gamma^{(m)}_p(a,q)\,X_p^* .
\]
The left side is fixed by the automorphism, and the $X_p^*$ are linearly independent.
So the coefficients are fixed.
\end{proof}

\subsubsection*{Modifications and multisets}
Let $\cE$ be the sum of $d$ different conjugate stable bundles as in \eqref{eq:single-bundle}, with the vector $x$ and the position $c$.
Let $z$ be a closed point of degree $m$ that is the orbit of $c'\in E(\mathbb F_{q^m})$.
An extension of $\cO_z$ by $\cE$ that is not split is a vector bundle.
The product $[\cO_z]*[\cE]$ contains $[\cE\oplus\cO_z]$ with the coefficient $q^{mr}$, the number of maps $\cE\to\cO_z$, and $[\cE]*[\cO_z]=[\cE\oplus\cO_z]$.
For a bundle $\cE'$, the number of the modifications $\cE''\supset\cE$ with $\cE''\simeq\cE'$ and $\cE''/\cE\simeq\cO_z$ is $\lvert\mathrm{Aut}(\cE)\rvert/\lvert\mathrm{Aut}(\cE')\rvert$ times the coefficient of $[\cE']$ in $[\cO_z]*[\cE]$.
Since $X_{(0,m),c'}=(q^m-1)[\cO_z]$, the sum of a function $f$ over the modifications is therefore
\begin{equation}\label{eq:operator-commutator}
\sum_{\cE'}f(\cE')=\Bigl(v^{-mr}\,\frac{X_{(0,m),c'}X_{x,c}-X_{x,c}X_{(0,m),c'}}{q^m-1},\,f\Bigr).
\end{equation}

The following lemma evaluates the right side for the functions $f_V$ of \cref{lem:two-traces}, which we extend by zero to the other strata.
For $c_i\in E(\mathbb F_{q^{k_i}})$, we write $c_i$ also for its image in $E[N]/(\varpi^{k_i}-1)$ under the homomorphism in \cref{lem:labels}.

\begin{lemma}\label{lem:pairing}
Let $p=(x_1,\dots,x_l)$ be a convex path whose vectors form the type of $\Sigma$ after adding those of equal slope.
Let $k_i=\gcd(x_i)$ and $c_i\in E(\mathbb F_{q^{k_i}})$.
Let $\varpi$ be the Frobenius element, $\theta=\theta_\varpi$, and let $g\in(\Z/N)^{2h}\rtimes S$ be an element whose cycles for every slope have the lengths $k_i$ and the displacements $c_i$.
Then
\[
\bigl(v^{-\det(p)}X_{x_1,c_1}\cdots X_{x_l,c_l},\,f_V\bigr)=\tr(t_\theta^{-1}g\mid V) .
\]
\end{lemma}

\begin{proof}
For a bundle $\cE'$ that is a sum of different stable bundles, this is \eqref{eq:regular-trace}.
The formula also holds if the $c_i$ have smaller degree or coincide.

\emph{Several slopes.}
Let $\cF_1,\cF_2$ be semistable bundles of the vectors $x$ and $y$ with $\det(x,y)>0$.
Then $\mathrm{Ext}^1(\cF_1,\cF_2)=0=\Hom(\cF_2,\cF_1)$, and $\Hom(\cF_1,\cF_2)$ has the dimension $\det(x,y)$.
So $[\cF_1]*[\cF_2]=[\cF_1\oplus\cF_2]$ and $\lvert\mathrm{Aut}(\cF_1\oplus\cF_2)\rvert=\lvert\mathrm{Aut}(\cF_1)\rvert\,\lvert\mathrm{Aut}(\cF_2)\rvert\,q^{\det(x,y)}$.
Since $v^{-\det(p)}$ times the product is $q^{\det(p)}$ times the product for $*$, the left side is the value of the form on the product of the semistable pieces, one slope after the other.
The function $f_V$ is pulled back from the product of the semistable stacks.
Hence it suffices to treat one slope.
By the action of $\SL_2(\Z)$, we can replace the semistable bundles by torsion sheaves, with the equivalence described before \cref{lem:labels}.

\emph{One slope.}
By the formula for the stalks in \cref{lem:costalks}, $f_V$ depends linearly on the restriction of the character of $V$ to $t_\theta^{-1}((\Z/N)^{2h}\rtimes S_h)$, and we can replace this restriction by any function that is invariant under conjugation.
Induction from $S_{h_1}\times S_{h_2}$ to $S_{h_1+h_2}$ corresponds to the product of the functions $f_V$ in the Hall algebra, since $\Ind$ is transitive.
So it suffices to consider the functions that are induced from products of the following ones.
For $k\ge1$ and a character $\chi$ of $E[N]/(\varpi^k-1)$, let $\psi_{k,\chi}$ have the value $\sum_{j<k}\chi(\varpi^j(c))$ on a cycle of length $k$ with the displacement $c$, and the value zero on all other elements for $h=k$.

Let $g_{k,\chi}$ be the function on torsion sheaves that belongs to $\psi_{k,\chi}$.
We claim that
\begin{equation}\label{eq:cycle-function}
g_{k,\chi}=\sum_{z:\,\deg z\mid k}\deg z\;\chi(z)\,\pi_{z,k/\deg z},
\end{equation}
where $\chi(z)$ is the mean of $\chi$ over the points $c\in E(\mathbb F_{q^k})$ that lie over $z$.
For $\chi=1$, we use the trivial representations of the groups $S_h$.
They correspond to the constant functions, which are the products over $z$ of the complete symmetric functions, and the sum over $h$ of these representations is the exponential of $\sum_k\frac1k\psi_{k,1}$.
Since the sum of the complete symmetric functions is the exponential of $\sum_i\frac1i\pi_{z,i}$, comparing the logarithms gives \eqref{eq:cycle-function}.
In general, a flag of a torsion sheaf that contributes to the trace for a cycle of length $k$ has graded pieces at points $P_1,\dots,P_k$ with $P_{j+1}=\varpi(P_j)$.
So the sheaf is supported at one closed point $z$, there are $\deg z$ choices for $P_1$, and for each of them the character contributes the factor $\chi(P_1)$ and nothing else changes.
This proves the claim.

Let $z$ be the closed point below $c\in E(\mathbb F_{q^k})$.
By the values of the form on the power sums,
\[
\bigl(X_{(0,k),c},g_{k,\chi}\bigr)=(q^k-1)\deg z\;\chi(z)\,\frac{k/\deg z}{q^k-1}=k\,\chi(z)=\psi_{k,\chi}(c),
\]
and $(X_{(0,k),c},g_{k',\chi})=0$ for $k\ne k'$.
Since the power sums are primitive, the value of the form on two products of such elements is the sum over the bijections between the factors of the products of the values.
This is also the value of the function that is induced from a product of functions $\psi_{k,\chi}$ on an element with the given cycles.
\end{proof}

\subsection{Proof of the theorem on all loops}\label{subsec:all-loops-proof}

We first compute the function $\vartheta_V$ of \cref{lem:two-traces} at Frobenius elements.
Then we show that the coefficients are polynomials, and we pass to the element of a closed braid.

Let $\pi_1(\mathcal X^\circ)^{\mathrm{cyc}}$ be the set of the $\varpi\in\pi_1(\mathcal X^\circ)$ that permute the $d$ stable bundles in one cycle and the $m$ points in one cycle.
It is open and closed.
An element $\varpi$ of this set has a displacement $c\in E[N]/(\varpi^d-1)$ of the bundles and a displacement $\gamma\in E[N]/(\varpi^m-1)$ of the points, defined as in \cref{lem:labels}, up to the action of $\varpi$.

\begin{lemma}\label{lem:frobenius-count}
Let $\varpi\in\pi_1(\mathcal X^\circ)^{\mathrm{cyc}}$ be a Frobenius element over $\mathbb F_q$ with the eigenvalues $\lambda_1,\lambda_2$ on the Tate module of $E$, and let $a_\nu=\lambda_1^\nu+\lambda_2^\nu$.
Then
\[
\vartheta_V(\varpi)=\sum_{p,\delta}\sum_\nu\mu\Bigl(\frac\nu\delta\Bigr)\frac\nu\delta\,\varepsilon_\nu(p)\,q^{\frac{(\nu-1)(mr-\det(p))}{2\nu}}\,\Gamma^{(m/\nu)}_{p/\nu}(a_\nu,q^\nu)\sum_{j=0}^{\delta-1}\mathrm{Av}^\delta_p\bigl[c+\varpi^j(\gamma)\bigr]_V ,
\]
where $p$, $\delta$ and $\nu$ run as in \eqref{eq:loop-formula} with the additional condition that $p$ belongs to $\Sigma$.
Here, $\mathrm{Av}^\delta_p[\cdot]_V$ is the average of $\tr(t_\theta^{-1}g\mid V)$, where $g$ has the cycle lengths $\gcd(x_i)$ and the displacements $c_i$, over the $(c_i)\in\prod_iE[N]/(\varpi^{\gcd(x_i)}-1)$ with the given sum in $E[N]/(\varpi^\delta-1)$.
The exponent of $q$ is an integer.
\end{lemma}

\begin{proof}
Let $c\in E(\mathbb F_{q^d})$ be the position of the bundles and $\gamma\in E(\mathbb F_{q^m})$ one of the points.
By \cref{lem:two-traces}~\ref{it:tt-frob} and \eqref{eq:operator-commutator}, we have to compute the commutator of $X_{(0,m),\gamma}$ and $X_{x,c}$, and we write both as sums over characters by \eqref{eq:character-sum}.

Every character of $E(\mathbb F_{q^d})$ is the composite of the norm and a character of $E(\mathbb F_{q^\nu})$ with exactly $\nu$ conjugates, for a unique $\nu\mid d$.
So $X_{x,c}$ is the sum of the terms $\chi(c)^{-1}X^{[\chi]}_{x/\nu}$ over $\nu$ and these characters $\chi$, where $\chi(c)$ is the value at the norm of $c$.
Elements for different orbits commute by \cref{lem:eigenform}~\ref{it:eig-commute}.
So only the $\nu$ that divide $m$ contribute, and the commutator is
\[
\sum_\nu\sum_\chi\chi(c)^{-1}\sum_{j=0}^{\nu-1}\chi(\varpi^j(\gamma))^{-1}\bigl(X^{[\chi]}_{(0,m/\nu)}X^{[\chi]}_{x/\nu}-X^{[\chi]}_{x/\nu}X^{[\chi]}_{(0,m/\nu)}\bigr).
\]
By \cref{lem:twisted-relations,lem:coefficients}, the last factor is
\[
(q^m-1)\sum_{p:\,\nu\mid p}\varepsilon_\nu(p)\,v^{\nu\left(\frac{mr}{\nu^2}-\frac{\det(p)}{\nu^2}\right)}\,\Gamma^{(m/\nu)}_{p/\nu}(a_\nu,q^\nu)\prod_iX^{[\chi]}_{x_i/\nu} .
\]
The sign is $\varepsilon_\nu(p)$, because $\sum_ir_i=r$.
We multiply by $v^{-mr}$ as in \eqref{eq:operator-commutator} and write the product as $v^{\det(p)}$ times the product in \cref{lem:pairing}.
The remaining power of $v$ has the exponent $-(1-\frac1\nu)(mr-\det(p))$, which gives the power of $q$ in the lemma.
The number $mr-\det(p)$ is divisible by $\nu^2$, and $\nu(\nu-1)$ is even, so that the exponent of $q$ is an integer.

It remains to sum over $\chi$.
A character of $E(\mathbb F_{q^\nu})$ has fewer than $\nu$ conjugates if and only if it is the composite of the norm and a character of $E(\mathbb F_{q^\delta})$ for a proper divisor $\delta$ of $\nu$.
Hence by M\"obius inversion, the sum over the characters with exactly $\nu$ conjugates is the sum over $\delta\mid\nu$ of $\mu(\nu/\delta)$ times the sum over all characters $\chi$ of $E(\mathbb F_{q^\delta})$.
For such a character, $\sum_{j<\nu}\chi(\varpi^j(\gamma))^{-1}=\frac\nu\delta\sum_{j<\delta}\chi(\varpi^j(\gamma))^{-1}$.
The norms are surjective, and $X^{[\chi]}_{x_i/\nu}$ is the average of $\chi(c_i)X_{x_i,c_i}$.
So for $b\in E(\mathbb F_{q^\delta})$, the sum of $\chi(b)^{-1}\prod_iX^{[\chi]}_{x_i/\nu}$ over $\chi$ is the average of $\prod_iX_{x_i,c_i}$ over the $(c_i)\in\prod_iE(\mathbb F_{q^{\gcd(x_i)}})$ whose norms have the sum $b$.

By \cref{lem:pairing}, the form with $f_V$ depends only on the images of the $c_i$ in $E[N]/(\varpi^{\gcd(x_i)}-1)$.
The homomorphisms in \cref{lem:labels}~\ref{it:lab-frob} are surjective and transform the norm to $E(\mathbb F_{q^\delta})$ into the projection to $E[N]/(\varpi^\delta-1)$.
Their kernels are the multiples of $N$, which the norms map onto each other.
So the $(c_i)$ whose norms have the sum $b$ are distributed uniformly over the classes modulo $N$ with the sum $b$, and the average is $\mathrm{Av}^\delta_p[b]_V$.
\end{proof}

\begin{lemma}\label{lem:polynomial}
The elements $\Gamma^{(m)}_p(a,q)$ belong to $\mathbb Q[a,q^{\pm1}]$.
\end{lemma}

\begin{proof}
The idea is that $\Gamma^{(m)}_p(a,q)$ is a trace on a representation, and that a trace has no poles.
We use $\mathcal X^\circ$ for $N=1$.
For a representation $V$ of $S$, the averages in \cref{lem:frobenius-count} are the values of the character of $V$ at the cycle type $p$, and the sum over $\delta$ is $\sum_{\delta\mid\nu}\mu(\nu/\delta)\nu$, which is zero unless $\nu=1$.
So
\[
\vartheta_V(\varpi)=\sum_p\Gamma^{(m)}_p(a,q)\,\tr(p\mid V),
\]
where $p$ runs through the cycle types of $S$.
The character table of $S$ is rational and invertible.
Hence for every $p$, there is a rational combination $\vartheta$ of functions $\vartheta_V$ with $\vartheta(\varpi)=\Gamma^{(m)}_p(a(\varpi),q(\varpi))$ for all Frobenius elements $\varpi\in\pi_1(\mathcal X^\circ)^{\mathrm{cyc}}$.

Let $\Pi_0\subset\pi_1(\mathcal X^\circ)$ be the subgroup of the elements that fix all $d$ bundles and all $m$ points, and let $\varpi_0\in\pi_1(\mathcal X^\circ)^{\mathrm{cyc}}$.
Let $\mathbf G$ be the Zariski closure of the image of $\Pi_0$ in the product of $\GL_2$, acting on the Tate module of $E$, and of the linear groups of the cohomology spaces that occur in $\vartheta$.
The image of $\Pi_0$ in $\GL_2(\Z_\ell)$ is open.
Indeed, its intersection with $\SL_2(\Z_\ell)$ contains the closure of a subgroup of finite index in $\SL_2(\Z)$, and the determinant is the cyclotomic character of a number field.
So $\mathbf G\to\GL_2$ is surjective, and so is the map from the coset $\varpi_0\mathbf G$ to $\GL_2$.
The function $\vartheta$ extends to a regular function on $\varpi_0\mathbf G$.

By Chebotarev's theorem \cite[Theorem~9.11]{Ser14}, the Frobenius elements are dense in $\pi_1(\mathcal X^\circ)$, and hence those in $\varpi_0\Pi_0$ are Zariski dense in $\varpi_0\mathbf G$.
Let $\Gamma^{(m)}_p=P_1/P_2$ with coprime $P_1,P_2\in\mathbb Q[a,q^{\pm1}]$.
Then $P_2\vartheta=P_1$ on $\varpi_0\mathbf G$, where $a$ and $q$ are the trace and the determinant in $\GL_2$.
If $P_2$ is not a unit, then it vanishes on a curve in the plane of the $(a,q)$ with $q\ne0$.
Every point of this curve is the image of a point of $\varpi_0\mathbf G$, so that $P_1$ also vanishes on the curve, in contradiction to the choice of $P_1$ and $P_2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:all-loops}]
Let $m\ge1$.
We put $\Gamma^{(m)}_p(\tau)=\Gamma^{(m)}_p(a,q)$ at $(a,q)=(\tau,1)$, which is a polynomial in $\tau$ by \cref{lem:polynomial}.

Consider both sides of the formula in \cref{lem:frobenius-count} as functions on $\pi_1(\mathcal X^\circ)^{\mathrm{cyc}}$, with $a(\varpi)$ and $q(\varpi)$ in place of $a$ and $q$.
The left side is continuous.
So is the right side, because the $a_\nu$ and hence the coefficients are polynomials in $a$ and $q^{\pm1}$, and the averages depend only on $\theta_\varpi$ and the displacements modulo $N$.
By Chebotarev's theorem, the Frobenius elements are dense, so that the two sides agree.

Let $\varpi$ be the element of a connected closed braid in the class of $\gamma t^m$ and a loop of bundles for $\br{r,e,c}$.
It lies in this set, $(a(\varpi),q(\varpi))=(\tau,1)$, and $a_\nu=\tau_\nu$.
By \cref{lem:labels}~\ref{it:lab-loop}, its displacements are the images of $c$ and $\gamma$ modulo $N$.
By \cref{lem:two-traces}~\ref{it:tt-loop}, the left side is the value of the linear form of $V$ on the part of $T_{m,\gamma}\br{r,e,c}$ in $\Sigma$.
The right side is the value of this linear form on the part of the right side of \eqref{eq:loop-formula} in $\Sigma$, because the linear form sends a class with the element $g$ to $\tr(t^{-1}g\mid V)$.
These linear forms separate the elements modulo $N$, and \eqref{eq:loop-formula} follows.
The finiteness is part of \cref{lem:coefficients}.
\end{proof}

\subsection{Realization by functions}\label{subsec:realization}

For hyperbolic $\varphi$, we give functions on which the operators $T_{m,\gamma}$ act as multiplications.
Here, we forget the displacements.

On $\bigoplus_n\C(z_1,\dots,z_n)^{S_n}$, we use the \emph{shuffle product}
\[
(f\star f')(z_1,\dots,z_{n+n'})=\sum_If(z_I)\,f'(z_{I'}),
\]
where $I$ runs through the subsets of $\{1,\dots,n+n'\}$ with $n$ elements, $I'$ is the complement of $I$, and $z_I$ is the tuple of the $z_i$ with $i\in I$.
It is commutative and associative.
For $m\ne0$, the multiplication by $p_m=\sum_iz_i^m$ is a derivation, because $p_m(z)=p_m(z_I)+p_m(z_{I'})$.

Let $\lambda$ be an eigenvalue of $\varphi$, and let
\[
K_{ij}=\frac{1-\lambda}{1-\lambda z_j/z_i}=\frac{(1-\lambda)z_i}{z_i-\lambda z_j} .
\]
For a word $\mathbf s=(s_1,\dots,s_r)$ of integers, let
\[
C(\mathbf s)=\sum_{\sigma\in S_r}\prod_{i\in\Z/r}K_{\sigma(i)\sigma(i+1)}\,z_{\sigma(i)}^{s_i} .
\]
It does not change if the word is rotated.
For a vector $x=(r,e)$ with $r\ge1$, let $\mathbf s(x)$ be the word with the letters $a_i=\lfloor\frac{ie}r\rfloor-\lfloor\frac{(i-1)e}r\rfloor$, $1\le i\le r$, and let $C_x=C(\mathbf s(x))$.

\begin{theorem}\label{thm:realization}
Let $\varphi$ be hyperbolic.
There is a homomorphism of algebras
\[
\Psi\colon\bigoplus_n\Vautz_n\longrightarrow\bigoplus_n\C(z_1,\dots,z_n)^{S_n},\qquad\Psi\bigl(\br{r,e,c}\bigr)=C_{(r,e)},
\]
for the product $*$ and the shuffle product, and $\Psi(T_{m,\gamma}f)=\bigl(\sum_iz_i^m\bigr)\Psi(f)$ for all $m\ne0$, $\gamma\in\Z^2$ and $f$.
\end{theorem}

The homomorphism exists by \cref{thm:product}, and the content of the theorem is the action of the operators.
The proof has three steps.
First, we construct a homomorphism that is compatible with the operators, without knowing its values.
Second, we show that it preserves a Poisson bracket, which comes from the commutators in the Hall algebra.
Third, we use the bracket to compute its values.

Let $\mathcal V=\bigoplus_n\mathcal V_n$ be the quotient of $\bigoplus_n\Vautz_n$ in which we identify classes with different displacements.
By \cref{thm:basis,thm:product}, it is the polynomial algebra on the classes $[x]$ of the vectors $x=(r,e)$ with $r\ge1$.
By \eqref{eq:no-displacements} and \cref{thm:product-rule}, the operators $T_{m,\gamma}$ induce commuting derivations $T_m$ of $\mathcal V$, which do not depend on $\gamma$.

\begin{lemma}\label{lem:realization-exists}
There is exactly one homomorphism of graded algebras $\Psi\colon\mathcal V\to\bigoplus_n\C(z_1,\dots,z_n)^{S_n}$ with $\Psi([(1,e)])=z_1^e$ and $\Psi(T_mf)=p_m\Psi(f)$ for $m=\pm1$.
It satisfies $\Psi(T_mf)=p_m\Psi(f)$ for all $m\ne0$.
\end{lemma}

\begin{proof}
We construct $\Psi$ on $\mathcal V_n$ by induction on $n$.
For $n=1$, the coefficient in \eqref{eq:no-displacements} is $1$, because \eqref{eq:hall-relation} gives $X_{(0,m)}X_{(1,e)}-X_{(1,e)}X_{(0,m)}=(q^m-1)v^mX_{(1,e+m)}$, and the claims hold for $m>0$.
For $m<0$, we use the duality \eqref{eq:duality}.

Let $n\ge2$, and let $\mathcal V_n'\subset\mathcal V_n$ be the span of the products of elements of smaller positive rank.
On $\mathcal V_n'$, the values of $\Psi$ are given by those in smaller rank, and $\Psi$ is compatible with all $T_m$, because these are derivations.
The quotient $\mathcal V_n/\mathcal V_n'$ has the basis $[(n,e)]$ with $e\in\Z$, and $T_m$ raises $e$ by $m$.
So there are numbers $b_e$ with $(T_1T_{-1}-b_e)[(n,e)]\in\mathcal V_n'$.
The function $s=p_1p_{-1}$ of $n\ge2$ variables is not constant.
Thus $\Psi([(n,e)])$ has to be $(s-b_e)^{-1}\Psi\bigl((T_1T_{-1}-b_e)[(n,e)]\bigr)$, and we define it by this formula.
Let $f\in\mathcal V_n$, and let $R\ne0$ be a polynomial in one variable that vanishes at $b_e$ for every $[(n,e)]$ that occurs in $f$ modulo $\mathcal V_n'$.
It follows that
\[
\Psi(f)=R(s)^{-1}\Psi\bigl(R(T_1T_{-1})f\bigr).
\]
We apply this to $[(n,e)]$ and $T_m[(n,e)]$, with a polynomial $R$ that vanishes at $b_e$ and $b_{e+m}$.
Since $T_m$ commutes with $T_1T_{-1}$, we obtain $\Psi(T_m[(n,e)])=p_m\Psi([(n,e)])$.
\end{proof}

\subsubsection*{The Poisson brackets}
Let $\cA_0\subset\cA$ be the span over $\mathbb Q[a,v^{\pm1}]$ of the elements $X_p$ for convex paths $p$ of vectors of positive rank.

\begin{lemma}\label{lem:bracket}
The module $\cA_0$ is a subalgebra, and $ff'-f'f\in(q-1)\cA_0$ for $f,f'\in\cA_0$.
Hence
\[
\{f,f'\}=\frac{ff'-f'f}{q-1}\quad\text{at }(a,v)=(\tau,1)
\]
defines a Poisson bracket on $\mathcal V$, where $[x]$ is the image of $X_x$.
The operators $T_m$ with $m\ne0$ are derivations of this bracket.
If $\tau\ne2$, and $x$ and $y$ are primitive vectors of positive rank with $\det(x,y)=k>0$ and $x+y=kx_0$, then
\begin{equation}\label{eq:bracket-relation}
\{[y],[x]\}=\frac{\theta_{kx_0}}{2-\tau},\qquad\sum_{i\ge0}\theta_{ix_0}w^i=\exp\sum_{i\ge1}\frac{2-\tau_i}i[ix_0]w^i .
\end{equation}
\end{lemma}

\begin{proof}
Let $x$ and $y$ be vectors of positive rank with $\det(x,y)>0$, and let $m=\gcd(y)$.
We choose $g\in\SL_2(\Z)$ with $gy=(0,m)$.
Then $gx$ has the rank $\det(x,y)/m>0$.
By \cref{lem:coefficients,lem:polynomial}, the commutator of $X_{gy}$ and $X_{gx}$ is $q^m-1$ times a combination of elements $X_p$ with coefficients in $\mathbb Q[a,v^{\pm1}]$, for convex paths in the triangle of $gx$ and $gy$.
The matrix $g^{-1}$ maps these paths to convex paths in the triangle of $x$ and $y$, whose vectors have positive rank.
So the commutator of $X_y$ and $X_x$ lies in $(q-1)\cA_0$.
An arbitrary product of elements $X_x$ is brought into the order of a convex path by exchanging neighbors, and this process ends by the proof of \cite[Lemma~5.6]{BS12}.
Hence $\cA_0$ is a subalgebra, and all commutators lie in $(q-1)\cA_0$.

Since the $X_p$ form a basis of $\cA_0$, its quotient at $v=1$ and $a=\tau$ becomes the polynomial algebra $\mathcal V$ after extension of the scalars from $\mathbb Q$ to $\C$, and the bracket is well defined.
For $m\ge1$, the commutator with $X_{(0,m)}$, divided by $q^m-1$, preserves $\cA_0$ by \eqref{eq:coefficients}.
It is a derivation of the algebra $\cA_0$, and hence of its commutators.
For $(a,v)=(\tau,1)$, it is $T_m$ by \eqref{eq:no-displacements}.
The duality $(r,e)\mapsto(r,-e)$ is an antiautomorphism of the Hall algebra of vector bundles \cite[Proposition~3.11 and Remark~3.12]{BS12} and of $\cA_0$.
So it changes the sign of the bracket, and by \eqref{eq:duality}, $T_{-m}$ is also a derivation of the bracket.

The triangle of $x$ and $y$ in the last statement is empty by Pick's formula, because $k=1+1+\gcd(x+y)-2$.
So the formula is the limit of \eqref{eq:hall-relation}, where $\beta_i$ becomes $2-\tau_i$.
\end{proof}

On the functions, let
\[
\{f,f'\}(z)=\sum_If(z_I)f'(z_{I'})\sum_{i\in I,\,j\in I'}\kappa_{ij},\qquad\kappa_{ij}=\frac{z_i+z_j}{z_i-z_j}K_{ij}K_{ji} .
\]
Since $\kappa_{ij}=-\kappa_{ji}$, this is antisymmetric, and it is a derivation in each argument for the shuffle product.
The multiplications by the $p_m$ are derivations of it.
The Jacobi identity also holds, but we do not need it.

\begin{lemma}\label{lem:bracket-preserved}
For the homomorphism $\Psi$ of \cref{lem:realization-exists}, $\Psi(\{f,f'\})=\{\Psi(f),\Psi(f')\}$ for all $f,f'\in\mathcal V$.
\end{lemma}

\begin{proof}
Let $B(f,f')=\Psi(\{f,f'\})-\{\Psi(f),\Psi(f')\}$.
It is a derivation along $\Psi$ in each argument, and since the $T_m$ and the $p_m$ are derivations of the brackets,
\begin{equation}\label{eq:defect}
p_mB(f,f')=B(T_mf,f')+B(f,T_mf')\qquad\text{for }m\ne0 .
\end{equation}
We show by induction on $n+n'$ that $B$ is zero on $\mathcal V_n\otimes\mathcal V_{n'}$.
By the induction hypothesis, $B$ is zero if one argument is a product of elements of smaller positive rank.
So it suffices to consider $b(e,e')=B([(n,e)],[(n',e')])$ for $e,e'\in\Z$, and in \eqref{eq:defect}, only the multiples of $[(n,e+m)]$ and $[(n',e'+m)]$ in $T_m[(n,e)]$ and $T_m[(n',e')]$ matter.

Let $n+n'\ge3$.
For $i\ge1$, consider the polynomials in $p_1,p_2,\dots$ that are homogeneous of degree $i$ in the $z_j$.
In $n+n'$ variables, they form a space whose dimension is at least the number of partitions of $i$ into at most three parts, which is larger than $i+1$ for large $i$.
By \eqref{eq:defect}, they act on the span of the pairs $[(n,e)]\otimes[(n',e')]$, by derivations in place of the $p_m$.
They map one pair to the span of the $i+1$ pairs with the degrees $(e+j,e'+i-j)$, $0\le j\le i$.
So for large $i$, there is a polynomial $R\ne0$ of this kind that maps the given pair to zero.
Hence $R\,b(e,e')=0$, and $b(e,e')=0$.

Let $n=n'=1$.
Then $T_m[(1,e)]=[(1,e+m)]$, and \eqref{eq:defect} says that the linear map $w_1^ew_2^{e'}\mapsto b(e,e')$ on $\C[w_1^{\pm1},w_2^{\pm1}]$ transforms the multiplication by $w_1^m+w_2^m$ into that by $z_1^m+z_2^m$.
The symmetric Laurent polynomials are generated by these sums, and $1$ and $w_1$ generate all Laurent polynomials over them.
So it suffices to show that $b(0,0)=0$ and $b(1,0)=0$.
The first equation holds because $B$ is antisymmetric.

For the second one, $\{[(1,1)],[(1,0)]\}=[(2,1)]$ by \eqref{eq:bracket-relation}.
By \cref{prop:values} and the duality, $T_{\pm1}[(2,0)]=2[(2,\pm1)]$ and $T_1[(2,-1)]=\frac{2+\tau}2[(2,0)]+\frac{2-\tau}2[(1,0)]^2$.
Since $\Psi([(1,0)]^2)=2$, the function $f=\Psi([(2,0)])$ satisfies
\[
\Bigl(\frac{(z_1+z_2)^2}{z_1z_2}-2-\tau\Bigr)f=2(2-\tau).
\]
So $f=2(2-\tau)z_1z_2/(z_1^2-\tau z_1z_2+z_2^2)$, and $\Psi([(2,1)])=\frac12(z_1+z_2)f$.
On the other side, $\{\Psi([(1,1)]),\Psi([(1,0)])\}=(z_1-z_2)\kappa_{12}=(z_1+z_2)K_{12}K_{21}$.
Since $(z_1-\lambda z_2)(z_2-\lambda z_1)=-\lambda(z_1^2-\tau z_1z_2+z_2^2)$ and $(1-\lambda)^2=-\lambda(2-\tau)$, the two functions agree.
\end{proof}

\subsubsection*{Brackets of cyclic sums}
To compute $\Psi([x])$, we show that the functions $C_x$ satisfy the relations \eqref{eq:bracket-relation} that determine these values.
For words $\mathbf a$ and $\mathbf b$, we write $\mathbf{ab}$ for their concatenation.
If $\mathbf s=\mathbf s(x)$ and $k\ge1$, then $\mathbf s(kx)=\mathbf s^k$.

\begin{lemma}\label{lem:words}
Let $x_1=(r_1,e_1)$ and $x_2=(r_2,e_2)$ be vectors of positive rank with $\det(x_1,x_2)=1$, let $x_0=x_1+x_2$, and let $\mathbf a=\mathbf s(x_1)$ and $\mathbf b=\mathbf s(x_2)$.
Then $\mathbf s(x_0)=\mathbf{ab}$, and for $k\ge1$,
\[
\bigl\{C_{x_2+(k-1)x_0},C_{x_1}\bigr\}=\sum_{i=0}^{k-1}C\bigl(\mathbf a(\mathbf{ab})^{k-1-i}\mathbf b(\mathbf{ab})^i\bigr).
\]
\end{lemma}

\begin{proof}
The points $(j,\lfloor je/r\rfloor)$ for $0\le j\le r$ are the highest lattice points on or below the segment from $0$ to $(r,e)$.
Since $\det(x_1,x_2)=1$, the triangle with the corners $0$, $x_1$ and $x_0$ contains no other lattice points.
So the highest lattice points below the segment from $0$ to $x_0$ are those below the two other sides, which proves that $\mathbf s(x_0)=\mathbf{ab}$.
Let $y=x_2+(k-1)x_0$.
In the same way, $\mathbf s(y)=(\mathbf{ab})^{k-1}\mathbf b$, because $\det(x_0,x_2)=1$.

\emph{Merging.}
Let $\mathbf u=\mathbf s(x_1)$ and $\mathbf u'=\mathbf s(y)$, with the letters $u_j$ and $u'_j$, continued periodically.
Consider one summand of $C(\mathbf u)$ and one of $C(\mathbf u')$ in disjoint sets of variables.
Let $i\mapsto i^+$ denote the next variable in the cyclic order, and let $\xi(w)=\frac12\frac{w+1}{w-1}$.
Then $\kappa_{ij}=2\xi(\frac{z_i}{z_j})-\xi(\frac{z_i}{\lambda z_j})-\xi(\frac{\lambda z_i}{z_j})$, because both sides are functions of $z_i/z_j$ with the same simple poles and residues, and both vanish at infinity.
So the sum of $\kappa_{ij}$ over all $i$ in the first cycle and $j$ in the second is the sum over $i$ and $j$ of
\[
\xi\bigl(\tfrac{z_i}{z_j}\bigr)+\xi\bigl(\tfrac{z_{i^+}}{z_{j^+}}\bigr)-\xi\bigl(\tfrac{z_i}{\lambda z_{j^+}}\bigr)-\xi\bigl(\tfrac{\lambda z_{i^+}}{z_j}\bigr).
\]
The product of this expression and $K_{ii^+}K_{jj^+}$ is $\bigl(\xi(\frac{z_i}{z_j})+\xi(\frac{z_{i^+}}{z_{j^+}})\bigr)K_{ij^+}K_{ji^+}$, because both are equal to
\[
(1-\lambda)^2z_iz_j\,\frac{z_iz_{i^+}-z_jz_{j^+}}{(z_i-z_j)(z_{i^+}-z_{j^+})(z_i-\lambda z_{j^+})(z_j-\lambda z_{i^+})} .
\]
So the two cycles are merged into one, in which $i$ is followed by $j^+$ and $j$ by $i^+$.
Let $\mathbf w_{g,g'}$ be the cyclic word that consists of the rotation of $\mathbf u$ that ends with $u_g$ and the rotation of $\mathbf u'$ that ends with $u'_{g'}$.
The term with $\xi(z_i/z_j)$, where $i$ and $j$ carry the letters $u_g$ and $u'_{g'}$, belongs to $\mathbf w_{g,g'}$.
The term with $\xi(z_{i^+}/z_{j^+})$, where $i^+$ and $j^+$ carry these letters, belongs to $\mathbf w_{g-1,g'-1}$, which is $\mathbf w_{g,g'}$ with the two letters exchanged.
The letters $u_g$ and $u'_{g'}$ differ by at most one, because the slopes of $x_1$ and $y$ lie in one interval between neighboring integers, and
\[
\xi(w)\bigl(w^u-w^{u'}\bigr)=\tfrac12(u-u')\bigl(w^u+w^{u'}\bigr)\qquad\text{for }\lvert u-u'\rvert\le1 .
\]
Summing over all orderings of the variables, we obtain
\begin{equation}\label{eq:merged}
\{C(\mathbf u'),C(\mathbf u)\}=\frac12\sum_{g,g'}(u'_{g'}-u_g)\bigl(C(\mathbf w_{g,g'})+C(\mathbf w_{g-1,g'-1})\bigr),
\end{equation}
where $g$ and $g'$ run through the positions of the two words.

\emph{Counting.}
We follow the pairs $(g+j,g'+j)$ for $j\in\Z$, and call $u'_{g'+j}-u_{g+j}\in\{0,\pm1\}$ the step at $j$.
The word $\mathbf w_{g+j,g'+j}$ changes only at nonzero steps.
So \eqref{eq:merged} is the sum over all pairs of consecutive nonzero steps of half the sum of the two steps, times the value of $C$ at the word between them.
Pairs of opposite steps contribute zero.
The sum of the steps in an interval is a difference of two functions $\lfloor\cdot\rfloor$.
It differs by less than $2$ from a linear function of its length, which increases, because the slope of $y$ is larger than that of $x_1$.
So it is never $-2$, and two consecutive nonzero steps are not both $-1$.
Hence $\{C(\mathbf u'),C(\mathbf u)\}$ is the sum of $C$ over the places between two consecutive steps $+1$.
Since every step $-1$ is followed by a step $+1$, the number of these places is the sum of all steps over all pairs $(g,g')$, which is $\det(x_1,y)=k$.

\emph{The places.}
For $0\le i\le k-1$, consider the pair where $\mathbf u$ has just ended and $\mathbf u'$ is read after its first $i$ blocks $\mathbf{ab}$.
The word at this pair is $\mathbf a(\mathbf{ab})^{k-1-i}\mathbf b(\mathbf{ab})^i$.
We show that the next and the previous nonzero step are $+1$.
Let $\mu_1<\mu_0\le\mu$ be the slopes of $x_1$, $x_0$ and $y$.
The sum of the next $j$ letters of $\mathbf u'$ is $\lfloor(ir_0+j)\mu\rfloor-ie_0\ge\lfloor j\mu_0\rfloor\ge\lfloor j\mu_1\rfloor$, where $x_0=(r_0,e_0)$, and $\lfloor j\mu_1\rfloor$ is that of the next $j$ letters of $\mathbf u$.
The sum of the previous $j$ letters of $\mathbf u'$ is $ie_0-\lfloor(ir_0-j)\mu\rfloor$.
This is at least $ie_0-\lfloor(ir_0-j)\mu_0\rfloor=\lceil j\mu_0\rceil$.
Indeed, for $j\le ir_0$, the first $ir_0$ letters of $\mathbf u'$ are those of $(\mathbf{ab})^i$, and for $j>ir_0$, we use $\mu\ge\mu_0$.
It is thus at least $\lceil j\mu_1\rceil$, the sum of the previous $j$ letters of $\mathbf u$.
So all sums of steps that start or end at the pair are nonnegative.
They are not all zero, because $\mu>\mu_1$, and the claim follows.

These $k$ pairs belong to different places.
Otherwise, there are two of them, with $i$ and $i'$, such that all steps between them are zero.
Let $j>0$ be their distance.
Then the sum of the $j$ letters of $\mathbf u$ is $j\mu_1$, because $j$ is a multiple of $r_1$.
The $j$ letters of $\mathbf u'$ belong to a vector $(j,\cdot)$ that is a combination of $x_0$ and $x_2$ with nonnegative coefficients, and its slope is at least $\mu_0>\mu_1$.
This is a contradiction.
Since there are exactly $k$ places, the lemma follows.
\end{proof}

We evaluate the sum in \cref{lem:words} by linear algebra.

\begin{lemma}\label{lem:matrix}
Let $Y$ and $Y'$ be square matrices over a ring of formal power series, with coefficients in a field of characteristic zero and without constant terms.
Suppose that $Y'=\lambda Y+(1-\lambda)\mathbf v\mathbf v'$ for a column $\mathbf v$ and a row $\mathbf v'$ and that $\tr(Y^i)=\tr(Y'^i)$ for all $i\ge1$.
Then
\[
(2-\tau)\sum_{k\ge1}w^k\sum_{j=1}^k\tr\bigl(Y^jY'^{k-j}\bigr)=\exp\Bigl(\sum_{i\ge1}\frac{2-\tau_i}i\tr(Y^i)w^i\Bigr)-1 .
\]
\end{lemma}

\begin{proof}
Let $Q=(1-wY)^{-1}$ and $R=(1-wY')^{-1}$, and let $\Delta(w)=\det(1-wY)=\det(1-wY')$.
Let $A_1=w\mathbf v'R\mathbf v$ and $A_2=w\mathbf v'Q\mathbf v$.
Since $1-\lambda wY=1-wY'+(1-\lambda)w\mathbf v\mathbf v'$ and $1-\lambda^{-1}wY'=1-wY-(\lambda^{-1}-1)w\mathbf v\mathbf v'$,
\[
\frac{\Delta(\lambda w)}{\Delta(w)}=1+(1-\lambda)A_1,\qquad\frac{\Delta(\lambda^{-1}w)}{\Delta(w)}=1-(\lambda^{-1}-1)A_2 .
\]
As $(1-\lambda)(\lambda^{-1}-1)=\tau-2$, we obtain
\[
\frac{\Delta(\lambda w)\Delta(\lambda^{-1}w)}{\Delta(w)^2}-1=(1-\lambda)A_1-\frac{1-\lambda}\lambda A_2+(2-\tau)A_1A_2 .
\]
The left side is the right side of the lemma, because $\log\Delta(w)=-\sum_i\frac1i\tr(Y^i)w^i$.

The sum on the left side of the lemma is $\tr(QR)-\tr(R)$.
We have $\lambda Q^{-1}-R^{-1}=-(1-\lambda)(1-w\mathbf v\mathbf v')$.
Multiplying this by $Q$ and $R$, in both orders, we find
\[
QR=\frac{Q-\lambda R}{1-\lambda}+wQ\mathbf v\mathbf v'R,\qquad RQ=\frac{Q-\lambda R}{1-\lambda}+wR\mathbf v\mathbf v'Q .
\]
Since $\tr(Q)=\tr(R)$, the first formula gives $\tr(QR)-\tr(R)=w\mathbf v'RQ\mathbf v$.
By the second one, this is $\frac{A_2-\lambda A_1}{1-\lambda}+A_1A_2$.
Finally, $(2-\tau)\lambda=-(1-\lambda)^2$, and the claim follows.
\end{proof}

Let $y_1,\dots,y_r$ be further variables, and let $\Delta_y$ and $\Delta_z$ be the diagonal matrices with the entries $y_i$ and $z_i$.
For a letter $s$, let $L_s=\Delta_y\Delta_z^sK$ with $K=(K_{ij})$, and for a word $\mathbf s$ of length $r$, let $L_{\mathbf s}$ be the product of the matrices of its letters.
Then $C(\mathbf s)$ is the coefficient of $y_1\cdots y_r$ in $\tr(L_{\mathbf s})$, and for a product of traces, this coefficient is the shuffle product of the functions $C$.
Let $\mathbf h$ be the column with all entries equal to $1$, and $\mathbf h^{\mathrm t}$ its transpose.
The definition of $K_{ij}$ gives
\begin{equation}\label{eq:rank-one}
\Delta_zK=\lambda K\Delta_z+(1-\lambda)\Delta_z\mathbf h\mathbf h^{\mathrm t} .
\end{equation}

\begin{lemma}\label{lem:function-relations}
Let $x_0$ be a primitive vector of positive rank, and let $k\ge1$.
Let $\theta_k(C)$ be the function that arises from $\theta_{kx_0}$ in \eqref{eq:bracket-relation} if $[ix_0]$ is replaced by $C_{ix_0}$ and the product by the shuffle product.
\begin{enumerate}
\item\label{it:fr-general} If $x_0=x_1+x_2$ with $x_1$, $x_2$ as in \cref{lem:words}, then $\bigl\{C_{x_2+(k-1)x_0},C_{x_1}\bigr\}=\theta_k(C)/(2-\tau)$.
\item\label{it:fr-zero} If $x_0=(1,0)$, then $p_1C_{(k,-1)}=\theta_k(C)/(2-\tau)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:fr-general} If we add an integer $s$ to the slopes of all vectors, then all functions of rank $n$ are multiplied by $(z_1\cdots z_n)^s$, and the claim does not change.
So we assume that the slope of $x_0$ lies strictly between $0$ and $1$.
Then that of $x_1$ lies in $[0,1)$ and that of $x_2$ in $(0,1]$.

Let $x=(r,e)$ be a primitive vector with $0<e<r$.
Then $\mathbf s(x)=0\mathbf c1$ with a palindrome $\mathbf c$.
Indeed, for $1\le j<r$, $\frac{je}r$ is not an integer, so that for $2\le j\le r-1$, the letter at the place $r+1-j$ is $\lceil\frac{je}r\rceil-\lceil\frac{(j-1)e}r\rceil=\lfloor\frac{je}r\rfloor-\lfloor\frac{(j-1)e}r\rfloor$, the letter at the place $j$.
Let $\mathbf{ab}=\mathbf s(x_0)=0\mathbf c1$.
The word $\mathbf b$ is $1$ or $0\mathbf c'1$ with a palindrome $\mathbf c'$, and we write $\mathbf b=\mathbf b'1$.
We claim that
\begin{equation}\label{eq:word-identity}
\mathbf b'\,01\mathbf c=0\mathbf c1\,\mathbf b' .
\end{equation}
By \cref{lem:words}, $\mathbf s(x_0+x_2)=\mathbf{abb}=0\mathbf c1\mathbf b'1$, so that $\mathbf c1\mathbf b'$ is a palindrome.
It is therefore equal to its reverse, which is $\mathbf b''1\mathbf c$ for the reverse $\mathbf b''$ of $\mathbf b'$.
If $\mathbf b'$ is empty, this is the claim.
Otherwise, $\mathbf b'=0\mathbf c'$ and $\mathbf b''=\mathbf c'0$, so that $0\mathbf c1\mathbf b'=0\mathbf c'01\mathbf c=\mathbf b'01\mathbf c$.

By \eqref{eq:word-identity}, $\mathbf b'(01\mathbf c)^j=(\mathbf{ab})^j\mathbf b'$ for all $j$.
Moreover, $10\mathbf c=1\mathbf{ab}'$.
So for $1\le j\le k-1$, the cyclic word $(01\mathbf c)^j(10\mathbf c)^{k-j}=(01\mathbf c)^j1(\mathbf{ab})^{k-j-1}\mathbf{ab}'$ is a rotation of
\[
\mathbf b'(01\mathbf c)^j1(\mathbf{ab})^{k-1-j}\mathbf a=(\mathbf{ab})^j\mathbf b(\mathbf{ab})^{k-1-j}\mathbf a,
\]
and hence of $\mathbf a(\mathbf{ab})^j\mathbf b(\mathbf{ab})^{k-1-j}$.
For $j=k$, $(01\mathbf c)^k$ is a rotation of $(\mathbf{ab})^k=\mathbf{ab}(\mathbf{ab})^{k-1}$.
These are the words in \cref{lem:words}, with $i=k-1-j$ for $j<k$ and $i=k-1$ for $j=k$.
So the bracket is the coefficient of $y_1\cdots y_r$ in $\sum_{j=1}^k\tr(Y^jY'^{k-j})$ with $Y=L_{01\mathbf c}$ and $Y'=L_{10\mathbf c}$.

By \eqref{eq:rank-one}, $L_1L_0=\lambda L_0L_1+(1-\lambda)\Delta_y\Delta_z\mathbf h\mathbf h^{\mathrm t}\Delta_yK$.
Multiplying by $L_{\mathbf c}$, we see that $Y'=\lambda Y+(1-\lambda)\mathbf v\mathbf v'$ for a column $\mathbf v$ and a row $\mathbf v'$.
The words $01\mathbf c$, $10\mathbf c$ and $0\mathbf c1$ are rotations of each other, so that $\tr(Y^i)=\tr(Y'^i)$, and its coefficients are the functions $C_{ix_0}$.
Hence \cref{lem:matrix} gives the claim.

\ref{it:fr-zero} Let $Y=L_0=\Delta_yK$ and $Y'=\Delta_zY\Delta_z^{-1}$.
By \eqref{eq:rank-one}, $Y'=\lambda Y+(1-\lambda)\Delta_y\Delta_z\mathbf h\mathbf h^{\mathrm t}\Delta_z^{-1}$.
The coefficient of $y_1\cdots y_k$ in $\tr(Y^jY'^{k-j})$ is the sum over $\sigma\in S_k$ of $\prod_iK_{\sigma(i)\sigma(i+1)}$ times $z_{\sigma(j+1)}z_{\sigma(1)}^{-1}$, with the indices modulo $k$.
The sum over $j=1,\dots,k$ is $p_1$ times the sum with the factor $z_{\sigma(1)}^{-1}$.
Since $\mathbf s(k,-1)=(-1,0,\dots,0)$, this is $p_1C_{(k,-1)}$, and we use \cref{lem:matrix} again.
\end{proof}

\begin{proof}[Proof of \cref{thm:realization}]
By \cref{lem:realization-exists}, it suffices to show that $\Psi([x])=C_x$ for all $x=(r,e)$ with $r\ge1$.
We use induction on $r$.
For $r=1$, both sides are $z_1^e$, because $K_{11}=1$.
Let $r\ge2$, and let $x=kx_0$ with a primitive vector $x_0=(r_0,e_0)$.
Since $\varphi$ is hyperbolic, $2-\tau_i\ne0$ for all $i\ge1$.

Let $r_0\ge2$.
Then there are vectors $x_1$ and $x_2$ of positive rank with $x_0=x_1+x_2$ and $\det(x_1,x_2)=1$, because the solutions $x_1$ of $\det(x_1,x_0)=1$ differ by multiples of $x_0$, and their ranks are not divisible by $r_0$.
The vectors $x_1$ and $y=x_2+(k-1)x_0$ are primitive, have smaller rank than $x$, and satisfy $x_1+y=kx_0$ and $\det(x_1,y)=k$.
By \eqref{eq:bracket-relation}, \cref{lem:bracket-preserved} and the induction hypothesis, $\Psi(\theta_{kx_0})=(2-\tau)\{C_y,C_{x_1}\}$.
By \cref{lem:function-relations}~\ref{it:fr-general}, this is $\theta_k(C)$.
In $\theta_{kx_0}$, the class $[kx_0]$ has the coefficient $(2-\tau_k)/k\ne0$, and the other terms contain only the $[ix_0]$ with $i<k$.
By induction, $\Psi([kx_0])=C_{kx_0}$.

Let $r_0=1$, so that $x=(r,re_0)$.
The twist by a point induces the automorphism $[(r_1,e_1)]\mapsto[(r_1,e_1+r_1)]$ of $\mathcal V$.
By \cref{prop:exterior-powers}, it is given by $\Lambda^n_\gamma$ on $\mathcal V_n$, and it is a polynomial in the operators $T_j$ with $j\ge1$.
By Newton's identities, $\Psi$ transforms it into the multiplication by $z_1\cdots z_n$, which maps $C_{(r_1,e_1)}$ to $C_{(r_1,e_1+r_1)}$.
So we can assume that $e_0=0$.
By \cref{prop:values}~\ref{it:value-minus}, $(2-\tau)T_1[(r,-1)]$ is $\theta_{r(1,0)}$, because the coefficient of $\prod_i[(k_i,0)]$ in both is $\prod_i(2-\tau_{k_i})\prod_j(j^{d_j}d_j!)^{-1}$, where $d_j$ is the number of the $k_i$ equal to $j$.
We have shown that $\Psi([(r,-1)])=C_{(r,-1)}$.
Hence $\Psi(\theta_{r(1,0)})=(2-\tau)p_1C_{(r,-1)}$, which is $\theta_r(C)$ by \cref{lem:function-relations}~\ref{it:fr-zero}.
As before, $\Psi([(r,0)])=C_{(r,0)}$ follows by induction.
\end{proof}
\section{The spectral trace by slopes}\label{sec:slopes}

In this section, we compute the spectral trace in degree zero as a vector space, for every $n$ and every $\varphi$.
The result has the same form as \cref{thm:basis}, but the slopes now come from the weights of the scalars in $\GL_n$ and not from the degree of a bundle.
We first decompose $\IndCoh_{\cN}(\Loc_n)$ into products of categories of one slope (\cref{subsec:spectral-slopes}).
We then show that the category of one slope behaves like the sheaves on $k$ unordered points of $\dual E$ (\cref{thm:one-slope}).
This gives the classes $\bq_{r,e}(f)$ of single cycles, and every element of $\bigoplus_n\Vspecz_n$ is a sum of products of them (\cref{prop:spectral-sectors}).

All results of this section depend on the inputs \ref{in:additivity}, \ref{in:support}, \ref{in:slopes}, \ref{in:koszul} and \ref{in:one-slope}.
Categories are differential graded categories over $\C$, and equivalences and generation of small categories are understood up to direct summands.
We write $\mathrm{Coh}_{\cN}$ for the coherent complexes with nilpotent singular support, which are the compact objects of $\IndCoh_{\cN}$.

\subsection{The decomposition by slopes}\label{subsec:spectral-slopes}

We define the slope on the spectral side and quote the semiorthogonal decomposition of Bu, P\u{a}durariu and Toda.

\subsubsection*{Presentation}
For an algebraic group $H$, let $Z_H$ be the derived scheme of the pairs $(x_1,x_2)\in H^2$ with $x_1x_2x_1^{-1}x_2^{-1}=1$.
The quotient $Z_H/H$ is the stack of local systems on $E$ with structure group $H$.
In particular, $\Loc_r=Z_{\GL_r}/\GL_r$, and $\Loc_P=Z_P/P$ for the group $P\subset\GL_n$ that preserves a subspace of dimension $n_1$.
In the product $\cF_1*\cF_2=p_*q^*(\cF_1\boxtimes\cF_2)$ of \cref{subsec:operators}, the first factor belongs to the local subsystem.

\subsubsection*{Weights}
The scalars in $\GL_n$ act on every object of $\mathrm{Coh}(\Loc_n)$, and the category is the direct sum of its parts of the \emph{weights} $l\in\Z$, on which the scalar $a$ acts by $a^l$.
The fiber of the universal local system at the origin has weight $1$.
In \cref{sec:spectral-operators}, we show that the multiplication by $\tr\rho(t)$ on $\Vspec_n$ comes from the tensor product with the dual of this bundle, because $\varphi$ acts by push-forward.
So it lowers the weight by $1$.
We therefore use the index $e=-l$.

\subsubsection*{Windows}
Let $\theta$ be a cocharacter of the diagonal torus of $\GL_r$, with the entries $\theta_1,\dots,\theta_r$.
We put
\[
\lvert\theta\rvert=\sum_i\theta_i,\qquad \varrho(\theta)=\sum_{i,j:\,\theta_i>\theta_j}(\theta_i-\theta_j) .
\]
For a commuting pair $x=(x_1,x_2)\in\GL_r^2$ and an object $\cF$ of $\mathrm{Coh}(\Loc_r)$, let $\cF_x=\C_x\otimes^L_{\cO(\GL_r^2)}\cF$.
This complex has finite-dimensional cohomology, because $\GL_r^2$ is smooth.
If $\theta$ commutes with $x_1$ and $x_2$, then it acts on $\cF_x$.

\begin{definition}\label{def:window}
For $r\ge1$ and $e\in\Z$, let $\mathbb W_{r,e}\subset\mathrm{Coh}(\Loc_r)$ be the full subcategory of the objects $\cF$ such that
\begin{equation}\label{eq:window-condition}
\Bigl\lvert\,l+\frac er\lvert\theta\rvert\,\Bigr\rvert\le\varrho(\theta)
\end{equation}
for every commuting pair $x$, every cocharacter $\theta$ of $\GL_r$ that commutes with it, and every weight $l$ of $\theta$ on the cohomology of $\cF_x$.
We write $\mathbb W_{r,e}^{\cN}=\mathbb W_{r,e}\cap\mathrm{Coh}_{\cN}(\Loc_r)$ and call $e/r$ the \emph{slope}.
\end{definition}

For scalar $\theta$, condition \eqref{eq:window-condition} says that $\cF$ has weight $-e$.
By \cite[Lemma~4.1.2]{BPT26}, this is the window subcategory of \cite[Section~4.1.1]{BPT26}, which is defined by weights of pull-backs along quasi-smooth maps from $V[-1]/\C^\times$ for representations $V$ of $\C^\times$, and which does not depend on the presentation.
The lemma applies to the section $x_1x_2x_1^{-1}x_2^{-1}-1$ of the bundle with the fiber $\mathfrak g$ on $\GL_r^2$.
The bound in the source is half the sum of the positive weights of $\theta$ on $\mathfrak g\oplus\mathfrak g$, which is $\varrho(\theta)$.

Let $\mathbb D$ be the Grothendieck--Serre duality on $\mathrm{Coh}(\Loc_r)$.
The canonical bundles of $\Loc_r$ and of the map $q$ are the determinants of the cochains of $E$ with values in adjoint representations.
They are trivial, because the Euler characteristic of $E$ is zero.
Hence $\mathbb D$ preserves nilpotent singular support, by \cite[Proposition~4.7.2]{AG15} on a smooth chart, it changes the sign of the weights in \eqref{eq:window-condition}, and
\begin{equation}\label{eq:serre-duality}
\mathbb D(\mathbb W_{r,e})=\mathbb W_{r,-e},\qquad\mathbb D(\cF'*\cF'')=\mathbb D(\cF')*\mathbb D(\cF'') .
\end{equation}

\begin{theorem}\label{thm:slopes}
Let $n\ge1$, and fix one of the two orders of slopes, increasing or decreasing.
Consider the sequences $(r_1,e_1),\dots,(r_l,e_l)$ with $r_i\ge1$ and $\sum r_i=n$ whose slopes $e_i/r_i$ are strictly monotone in this order.
\begin{enumerate}
\item\label{it:slopes-sod} For every such sequence, the product
\[
\mathbb W_{r_1,e_1}^{\cN}\otimes\dots\otimes\mathbb W_{r_l,e_l}^{\cN}\longrightarrow\mathrm{Coh}_{\cN}(\Loc_n)
\]
is fully faithful. The images of these functors form a semiorthogonal decomposition, which is linear over the functions on the coarse space of $\Loc_n$.
\item\label{it:slopes-phi} The action of $\varphi$ preserves all $\mathbb W_{r,e}$, and it acts on the images in \ref{it:slopes-sod} through the factors.
\item\label{it:slopes-trace} The products induce an isomorphism in all cohomological degrees
\[
\bigoplus_{(r_1,e_1),\dots,(r_l,e_l)}\ \bigotimes_i H^\bullet\Tr\bigl(\varphi;\Ind\mathbb W_{r_i,e_i}^{\cN}\bigr)\longrightarrow\Vspec_n .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The stack $\Loc_n$ is quasi-smooth with a good moduli space \cite[Theorem~13.2]{Alp13}, and the class of its tangent complex at every closed point is zero as a representation of the stabilizer.
For decreasing slopes, the statement is \cite[Theorem~4.3.3, Example~4.4.5]{BPT26}.
There, the shift of the windows is proportional to the Euler characteristic of $E$ and vanishes.
The slopes of the weights $-e_i$ increase from the subobject to the quotient, and hence the $e_i/r_i$ decrease.
The terms in the source are windows for the Levi subgroup $L=\prod_i\GL_{r_i}$.
We have to identify them with the tensor products of the $\mathbb W_{r_i,e_i}^{\cN}$.
By \cite[Lemma~4.6.4]{AG15}, $\mathrm{Coh}_{\cN}$ of $Z_L/L$ is the tensor product of the categories $\mathrm{Coh}_{\cN}(\Loc_{r_i})$.
The lemma is stated for schemes, and it extends to $Z_L/L$ by smooth descent along the maps $Z_{\GL_{r_i}}\to\Loc_{r_i}$.
Here, the tensor product commutes with the limits, because the categories $\IndCoh_{\cN}(\Loc_{r_i})$ are dualizable \cite[Corollary~8.2.12]{AG15}.
So we have two decompositions of $\mathrm{Coh}_{\cN}(\Loc_L)$: that of the source for the group $L$, and the products of the decompositions for the groups $\GL_{r_i}$.
Both are indexed by the Levi subgroups $L'=\prod_iL'_i$ of $L$ with weights, and a tensor product of windows for the $L'_i$ is contained in the window for $L'$, because weights and bounds add up.
In the source, the terms are ordered by a quadratic norm on the cocharacters, and the order of terms with the same norm is arbitrary \cite[Theorem~3.2.3]{BPT26}.
We take the quadratic norms that are given by the trace forms, so that the one for $L$ is the sum of those for the $\GL_{r_i}$.
If two indices for $L$ are different and the sum of the norms is not smaller for the first one, then the same holds for the norms in one of the factors.
Hence both decompositions are semiorthogonal for the order by the sum of the norms, and since both generate the category, their terms agree.
For $L'=L$, this is the claim.

For increasing slopes, we apply $\mathbb D$.
It is a contravariant equivalence, so that it carries a semiorthogonal decomposition to one with the reversed order of the terms, and by \eqref{eq:serre-duality} it changes the signs of all $e_i$.
In particular, the theorem does not depend on whether the source takes the first factor of a product as the subobject or as the quotient.

(b) The action of $\varphi$ on $\Loc_r$ is an automorphism over the classifying stack of $\GL_r$, because $\varphi$ fixes the origin of $E$.
The intrinsic form of the window condition uses only weights on pull-backs and on the tangent complex, and the function $\theta\mapsto-\frac er\lvert\theta\rvert$ of cocharacters of $\GL_r$.
All of these are preserved by automorphisms over this classifying stack.
The second claim holds because $\varphi$ commutes with products.

(c) The category is the direct sum over the values of $\sum_ie_i$.
For a fixed sum, the semiorthogonal decomposition can be ordered by the values of $\sum_ie_i^2/r_i$ \cite[Theorems~3.2.3, 4.1.3 and~4.3.3]{BPT26}, for the norm that is given by the trace form on the cocharacters, and there are finitely many sequences with a given bound for this number.
So $\mathrm{Coh}_{\cN}(\Loc_n)$ is a directed union of subcategories that are stable under $\varphi$ and have finite semiorthogonal decompositions.
On these, the trace is the sum of the traces of the terms \cite[Theorem~3.4]{HSS17}, because the localization sequence of a semiorthogonal decomposition has a section that commutes with $\varphi$.
The trace commutes with filtered colimits \cite[Corollary~4.25]{HSS17} and is multiplicative for tensor products of categories \cite[Section~3.1.2]{GKRV}.
\end{proof}

\subsection{The linear model}\label{subsec:slope-linear-model}

Near a local system with one character, $\Loc_r$ looks like the stack of commuting pairs of matrices.
This linear model has more symmetry, and its sheaves are modules over an algebra.

Let $\mathfrak g$ be the space of $r\times r$ matrices and $\mathfrak g_0\subset\mathfrak g$ the subspace of trace zero.
Let
\[
\mathrm{Com}_r=\{(x_1,x_2)\in\mathfrak g^2\mid[x_1,x_2]=0\}/\GL_r
\]
as a derived stack, and let $\mathrm{Com}_r^0$ be the same stack for $\mathfrak g_0$.
The group $\SL_2(\C)$ acts on both by linear combinations of $x_1$ and $x_2$, because it preserves the commutator.
Since the trace of the commutator is zero, the splitting $\mathfrak g=\C\oplus\mathfrak g_0$ gives
\begin{equation}\label{eq:center}
\mathrm{Com}_r=\C^2\times\operatorname{Spec}\C[\varepsilon]\times\mathrm{Com}_r^0,\qquad\deg\varepsilon=-1 .
\end{equation}
For a product $L=\prod_j\GL_{d_j}$, we define the \emph{window condition for $L$ and the slope $e/r$} by \eqref{eq:window-condition} for the cocharacters $\theta$ of $L$, where $\varrho(\theta)$ is replaced by the sum $\varrho_L(\theta)$ over the pairs of indices in one block.
Products, duality and windows are defined for $\mathrm{Com}_r$ as for $\Loc_r$, with $\mathfrak g^2$ in place of $\GL_r^2$.
We write $\mathbb W_{r,e}$ also for the window in $\mathrm{Coh}(\mathrm{Com}_r)$ when the stack is clear, and $\mathbb W_{r,e}^0$ for the window in $\mathrm{Coh}(\mathrm{Com}_r^0)$.

\begin{lemma}\label{lem:linear-model}
The completions of $\Loc_r$ have the following descriptions.
\begin{enumerate}
\item\label{it:lin-one} The completion of $\Loc_r$ along the local systems with a single character is
\[
\dual E\times\operatorname{Spec}\C[\varepsilon]\times(\mathrm{Com}_r^0)^\wedge ,
\]
where $(\mathrm{Com}_r^0)^\wedge$ is the completion along the pairs of nilpotent matrices. The action of $\varphi$ is the product of its action on $\dual E$, the identity on $\operatorname{Spec}\C[\varepsilon]$, and the action of an element of $\SL_2(\Z)$ on $\mathrm{Com}_r^0$. An object is nilpotent if and only if it is so for the two factors $\operatorname{Spec}\C[\varepsilon]$ and $\mathrm{Com}_r^0$.
\item\label{it:lin-many} Let $\chi_1,\dots,\chi_h\in\dual E$ be pairwise different and $d_1+\dots+d_h=r$. The completion of $\Loc_r$ along the local systems with the characters $\chi_j$ of multiplicities $d_j$ is the product of the completions of the $\mathrm{Com}_{d_j}$ along the pairs of nilpotent matrices. Objects of $\mathbb W_{r,e}$ with support in this set correspond to objects that satisfy the window condition for $\prod_j\GL_{d_j}$ and the slope $e/r$, and they are zero if $ed_j/r\notin\Z$ for some $j$. A product of objects becomes the direct sum of the products over the ways to distribute the characters, with their multiplicities, over the factors.
\end{enumerate}
In \ref{it:lin-many}, the completion of $\mathrm{Com}_r$ at pairs with $h$ different joint eigenvalues of multiplicities $d_j$ has the same description.
\end{lemma}

\begin{proof}
(a) The stack $\Loc_r$ classifies the modules of rank $r$ over the group ring $\C[\Z^2]$.
Consider families of such modules on which the augmentation ideal acts nilpotently modulo nilpotent functions of the base.
These are torsion modules for this ideal, and they depend only on the completion of $\C[\Z^2]$ at it.
The logarithms of two generators of $\Z^2$ identify this completion with $\C[[x_1,x_2]]$.
Since $\log(\gamma\gamma')=\log\gamma+\log\gamma'$, the group $\SL_2(\Z)$ acts linearly on the span of $x_1$ and $x_2$.
So the completion of $\Loc_r$ along the unipotent local systems is that of $\mathrm{Com}_r$ along the pairs of nilpotent matrices, compatibly with $\varphi$.
The singular support at a module lies in its endomorphisms on both sides.
The two identifications differ by a unit of $\C[[x_1,x_2]]$, which commutes with all endomorphisms, so that nilpotency is preserved.

The tensor product with characters defines a map from the product in the statement to $\Loc_r$, where $\dual E\times\operatorname{Spec}\C[\varepsilon]$ is $\Loc_1$ without its automorphisms.
It commutes with $\varphi$.
The class $\varepsilon$ comes from $H^2(E)$, on which $\varphi$ acts as the identity.
An automorphism of $\dual E\times\operatorname{Spec}\C[\varepsilon]$ that fixes $\varepsilon$ is determined by its action on $\dual E$, because the higher terms lie in groups $\mathrm{Ext}^j$ with $j>0$ from the cotangent bundle of the smooth affine variety $\dual E$.
So $\varphi$ acts on this product through the factors.
Near every character, it is an isomorphism onto the completion by the previous paragraph and \eqref{eq:center}, and it is bijective on points.

(b) A module with the given characters is the sum of its parts at the $\chi_j$, also in families over the completion, and the same holds for its submodules.
There are no extensions between parts at different characters.
This gives the product decomposition and the statement on products.
Let $L=\prod_j\GL_{d_j}$.
The intrinsic form of the window condition is a condition on the completions, so that it is the window condition for $L$.
For the scalars of the $j$-th block, $\varrho_L=0$, so that the weight is $-ed_j/r$, which has to be an integer.
The claim on $\mathrm{Com}_r$ has the same proof, with $\C[x_1,x_2]$ in place of $\C[\Z^2]$.
\end{proof}

\subsubsection*{Factorizations}
Let $x_3\in\mathfrak g$ be a third matrix, and let $w=\tr(x_3[x_1,x_2])$, a function on $\mathfrak g^3$.
We let $\C^\times$ act with weight $1$ on $x_3$ and $0$ on $x_1,x_2$, so that $w$ has weight $1$.
In a graded factorization of $w$, we identify the twist by this weight with the shift by two.
The sources below use the weight $2$, and the two conventions are equivalent \cite[Section~2.6.2]{PT22a}.
By Koszul duality, $\mathrm{Coh}(\mathrm{Com}_r)$ is the category of the $\GL_r$-equivariant graded factorizations of $w$ \cite[Theorem~2.3.3]{Tod21}, and nilpotent singular support corresponds to support in the set where $x_3$ is nilpotent \cite[Proposition~2.3.9]{Tod21}.
In the same way, $\mathrm{Coh}(\Loc_r)$ is a category of factorizations on $\GL_r^2\times\mathfrak g$.

For a dominant weight $\mu=(\mu_1\ge\dots\ge\mu_r)$, let $V_\mu$ be the irreducible representation of $\GL_r$ with highest weight $\mu$.
We call $\mu$ \emph{admissible} for $(r,e)$ if all weights of $V_\mu$ satisfy \eqref{eq:window-condition} for all $\theta$.
It suffices that this holds for the highest weight and for the cocharacters $\omega_i$ with $i$ entries $1$ followed by $r-i$ entries $0$, that is,
\begin{equation}\label{eq:admissible}
\mu_1+\dots+\mu_i\le-\frac{ei}r+i(r-i)\qquad\text{for }0\le i\le r,\text{ with equality for }i=r .
\end{equation}
Indeed, a dominant $\theta$ is a combination of the $\omega_i$ with nonnegative coefficients for $i<r$, and $\varrho$ is additive on dominant cocharacters.
The lower bounds are the upper bounds for $-\theta$.
We call $\mu$ \emph{interior} if the inequality is strict for $0<i<r$.

Let $U$ be the direct sum of the $V_\mu$ over the admissible $\mu$, and let
\[
\mathcal M=\bigl(\End(U)\otimes\cO(\mathfrak g^3)\bigr)^{\GL_r},\qquad\mathcal Z=\cO(\mathfrak g^3)^{\GL_r} .
\]
The algebra $\mathcal M$ is finite over the finitely generated algebra $\mathcal Z$, and it has finite global dimension \cite[Theorem~1.6.1]{SVdB15}.
Under Koszul duality, $\mathbb W_{r,e}$ corresponds to the factorizations with terms $V_\mu\otimes\cO(\mathfrak g^3)$ for admissible $\mu$, by \cite[Lemma~4.2.2]{BPT26} and the argument in the proof of \cite[Lemma~3.4]{PT22b}.
The equivariant maps from $U\otimes\cO(\mathfrak g^3)$ identify the finite sums of the $V_\mu\otimes\cO(\mathfrak g^3)$ and their direct summands with the finitely generated projective $\mathcal M$-modules.
So $\mathbb W_{r,e}$ is the category $\mathrm{MF}^{\mathrm{gr}}(\mathcal M,w)$ of the graded factorizations of $w$ by finitely generated projective $\mathcal M$-modules.
Let $\mathcal M^0$ and $\mathcal Z^0$ be the same algebras for $\mathfrak g_0^3$.
Then $\mathcal M=\mathcal M^0\otimes\cO(\C^3)$ with $w\in\mathcal M^0$, and $\mathbb W_{r,e}^0=\mathrm{MF}^{\mathrm{gr}}(\mathcal M^0,w)$.
The support of an object is its support on $\operatorname{Spec}\mathcal Z$ or $\operatorname{Spec}\mathcal Z^0$.

\begin{lemma}\label{lem:faces}
Let $k=\gcd(r,e)$ and $0<i<r$.
If equality holds in \eqref{eq:admissible} for an admissible weight and $i$, then $i$ is a multiple of $r/k$.
In particular, all admissible weights are interior if $k=1$.
More generally, if \eqref{eq:window-condition} is an equality for some $\theta$ and $l$ and $k=1$, then $\theta$ is a scalar. For the window condition for $\GL_r^h$ with $h\ge1$ and $k=1$, equality implies that $\theta$ is central in $\GL_r^h$.
\end{lemma}

\begin{proof}
The left-hand side of \eqref{eq:admissible} is an integer, so that equality implies that $r$ divides $ei$.
For the last claim, let $\theta$ be dominant and not scalar, and let $\omega_i$ with $0<i<r$ occur in it with a positive coefficient.
The pair $x$ lies in the centralizer of $\theta$.
So the center of this centralizer, a torus that contains the $\omega_i$ that occur in $\theta$, acts on $\cF_x$, and $l$ is the value of $\theta$ at a weight of this torus.
This weight satisfies \eqref{eq:window-condition} for all these $\omega_i$.
Hence equality for $\theta$ implies equality for $\omega_i$, and $ei/r$ is an integer.
This is impossible for $k=1$.
For $\GL_r^h$, we apply this argument to the cocharacters $\omega_i$ in each block.
\end{proof}

\subsection{The category of one slope}\label{subsec:one-slope}

We state the main result of this section.
Let $r\ge1$ and $e\in\Z$, let $k=\gcd(r,e)$, and write $(r,e)=k(r_0,e_0)$.
Let
\[
\mathcal A_k=\cO(\dual E^k)\otimes\Lambda(\varepsilon_1,\dots,\varepsilon_k),\qquad\deg\varepsilon_i=-1 ,
\]
with the action of the symmetric group $S_k$ by simultaneous permutations.
For the linear model, we replace $\dual E$ by $\C^2$.

\begin{theorem}\label{thm:one-slope}
With this notation, the following statements hold.
\begin{enumerate}
\item\label{it:one-rigid} The category $\mathbb W_{r_0,e_0}^0$ is equivalent to $D^b(\C)$. Its indecomposable object $X^0$ is unique up to shifts, and it has a unique $\SL_2(\C)$-equivariant structure.
\item\label{it:one-coprime} Let $\mathcal X_{r_0,e_0}\in\mathrm{Coh}_{\cN}(\Loc_{r_0})$ be the object that corresponds to $\cO_{\dual E}\boxtimes\C[\varepsilon]\boxtimes X^0$ under \cref{lem:linear-model}~\ref{it:lin-one}. Then $\cF\mapsto\cF\otimes X^0$ is an equivalence
\[
\mathrm{QCoh}\bigl(\dual E\times\operatorname{Spec}\C[\varepsilon]\bigr)\simeq\Ind\mathbb W_{r_0,e_0}^{\cN}
\]
that commutes with $\varphi$, where $\varphi$ acts on the left by push-forward along its action on $\dual E$.
\item\label{it:one-generator} Let $\mathcal X_{r,e}$ be the $k$-th power of $\mathcal X_{r_0,e_0}$ for the product $*$. It is a compact generator of $\Ind\mathbb W_{r,e}^{\cN}$, and
\[
H^\bullet\End\bigl(\mathcal X_{r,e}\bigr)=\mathcal A_k\rtimes S_k .
\]
The equivariant structure of $X^0$ gives an isomorphism of $\mathcal X_{r,e}$ with its image under $\varphi$. The induced action on $\mathcal A_k\rtimes S_k$ is the action of $\varphi$ on $\dual E^k$ and fixes $S_k$ and the $\varepsilon_i$. A symmetric function on $\dual E^r$, that is, a function on the coarse space of $\Loc_r$, acts on $\mathcal X_{r,e}$ by the function on $\dual E^k$ that is obtained by repeating each of the $k$ characters $r_0$ times.
\end{enumerate}
The same statements hold for the linear model, with $\C^2$ in place of $\dual E$ and any element of $\SL_2(\C)$ in place of $\varphi$.
\end{theorem}

We call the objects in \ref{it:one-rigid} and \ref{it:one-coprime} for all coprime $(r_0,e_0)$ the \emph{generators}.
We choose the shift of $X^0$ for each $(r_0,e_0)$ once and for all, and for $r_0=1$ we take $X^0=\C$ in degree zero.
We do not claim that $\End(\mathcal X_{r,e})$ is quasi-isomorphic to its cohomology.

The proof occupies \cref{subsec:restriction,subsec:rigidity,subsec:periodic,subsec:external,subsec:count}.
It has the following steps.
Products of generators have the stated endomorphisms, by a computation of weights on flag varieties (\cref{subsec:restriction}).
Their complement has a trivial Serre functor and is detected by its Hochschild homology (\cref{subsec:rigidity}).
To show that nothing is left, we count.
The sum of the periodic cyclic homologies over all sequences of slopes in an interval of length one is the cohomology of a space that is related to the Hilbert scheme of points of $\C^3$.
Its dimension is the number of plane partitions, and the products of generators account for all of it (\cref{subsec:periodic,subsec:external,subsec:count}).

\subsection{Restriction and induction}\label{subsec:restriction}

We compute the right adjoint of the product by weights.
Let $L=\prod_i\GL_{r_i}\subset\GL_r$ be a group of block diagonal matrices with the Lie algebra $\mathfrak l$, and let $P\supset L$ be the group of block triangular matrices that preserves the subspaces spanned by the first blocks.
Let $\mathfrak p$ be its Lie algebra, $\mathfrak n$ the nilpotent radical, and $N=\dim\mathfrak n$.
Let $m=p_*q^*$ be the product for $P$, from $\mathrm{Coh}(Z_L/L)$ to $\mathrm{Coh}(\Loc_r)$.
We fix a cocharacter $\theta$ of the center of $L$ whose entries decrease strictly from block to block.
So $\theta$ has positive weights on $\mathfrak n$, and the sum of these weights is $\varrho(\theta)$.

For $\cF\in\mathrm{Coh}(\Loc_r)$, let
\[
\mathcal R(\cF)=\cO(L^2)\otimes^L_{\cO(\GL_r^2)}\cF ,
\]
an object of $\mathrm{Coh}(Z_L/L)$ through the projection $\mathfrak g\to\mathfrak l$ to the block diagonal part of the equation $x_1x_2x_1^{-1}x_2^{-1}-1=0$.
On factorizations, this is the restriction from $\GL_r^2\times\mathfrak g$ to $L^2\times\mathfrak l$.
Indeed, we first restrict the equation to $L^2$, which restricts the factorization to $L^2\times\mathfrak g$, and then apply \cite[Lemma~2.4.4]{Tod21} to the projection $\mathfrak g\to\mathfrak l$, whose dual is the inclusion $\mathfrak l\subset\mathfrak g$.
Hence $\mathcal R$ preserves nilpotent singular support.
Let $\mathcal R_{\max}(\cF)$ be the part of $\mathcal R(\cF)$ on which $\theta$ has the weight $-\frac er\lvert\theta\rvert+\varrho(\theta)$, the largest one allowed by \eqref{eq:window-condition}.
Let $\mathbb W_L\subset\mathrm{Coh}(Z_L/L)$ be the subcategory given by the window condition for $L$ and the slope $e/r$.
It contains the external products of objects of the $\mathbb W_{r_i,er_i/r}$, and it is zero if one of the $er_i/r$ is not an integer.

\begin{lemma}\label{lem:restriction}
With $L$, $P$, $\mathfrak n$, $N$, $m$, $\theta$ and $\mathbb W_L$ as above, let $\cF\in\mathbb W_{r,e}$. The object
\[
m^R(\cF)=\mathcal R_{\max}(\cF)\otimes\det(\mathfrak n)^{-1}[-N]
\]
lies in $\mathbb W_L$, and $\Hom(m(\cF'),\cF)=\Hom(\cF',m^R(\cF))$ for all $\cF'\in\mathbb W_L$.
If $\cF$ is nilpotent, then so is $m^R(\cF)$.
The same holds for the linear model.
\end{lemma}

\begin{proof}
By adjunction, $\Hom(m(\cF'),\cF)=\Hom(\cF',q_*p^!\cF)$.
Since $\theta$ is central in $L$ and has the weight $-\frac er\lvert\theta\rvert$ on $\cF'$, only the part of $q_*p^!\cF$ of this weight matters.
We factor $p$ as
\[
Z_P/P\xrightarrow{\;p_1\;}\bigl(P^2\times_{\mathfrak g}\{0\}\bigr)/P\xrightarrow{\;p_2\;}Z_{\GL_r}/P\xrightarrow{\;p_3\;}Z_{\GL_r}/\GL_r
\]
and consider the highest weights of $\theta$.
\begin{itemize}
\item The map $p_3$ is smooth with tangent space $\mathfrak g/\mathfrak p\simeq\mathfrak n^*$, so that $p_3^!=p_3^*\otimes\det(\mathfrak n)[N]$.
\item The map $p_2$ is the base change of the regular immersion $P^2\subset\GL_r^2$ with normal bundle $(\mathfrak g/\mathfrak p)^{\oplus2}$, so that $p_2^!=p_2^*\otimes\det(\mathfrak n)^{-2}[-2N]$.
\item On $P^2$, the components of the equation in $\mathfrak g/\mathfrak p$ vanish. So $p_1^!\cF''$ is the complex of maps from $\C$ to $\cF''$ over the exterior algebra on $(\mathfrak g/\mathfrak p)^*$ in degree $-1$. It is filtered by $\cF''\otimes\Sym^i(\mathfrak g/\mathfrak p)[-2i]$. Since $\mathfrak g/\mathfrak p$ has negative weights, the natural map $p_1^!\cF''\to\cF''$ is an isomorphism on the highest weight.
\item The functor $q_*$ takes the derived invariants of the unipotent radical, computed by cochains with values in $\Lambda(\mathfrak n^*)$. Since $\mathfrak n^*$ has negative weights, the map from the invariants to the module is an isomorphism on the highest weight.
\item The functions on $P^2$ have weights $\le0$, and those of weight zero are the functions on $L^2$. So by Nakayama's lemma, the part of highest weight of $\cO(P^2)\otimes^L_{\cO(\GL_r^2)}\cF$ is that of $\mathcal R(\cF)$.
\end{itemize}
The twists and shifts add up to $\det(\mathfrak n)^{-1}[-N]$, and $\det(\mathfrak n)^{-1}$ has the weight $-\varrho(\theta)$.
By \eqref{eq:window-condition} and Nakayama's lemma, $\mathcal R(\cF)$ has no larger weights than $-\frac er\lvert\theta\rvert+\varrho(\theta)$.
Hence $-\frac er\lvert\theta\rvert$ is the highest weight of $q_*p^!\cF$, and its part of this weight is the object $m^R(\cF)$ of the statement.

It lies in $\mathbb W_L$.
Indeed, let $\theta'$ be a cocharacter of $L$ that commutes with $x'\in L^2$, and let $l$ be a weight of $\theta'$ on $\mathcal R_{\max}(\cF)_{x'}$.
For large $a$, we apply \eqref{eq:window-condition} to $\cF_{x'}$ and the cocharacter $a\theta+\theta'$, which gives
\[
a\Bigl(-\frac er\lvert\theta\rvert+\varrho(\theta)\Bigr)+l\le-\frac er\bigl(a\lvert\theta\rvert+\lvert\theta'\rvert\bigr)+a\varrho(\theta)+\langle\det\mathfrak n,\theta'\rangle+\varrho_L(\theta') .
\]
So the weights $l-\langle\det\mathfrak n,\theta'\rangle$ of $\theta'$ on $m^R(\cF)_{x'}$ are at most $-\frac er\lvert\theta'\rvert+\varrho_L(\theta')$.
The lower bound follows with $-\theta'$ in place of $\theta'$.
The statement on nilpotent objects holds because $\mathcal R$ preserves them.
\end{proof}

By duality, $m$ also has a left adjoint $m^L=\mathbb D\,m^R\,\mathbb D$ on the windows.
It is given by the part of $\mathcal R(\cF)$ of the lowest weight that \eqref{eq:window-condition} allows.

\begin{lemma}\label{lem:mackey}
Let $L$, $P$, $m$ and $\mathbb W_L$ be as in \cref{lem:restriction}, and let $\cF\in\mathbb W_L$.
\begin{enumerate}
\item\label{it:mackey-window} The product $m(\cF)$ lies in $\mathbb W_{r,e}$.
\item\label{it:mackey-pieces} Let $L=\GL_{r_0}^k$ and $(r,e)=k(r_0,e_0)$ with coprime $r_0$ and $e_0$. Then $m^Rm(\cF)$ has a finite filtration with the graded pieces $\sigma^*\cF$ for $\sigma\in S_k$, each once and without shift, where $S_k$ permutes the factors of $L$.
\end{enumerate}
The same holds for the linear model.
\end{lemma}

\begin{proof}
The idea is to compute the weights on a push-forward from the flag variety $\mathcal B=\GL_r/P$ by local cohomology along the cells of a torus action.

(a) Let $\theta$ be any cocharacter of $\GL_r$, and let $x$ be a commuting pair whose entries commute with $\theta$.
Then $m(\cF)_x=R\Gamma(\mathcal B,\mathcal V)$, where $\mathcal V$ is the complex on $\mathcal B$ that is obtained from $q^*\cF$ by base change to $x$.
It is bounded above with coherent cohomology.
Let $P'$ be a point of $\mathcal B$, that is, a conjugate of $P$, with Levi quotient $L'$ and nilpotent radical $\mathfrak n'$, and let $\mathfrak p'$ be its Lie algebra.
The derived fiber of $\mathcal V$ at $P'$ is zero if $x\notin P'^2$.
Otherwise, it has a finite filtration with the pieces
\begin{equation}\label{eq:flag-fiber}
\Lambda^i\bigl((\mathfrak g/\mathfrak p')^*\oplus(\mathfrak g/\mathfrak p')^*\bigr)[i]\otimes\Lambda^j(\mathfrak n'^*)[j]\otimes\cF_x .
\end{equation}
The first factor is the conormal space of $P'^2$ in $\GL_r^2$ at $x$.
The second one comes from the equation in $\mathfrak p'$ in place of $\mathfrak l'$, and in the third one, $x$ stands for its image in $L'^2$.

The fixed points of $\theta$ on $\mathcal B$ form finitely many components $F$.
Let $C_F$ be the set of the points that $\theta(a)$ moves to $F$ for $a\to0$.
These cells are locally closed, they are affine bundles over the $F$, and they form a filtration of $\mathcal B$ by closed unions.
So $R\Gamma(\mathcal B,\mathcal V)$ is filtered by the local cohomologies $R\Gamma_{C_F}(\mathcal V)$.
At a point of $F$, let $T^+$ and $T^-$ be the parts of the tangent space of $\mathcal B$ with positive and negative weights.
The tangent space of $C_F$ is that of $F$ plus $T^+$, and the normal space is $T^-$.
Hence $R\Gamma_{C_F}(\mathcal V)$ is filtered by the complexes
\begin{equation}\label{eq:local-cohomology}
R\Gamma\bigl(F,\mathcal V|_F\otimes\Sym^i(T^{+*})\otimes\Sym^j(T^-)\otimes\det T^-\bigr)[-\dim T^-] .
\end{equation}
The symmetric powers with $i+j>0$ have negative weights.

Let $P'\in F$.
Then $\theta$ is a cocharacter of $P'$, and we regard it as one of $L'$.
Let $c_+$ and $c_-$ be the sums of the absolute values of the positive and of the negative weights of $\theta$ on $\mathfrak n'$.
Since $(\mathfrak g/\mathfrak p')^*\simeq\mathfrak n'$, the largest weights on the factors in \eqref{eq:flag-fiber} are $2c_+$, $c_-$ and, by assumption, at most $-\frac er\lvert\theta\rvert+\varrho_{L'}(\theta)$.
The weight of $\det T^-$ is $-c_+$.
So all weights of \eqref{eq:local-cohomology} are at most
\[
-\frac er\lvert\theta\rvert+\varrho_{L'}(\theta)+c_++c_-=-\frac er\lvert\theta\rvert+\varrho(\theta) ,
\]
because the roots of $\GL_r$ are those of $L'$ and the weights of $\mathfrak n'$ and $\mathfrak n'^*$.
With $-\theta$ in place of $\theta$, we obtain the lower bound in \eqref{eq:window-condition}.

(b) Now let $\theta$ be the cocharacter of the center of $L$ used in \cref{lem:restriction}.
We apply the computation in (a) to $\mathcal R(m(\cF))$, where $x$ varies in $L^2$, and determine the contributions of the highest weight.
For them, the weight of $\theta$ on $\cF_x$ must be the largest one allowed in $\mathbb W_{L'}$.
By \cref{lem:faces} for $L'\simeq\GL_{r_0}^k$, this implies that $\theta$ is central in $L'$.
So $L'$ is contained in the centralizer $L$ of $\theta$, and $L'=L$ for reasons of dimension.
Hence $P'$ is the parabolic subgroup that is obtained from $P$ by a permutation $\sigma$ of the blocks.
Its component $F$ is a point, because $L\subset P'$.

For this point, the highest weight occurs in \eqref{eq:flag-fiber} and \eqref{eq:local-cohomology} exactly once.
Let $\mathfrak n'_\pm\subset\mathfrak n'$ be the parts of positive and negative weights, of the dimensions $N_\pm$.
The factors are $\det(\mathfrak n'_+)^2$ in degree $-2N_+$, $\det(\mathfrak n'_-)^{-1}$ in degree $-N_-$, $\det(T^-)=\det(\mathfrak n'_+)^{-1}$ with the shift $[-N_+]$, and $\cF$ with permuted factors.
Since $\mathfrak n\simeq\mathfrak n'_+\oplus(\mathfrak n'_-)^*$ as a representation of $L$, the product of the determinants is $\det\mathfrak n$, and the total shift is $[2N_++N_--N_+]=[N]$.
So the contribution of $\sigma$ to $\mathcal R_{\max}(m(\cF))$ is $\sigma^*\cF\otimes\det(\mathfrak n)[N]$.
The claim follows from \cref{lem:restriction}.
\end{proof}

We apply \cref{lem:mackey} to powers of a generator.
We assume \cref{thm:one-slope}~\ref{it:one-rigid} and~\ref{it:one-coprime} for $(r_0,e_0)$, which we prove in \cref{subsec:count} by induction on the rank.
Besides the nilpotent object $\mathcal X_{r_0,e_0}$, we use the object $X=\cO_{\dual E}\boxtimes\C\boxtimes X^0$ of $\mathbb W_{r_0,e_0}$, where $\C$ is the residue field of $\C[\varepsilon]$.
In the linear model, we write $X$ for the same object with $\C^2$ in place of $\dual E$.
Its endomorphisms are $\cO(\dual E)[\xi]$ with $\deg\xi=2$.

\begin{lemma}\label{lem:endomorphisms}
Let $(r_0,e_0)$ be coprime, and assume that \cref{thm:one-slope}~\ref{it:one-rigid} and~\ref{it:one-coprime} hold for $(r_0,e_0)$.
Then
\[
\begin{aligned}
H^\bullet\End(X^{*k})&=\cO(\dual E^k)[\xi_1,\dots,\xi_k]\rtimes S_k,\\
H^\bullet\End\bigl(\mathcal X_{r,e}\bigr)&=\mathcal A_k\rtimes S_k .
\end{aligned}
\]
The inclusion of $\cO(\dual E^k)$ and the $\xi_i$ or $\varepsilon_i$ is induced by the functor $m$.
The action of $\varphi$ is the one in \cref{thm:one-slope}~\ref{it:one-generator}.
For $a+b=k$, the product functor induces the inclusion of the algebras for $S_a\times S_b\subset S_k$.
The same holds for the linear model with $\C^2$ in place of $\dual E$.
\end{lemma}

\begin{proof}
Let $\cF$ be $X^{\boxtimes k}$ or $\mathcal X_{r_0,e_0}^{\boxtimes k}$, and let $R=H^\bullet\End(\cF)$.
By adjunction and \cref{lem:mackey}, $H^\bullet\End(m(\cF))$ is computed by a filtered complex whose graded pieces have the cohomology $H^\bullet\Hom(\cF,\sigma^*\cF)\simeq R$, one for each $\sigma\in S_k$.
In every degree, $R$ is a free module of finite rank over $\cO(\dual E^k)$, and the connecting maps are linear over this ring.

Let $\mathcal U\subset\dual E^k$ be the set of the $k$-tuples of pairwise different characters.
The map that sends $(\chi_1,\dots,\chi_k)$ to the multiset with each $\chi_i$ taken $r_0$ times is finite, and $\mathcal U$ is the preimage of an open subset $\mathcal V$ of the coarse space.
We show that over $\mathcal V$, $\End(m(\cF))$ is the direct sum of the $\Hom(\cF,\sigma^*\cF)$.

Let $Z^\circ\subset Z_L/L$ be the open part where no character occurs in two blocks.
Over it, extensions of the blocks split canonically, so that it is also an open part of $Z_P/P$, and the direct sum is an \'etale map $\iota\colon Z^\circ\to\Loc_r$.
Every block of a point in the support of $\cF$ has a single character.
So over $\mathcal V$, the support of $q^*\cF$ is contained in $Z^\circ$, and since $p$ is proper,
\[
\Hom\bigl(m(\cF),m(\cF)\bigr)=\Hom\bigl(\cF,\iota^*m(\cF)\bigr)=\Hom\bigl(\mathrm{pr}_1^*\cF,\mathrm{pr}_2^*\cF\bigr)
\]
for the two projections of $Z^\circ\times_{\Loc_r}Z^\circ$ to $Z^\circ$.
A point of this fiber product is a local system with two decompositions $\bigoplus_i\rho_i=\bigoplus_j\rho'_j$ of this kind.
The projections to the summands are polynomials in the holonomies, so that they commute, and the ranks of the $\rho_i\cap\rho'_j$ are locally constant.
Suppose that the point belongs to the supports of $\mathrm{pr}_1^*\cF$ and $\mathrm{pr}_2^*\cF$.
Then all $\rho_i$ and $\rho'_j$ have a single character, and $\rho'_j=\rho_{\sigma(j)}$ for a permutation $\sigma$.
On the open and closed part where this holds, both projections are isomorphisms, and it contributes $\Hom(\cF,\sigma^*\cF)$.
The other parts contribute zero, because there the two supports are disjoint.

Hence over $\mathcal U$, the cohomology is canonically $R|_{\mathcal U}\rtimes S_k$.
Here, $S_k$ acts on $\cF$ by the symmetry of the external product.

In every degree, this has the same rank as the sum of the graded pieces of the filtration.
A nonzero connecting map between the free modules would make the rank smaller at a general point, so that all connecting maps vanish.
Hence $H^\bullet\End(m(\cF))$ is free over $\cO(\dual E^k)$ in every degree.
The complement of $\mathcal U$ in $\dual E^k$ has codimension two, so that a free module is determined by its restriction to $\mathcal U$.
This gives the first claim.
The statements on $\varphi$ and on the product functor can also be checked over $\mathcal U$.
There, the isomorphism of $\cF$ with its image under $\varphi$ is a $k$-th external power, which commutes with $S_k$.
\end{proof}

\subsection{Categories with trivial Serre functor}\label{subsec:rigidity}

We show that a category in which only interior weights occur has a trivial Serre functor, and that such a category is determined by its Hochschild homology.

\begin{lemma}\label{lem:serre}
Let $r\ge2$, and let $\mathcal C$ be a direct summand of $\mathbb W_{r,e}^0$ whose objects are supported at the origin of $\operatorname{Spec}\mathcal Z^0$ and are given by factorizations with interior weights.
If $\mathcal C$ is smooth, then it is smooth and proper, and its Serre functor is the identity.
If moreover $\mathcal C\ne0$, then its Hochschild homology $HH_0(\mathcal C)$ is not zero.
\end{lemma}

\begin{proof}
The complexes of morphisms are finitely generated over $\mathcal Z^0$ and supported at the origin.
Hence $\mathcal C$ is proper.

Let $U'$ be the sum of the $V_\mu$ over the interior $\mu$, and let $\mathcal M'=(\End(U')\otimes\cO(\mathfrak g_0^3))^{\GL_r}$.
The triples in $\mathfrak g_0^3$ that are not irreducible form a set of codimension at least two, and the stabilizer of an irreducible triple consists of scalars.
So for the group $\mathrm{PGL}_r$, which has the same invariants, $\mathcal Z^0$ is Gorenstein of dimension $2(r^2-1)$ \cite[Theorem~4.1.7]{SVdB15}.
By \cite[Proposition~4.4.4]{SVdB15}, applied to the representations $V_\mu$ and $V_{\mu'}^\vee$ of $\SL_r$ for each pair of interior weights, $\mathcal M'$ is a Cohen--Macaulay module over $\mathcal Z^0$.
The hypothesis of that proposition is that the sum of the highest weights of $V_\mu$ and $V_{\mu'}^\vee$ is strongly critical.
This means that its values at the cocharacters $\omega_i$ with $0<i<r$ are smaller than $2i(r-i)$, which follows from the strict inequalities in \eqref{eq:admissible} for $\mu$ and $\mu'$.
The trace form $(a,b)\mapsto\tr(ab)$ defines a map of bimodules $\mathcal M'\to\Hom_{\mathcal Z^0}(\mathcal M',\mathcal Z^0)$.
It is an isomorphism over the irreducible triples, and hence everywhere, because both sides are reflexive.
Since $\mathcal M'$ is Cohen--Macaulay and $\mathcal Z^0$ has finite injective dimension, the derived dual can be computed term by term.
For factorizations $\cF,\cF'$ with interior weights, this gives
\[
R\Hom_{\mathcal Z^0}\bigl(\Hom(\cF,\cF'),\mathcal Z^0\bigr)\simeq\Hom(\cF',\cF),
\]
naturally in both objects.

The canonical module of $\mathcal Z^0$ is $\mathcal Z^0$ with the twist by the determinant of $\mathfrak g_0^3$ \cite[Theorem~11.18]{Has15}.
We apply this theorem to the projection $\mathrm{PGL}_r\times\C^\times\to\C^\times$, which includes the grading.
The character of the source is trivial, because it is the determinant of the adjoint representation of $\mathrm{PGL}_r$.
For this, we also need that the triples that are not irreducible have an image of codimension at least two in the spectrum of $\mathcal Z^0$.
For $\mathfrak g^3$, the spectrum of the invariants has the dimension $2r^2+1$, and the sums of triples of the ranks $r_1$ and $r_2$ form a set of dimension $2r_1^2+2r_2^2+2$, so that the codimension is $4r_1r_2-1\ge3$.
This determinant has the weight $r^2-1$ for the grading, because $x_3$ has weight $1$.
For factorizations, this twist is a shift by $2(r^2-1)$, which cancels the shift by the dimension in local duality at the origin.
So the dual of $\Hom(\cF,\cF')$ is $\Hom(\cF',\cF)$ for $\cF,\cF'\in\mathcal C$, naturally, and the Serre functor is the identity.

For a smooth and proper category with trivial Serre functor, the Hochschild homology is isomorphic to the Hochschild cohomology without a shift.
If $\mathcal C\ne0$, then the identity is a nonzero class in Hochschild cohomology of degree zero.
\end{proof}

\begin{lemma}\label{lem:rigid}
Let $\mathcal C$ be a smooth and proper category that is closed under direct summands and has a trivial Serre functor.
If $HH_\bullet(\mathcal C)=\C$, in degree zero, then $\mathcal C\simeq D^b(\C)$.
\end{lemma}

\begin{proof}
The idea is that the exchange of the two factors of $\mathcal C\otimes\mathcal C$ has to be isomorphic to the identity.
Let $s$ be this exchange.
The category of endofunctors of $\mathcal C\otimes\mathcal C$ is smooth and proper with trivial Serre functor.
Hence
\[
\Hom(\mathrm{id},s)\simeq HH_\bullet(\mathcal C\otimes\mathcal C;s)\simeq HH_\bullet(\mathcal C)=\C,\qquad
\Hom(\mathrm{id},\mathrm{id})\simeq HH_\bullet(\mathcal C\otimes\mathcal C)=\C .
\]
By Serre duality for endofunctors, the composition $\Hom(s,\mathrm{id})\otimes\Hom(\mathrm{id},s)\to\Hom(\mathrm{id},\mathrm{id})$ is a perfect pairing.
So there are maps $\mathrm{id}\to s\to\mathrm{id}$ with composite $1$.
Since $s$ is invertible, $\End(s)=\C$, and the other composite is a nonzero idempotent, that is, $1$.
Hence $s\simeq\mathrm{id}$.

It follows that $\cF\otimes\cF'\simeq\cF'\otimes\cF$ in $\mathcal C\otimes\mathcal C$ for all objects $\cF,\cF'$ of $\mathcal C$.
We apply $\Hom(\cF,-)$ to the first factor and obtain
\[
\Hom(\cF,\cF)\otimes\cF'\simeq\Hom(\cF,\cF')\otimes\cF .
\]
Let $\cF$ and $\cF'$ be indecomposable.
By the theorem of Krull and Schmidt, $\cF'$ is a shift of $\cF$.
So every object is a sum of shifts of $\cF$.

Let $R=H^\bullet\End(\cF)$ and $d=\dim R$, and suppose that $d>1$.
Let $f\ne0$ be a homogeneous element of the graded radical that is annihilated by the radical from the right.
Then the multiplication $a\mapsto fa$ on $R$ has rank one, so that the complex of maps from $\cF$ to the cone of $f$ has cohomology of dimension $2d-2$.
This is a multiple of $d$.
Hence $d=2$ and $R=\C[f]/f^2$.
Let $i$ be the degree of $f$.
A higher operation on $n\ge3$ copies of $f$ has the degree $ni+2-n$, which would have to be $0$ or $i$.
Then $i$ would be $\frac{n-2}n$ or $\frac{n-2}{n-1}$, which is not an integer.
So $\End(\cF)$ is quasi-isomorphic to $\C[f]/f^2$, which is not smooth.
This is a contradiction, and hence $R=\C$.
\end{proof}

\subsection{Graded and periodic factorizations}\label{subsec:periodic}

The count in \cref{subsec:count} concerns factorizations without grading.
We compare the two kinds and compute the periodic cyclic homology of the part generated by $X^{*k}$.

Let $\varpi$ be a variable of degree two.
For a category $\mathcal C$, we write $\mathcal C_{\mathrm{per}}=\mathcal C\otimes\C[\varpi^{\pm1}]$, a category with a two-periodic shift.
Let $\mathrm{MF}(\mathcal M,w)$ be the two-periodic category of factorizations of $w$ by finitely generated projective $\mathcal M$-modules without grading, and $\mathbb W_{r,e}^{\mathrm{per}}$ this category for the algebra $\mathcal M$ of $(r,e)$.
For a mixed complex $C$ with the differentials $\delta$ of degree $1$ and $B$ of degree $-1$, the \emph{periodic cyclic homology} is $HP=H(C((\hbar)),\delta+\hbar B)$.
For two-periodic categories, it is a $\Z/2$-graded vector space over $\C((\hbar))$, and $\dim HP$ is its total dimension.

\begin{lemma}\label{lem:periodic}
Let $\mathcal M$ be an algebra of finite global dimension with a grading by nonnegative weights that is finite over a finitely generated graded central subalgebra.
Let $w$ be a central element of weight one that is not a zero divisor.
\begin{enumerate}
\item\label{it:per-equivalence} The functor $\mathrm{MF}^{\mathrm{gr}}(\mathcal M,w)_{\mathrm{per}}\to\mathrm{MF}(\mathcal M,w)$ is an equivalence up to direct summands.
\item\label{it:per-polynomial} For graded variables $y_1,\dots,y_h$, the category $\mathrm{MF}(\mathcal M[y_1,\dots,y_h],w)$ is generated by the objects $\cF\otimes\C[y_1,\dots,y_h]$ with $\cF\in\mathrm{MF}(\mathcal M,w)$. The same holds with grading, and for Laurent polynomials.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Gamma=\mathcal M/w$.
Since $\mathcal M$ has finite global dimension, every factorization is the image of a finitely generated $\Gamma$-module under the stabilization functor from the derived category of $\Gamma$.
This also holds with grading.
So it suffices to generate the derived categories of finitely generated modules.

(b) Let $M_1$ be a finitely generated $\Gamma[y]$-module, $M_2\subset M_1$ a finitely generated $\Gamma$-submodule that generates it, and $M_{2,i}=\sum_{j\le i}y^jM_2$.
For large $i$, there is an exact sequence
\[
0\to M_{2,i-1}[y]\to M_{2,i}[y]\to M_1\to0 ,
\]
because the associated graded module of the filtration is finitely generated.
This works with any grading of $y$, and \ref{it:per-polynomial} follows by induction on $h$.
Modules over Laurent polynomials are localizations of modules over polynomials.

(a) For graded factorizations $\cF$ and $\cF'$, the complex of maps without grading is the sum over $i$ of the complexes of graded maps from $\cF$ to the twist of $\cF'$ by $i$, which is $\cF'[2i]$.
So the functor is fully faithful.
Let $M_1$ be a finitely generated $\Gamma$-module with generators $a_1,\dots,a_h$.
Let a homogeneous element $c\in\Gamma$ of weight $i$ act on $M_1[y^{\pm1}]$ as $cy^i$, and let $M_2$ be the $\Gamma[y]$-submodule generated by the $a_j$.
With $y$ of weight one, $M_2$ is a finitely generated graded module without $y$-torsion, and $M_2/(y-1)=M_1$.
By the argument for \ref{it:per-polynomial}, $M_2$ is generated by modules $M_3[y]$ with graded $\Gamma$-modules $M_3$.
The functor that sets $y=1$ sends $M_3[y]$ to $M_3$.
Hence $M_1$ is generated by graded modules.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $\mathcal C$ be a category, and let $\mathcal P$ be a polynomial algebra with generators of even degrees.
\begin{enumerate}
\item\label{it:desc-per} If $\mathcal C_{\mathrm{per}}$ is smooth over $\C[\varpi^{\pm1}]$, then $\mathcal C$ is smooth.
\item\label{it:desc-poly} If $\mathcal C\otimes\mathcal P$ is smooth, then $\mathcal C$ is smooth.
\item\label{it:desc-hp} If $\mathcal C$ is smooth and proper, then $\dim HP\bigl((\mathcal C\otimes\mathcal P)_{\mathrm{per}}\bigr)=\dim HH_\bullet(\mathcal C)$.
\item\label{it:desc-window} In the linear model, $\mathbb W_{r,e}^0$ is smooth, and $(\mathbb W_{r,e}^0\otimes\cO(\C^3))_{\mathrm{per}}\simeq\mathbb W_{r,e}^{\mathrm{per}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathcal C^e$ be the category of bimodules over $\mathcal C$ and $\Delta\in\mathcal C^e$ the diagonal bimodule.
Smoothness means that $\Delta$ is compact.

(a) For a bimodule $K$, the maps from $\Delta_{\mathrm{per}}$ to $K_{\mathrm{per}}$ over $\C[\varpi^{\pm1}]$ are the maps from $\Delta$ to $\bigoplus_iK[2i]$.
The maps from $\Delta$ to $K$ are a natural direct summand.
If $\Delta_{\mathrm{per}}$ is compact, then they commute with direct sums in $K$.

(b) The bimodule $\Delta\otimes\mathcal P$ is compact over $\mathcal C^e\otimes\mathcal P\otimes\mathcal P$.
We apply $-\otimes^L_{\mathcal P\otimes\mathcal P}\C$ for the augmentation.
By the Koszul resolution, $\mathcal P\otimes^L_{\mathcal P\otimes\mathcal P}\C$ is an exterior algebra with zero differential.
So the tensor product of $\Delta$ with this algebra is compact over $\mathcal C^e$, and $\Delta$ is a direct summand of it.

(c) A smooth category has a generator, so that we may replace $\mathcal C$ by the differential graded algebra of its endomorphisms, which is again smooth and proper.
Its Hochschild homology is finite-dimensional, and the spectral sequence from it to periodic cyclic homology degenerates \cite[Theorem~5.4]{Kal16}.
The mixed complex of $\mathcal C$ is equivalent to a differential $\sum_{j\ge1}u^jB_j$ on $HH_\bullet(\mathcal C)[[u]]$.
The degeneration implies that the first nonzero $B_j$ vanishes, and there are finitely many, because $HH_\bullet(\mathcal C)$ is finite-dimensional.
So the mixed complex of $\mathcal C$ is quasi-isomorphic to $HH_\bullet(\mathcal C)$ with $B=0$.
By the K\"unneth theorem for mixed complexes, that of $(\mathcal C\otimes\mathcal P)_{\mathrm{per}}$ is a finite sum of copies of that of $\mathcal P$, one for each element of a basis of $HH_\bullet(\mathcal C)$.
By the theorem of Hochschild, Kostant and Rosenberg and the Poincar\'e lemma, $HP$ of a polynomial algebra is $\C((\hbar))$.

(d) For $r=1$, $\mathbb W_{1,e}^0=D^b(\C)$, and the claims hold.
For $r\ge2$, the second claim is \cref{lem:periodic}, because $\mathcal M=\mathcal M^0\otimes\cO(\C^3)$.
Let $\mathcal H_r$ be the quotient by $\GL_r$ of the set of the $(v,x_1,x_2,x_3)\in\C^r\times\mathfrak g^3$ for which $v$ generates $\C^r$ under the $x_i$.
It is a smooth quasi-projective variety, and the category $\mathrm{MF}(\mathcal H_r,w)$ is smooth over $\C[\varpi^{\pm1}]$ \cite[Theorem~8.1.1]{Pre11}.
By \cite[Theorem~1.1]{PT22a}, $\mathbb W_{r,e}^{\mathrm{per}}$ is a term of a semiorthogonal decomposition of it if $0\le-e<r$.
The tensor product with the determinant gives $\mathbb W_{r,e}^{\mathrm{per}}\simeq\mathbb W_{r,e-r}^{\mathrm{per}}$, so that this category is smooth for all $e$.
The first claim follows from \ref{it:desc-per} and \ref{it:desc-poly}.
\end{proof}

\begin{proposition}\label{prop:periodic-generated}
Let $A$ be a differential graded algebra with an algebraic action of $\C^\times$ and
\[
H^\bullet(A)=\cO\bigl((\C^3)^k\bigr)\rtimes S,\qquad S=S_{k_1}\times\dots\times S_{k_h}\subset S_k ,
\]
where the three coordinates of each factor $\C^3$ have the degrees $0,0,2$ and the weights $1,1,-2$, and $S$ has weight zero.
Then $\dim HP(A_{\mathrm{per}})$ is the number of conjugacy classes of $S$.
\end{proposition}

\begin{proof}
The idea is to restrict to weight zero, where the filtration by degree is finite-dimensional, and to remove all pieces except the first one by the Cartan homotopy formula.
Let $C$ be the Hochschild complex of $A$ with its mixed structure.

\emph{Weight zero.}
The weight is a derivation of $A$.
By the Cartan formula, the multiplication by $\hbar$ times the weight on $(C((\hbar)),\delta+\hbar B)$ is homotopic to zero by a homotopy that preserves weights.
So the part of nonzero weight is contractible, and $HP$ is computed by the part $C_0$ of weight zero.

\emph{The filtration.}
The truncations $\tau^{\le2i}A$ induce an increasing exhaustive filtration $F_i$ of $C_0$ by mixed subcomplexes.
As a filtered complex of representations of $\C^\times$, $A$ is the sum of its cohomology, with indices $i\ge0$, and of contractible pieces.
Hence $F_{-1}\simeq0$, and the graded piece $i$ is the part of weight zero and degree $i$ in the third coordinates of the Hochschild complex of $H^\bullet(A)$.
Its cohomology consists of the invariant differential forms on the fixed sets of the elements of $S$, with a total number of $i$ third coordinates and their differentials and $2i$ other coordinates and differentials.
So it is finite-dimensional and lies in the degrees from $2i-3k$ to $2i$.
By homotopy transfer, we may replace $C_0$ by the sum of the cohomologies of the graded pieces and $\delta+\hbar B$ by a differential $\mathcal D=\sum_{j\ge0}\hbar^j\mathcal D_j$ that preserves the filtration, with $\mathcal D_j$ of degree $1-2j$.
The sum is finite on every element, because the degrees are at least $-3k$.

\emph{The pieces.}
The piece $i=0$ has a basis given by the conjugacy classes of $S$, in degree zero, and $B=0$ on it.
For $i>0$, the degree in the third coordinates is a derivation that acts as the nonzero number $i$.
By the Cartan formula, $HP$ of the piece is zero.
Hence $HP(F_i/F_0)=0$ for all $i$.
Since $F_i/F_0$ is finite-dimensional, this also holds with $\C[\hbar^{\pm1}]$ in place of $\C((\hbar))$.

\emph{The union.}
It remains to show that $HP(Q)=0$ for $Q=C_0/F_0$.
This does not follow from the vanishing for all $i$ alone, because Laurent series do not commute with infinite unions.
An element of $\hbar^jQ^i$ has the total degree $i+2j$, and $\mathcal D$ raises it by one.
For a fixed total degree and $j\ge j_0$, only finitely many $j$ occur.
So a cocycle in the periodic complex of $Q$ is a sum of cocycles $a_n\in Q[\hbar^{\pm1}]$ of total degrees $n$, and every power of $\hbar$ occurs in finitely many of them.
We claim that there is a constant $c_0$ such that every cocycle $a\in Q[\hbar^{\pm1}]$ whose lowest power is $\hbar^{j_0}$ is $\mathcal D(a')$ for an element $a'$ whose lowest power is at least $\hbar^{j_0-c_0}$.

Let $n$ be the total degree of $a$.
Its components lie in the $Q^i$ with $i\le n-2j_0$.
Let $i_1\ge0$ be the smallest number with $2i_1+2-3k>n-2j_0$.
Then $C_0/F_{i_1}$ has no cohomology in degrees up to $n-2j_0$.
So we can remove the image of $a$ in $C_0/F_{i_1}$ by coboundaries, beginning with the lowest power of $\hbar$.
This uses only powers at least $j_0$ and ends, because the degrees are bounded below.
Hence we may assume that $a\in(F_{i_1}/F_0)[\hbar^{\pm1}]$, and $a=\mathcal D(a')$ with $a'$ in the same complex.
The complex $F_{i_1}/F_0$ has no cohomology in degrees larger than $2i_1$.
So we can also remove the components of $a'$ in degrees larger than $\max(2i_1,n-2j_0)$.
By the choice of $i_1$, this maximum is at most $n-2j_0+3k$ if $i_1>0$, and at most $\max(0,n-2j_0)$ with $n-2j_0\ge-3k$ if $i_1=0$.
So the powers of $\hbar$ in $a'$ are at least $j_0-c_0$ for a constant $c_0$ that depends only on $k$.

We apply the claim to each $a_n$.
Every power of $\hbar$ occurs in finitely many of the resulting elements, so that their sum exists and bounds the given cocycle.
Hence $HP(Q)=0$, and $HP(C_0)=HP(F_0)$ has the stated dimension.
\end{proof}

We apply \cref{prop:periodic-generated} to the algebras $\bigotimes_i\End(X_i^{*k_i})$ for objects $X_i$ of the linear model as in \cref{subsec:restriction}.
By \cref{lem:endomorphisms}, their cohomology has the required form, where the third coordinates are the $\xi_i$.
The action of $\C^\times$ comes from the diagonal matrices in $\GL_3(\C)$ with the weights $1,1,-2$, which act on $(x_1,x_2,x_3)$ and preserve $w$.
Since $\End(X^0)=\C$, the object $X^0$ has an equivariant structure.

\subsection{The complement of the products of generators}\label{subsec:external}

Let $k\ge2$.
We show that in the linear model, $\mathbb W_{r,e}$ is the sum of the part generated by $X^{*k}$ and a part to which \cref{lem:serre} applies.
We first treat the windows $\mathbb W_L$ for block diagonal groups.

\begin{lemma}\label{lem:external}
Let $\mathcal M_1$ and $\mathcal M_2$ be two of the algebras $\mathcal M$ of the linear model, or finite tensor products of such algebras, with the functions $w_1$ and $w_2$.
The category $\mathrm{MF}(\mathcal M_1\otimes\mathcal M_2,w_1+w_2)$ is generated by external products, also with grading.
If $\cF_i$ generates the category for $\mathcal M_i$, then an object $\cF$ with $\Hom(\cF_1\boxtimes\cF_2,\cF)=0$ is zero.
\end{lemma}

\begin{proof}
The algebra $\mathcal M_1\otimes\mathcal M_2$ is defined like $\mathcal M$, for a product of general linear groups, so that it has finite global dimension by \cite[Theorem~1.6.1]{SVdB15}.
If $w_i=0$ for exactly one $i$, then $\mathcal M_i$ is a polynomial ring, and the first claim is \cref{lem:periodic}~\ref{it:per-polynomial}.
If $w_1=w_2=0$, then $\mathcal M_1\otimes\mathcal M_2$ is a polynomial ring, which generates the category and is an external product.
Otherwise, we first show that $w_1$ and $w_2$ act by zero.
The terms of a factorization are direct summands $P=p(V\otimes\cO)$, where $V$ is a representation and $p$ is an equivariant idempotent, of degree zero in the graded case.
Let $\xi$ be the invariant vector field that scales the third matrix of the first factor.
It has weight zero, and it multiplies $w_1$ by $1$ and $w_2$ by $0$.
Let $\nabla=p\,\xi$ be the induced derivative on $P$, where $\xi$ acts on $V\otimes\cO$ through the second factor.
It satisfies $\nabla(fm)=\xi(f)m+f\,\nabla(m)$, and it preserves the grading.
Let $\delta$ be the differential.
Then $[\nabla,\delta]$ is linear over $\cO$, and $[\delta,[\nabla,\delta]]=[\nabla,\delta^2]=\xi(w_1+w_2)=w_1$.
So $w_1$ is homotopic to zero on every factorization, and so is $w_2$.
So every factorization $\cF$ is a direct summand of the iterated cone of $w_1$ and $w_2$ on it.
On the terms of $\cF$, which are projective, $w_1,w_2$ is a regular sequence.
Indeed, $w_i\ne0$ acts injectively on $\mathcal M_i$, which consists of matrices over a polynomial ring.
Since tensor products over $\C$ are exact, $w_1$ is injective on $\mathcal M_1\otimes\mathcal M_2$, and $w_2$ is injective on $\mathcal M_1/(w_1)\otimes\mathcal M_2$.
So the Koszul resolution shows that the iterated cone is isomorphic to $\cF/(w_1,w_2)\cF$ in the derived category of factorizations with finitely generated terms, which is $\mathrm{MF}(\mathcal M_1\otimes\mathcal M_2,w_1+w_2)$, since the global dimension is finite.
The square of the differential of $\cF/(w_1,w_2)\cF$ is zero, and its terms are finitely generated modules over $\Gamma_1\otimes\Gamma_2$ with $\Gamma_i=\mathcal M_i/w_i$.
It is an extension of the image by the kernel of its differential, which have the differential zero.

It remains to show that the derived category of finitely generated modules over $\Gamma_1\otimes\Gamma_2$ is generated by external products.
Let $\mathcal T$ be the subcategory that they generate, which is closed under direct summands.
We show by Noetherian induction that $\mathcal T$ contains all modules that are supported on $Z_1\times Z_2$, for closed subsets $Z_i$ of the spectra of the centers of the $\Gamma_i$, which are invariant in the graded case.
Such a module has a finite filtration whose pieces are modules over $\Lambda=\overline\Gamma_1\otimes\overline\Gamma_2$, where the $Z_i$ can be assumed integral, and $\overline\Gamma_i$ is the quotient of the restriction of $\Gamma_i$ to $Z_i$ by its nilpotent radical.
Over a dense open subset of $Z_i$, $\overline\Gamma_i$ is separable over its center, and the center is finite \'etale over a regular scheme.
So there are functions $s_i\ne0$ on $Z_i$, homogeneous in the graded case, such that $\Lambda$ has finite global dimension after inverting $s=s_1s_2$.

Let $K$ be a finitely generated module over $\Lambda$.
In the graded case, $K$ is graded, and a free module is a finite sum of shifts of $\Lambda$, which are external products.
We choose a resolution of $K$ by finitely generated free modules and stop at a step that is at least this dimension.
Since free modules belong to $\mathcal T$, it suffices to treat the last kernel $N$, which becomes projective after inverting $s$.
Let $\pi\colon Q\to N$ be a surjection from a finitely generated free module.
It splits after inverting $s$, and in the graded case, the part of degree zero of a splitting is again a splitting.
Clearing denominators, we obtain a map $g\colon N\to Q$ with $\pi g=s^b$ for some $b$.
In the graded case, $g$ and $s^b$ are maps of degree zero to shifts of $Q$ and $N$.
The kernel and the cokernel of $s^b$ on $N$ have finite filtrations whose pieces are killed by $s_1$ or by $s_2$.
So they belong to $\mathcal T$ by induction, and $s^b$ is an isomorphism from $N$ to $N$, or to its shift, in the quotient of the derived category by $\mathcal T$.
It factors through $Q$, or through its shift, which is zero in the quotient.
Hence $N$ is zero there, and it belongs to $\mathcal T$.

For the last claim, the functor $\cF'\mapsto\Hom(\cF_1\boxtimes\cF',\cF)$ vanishes on $\cF_2$, and hence on all objects.
For fixed $\cF'$, the same argument applies to the first factor.
So $\cF$ is orthogonal to all external products.
\end{proof}

\begin{proposition}\label{prop:complement}
Let $k\ge2$ and $(r,e)=k(r_0,e_0)$ with coprime $r_0$ and $e_0$.
Assume that \cref{thm:one-slope}~\ref{it:one-rigid} holds for $(r_0,e_0)$, which in the linear model implies~\ref{it:one-coprime} by \cref{lem:periodic}~\ref{it:per-polynomial}.
Assume also that in the linear model, $X^{*k'}$ generates the category $\mathbb W_{k'r_0,k'e_0}$ for all $k'<k$.
Then there is a smooth and proper category $\mathcal K$ whose Serre functor is trivial such that
\[
\dim HP\bigl(\mathbb W_{r,e}^{\mathrm{per}}\bigr)=p(k)+\dim HH_\bullet(\mathcal K) ,
\]
where $p(k)$ is the number of partitions of $k$.
If $\mathcal K=0$, then the category $\mathbb W_{r,e}$ in the linear model is generated by $X^{*k}$.
\end{proposition}

\begin{proof}
By \eqref{eq:center}, $X^{*k}$ is the external product of an object $S$ of $\mathbb W_{r,e}^0$ and the structure sheaf of $\C^2$ tensored with the residue field of $\C[\varepsilon]$.
On factorizations, this is $S\otimes\cO(\C^3)$.
Let $\mathcal K\subset\mathbb W_{r,e}^0$ be the subcategory of the objects $\cF$ with $\Hom(S,\cF)=0$.

\emph{Step 1. A semiorthogonal decomposition.}
By \cref{lem:endomorphisms}, $H^\bullet\End(X^{*k})$ has finite global dimension, and $\Hom(X^{*k},\cF)$ is finitely generated over it for every $\cF$, because it is so over $\mathcal Z$, which acts through $\End(X^{*k})$.
So the subcategory $\langle X^{*k}\rangle$ generated by $X^{*k}$ has a right adjoint projection, and the same holds for $S$ and for periodic factorizations.
By \cref{lem:periodic}, all categories are generated by objects $\cF\otimes\cO(\C^3)$, and the projections are compatible with $-\otimes\cO(\C^3)$.
So the orthogonal complement of $X^{*k}$ in $\mathbb W_{r,e}^{\mathrm{per}}$ is generated by $\mathcal K\otimes\cO(\C^3)$.

\emph{Step 2. The objects of $\mathcal K$ are supported at the origin.}
Let $\cF\in\mathbb W_{r,e}^{\mathrm{per}}$ with $\Hom(X^{*k},\cF)=0$.
We first show that the support of $\cF$ lies in the image of the critical points of $w$, which is the symmetric power $\Sym^r(\C^3)$ of joint eigenvalues.
This image is closed, because the set of critical points is closed and invariant.
So it suffices that every $f\in\mathcal Z$ that vanishes at the critical points acts nilpotently on $\cF$.
We forget the action of $\GL_r$.
As in the proof of \cref{lem:external}, now with the coordinate vector fields, the partial derivatives of $w$ are homotopic to zero on $\cF$.
By the Nullstellensatz, a power $f^N$ lies in the ideal that they generate, so that $f^N=[\delta,h]$ for an endomorphism $h$ of the terms.
The group $\GL_r$ is reductive, and it acts rationally on the endomorphisms, with $\delta$ and $f^N$ invariant.
So we can replace $h$ by its invariant part, and $f^N$ is zero on $\cF$ also as an equivariant factorization.
Suppose that the support of $\cF$ contains a point $q=\sum_jd_jq_j$ with at least two different $q_j\in\C^3$.
The iterated cone $\cF'$ of $\cF$ on generators of the maximal ideal of $q$ is not zero by Nakayama's lemma, it is orthogonal to $X^{*k}$, and it depends only on the completion at $q$.
Let $L=\prod_j\GL_{d_j}$.
By \cite[(3.8) and its proof]{PT22b}, the category of factorizations in $\mathbb W_{r,e}^{\mathrm{per}}$ completed at $q$ is, up to direct summands, that for $\mathbb W_L^{\mathrm{per}}$ completed at $(d_jq_j)_j$.
The source allows any number of points and writes the proof for two of them.
We go through its steps for all points at once.
Let $\mathfrak g=\mathfrak l\oplus\mathsf U$, where $\mathsf U$ consists of the off-diagonal blocks.

First, we split the function $w$.
The periodic categories have no grading, and $w$ is invariant under $\SL_3(\C)$.
So we can assume that the third coordinates of the $q_j$ are different, and near $q$, that $x_3$ is block diagonal with blocks $Z_j$ without common eigenvalues.
If $x_1$ and $x_2$ have the blocks $(X_{ij})$ and $(Y_{ij})$, then $w$ is the sum of the functions for the single points and of the terms $\tr\bigl(X_{ij}(Y_{ji}Z_i-Z_jY_{ji})\bigr)$ with $i\ne j$.
The maps $Y_{ji}\mapsto Y_{ji}Z_i-Z_jY_{ji}$ are invertible, so that these terms form a nondegenerate quadratic form on $\mathsf U\oplus\mathsf U$.
By Kn\"orrer periodicity, the factorizations for $L$ and for $\GL_r$ near $q$ correspond to each other, up to direct summands.

Second, we compare the windows.
A Koszul resolution shows that the weights of corresponding factorizations differ by weights of the exterior algebra of $\mathsf U$.
Since $\mathsf U$ is self-dual, the weights of $\theta$ on this algebra lie between $-(\varrho(\theta)-\varrho_L(\theta))$ and $\varrho(\theta)-\varrho_L(\theta)$.
So the window for $L$ is mapped to the window for $\GL_r$.

Third, every object of the window for $\GL_r$ is a direct summand of an object in the image.
In the source, this follows from the semiorthogonal decompositions of the two categories of all factorizations into products of windows.
Their terms are compared for one cocharacter of $L$ at a time, and this argument applies to any number of blocks.
In particular, $d_j=k_jr_0$ for integers $k_j$.
So $\cF'$ corresponds to an object $\cF''\ne0$ of this completion that is supported at the closed point.

We determine the object of this completion that corresponds to $X^{*k}$.
On factorizations, a product is the push-forward from triples of matrices with a flag that they preserve, twisted by the character $\det(\mathfrak g^{\vartheta>0})^\vee$ and a shift, where the cocharacter $\vartheta$ defines the flag \cite[(2.39) and~(2.40)]{PT22b}.
Near $q$, a linear coordinate of the triple has disjoint sets of eigenvalues for the different $q_j$.
So the flag is the direct sum of its intersections with the corresponding generalized eigenspaces.
Since $X^{\boxtimes k}$ is supported on the $k$-tuples of points of $\C^3$, each of the $k$ blocks lies in one of these eigenspaces.
By base change, the completion of $X^{*k}$ is the direct sum over the ways to distribute the $k$ blocks over the $q_j$, with $k_j$ blocks at $q_j$.
For one distribution, the commutative diagram after \cite[(3.14)]{PT22b}, which holds for every cocharacter of $L$ by \cite[Proposition~2.5]{Tod21b}, identifies the push-forward for $\GL_r$ with that for $L$, up to a shift and the twist by $\det(\mathsf U^{\vartheta>0})^\vee$.
This is the quotient of the twists by $\det(\mathfrak g^{\vartheta>0})^\vee$ and $\det(\mathfrak l^{\vartheta>0})^\vee$ in the two products.
So the summand is $\boxtimes_jX^{*k_j}$ up to a shift.

Hence $\cF''$ is orthogonal to the completion of $\boxtimes_jX^{*k_j}$.
Let $\mathcal M_L$ be the algebra for $\mathbb W_L$ and $\mathcal Z_L$ the algebra of the invariant functions for $L$, as in \cref{subsec:slope-linear-model}.
We regard $\cF''$ as a factorization over $\mathcal M_L$ whose terms need not be finitely generated.
For a factorization $P$ by finitely generated projective $\mathcal M_L$-modules, the morphisms from the completion of $P$ to $\cF''$ are the morphisms from $P$ to $\cF''$ over $\mathcal M_L$.
By \cref{lem:external} and the assumption for $k_j<k$, which passes to periodic factorizations by \cref{lem:periodic}, $\boxtimes_jX^{*k_j}$ generates the category of these $P$.
The $P$ are compact generators of the derived category of all factorizations over $\mathcal M_L$, because $\mathcal M_L$ is noetherian and has finite global dimension \cite[Sections~3.6 and~3.11, Theorem~2]{Pos11}.
So $\cF''$ is zero over $\mathcal M_L$, and so is its tensor product with the completion of $\mathcal Z_L$, which is flat.
Powers of generators of the maximal ideal act by zero on $\cF''$, so that $\cF''$ is a direct summand of its iterated cone on these powers.
The tensor product with the completion does not change this cone.
Indeed, the cohomology of the Koszul complex of these powers on a finitely generated module over the completion is killed by a power of the maximal ideal, and the tensor product over $\mathcal Z_L$ with the completion does not change such modules.
Hence $\cF''=0$, which is a contradiction.
Hence the support of $\cF$ lies in the small diagonal $\C^3$.
For $\cF=\cF_0\otimes\cO(\C^3)$ with $\cF_0\in\mathcal K$, this means that $\cF_0$ is supported at the origin.

\emph{Step 3. The objects of $\mathcal K$ have interior weights.}
Let $\cF\in\mathcal K$.
The weights of $\mathcal M^0$ for the grading are nonnegative, and its part of each weight is finite over the part of $\mathcal Z^0$ of weight zero.
Completing each weight separately at the maximal ideal of the origin in this part gives again a graded algebra.
Since $\cF$ is supported at the origin, it is given by a graded factorization over this completion, and the complexes of morphisms do not change.
The properties of $\mathcal Z^0$ and $\mathcal M'$ in the proof of \cref{lem:serre} pass to the completion, so that this lemma also applies to such factorizations.
The quotient of the completion by its graded radical is a product of copies of $\C$, one for each admissible $\mu$.
Hence we can choose the factorization \emph{minimal}, that is, the components of the differential between terms with the same $V_\mu$ vanish at the origin.
A minimal factorization that is contractible is zero, because the identity is $[\delta,h]$ for some $h$ and vanishes modulo the radical.

Suppose that an admissible weight that is not interior occurs, with equality in \eqref{eq:admissible} for $i$.
By \cref{lem:faces}, $i=k'r_0$ with $0<k'<k$.
Let $L$ be the group with the blocks $k'r_0$ and $(k-k')r_0$, and take $\theta=\omega_i$ in \cref{lem:restriction}.
The restriction of $V_\mu$ to $L$ has the highest weight for $\theta$ exactly on the irreducible representation of $L$ with highest weight $\mu$.
We first show that $m^R(\cF\otimes\cO(\C^3))=0$, before any completion.
By \cref{lem:restriction} and the associativity of products,
\[
\Hom\bigl(X^{*k'}\boxtimes X^{*(k-k')},m^R(\cF\otimes\cO(\C^3))\bigr)=\Hom\bigl(X^{*k},\cF\otimes\cO(\C^3)\bigr)=0 .
\]
The object $m^R(\cF\otimes\cO(\C^3))$ belongs to the window category for $L$, which is the category in \cref{lem:external} for the two blocks.
So by this lemma and the assumption for $k'$ and $k-k'$, it is zero.
Hence $\mathcal R_{\max}(\cF\otimes\cO(\C^3))$ is contractible.
It is $\mathcal R^0_{\max}(\cF)\otimes\cO(\C^3)$, where $\mathcal R^0_{\max}$ is defined in the same way by the restriction from $\mathfrak g_0^3$ to $(\mathfrak l\cap\mathfrak g_0)^3$, because the scalar matrices are a direct summand of both $\mathfrak g$ and $\mathfrak l$ and have the weight zero.
Setting the coordinates of $\C^3$ equal to zero, we see that $\mathcal R^0_{\max}(\cF)$ is contractible, and so is its completion.

We compute this completion with the minimal factorization.
It consists of the terms with equality for $i$, and the components of the differential between them.
The components between terms with the same $V_\mu$ vanish at the origin.
The center of the algebra for $L$ is finite over $\mathcal Z$, and the origin is the only point over the origin.
So the quotient of the completed algebra for $L$ by its graded radical is again a product of copies of $\C$, one for each representation of $L$ that occurs.
So this factorization is also minimal.
Being minimal and contractible, it has no terms.
This is a contradiction.

\emph{Step 4. Conclusion.}
By Step 3 and its dual, the left adjoint $m^L$ of \cref{subsec:restriction} also vanishes on $\mathcal K$, because it is given by the weights with equality in the lower bounds of \eqref{eq:window-condition}.
So $\Hom(\cF,S)=0$ for $\cF\in\mathcal K$, and $\mathbb W_{r,e}^0$ is the orthogonal sum of $\langle S\rangle$ and $\mathcal K$.
By \cref{lem:descent}~\ref{it:desc-window}, $\mathcal K$ is smooth, and \cref{lem:serre} applies to it.
We take periodic categories and tensor with $\cO(\C^3)$.
The part of $S$ has periodic cyclic homology of dimension $p(k)$ by \cref{prop:periodic-generated}, and that of $\mathcal K$ has the dimension $\dim HH_\bullet(\mathcal K)$ by \cref{lem:descent}~\ref{it:desc-hp}.
If $\mathcal K=0$, then $S$ generates $\mathbb W_{r,e}^0$, and $X^{*k}$ generates $\mathbb W_{r,e}$.
\end{proof}

\subsection{The count, and the proof for one slope}\label{subsec:count}

We compare the lower bounds from the previous subsections with the total dimension.
Let $p_3(r)$ be the number of plane partitions of $r$, so that $\sum_rp_3(r)q^r=\prod_{j\ge1}(1-q^j)^{-j}$ by MacMahon's formula.
Let $\mathcal H_r$ be the variety in the proof of \cref{lem:descent}.

\begin{lemma}\label{lem:count}
The total dimension of $HP(\mathrm{MF}(\mathcal H_r,w))$ is $p_3(r)$.
\end{lemma}

\begin{proof}
The critical locus of $w$ on $\mathcal H_r$ is the Hilbert scheme of $r$ points on $\C^3$ \cite[(69)]{Dav16}, and $w=0$ on it, because $w$ is linear in $x_3$.
Let $\phi_w$ be the complex of vanishing cycles of $w$ with coefficients in the constant sheaf on $\mathcal H_r$.
By \cite[Corollary~6.7]{Dav16}, the cohomology with compact supports of the Hilbert schemes with coefficients in $\phi_w$, summed over $r$ and up to twists, is the symmetric algebra of a space with $j$ generators for every $r=j$, all in even degrees.
So its total dimension for $r$ is $p_3(r)$ by MacMahon's formula.
Vanishing cycles commute with Verdier duality up to a shift \cite[Theorem~3.1]{Mas09}, and $\mathcal H_r$ is smooth, so that $\phi_w$ is self-dual up to a shift.
Hence the cohomology without supports has the same total dimension.
By \cite[Theorem~1.1]{Efi12}, which applies to smooth quasi-projective varieties, this is the total dimension of the periodic cyclic homology.
\end{proof}

\begin{proposition}\label{prop:linear-generation}
In the linear model, $\mathbb W_{r_0,e_0}^0\simeq D^b(\C)$ for all coprime $(r_0,e_0)$ with $r_0\ge1$, and $\mathbb W_{kr_0,ke_0}$ is generated by $X^{*k}$ for all $k\ge1$.
\end{proposition}

\begin{proof}
We use induction on the rank $r$.
For $r=1$, $\mathbb W_{1,e}^0=D^b(\C)$.
Let $r\ge2$.
By \cite[Theorem~1.1]{PT22a}, $\mathrm{MF}(\mathcal H_r,w)$ has a semiorthogonal decomposition with one term for every sequence $(r_1,e_1),\dots,(r_h,e_h)$ with $\sum r_i=r$ and
\[
0\le-\frac{e_1}{r_1}<\dots<-\frac{e_h}{r_h}<1 .
\]
Up to a twist by powers of the determinants of the blocks, the term is the category of periodic factorizations for $\bigotimes_i\mathcal M_i$, where $\mathcal M_i$ is the algebra for $(r_i,e_i)$.
In the source, it is the tensor product of the periodic categories for the $\mathcal M_i$, and the two agree by the K\"unneth formula and \cref{lem:external}.
We bound the dimensions of their periodic cyclic homologies from below.

Let $h\ge2$, and let $k_i=\gcd(r_i,e_i)$.
By induction, the objects $X_i$ of the linear model for $(r_i,e_i)/k_i$ are defined.
The cohomology of $\bigotimes_i\End(X_i^{*k_i})$ has finite global dimension.
So the external product of the $X_i^{*k_i}$ generates a subcategory with a right adjoint projection, as in Step 1 of the proof of \cref{prop:complement}.
Its periodic cyclic homology is a direct summand, and it has the dimension $\prod_ip(k_i)$ by \cref{prop:periodic-generated}.

Let $h=1$ and $k=\gcd(r,e)\ge2$.
By induction and \cref{prop:complement}, the dimension is $p(k)+\dim HH_\bullet(\mathcal K)$.

Let $h=1$ and $\gcd(r,e)=1$.
By \cite[Theorem~3.1]{PT22b}, all objects of $\mathbb W_{r,e}^{\mathrm{per}}$ are supported on the small diagonal, so that those of $\mathbb W_{r,e}^0$ are supported at the origin.
By \cref{lem:faces}, all weights are interior.
The category $\mathbb W_{r,e}^0$ is not zero.
Indeed, \cite[Theorem~4.13]{PT22a} gives a nonzero object that is equivariant for a torus, and an object that is zero without the equivariant structure is zero.
By \cref{lem:descent,lem:serre}, it is smooth and proper with trivial Serre functor and $HH_0\ne0$, and the dimension is $\dim HH_\bullet(\mathbb W_{r,e}^0)\ge1=p(1)$.

Periodic cyclic homology is additive in semiorthogonal decompositions \cite[Theorem~3.9]{Efi12}.
By \cref{lem:count},
\[
p_3(r)\ge\sum_{(r_1,e_1),\dots,(r_h,e_h)}\ \prod_ip\bigl(\gcd(r_i,e_i)\bigr) .
\]
The right-hand side is the coefficient of $q^r$ in
\[
\prod_{\substack{\gcd(r_0,e_0)=1\\0\le-e_0<r_0}}\ \prod_{j\ge1}\bigl(1-q^{jr_0}\bigr)^{-1}=\prod_{j\ge1}(1-q^j)^{-j} ,
\]
because every pair $(j,e)$ with $0\le-e<j$ is a multiple of exactly one coprime pair.
So it is equal to $p_3(r)$, and all lower bounds are equalities.
The tensor product with the determinant extends this to all $e$.

If $\gcd(r,e)=1$, then $HH_\bullet(\mathbb W_{r,e}^0)$ has dimension one and is not zero in degree zero.
Hence $\mathbb W_{r,e}^0\simeq D^b(\C)$ by \cref{lem:rigid}.
If $k\ge2$, then $HH_\bullet(\mathcal K)=0$, so that $\mathcal K=0$ by \cref{lem:serre}, and $X^{*k}$ generates $\mathbb W_{r,e}$ by \cref{prop:complement}.
\end{proof}

\begin{proof}[Proof of \cref{thm:one-slope}]
(a) The equivalence is \cref{prop:linear-generation}.
For $g\in\SL_2(\C)$, the object $g^*X^0$ is a shift of $X^0$, and the shift defines a homomorphism $\SL_2(\C)\to\Z$.
It is trivial, because $\SL_2(\C)$ is equal to its commutator subgroup.
So $g^*X^0\simeq X^0$ for all $g$, and the isomorphisms form a central extension of algebraic groups of $\SL_2(\C)$ by $\End(X^0)^\times=\C^\times$.
It splits uniquely, because $\SL_2(\C)$ is simply connected and has no nontrivial characters.

(b) For $r_0=1$, $\mathbb W_{1,e_0}$ is the category of the objects of weight $-e_0$ on $\Loc_1$, which is $\mathrm{Coh}(\dual E\times\operatorname{Spec}\C[\varepsilon])$.
Let $r_0\ge2$, and let $\cF\in\mathbb W_{r_0,e_0}$ on $\Loc_{r_0}$.
By \cref{lem:linear-model}~\ref{it:lin-many}, $\cF$ has no support at local systems with two different characters, because $e_0d/r_0$ is not an integer for $0<d<r_0$.
So $\cF$ is an object on the completion in \cref{lem:linear-model}~\ref{it:lin-one}.
Since it is supported on the closed substack, it is also an object on $\dual E\times\operatorname{Spec}\C[\varepsilon]\times\mathrm{Com}_{r_0}^0$ without completion, with the same window condition.
By Koszul duality and \cref{lem:periodic}~\ref{it:per-polynomial}, applied to $\mathcal M^0$ and the functions on $\dual E\times\C$, it is generated by external products of coherent complexes on $\dual E\times\operatorname{Spec}\C[\varepsilon]$ with objects of $\mathbb W_{r_0,e_0}^0$.
By \ref{it:one-rigid}, $\cF'\mapsto\cF'\otimes X^0$ is an equivalence from $\mathrm{Coh}(\dual E\times\operatorname{Spec}\C[\varepsilon])$ to $\mathbb W_{r_0,e_0}$.
Since $X^0$ is supported at the origin of $\operatorname{Spec}\mathcal Z^0$, it is nilpotent.
The singular support of a coherent object is the support of its graded algebra of endomorphisms \cite[Lemma~4.1.7]{AG15}, which we compute on an affine smooth chart. For $\cF'\otimes X^0$, it is the tensor product of the two algebras, and that of $X^0$ is not zero.
So $\cF'\otimes X^0$ is nilpotent if and only if the singular support of $\cF'$ is zero, that is, if $\cF'$ is perfect, by \ref{in:support}.
This gives the equivalence for the nilpotent parts.

By \cref{lem:linear-model}~\ref{it:lin-one}, $\varphi$ acts as a product.
On $\mathbb W_{r_0,e_0}^0\simeq D^b(\C)$, its action is isomorphic to the identity by the equivariant structure of $X^0$.
On the first factor, it is the push-forward along the action of $\varphi$ on $\dual E$.

(c) We first show that $X^{*k}$ generates $\mathbb W_{r,e}$ on $\Loc_r$.
Its endomorphism algebra has cohomology of finite global dimension by \cref{lem:endomorphisms}.
So $\langle X^{*k}\rangle$ has a right adjoint projection, and it suffices to show that an object $\cF$ with $\Hom(X^{*k},\cF)=0$ is zero.
Otherwise, as in Step 2 of the proof of \cref{prop:complement}, an iterated cone of $\cF$ is a nonzero object that is orthogonal to $X^{*k}$ and depends only on the completion of $\Loc_r$ at a point $\sum_jd_j\chi_j$ of the coarse space.
By \cref{lem:linear-model}~\ref{it:lin-many}, this is also the completion of $\mathrm{Com}_r$ at a point $\sum_jd_jq_j$ with pairwise different $q_j\in\C^2$, compatibly with windows and with $X^{*k}$.
This contradicts \cref{prop:linear-generation}.

Let $S=\mathcal X_{r,e}$, and let $\cF\in\Ind\mathbb W_{r,e}^{\cN}$ with $\Hom(S,\cF)=0$.
For $L=\GL_{r_0}^k$, the functor $m^R$ of \cref{lem:restriction} preserves nilpotent objects and commutes with colimits.
The nilpotent part of $\Ind\mathbb W_L$ is the tensor product of $k$ copies of $\Ind\mathbb W_{r_0,e_0}^{\cN}$, as in the proof of \cref{thm:slopes}~\ref{it:slopes-sod}.
Hence it is generated by $\mathcal X_{r_0,e_0}^{\boxtimes k}$, by \ref{it:one-coprime}.
By adjunction, $m^R(\cF)$ is orthogonal to it, and hence $m^R(\cF)=0$.
So $\Hom(X^{*k},\cF)=\Hom(X^{\boxtimes k},m^R(\cF))=0$, and $\cF=0$.
Since $S$ is coherent, it is compact, and it is a compact generator.
The endomorphisms and the action of $\varphi$ are given by \cref{lem:endomorphisms}.
For the last claim in \ref{it:one-generator}, it suffices to consider $k=1$.
On the completion in \cref{lem:linear-model}~\ref{it:lin-one}, the elements of $\mathcal Z^0$ that vanish at the origin act on $X^0$ by zero, because they are nilpotent on $X^0$ and $\End(X^0)=\C$.
So a function on the coarse space acts on $\mathcal X_{r_0,e_0}$ by its restriction to the local systems with a single character.

For the linear model, the same proof applies with $\C^2$ in place of $\dual E$ and \cref{prop:linear-generation} in place of the first step of (c).
It uses only the action of $\SL_2(\C)$ on $\mathrm{Com}_r$.
\end{proof}

\subsection{The trace in degree zero}\label{subsec:one-slope-trace}

The endomorphism algebra of the generator has no cohomology in positive degrees.
So its trace in degree zero depends only on the algebra $\cO(\dual E^k)\rtimes S_k$.

For $g\in S_k$, let
\[
(\dual E^k)^g_\varphi=\bigl\{(\chi_1,\dots,\chi_k)\in\dual E^k\mid\chi_{g(i)}=\varphi\chi_i\text{ for all }i\bigr\} .
\]
If $g$ has the cycles $(i,g(i),\dots)$ of lengths $k_1,\dots,k_h$, then the components $\chi_i$ for one $i$ in each cycle give an isomorphism
\begin{equation}\label{eq:fixed-locus}
(\dual E^k)^g_\varphi\simeq\prod_{j=1}^h\dual E^{\varphi^{k_j}} .
\end{equation}
The centralizer $C(g)$ of $g$ in $S_k$ acts on this set.
In particular, for a $k$-cycle, $C(g)$ is generated by $g$, which acts on $\dual E^{\varphi^k}$ as $\varphi$.

\begin{proposition}\label{prop:one-slope-trace}
Let $r\ge1$, $e\in\Z$ and $k=\gcd(r,e)$.
The trace of $\varphi$ on $\Ind\mathbb W_{r,e}^{\cN}$ has no cohomology in positive degrees, and there is an isomorphism
\[
H^0\Tr\bigl(\varphi;\Ind\mathbb W_{r,e}^{\cN}\bigr)\simeq\bigoplus_g\cO\bigl((\dual E^k)^g_\varphi\bigr)_{C(g)} ,
\]
where $g$ runs through representatives of the conjugacy classes of $S_k$, and the index denotes coinvariants.
The class of the generator $\mathcal X_{r,e}$ of \cref{thm:one-slope} with the endomorphism $Fg$, for $F\in\cO(\dual E^k)$ and $g\in S_k$, is the restriction of $F$ to $(\dual E^k)^g_\varphi$.
The same holds for the linear model with $\C^2$ in place of $\dual E$ and any $\psi\in\SL_2(\C)$ in place of $\varphi$.
\end{proposition}

\begin{proof}
By \cref{thm:one-slope}~\ref{it:one-generator}, $\mathcal X_{r,e}$ is a compact generator with an isomorphism to its image under $\varphi$, and its endomorphisms have no cohomology in positive degrees.
So by \cref{lem:cocenter}, the trace has no cohomology in positive degrees, and the lemma gives the classes of its endomorphisms and $H^0$ of the trace, as the quotient of $\cO(\dual E^k)\rtimes S_k$ by the span of the elements $ab-\varphi(b)a$.

Since $\varphi$ acts on objects by push-forward along $\chi\mapsto\chi\circ\varphi^{-1}$, it acts on $F\in\cO(\dual E^k)$ by $\varphi(F)(\chi_i)=F(\varphi\chi_i)$.
For $a=Fg$ and $b=F'$, the relation says that $F\cdot(F'(\chi_{g(i)})-F'(\varphi\chi_i))$ times $g$ is zero.
So the class of $Fg$ depends only on the restriction of $F$ to $(\dual E^k)^g_\varphi$.
Here, $\cO((\dual E^k)^g_\varphi)$ is the quotient by these functions, which is reduced because the locus is a diagonalizable group, or a linear subspace for the linear model.
For $b\in S_k$, the relation identifies the classes that are conjugate under $S_k$, because $\varphi$ fixes $S_k$.
This gives the formula.
\end{proof}

The ring of functions $\cO(\dual E^{\varphi^k})$ is the group ring $\C[A_k]$.
We define the classes that occur in \cref{sec:spectral-operators,sec:degree-zero}.

\begin{definition}\label{def:single-cycle}
Let $r\ge1$, $e\in\Z$ and $k=\gcd(r,e)$, and let $f$ be a function on $\dual E^{\varphi^k}$.
Let $g\in S_k$ be the cycle $i\mapsto i+1$ modulo $k$, and let $F$ be a function on $\dual E^k$ with $F(\chi,\varphi\chi,\dots,\varphi^{k-1}\chi)=f(\chi)$ for $\chi\in\dual E^{\varphi^k}$.
The \emph{class of a single cycle} $\bq_{r,e}(f)\in\Vspecz_r$ is the image under \cref{thm:slopes}~\ref{it:slopes-trace} of the class of the generator $\mathcal X_{r,e}$ with the endomorphism $Fg$.
\end{definition}

By \cref{prop:one-slope-trace}, $\bq_{r,e}(f)$ depends only on $f$, and $\bq_{r,e}(f)=\bq_{r,e}(f\circ\varphi)$.
The choice of the shifts of the generators changes the $\bq_{r,e}$ for all $(r,e)$ of one slope by one common sign.
Indeed, an odd shift of $X^0$ multiplies the class of $g$ by $(-1)^k$ times the sign of $g$, which is $-1$ for every cycle of $g$.

\begin{proposition}\label{prop:spectral-sectors}
The classes $\bq_{r,e}(f)$ of one slope $e/r$ commute for the product $*$.
The products in the order of increasing slopes give an isomorphism of vector spaces
\[
\bigotimes_{\text{slopes}}\Sym\Bigl(\bigoplus_{(r,e)}\cO\bigl(\dual E^{\varphi^{\gcd(r,e)}}\bigr)_\varphi\Bigr)\longrightarrow\bigoplus_{n\ge0}\Vspecz_n ,
\]
where the sum is over the vectors $(r,e)$ of the given slope with $r\ge1$, embedded by the maps $\bq_{r,e}$, and the index $\varphi$ denotes coinvariants.
The same holds for the order of decreasing slopes.
Moreover, $H^i(\Vspec_n)=0$ for $i>0$ and all $n$.
\end{proposition}

\begin{proof}
Let $(r_0,e_0)$ be coprime, and let $a+b=k$.
We have $\mathcal X_{ar_0,ae_0}*\mathcal X_{br_0,be_0}=\mathcal X_{kr_0,ke_0}$.
By \cref{lem:endomorphisms}, the product induces the inclusion for $S_a\times S_b\subset S_k$ on $H^0$ of the endomorphisms.
So the product of the classes of $Fg$ and $F'g'$ is the class of $(F\otimes F')(g,g')$.
The permutation in $S_k$ that exchanges the first $a$ and the last $b$ elements conjugates it to $(F'\otimes F)(g',g)$.
Hence classes of one slope commute.

By \eqref{eq:fixed-locus}, the summand of $g$ in \cref{prop:one-slope-trace} is spanned by products of classes of single cycles, one for each cycle of $g$.
If $g$ has $m_j$ cycles of length $j$, then $C(g)$ is the product over $j$ of the wreath products of $\Z/j$ with $S_{m_j}$.
The generator of $\Z/j$ acts on $\dual E^{\varphi^j}$ as $\varphi$, and $S_{m_j}$ permutes the factors.
So the summand of $g$ is $\bigotimes_j\Sym^{m_j}\bigl(\cO(\dual E^{\varphi^j})_\varphi\bigr)$.
The sum of these spaces over $k\ge0$ and over all cycle types is the symmetric algebra of the sum over $j$ of the spaces $\cO(\dual E^{\varphi^j})_\varphi$, where $j$ belongs to the vector $j(r_0,e_0)$.

By \cref{thm:slopes}~\ref{it:slopes-trace}, the products in either order of the slopes induce an isomorphism from the sum of the tensor products of the traces for single slopes to $\Vspec_n$.
These traces have no cohomology in positive degrees.
So $\Vspec_n$ has none, and $\Vspecz_n$ is the sum of the tensor products of the spaces in degree zero.
\end{proof}

The right adjoint of the product separates single cycles from products.

\begin{proposition}\label{prop:restriction-cycles}
Let $(r,e)=k(r_0,e_0)$ with coprime $r_0$ and $e_0$, let $a+b=k$ with $a,b\ge1$, and let $m^R$ be the right adjoint of the product for the blocks $(ar_0,br_0)$ on the categories $\mathbb W^{\cN}$.
It preserves compact objects and induces a map
\[
\begin{aligned}
&H^0\Tr\bigl(\varphi;\Ind\mathbb W_{r,e}^{\cN}\bigr)\\
&\qquad\longrightarrow H^0\Tr\bigl(\varphi;\Ind\mathbb W_{ar_0,ae_0}^{\cN}\bigr)\otimes H^0\Tr\bigl(\varphi;\Ind\mathbb W_{br_0,be_0}^{\cN}\bigr) .
\end{aligned}
\]
\begin{enumerate}
\item\label{it:res-transfer} It sends the class of $Fg$ to the sum of the classes of $\sigma^{-1}Fg\sigma$ over the cosets $\sigma(S_a\times S_b)$ in $S_k$ with $\sigma^{-1}g\sigma\in S_a\times S_b$.
\item\label{it:res-kernel} The intersection of the kernels of these maps for all $a$ and $b$ is the space of the classes $\bq_{r,e}(f)$.
\end{enumerate}
The same holds for the linear model with $\C^2$ in place of $\dual E$ and any $\psi\in\SL_2(\C)$ in place of $\varphi$.
\end{proposition}

\begin{proof}
(a) Let $\mathcal Q$ and $\mathcal Q'$ be the endomorphism algebras of $\mathcal X_{r,e}$ and $\mathcal X_{ar_0,ae_0}\boxtimes\mathcal X_{br_0,be_0}$.
By adjunction, $m^R$ corresponds to the restriction of modules along the map $\mathcal Q'\to\mathcal Q$ that the product induces.
On cohomology, this map is the inclusion $\mathcal A_k\rtimes(S_a\times S_b)\subset\mathcal A_k\rtimes S_k$ by \cref{lem:endomorphisms}.
So $\mathcal Q$ is a free $\mathcal Q'$-module on representatives $\sigma$ of the cosets.
In particular, $m^R$ preserves compact objects.
The elements $\sigma$ have degree zero and are fixed by $\varphi$.
Hence the induced map on traces sends an element of $H^0(\mathcal Q)$ to the trace of the matrix by which it acts on this basis, and this is the formula in \ref{it:res-transfer}.

(b) The group $S_a\times S_b$ contains no $k$-cycle, so that the classes $\bq_{r,e}(f)$ are in all kernels.
Conversely, let $x$ be an element whose component for a permutation $g$ with at least two cycles is not zero.
We choose $a$ and $b$ such that $S_a\times S_b$ contains a conjugate of $g$, and we assume that it contains $g$.
The component of the image at the class of $g$ in $S_a\times S_b$ comes only from the component of $x$ at $g$.
By \ref{it:res-transfer}, it is the transfer from the coinvariants under $C(g)$ to those under $C(g)\cap(S_a\times S_b)$.
This map is injective in characteristic zero, because its composite with the projection to the coinvariants under $C(g)$ is the multiplication by the index.
Hence $x$ is not in the kernel for $(a,b)$.
\end{proof}

In the linear model, the scalars $\C^\times\subset\GL_2(\C)$ also act, because they multiply the commutator by a square.
The object $X^0$ has an equivariant structure for them, since $\End(X^0)=\C$.
So they act on the trace of every $\psi\in\SL_2(\C)$.
By \cref{prop:one-slope-trace}, its part of degree zero consists of functions on linear subspaces of $(\C^2)^k$, and the scalars act through the degree of polynomials.
Hence, in one slope, the elements of weight zero are spanned by the classes of the $g\in S_k$ without a function, and they have the basis given by the partitions of $k$, for every $\psi$.
\section{The spectral algebra and its operators}\label{sec:spectral-operators}

In this section, we determine how functions act on products, and we describe the spectral algebra near the characters of the fiber.
At an orbit of characters, it is a polynomial algebra with explicit generators, and its structure depends on $\varphi$ only through one trace.

\subsection{Traces and functors}\label{subsec:trace-functors}

We collect three facts on traces.
Categories are $\C$-linear, stable and compactly generated, and functors between them preserve colimits.
Let $\Phi$ be an endofunctor of $\mathcal C$.
A compact object $X$ with a map $\alpha\colon X\to\Phi(X)$ has a class $[X,\alpha]$ in the trace of $\Phi$.
Let $F\colon\mathcal C\to\mathcal C'$ be a functor that preserves compact objects, and let $\beta\colon F\Phi\to\Phi'F$ be a natural map.
Then $F$ and $\beta$ induce a map $\Tr(F)$ on traces, which sends $[X,\alpha]$ to $[F(X),\beta\circ F(\alpha)]$ \cite[Sections~3.2 and~3.4]{GKRV}.

The first fact identifies the trace with Hochschild homology, which we use for computations.

\begin{lemma}\label{lem:hochschild}
Let $\mathcal C_0$ be the category of compact objects of $\mathcal C$.
Then $\Tr(\Phi;\mathcal C)$ is the coend $\int^{X\in\mathcal C_0}\Hom(X,\Phi(X))$, that is, the Hochschild homology of $\mathcal C_0$ with coefficients in the bimodule $\Hom(-,\Phi(-))$.
The class $[X,\alpha]$ is the image of $\alpha$, and $\Tr(F)$ is induced by $f\mapsto\beta\circ F(f)$.
\end{lemma}

\begin{proof}
The dual category of $\mathcal C$ is generated by the opposite category of $\mathcal C_0$, with the evaluation $(X,X')\mapsto\Hom(X,X')$, and endofunctors are the objects of its tensor product with $\mathcal C$.
So they are generated by the functors $\Hom(X,-)\otimes X'$ with $X\in\mathcal C_0$.
For such a functor, the trace is $\Hom(X,X')$ by evaluation, and the coend is $\Hom(X,X')$ by the Yoneda lemma.
Both sides preserve colimits in $\Phi$, so that they agree.

The class $[X,\alpha]$ is defined by the identity in $\Hom(X,X)$, followed by $\alpha$, and this is the element $\alpha$ of the term of $X$.
The map $\Tr(F)$ is defined by $\beta$ and the units of the two dualities.
The unit of $\mathcal C$ is the coend of the external products of $X$ with itself over $X\in\mathcal C_0$, and $F$ sends the term of $X$ to the term of $F(X)$ by the identity, which gives the formula.
\end{proof}

The second fact is additivity for functors.

\begin{lemma}\label{lem:additive-functors}
Let $\Phi$ and $\Phi'$ be endofunctors of $\mathcal C$ and $\mathcal C'$, and let all functors $\mathcal C\to\mathcal C'$ below preserve compact objects.
\begin{enumerate}
\item\label{it:add-sequence} Let $F'\to F\to F''$ be a cofiber sequence of functors that is compatible with $\Phi$ and $\Phi'$. Then $\Tr(F)=\Tr(F')+\Tr(F'')$ on cohomology.
\item\label{it:add-permuted} Let $F=\bigoplus_kF_k$ be a finite sum, and let $\beta\colon F\Phi\to\Phi'F$ be a map whose components $F_k\Phi\to\Phi'F_k$ are zero for all $k$. Then $\Tr(F)=0$ on cohomology.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:add-sequence} The sequence is a functor from $\mathcal C$ to the category $\mathcal D$ of the arrows $Y_0\to Y_1$ in $\mathcal C'$.
Let $e_0,e_1,e_2$ be the functors from $\mathcal D$ to $\mathcal C'$ that send the arrow to $Y_0$, to $Y_1$ and to its cofiber.
The functors $Y\mapsto(0\to Y)$ and $e_0$ form a localization sequence, and $e_0$ has the section $Y\mapsto(Y=Y)$, which preserves compact objects.
Their right adjoints are $(Y_0\to Y_1)\mapsto Y_1$ and $Y\mapsto(Y\to0)$.
They preserve colimits and commute with the endofunctor that $\Phi'$ defines on arrows, so that \ref{in:additivity} applies also if $\Phi'$ is not an equivalence.
By \ref{in:additivity}, the cohomology of the trace of $\mathcal D$ is the sum of two copies of that of $\mathcal C'$, embedded by these two functors into $\mathcal D$.
On the images of both functors, $e_1$ is the sum of $e_0$ and $e_2$.
So $\Tr(e_1)=\Tr(e_0)+\Tr(e_2)$, and the claim follows by composition.

\ref{it:add-permuted} The map $\Tr(F)$ is linear in $\beta$, and $\beta$ is the sum of its components $\beta_{lk}\colon F_k\Phi\to\Phi'F_l$.
Let $\epsilon_k$ be the projection of $F$ to $F_k$.
By the relations of the coend in \cref{lem:hochschild}, the maps that $\Phi'(\epsilon_l)\circ\beta\circ\epsilon_k$ and $\beta\circ\epsilon_k\epsilon_l$ induce agree.
For $k\ne l$, the second one is zero, and for $k=l$, $\beta_{kk}=0$ by assumption.
\end{proof}

The third fact concerns functors that permute factors.
We use it for the characters in an orbit of $\varphi$.

\begin{lemma}\label{lem:cyclic}
Let $\nu\ge1$, and let $\Phi_i\colon\mathcal C_{i-1}\to\mathcal C_i$ be functors for $i\in\Z/\nu$.
Let $\Phi_\otimes$ be the endofunctor of $\mathcal C_1\otimes\dots\otimes\mathcal C_\nu$ with
\[
\Phi_\otimes(X_1\boxtimes\dots\boxtimes X_\nu)=\Phi_1(X_\nu)\boxtimes\Phi_2(X_1)\boxtimes\dots\boxtimes\Phi_\nu(X_{\nu-1}),
\]
and let $\Phi=\Phi_\nu\circ\dots\circ\Phi_1$, an endofunctor of $\mathcal C_\nu=\mathcal C_0$.
\begin{enumerate}
\item\label{it:cyc-iso} There is an isomorphism $\Tr(\Phi_\otimes)\simeq\Tr(\Phi)$. For compact $X_i\in\mathcal C_i$ and maps $\alpha_i\colon X_i\to\Phi_i(X_{i-1})$ of degree zero, it sends the class of $X_1\boxtimes\dots\boxtimes X_\nu$ with $\alpha_1\boxtimes\dots\boxtimes\alpha_\nu$ to the class of $X_\nu$ with the composite of $\alpha_\nu$, $\Phi_\nu(\alpha_{\nu-1})$, \dots, $(\Phi_\nu\cdots\Phi_2)(\alpha_1)$.
\item\label{it:cyc-natural} Let $\mathcal C'_i$ and $\Phi'_i$ be further data of this kind, and let $F_i\colon\mathcal C_i\to\mathcal C'_i$ be functors that preserve compact objects, with natural maps $\beta_i\colon F_i\Phi_i\to\Phi'_iF_{i-1}$. Then the isomorphisms in \ref{it:cyc-iso} carry the map that $\bigotimes_iF_i$ and $\bigotimes_i\beta_i$ induce on traces to the map that $F_\nu$ and the composite $F_\nu\Phi\to\Phi'F_\nu$ of the $\beta_i$ induce.
\item\label{it:cyc-endo} If a natural endomorphism of the identity of $\mathcal C_i$ acts on $\Phi_\otimes$ through the factor with the index $i$, then the isomorphism carries its action on $\Tr(\Phi_\otimes)$ to that of the corresponding endomorphism of the functor $\Phi=\Phi_\nu\cdots\Phi_{i+1}\circ\Phi_i\cdots\Phi_1$, inserted between $\Phi_{i+1}$ and $\Phi_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:cyc-iso} By \cref{lem:hochschild}, $\Tr(\Phi_\otimes)$ is the coend over $X_1,\dots,X_\nu$ of the complexes
\[
\Hom\bigl(X_1,\Phi_1(X_\nu)\bigr)\otimes\Hom\bigl(X_2,\Phi_2(X_1)\bigr)\otimes\dots\otimes\Hom\bigl(X_\nu,\Phi_\nu(X_{\nu-1})\bigr),
\]
because the external products of compact objects generate the compact objects of the tensor product.
We take the coend over $X_1$ first.
By the Yoneda lemma, composition induces an isomorphism
\begin{equation}\label{eq:cyclic-yoneda}
\int^{X_1}\Hom\bigl(X_1,\Phi_1(X_\nu)\bigr)\otimes\Hom\bigl(X_2,\Phi_2(X_1)\bigr)\simeq\Hom\bigl(X_2,\Phi_2\Phi_1(X_\nu)\bigr).
\end{equation}
Indeed, both sides preserve colimits in $\Phi_1(X_\nu)$, and for a compact object in its place, this is the Yoneda lemma.
We repeat this for $X_2,\dots,X_{\nu-1}$ and obtain the coend over $X_\nu$ of $\Hom(X_\nu,\Phi(X_\nu))$, which is $\Tr(\Phi)$.
The formula for classes follows, because all maps are given by composition, and no signs occur for maps of degree zero.

\ref{it:cyc-natural} By \cref{lem:hochschild}, the map on $\Tr(\Phi_\otimes)$ is induced by the maps $f_i\mapsto\beta_i\circ F_i(f_i)$ on the factors.
They are compatible with the composition in \eqref{eq:cyclic-yoneda}: for $f_1\colon X_1\to\Phi_1(X_\nu)$ and $f_2\colon X_2\to\Phi_2(X_1)$, the naturality of $\beta_2$ gives
\[
\Phi'_2\bigl(\beta_1\circ F_1(f_1)\bigr)\circ\beta_2\circ F_2(f_2)=\Phi'_2(\beta_1)\circ\beta_2\circ F_2\bigl(\Phi_2(f_1)\circ f_2\bigr),
\]
and $\Phi'_2(\beta_1)\circ\beta_2$ is the composite map $F_2\Phi_2\Phi_1\to\Phi'_2\Phi'_1F_\nu$.
The identity is one of natural maps of complexes, so that it holds in all degrees.

\ref{it:cyc-endo} The endomorphism acts on the factor $\Hom(X_i,\Phi_i(X_{i-1}))$ by composition, and the claim follows from the compatibility with \eqref{eq:cyclic-yoneda}.
\end{proof}

If all $\mathcal C_i$ and $\Phi_i$ are equal, then $\Phi_\otimes$ is the $\nu$-th external power of a functor followed by the cyclic permutation of the factors.

\subsection{Functions act by derivations}\label{subsec:spectral-derivations}

We prove the product rule.
The idea is to write a function as the class of a vector bundle, and to filter this bundle on the stack $\Loc_P$ of extensions.

Let $\cE$ be the tautological bundle on $\Loc_n$, whose fiber at $\rho$ is the fiber of $\rho$ at the origin of $E$.
Since $\varphi$ fixes the origin, there is a canonical isomorphism $\cE\simeq\varphi_*\cE$, and the same holds for the dual $\cE^\vee$.

\begin{lemma}\label{lem:functions-classes}
Let $k\ge1$ and $\gamma\in\Z^2$.
In the trace of $\varphi$ on quasi-coherent sheaves, $\tr\rho(\gamma t^k)$ is the class of $(\cE^\vee)^{\otimes k}$ with the following map: the transpose of $\rho(\gamma)$ on the first factor, followed by the cyclic permutation of the factors and the canonical isomorphism.
In the same way, $\tr\rho(\gamma t^{-k})$ is the class of $\cE^{\otimes k}$ with the map that is given by $\rho(\gamma)$ on the first factor.
\end{lemma}

\begin{proof}
On points, $\varphi$ sends $\rho$ to $\rho\circ\varphi^{-1}$, and $\varphi_*$ is the pull-back along the inverse map $\rho\mapsto\rho\circ\varphi$.
So the canonical isomorphism at a fixed point is a map from the fiber of $\rho$ to that of $\rho\circ\varphi$, and we compose it with the given isomorphism $\rho\circ\varphi\to\rho$.
By \eqref{eq:relation}, $\rho(t)\rho(\gamma)=\rho(\varphi(\gamma))\rho(t)$, so that $\rho(t)$ is an isomorphism from $\rho$ to $\rho\circ\varphi$.
Hence the given isomorphism is $\rho(t)^{-1}$.
It acts on $\cE$ by $\rho(t)^{-1}$ and on $\cE^\vee$ by the transpose of $\rho(t)$.

For matrices $B$ and $C$ and the cyclic permutation $\sigma$ of $k$ factors, the trace of $B^{\otimes k}\circ\sigma\circ(C\otimes1\otimes\dots\otimes1)$ is $\tr(B^kC)$.
So by \ref{in:qcoh}, the two classes are $\tr\bigl((\rho(\gamma)\rho(t)^k)^T\bigr)$ and $\tr(\rho(t)^{-k}\rho(\gamma))$.
\end{proof}

In particular, the class of an object on which the scalars of $\GL_n$ act with the weight $w$ is homogeneous of degree $-w$ in $\rho(t)$.
So the multiplication by $\tr\rho(t)$ lowers the weight by $1$, and it raises the sum of the indices $e$ in a product of classes $\bq_{r,e}(f)$ by $1$.

\begin{theorem}\label{thm:spectral-product-rule}
The multiplication by $\tr\rho(\kappa)$ is a derivation of the algebra $\bigoplus_n\Vspec_n$ for every loop $\kappa$ in $M$.
\end{theorem}

\begin{proof}
The loop $\kappa$ is freely homotopic to $\gamma t^m$ for some $m\in\Z$ and $\gamma\in\Z^2$.
Let $p$ and $q$ be the maps from $\Loc_P$ to $\Loc_n$ and $\Loc_{n_1}\times\Loc_{n_2}$, and let $F=p_*q^*$ be the functor that induces the product (\cref{lem:hall-functor}).
On $\Loc_P$, there is an exact sequence $0\to\cE_1\to p^*\cE\to\cE_2\to0$, where $\cE_1$ and $\cE_2$ are the pull-backs of the tautological bundles of the two factors.
It is compatible with $\varphi$ and with the action of $\Z^2$.

Let $m=0$.
The function $\tr\rho(\gamma)$ on $\Loc_n$ is a natural endomorphism of the identity functor, and its pull-back to $\Loc_P$ is $\tr\rho_1(\gamma)+\tr\rho_2(\gamma)$.
So it acts on the values of $F$ as the sum of the endomorphisms that come from the two factors.
The map that $F$ induces on traces is linear in the map $F\varphi_*\to\varphi_*F$, and the claim follows.

Let $m=k\ge1$.
By \ref{in:qcoh} and \cref{lem:functions-classes}, $\tr\rho(\gamma t^k)$ acts by the map that the functor $(\cE^\vee)^{\otimes k}\otimes-$ induces.
By the projection formula, the composite of $F$ with this functor is $p_*(p^*(\cE^\vee)^{\otimes k}\otimes q^*(-))$.
The bundle $p^*\cE^\vee$ has the subbundle $\cE_2^\vee$ with the quotient $\cE_1^\vee$.
So the $k$-th tensor power is filtered by the number of factors $\cE_2^\vee$, and the graded pieces are the sums of the tensor products for the words of length $k$ in $\cE_1^\vee$ and $\cE_2^\vee$.
The map in \cref{lem:functions-classes} preserves the filtration and permutes the words cyclically.
By \cref{lem:additive-functors}, only the words that are fixed by the cyclic permutation contribute to the trace, and these are the two constant words.
They give the functors $F\circ\bigl((\cE_1^\vee)^{\otimes k}\otimes-\bigr)$ and $F\circ\bigl((\cE_2^\vee)^{\otimes k}\otimes-\bigr)$ with the maps of \cref{lem:functions-classes} for the two factors.
Hence the multiplication by $\tr\rho(\gamma t^k)$ is a derivation.
For $m<0$, we use $\cE$ in place of $\cE^\vee$.
\end{proof}

\subsection{The structure sheaf}\label{subsec:structure-sheaf}

We express the classes $\one_n$ by the classes of cycles of slope zero.
The idea is that the structure sheaf is a direct summand of the generator $\mathcal X_{1,0}^{*n}$ of \cref{thm:one-slope}.

\begin{proposition}\label{prop:structure-sheaf}
In $\bigoplus_n\Vspecz_n$, completed with respect to $n$,
\[
\sum_{n\ge0}\one_n=\exp\Bigl(\sum_{k\ge1}\frac1k\,\bq_{k,0}(1)\Bigr).
\]
The same formula holds for the traces of every $\psi\in\SL_2(\C)$ on the linear models $\mathrm{Com}_n$ of \cref{subsec:slope-linear-model}.
\end{proposition}

\begin{proof}
We write $S=\mathcal X_{1,0}^{*n}$ and show that the structure sheaf $\cO$ of $\Loc_n$ is the direct summand of $S$ of the invariants under $S_n$.
Let $B\subset\GL_n$ be the subgroup of upper triangular matrices, $H$ the diagonal torus, and $p\colon\Loc_B\to\Loc_n$.
Since $\mathcal X_{1,0}$ is the structure sheaf of $\Loc_1$, we have $S=p_*\cO$.
Hence
\[
\Hom(\cO,S)=R\Gamma(\Loc_B,\cO).
\]
On the scheme of pairs of matrices that defines $\Loc_B$, the functions are those for $H$, tensored with functions and exterior powers in the coordinates of the strictly upper triangular part.
The same coordinates occur in the group cohomology.
All these coordinates have weights for $H$ in an open half-space, so that only the functions for $H$ contribute to the invariants.
So $H^\bullet\Hom(\cO,S)=\mathcal A_n$, generated by the unit $u\colon\cO\to p_*\cO$ as a module over the subalgebra $\mathcal A_n$ of $H^\bullet\End(S)=\mathcal A_n\rtimes S_n$.

Over the open set where the $n$ characters are different, $p$ is a Galois covering with the group $S_n$, and $S_n\subset H^0\End(S)$ acts by deck transformations.
So $gu=u$ there for $g\in S_n$, and this holds everywhere, because $H^0\Hom(\cO,S)=\cO(\dual E^n)$ has no torsion.
Let $\pi=\frac1{n!}\sum_{g\in S_n}g$.
Then $u$ is a map from $\cO$ to the summand $\pi S$.
On $H^\bullet\Hom(-,S)$, it induces the isomorphism $H^\bullet\End(S)\pi\to\mathcal A_n$, $a\pi\mapsto au$ for $a\in\mathcal A_n$.
So the cofiber of $u$ has no maps to $S$ in any degree.

The cofiber lies in the window category $\mathbb W_{n,0}^{\cN}$.
Indeed, $\cO$ is perfect, so that its singular support is zero.
Its restriction to a commuting pair of matrices is the exterior algebra of the dual of the Lie algebra of $\GL_n$, whose weights satisfy \eqref{eq:window-condition} for $e=0$.
By \cref{thm:one-slope}~\ref{it:one-generator}, every object of $\mathbb W_{n,0}^{\cN}$ is obtained from $S$ by shifts, finite colimits and direct summands.
So an object without maps to $S$ has no maps to itself, and it is zero.
Hence $u$ is an isomorphism from $\cO$ to $\pi S$.

The canonical isomorphisms of $\cO$ and $p_*\cO$ with their images under $\varphi$ commute with $u$.
Hence $\one_n=\frac1{n!}\sum_{g\in S_n}[g]$, where $[g]$ is the class of $S$ with the endomorphism $g$.
By \cref{lem:endomorphisms,prop:spectral-sectors}, $[g]$ is the product of the classes $\bq_{k,0}(1)$ over the cycles of $g$, where $k$ is the length, and these classes commute.
Ordering the permutations by their cycle types, we obtain the formula.
The proof for the linear model is the same.
\end{proof}

\subsection{Localization at characters}\label{subsec:local-model}

We replace $\Loc_n$ near a character by the linear model $\mathrm{Com}_n$ of \cref{subsec:slope-linear-model}, on which all of $\SL_2(\C)$ acts.
This gives a family of algebras that contains the local algebras for all monodromies.

Every $\psi\in\SL_2(\C)$ acts on the sheaves on $\mathrm{Com}_n$ by push-forward, and we consider the spaces
\[
H^0\Tr\bigl(\psi;\IndCoh_{\cN}(\mathrm{Com}_n)\bigr).
\]
Their sum over $n$ is an algebra, as for $\Loc_n$.
The proofs of \cref{thm:slopes,prop:spectral-sectors} apply to $\mathrm{Com}_n$ and $\psi$, since $\mathrm{Com}_n$ is also quasi-smooth with a good moduli space and the class of its tangent complex at every closed point is zero.
In particular, the classes $\bq_{r,e}(f)$ are defined for polynomials $f$ on the fixed space of $\psi^{\gcd(r,e)}$ in $\C^2$.

A fixed point of $\psi$ is a commuting pair $(x_1,x_2)$ of matrices with an isomorphism from the image of the pair under $\psi^{-1}$ to the pair itself.
As for $\Loc_n$, we write $\rho(t)$ for the inverse of this isomorphism.
Functions on the fixed stack act on the trace, as in \ref{in:qcoh}.
\Cref{thm:spectral-product-rule,lem:functions-classes} hold for the functions $\tr\rho(t^j)$ with the same proofs.

The scalars $\C^\times\subset\GL_2(\C)$ commute with $\psi$, and they act on the trace (\cref{subsec:one-slope-trace}).
We call their weights the \emph{scalar weights}, with the sign such that the entries of $x_1$ and $x_2$ have the weight $1$.

\subsubsection*{Objects with support}
The completion of a category is not compatible with traces.
We use objects with support instead, and we complete only the traces.

Let $f_1,\dots,f_q$ be commuting endomorphisms of the identity functor of a category $\mathcal C$.
We write $\mathcal C\langle f\rangle$ for the subcategory of the objects on which all $f_i$ act locally nilpotently, and $R\Gamma_f$ for the iterated fiber of the maps from a complex to its localization at the $f_i$.

\begin{lemma}\label{lem:spec-trace-support}
Let $\mathcal C$ be compactly generated with an automorphism $\varphi$ that preserves $\mathcal C\langle f\rangle$.
Then $\Tr(\varphi;\mathcal C\langle f\rangle)=R\Gamma_f\Tr(\varphi;\mathcal C)$, where the $f_i$ act on the trace through the functor $\varphi$.
This is natural for functors $F$ that are linear over the $f_i$ and preserve compact objects, with a natural map $F\varphi\to\varphi F$.
\end{lemma}

\begin{proof}
The category $\mathcal C\langle f\rangle$ is generated by the iterated cones of the $f_i$ on compact objects of $\mathcal C$.
So the right adjoint $i^R$ of its inclusion $i$ preserves colimits, and $i\,i^R$ is the iterated fiber $R\Gamma_f$ of the identity functor.
By \cref{lem:hochschild}, the trace is exact and commutes with colimits in the functor.
Hence $R\Gamma_f\Tr(\varphi;\mathcal C)=\Tr(i\,i^R\varphi;\mathcal C)$.
By \cref{lem:cyclic} for two functors, this is the trace of $i^R\varphi\,i$ on $\mathcal C\langle f\rangle$, which is the restriction of $\varphi$.
\end{proof}

Let $T=\Tr(\varphi;\mathcal C)$.
The map $R\Gamma_fT\to T$ becomes an isomorphism after derived completion along the $f_i$.
So the derived completion $T^\wedge$ depends only on $\varphi$ and $\mathcal C\langle f\rangle$.
It also depends only on the ideal that the $f_i$ generate in the following sense.
Suppose that the $f_i$ come from the action of a noetherian ring and generate a maximal ideal.
Every compact object of $\mathcal C\langle f\rangle$ is annihilated by a power of this ideal, so that the completed local ring acts on $\mathcal C\langle f\rangle$ and on its trace, and we can replace the $f_i$ by other generators of the maximal ideal of the completed ring.

The images of classes are determined by objects with support.
Indeed, let $K_j$ be the iterated cone of $f_1^j,\dots,f_q^j$ on the identity, so that $T^\wedge$ is the limit of the traces of the functors $K_j\varphi$.
By cyclicity, the image of the class $[X,\alpha]$ of a compact object $X$ in the trace of $K_j\varphi$ is the class of the compact object $K_j\varphi(X)$ of $\mathcal C\langle f\rangle$ with the map that $\alpha$ and the unit of $K_j$ induce.
It depends only on the objects $K_jX$ with support and on the action of $\alpha$ on them.
If $T$ has no cohomology in positive degrees and $H^0(T)$ is finitely generated over the noetherian ring, then $H^0(T^\wedge)$ is the completion of $H^0(T)$ at the maximal ideal.
Indeed, the cone of $f_1^j,\dots,f_q^j$ on $\tau^{\le-1}T$ has no cohomology in degrees $\ge0$, and its cohomology in degree $-1$ is a surjective system in $j$.
So the derived completion of $\tau^{\le-1}T$ has no cohomology in degrees $\ge0$, and for $H^0(T)$, we use \cite[Tags~0A6W and~0A06]{Stacks}.
In this case, the image of a class in $H^0(T^\wedge)$ is determined by its images in the quotients $H^0(T)/(f_1^j,\dots,f_q^j)$, which are $H^0$ of the traces of the $K_j\varphi$.

\begin{proposition}\label{prop:local-model}
Let $\varphi\in\SL_2(\Z)$ and $\psi\in\SL_2(\C)$.
\begin{enumerate}
\item\label{it:lm-weights} The scalar weights of $H^0\Tr(\psi;\IndCoh_{\cN}(\mathrm{Com}_n))$ are $\ge0$. The elements of positive weight form an ideal in the sum over $n$, and it is stable under multiplication by functions. In the quotient by this ideal, the products of classes $\bq_{r,e}(1)$ in the order of increasing slopes form a basis.
\item\label{it:lm-map} Let $\mathfrak P=\sum_\orb n_\orb\orb$ be a finite multiset of characters that is stable under $\varphi$, where the orbit $\orb$ has the length $\nu=\nu(\orb)$, and let $n=\sum_\orb n_\orb\nu$. There is a linear map from $\Vspecz_n$ to a completion of the tensor product over $\orb$ of the spaces $H^0\Tr(\varphi^\nu;\IndCoh_{\cN}(\mathrm{Com}_{n_\orb}))$. This is the union over the bounded intervals of slopes, where the part of the tensor product for an interval is completed with respect to the scalar weights. It sends the class of the structure sheaf to that of the structure sheaf. It is linear over $\cO(\Loc_n(M))$, which acts on the target through the local systems that are the sums over $\orb$ of parts that restrict to a neighborhood of $n_\orb\orb$.
\item\label{it:lm-product} The map for $\mathfrak P$ sends a product $x*y$ to the sum, over the decompositions $\mathfrak P=\mathfrak P'+\mathfrak P''$ into stable multisets, of the products of the images of $x$ and $y$ for $\mathfrak P'$ and $\mathfrak P''$.
\item\label{it:lm-classes} Let $\alpha$ be a character with $\varphi\alpha=\alpha$, and let $\mathfrak P=r\alpha$. Then the map sends $\bq_{r,e}(f)$ to $\bq_{r,e}$ of the Taylor expansion of $f$ at $\alpha$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:lm-weights} In one slope, the scalar weight is the degree of a polynomial, and the part of weight zero has the basis of the products of the classes $\bq_{r,e}(1)$ of this slope (\cref{subsec:one-slope-trace}).
So the weights are $\ge0$.
With the decomposition by slopes, we obtain the basis.
The scalars act compatibly with products, and functions on the fixed stack have weights $\ge0$, since they are polynomials in the entries of $x_1$ and $x_2$ with coefficients of weight zero.
This proves the other claims.

\ref{it:lm-map} The map is a composite of two maps.

\emph{Completion.}
Let $R_n$ be the algebra of the symmetric functions on $\dual E^n$, and let $f_1,\dots,f_q\in R_n$ generate the maximal ideal of the point $\mathfrak P$.
Let $\mathcal C\subset\IndCoh_{\cN}(\Loc_n)$ be the subcategory that is generated by the terms of \cref{thm:slopes} with slopes in a bounded interval, and let $T=\Tr(\varphi;\mathcal C)$.
Since $\mathfrak P$ is stable under $\varphi$, \cref{lem:spec-trace-support} applies, and the derived completion $T^\wedge$ is determined by $\mathcal C\langle f\rangle$.
By \cref{prop:one-slope-trace}, $T$ has no cohomology in positive degrees.
For a given $n$, a bounded interval contains the slopes of finitely many sequences.
So by \cref{prop:one-slope-trace}, $H^0(T)$ is a finite sum of quotients of modules $\bigotimes_i\cO(\dual E^{k_i})\otimes\C[S_{k_i}]$ with $k_i=\gcd(r_i,e_i)$.
On these, $R_n$ acts through the map that repeats every character of the $i$-th factor $r_i/k_i$ times, by \cref{thm:one-slope}~\ref{it:one-generator}.
This map is finite, so that $H^0(T)$ is finitely generated over $R_n$.
Hence $H^0(T^\wedge)$ is the completion of $H^0(T)$ at $\mathfrak P$.
We describe $\mathcal C\langle f\rangle$.

\emph{Separating the characters.}
Let $n_\chi$ be the multiplicity of $\chi$ in $\mathfrak P$, and let $U$ be the open substack of $\prod_\chi\Loc_{n_\chi}$ where no character occurs in two factors.
The direct sum defines a map $\iota\colon U\to\Loc_n$.
It is \'etale, because the cohomology of $E$ with coefficients in $\Hom(\rho',\rho'')$ vanishes if $\rho'$ and $\rho''$ have no common character.
The element $\varphi$ acts on $U$ and permutes the factors as it permutes the characters in $\mathfrak P$.
Near $\mathfrak P$, a module over $\C[\Z^2]$ is the sum of its parts at the characters, in a unique way.
So $\iota^*$, restricted to a neighborhood of the point $(n_\chi\chi)_\chi$, identifies the objects on $\Loc_n$ that are supported at $\mathfrak P$ with the objects on $\prod_\chi\Loc_{n_\chi}$ that are supported at the point $(n_\chi\chi)_\chi$, compatibly with nilpotent singular support and with slopes (\cref{lem:linear-model}~\ref{it:lin-many}).
Hence $\mathcal C\langle f\rangle$ is the tensor product over $\chi$ of the corresponding categories for $\Loc_{n_\chi}$.
By \cref{lem:cyclic}~\ref{it:cyc-iso}, the trace of $\varphi$ on it is the tensor product over the orbits $\orb$ of the traces of $\varphi^\nu$ on the category for one character in $\orb$.

\emph{One character.}
Let $\alpha$ be a character in $\orb$, $\psi=\varphi^\nu$ and $m=n_\orb$.
The tensor product with $\alpha^{-1}$ is an automorphism of $\Loc_m$ that commutes with $\psi$, so that we may assume $\alpha=1$.
By \cref{lem:linear-model}~\ref{it:lin-one} and its proof, the objects on $\Loc_m$ that are supported at $m\alpha$ are the objects on $\mathrm{Com}_m$ that are supported at the point $0$ of the coarse space, compatibly with $\psi$, with slopes and with nilpotent singular support.
For $\mathrm{Com}_m$, we also take the subcategory that is generated by the terms with slopes in the given interval. As before, its trace has no cohomology in positive degrees, and $H^0$ is finitely generated over the symmetric functions on $(\C^2)^m$.
The completed local rings of the two coarse spaces are identified by the logarithm, and the identification of the categories is linear over them.
So \cref{lem:spec-trace-support} for both stacks gives an isomorphism of the completions of $H^0$ of the two traces.
For the linear model, the completion at $0$ is the completion with respect to the scalar weights, because the symmetric functions that vanish at $0$ have positive weights and $H^0$ is finitely generated with weights $\ge0$.

With the tensor product over $\orb$, we obtain the map for $\mathcal C$.
For larger intervals of slopes, the maps are compatible, and together they give the map in the statement, where the target is the union of the completions for bounded intervals.

All functors used here commute with the action of vector bundles.
The tensor product with a vector bundle changes the slopes.
But each of the finitely many terms of $\mathcal C$ has one compact generator (\cref{thm:one-slope}~\ref{it:one-generator}), and a compact object has finitely many components for the decomposition in \cref{thm:slopes}.
So a functor that preserves compact objects maps $\mathcal C$ to the subcategory for a larger interval, and we can pass to the union over all intervals.
So the map is linear over functions, where the function $\tr\rho(\gamma t^j)$ on $\Loc_n(M)$ is pulled back to the fixed points of $\varphi$ on $U$.
At such a point, $\rho$ is a sum of parts, one for each orbit, and the part of $\orb$ is determined by a fixed point of $\varphi^\nu$ on $\Loc_{n_\orb}$, where the isomorphism is $\rho(t^\nu)$.
The structure sheaf goes to the structure sheaf under all these functors.

\ref{it:lm-product} A local system in $\Loc_P$ over a point of $U$ has a subobject that is the sum of its parts at the characters.
So the base change of $\Loc_P\to\Loc_n$ along $\iota$ is the disjoint union, over the decompositions $n_\chi=n'_\chi+n''_\chi$, of the products of the corresponding stacks for the factors.
By base change \ref{in:basechange}, $\iota^*$ carries the functor that induces the product to the sum of the functors for these decompositions.
The element $\varphi$ permutes them, and by \cref{lem:additive-functors}~\ref{it:add-permuted}, only the decompositions that are stable under $\varphi$ contribute.
For such a decomposition, \cref{lem:cyclic}~\ref{it:cyc-natural} identifies the map on the trace for an orbit with the product for $\varphi^\nu$.
The functor of the product is linear over symmetric functions and preserves compact objects, so that \cref{lem:spec-trace-support} applies to it, where the interval of slopes may become larger.
On objects with support, it is the same for the two moduli problems.

\ref{it:lm-classes} By their definition in \cref{thm:one-slope}~\ref{it:one-coprime}, the generators for $\Loc_r$ and for the linear model agree on the completion.
For a given $j$, we can choose the functions $f_i$ for the linear model so close to those for $\Loc_r$ that the two systems $(f_i^j)_i$ differ by an invertible matrix over the completed local ring.
Hence the cones $K_jX$ of the powers $X$ of the generators agree, compatibly with the units.
The actions of $S_k$ on them agree by \cref{lem:endomorphisms}, because they are the symmetry of the external product over the tuples of pairwise different points, and the endomorphisms have no torsion over the functions on $\dual E^k$.
The classes are determined by these data.
\end{proof}

We write $\mathbb V(\psi)$ for the quotient in \cref{prop:local-model}~\ref{it:lm-weights}, and call it the \emph{local algebra} of $\psi$.
It is graded by the rank $n$.
We also denote the images of $\one_n$ and $\bq_{r,e}(1)$ in it by the same symbols.
For $j\ne0$, let $\partial_j$ be the derivation of $\mathbb V(\psi)$ that the multiplication by $\tr\rho(t^j)$ induces.
For an orbit $\orb$ of length $\nu$, the local algebra at $\orb$ is $\mathbb V(\varphi^\nu)$, and $\partial_j$ is then written $\partial^\orb_j$.

The algebra $\mathbb V(\psi)$ has a second grading.
By \cref{lem:functions-classes}, the class $\bq_{r,e}(1)$ has the degree $e$ for the scalars of $\GL_r$, if $\rho(t)$ has the degree $1$.
Products preserve the sum of these degrees, and $\partial_j$ raises it by $j$.

\subsection{Values}\label{subsec:local-values}

We turn elements of the local algebra into functions of the eigenvalues $z_1,\dots,z_n$ of $\rho(t)$.
The idea is to restrict an object to the pair $x_1=x_2=0$ and to take the supertrace of a diagonal matrix.
The nilpotent condition makes this trace finite.

Let $\psi\in\SL_2(\C)$ have the eigenvalues $\lambda^{\pm1}$.
We put
\[
\omega(x)=\frac{(1-\lambda x)(1-\lambda^{-1}x)}{(1-x)^2},\qquad
\Delta_n(z)=\prod_{i\ne l}\Bigl(1-\frac{z_i}{z_l}\Bigr).
\]
Then $\omega(x)=\omega(x^{-1})$.
For functions $F$ and $F'$ of $a$ and $b$ variables, the \emph{shuffle product} is
\begin{equation}\label{eq:shuffle}
(F*F')(z_1,\dots,z_{a+b})=\sum_{I\sqcup J}F(z_I)\,F'(z_J)\prod_{i\in I,\,l\in J}\omega\Bigl(\frac{z_i}{z_l}\Bigr),
\end{equation}
where $I\sqcup J$ runs through the decompositions of $\{1,\dots,a+b\}$ with $\lvert I\rvert=a$.
It is commutative and associative.

\begin{proposition}\label{prop:local-values}
For every $\psi\in\SL_2(\C)$ and $n\ge0$, there is a linear map $x\mapsto x(z)$ from the part of rank $n$ of $\mathbb V(\psi)$ to the symmetric rational functions of $z_1,\dots,z_n$ with the following properties.
\begin{enumerate}
\item\label{it:val-basic} The function $\Delta_n(z)\,x(z)$ is a Laurent polynomial. We have $\one_n(z)=1$, and $(\partial_jx)(z)=\sum_iz_i^j\cdot x(z)$.
\item\label{it:val-product} The map carries the product to the shuffle product \eqref{eq:shuffle}.
\item\label{it:val-classes} For $x=\bq_{r,e}(1)$, the function $x(z)$ is homogeneous of degree $e$, and the coefficients of $\Delta_r(z)\,x(z)$ are polynomials in $\tr\psi$ that do not depend on $\psi$ otherwise.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Definition.}
Let $H\subset\GL_n$ be the diagonal torus and $\mathfrak h$ its Lie algebra.
For a vector space $V$, we write $\Omega_V=\{0\}\times_V\{0\}$, so that $\cO(\Omega_V)=\Lambda(V^*)$ with $V^*$ in degree $-1$.
Let $\cF$ be a coherent nilpotent object on $\mathrm{Com}_n$.
Its derived restriction $\cF_0=\C\otimes_{\cO(\mathfrak g^2)}\cF$ to $x_1=x_2=0$ is a module over $\Lambda(\mathfrak g^*)$ with finite-dimensional cohomology and an action of $\GL_n$.
The diagonal part $\mathfrak g\to\mathfrak h$ makes it a module over $\Lambda(\mathfrak h^*)$, on which $H$ acts as the identity, and we put
\[
v(\cF)=\cF_0\otimes_{\Lambda(\mathfrak h^*)}\C .
\]
We claim that $\cF_0$ is perfect over $\Lambda(\mathfrak h^*)$.
The map $\Omega_{\mathfrak g}\to\mathfrak g^2\times_{\mathfrak g}\{0\}$ is a base change of the inclusion of a point in $\mathfrak g^2$, so that its two pull-backs differ by a line and a shift.
By \ref{in:support}, the singular support of $\cF_0$ consists of nilpotent elements of $\mathfrak g$, which we identify with $\mathfrak g^*$ by the trace form.
Also by \ref{in:support}, an element of the singular support on $\Omega_{\mathfrak h}$ is a diagonal matrix that lies in this set.
So it is zero, and \ref{in:support} implies the claim.

Hence $v(\cF)$ is a finite-dimensional complex of representations of $H$.
Since $[x_1,x_2]$ is invariant under $\psi$, the functor $v$ commutes with $\psi$, which acts as the identity on the target.
The trace of the identity on the representations of $H$ is $\cO(H)$, where the class of a representation with an endomorphism $\alpha$ is the function $z\mapsto\tr(z\alpha)$.
For a class $x=[\cF,\alpha]$, let $x(z)$ be the supertrace of $z^{-1}\alpha$ on $v(\cF)$, divided by $\Delta_n(z)$.
By functoriality, this extends to all of $H^0\Tr(\psi;\IndCoh_{\cN}(\mathrm{Com}_n))$.
We use $z^{-1}$, because the isomorphism at a fixed point acts as $\rho(t)^{-1}$ by the proof of \cref{lem:functions-classes}.
The functor $v$ commutes with the scalars in $\GL_2(\C)$, and they act as the identity on the target.
So elements of positive scalar weight go to zero, and the map is defined on $\mathbb V(\psi)$.
It has symmetric values, because $v$ extends to the normalizer of $H$.

\ref{it:val-basic} For $\cF=\cO$, we have $\cF_0=\Lambda(\mathfrak g^*)$, which is free over $\Lambda(\mathfrak h^*)$.
So $v(\cO)$ has the cohomology $\Lambda((\mathfrak g/\mathfrak h)^*)$, and its supertrace is $\Delta_n(z)$.
For a vector bundle $W$ that comes from a representation of $\GL_n$, we have $v(W\otimes\cF)=W\otimes v(\cF)$.
So the formula for $\partial_j$ follows from \cref{lem:functions-classes}.

\ref{it:val-product} Let $n=a+b$, let $P\subset\GL_n$ be the group of block triangular matrices with the Levi quotient $L=\GL_a\times\GL_b$, and let $\mathcal B=\GL_n/P$.
A point of $\mathcal B$ is a conjugate $P'$ of $P$, and we write $\mathfrak p'$, $\mathfrak l'$ and $\mathfrak n'$ for its Lie algebra, its Levi quotient and its nilpotent radical.
Let $\cF$ be a coherent nilpotent object for $L$, and let $p_*q^*\cF$ be its image under the functor that induces the product.
We push $q^*\cF$ forward to $\mathcal B\times\mathfrak g^2$, restrict it to $x_1=x_2=0$ and take the tensor product with $\C$ over $\Lambda(\mathfrak h^*)$.
The result is an $H$-equivariant complex $\mathcal V(\cF)$ on $\mathcal B$ with $v(p_*q^*\cF)=R\Gamma(\mathcal B,\mathcal V(\cF))$, since $R\Gamma(\mathcal B,-)$ commutes with colimits.

\emph{The restriction to a point $P'$.}
As in the proof of \cref{lem:mackey}, $q^*\cF$ is an object over $(\mathfrak p')^2$.
The derived restriction from $\mathfrak g^2$ to $0$ is the restriction from $(\mathfrak p')^2$ to $0$, tensored over $\cO((\mathfrak p')^2)$ with an algebra whose cohomology in degree $-i$ is $\Lambda^i$ of the dual of $(\mathfrak g/\mathfrak p')^2$.
We filter by the truncations of this algebra.
Then the restriction of $\mathcal V(\cF)$ to $P'$ has a finite filtration, natural in $\cF$, with the pieces
\begin{equation}\label{eq:flag-pieces}
\Lambda^i\bigl(((\mathfrak g/\mathfrak p')\otimes\C^2)^*\bigr)[i]\otimes\Bigl(\bigl(\cO(\Omega_{\mathfrak p'})\otimes_{\cO(\Omega_{\mathfrak l'})}\cF_0\bigr)\otimes_{\Lambda(\mathfrak h^*)}\C\Bigr).
\end{equation}
The second factor is finite-dimensional.
Indeed, by \ref{in:support}, an element of the singular support of $\cO(\Omega_{\mathfrak p'})\otimes_{\cO(\Omega_{\mathfrak l'})}\cF_0$ over $\Omega_{\mathfrak h}$ is a diagonal matrix $y$ whose restriction to $\mathfrak p'$ under the trace form comes from a nilpotent element of $\mathfrak l'$.
Then $y$ is orthogonal to $\mathfrak n'$, so that $y\in\mathfrak p'$, and its image in $\mathfrak l'$ is nilpotent.
Hence $y$ is nilpotent, and $y=0$.
So $\mathcal V(\cF)$ is a complex with coherent cohomology whose restrictions to points are bounded, and it is perfect.

\emph{Localization.}
For every $H$-equivariant coherent sheaf $\mathcal M$ on $\mathcal B$, the functor $\cF\mapsto R\Gamma(\mathcal B,\mathcal V(\cF)\otimes\mathcal M)$ induces a map on traces.
By \cref{lem:additive-functors}, this map depends only on the class of $\mathcal M$ in the equivariant $K$-group $K_0^H(\mathcal B)$.
After inverting the elements $1-z_i/z_l$ with $i\ne l$, we have
\[
[\cO_{\mathcal B}]=\sum_{P'\in\mathcal B^H}\frac{[\cO_{P'}]}{\sum_i(-1)^i[\Lambda^iT^*_{P'}\mathcal B]} .
\]
This is the localization theorem \cite[Theorem~3.2]{Nie74}.
Indeed, the attracting cells of the fixed points for a generic cocharacter of $H$ are representations of $H$ with positive weights.
So by Koszul resolutions on the cells, the classes $[\cO_{P'}]$ span the localized group, and the coefficients follow by restriction to the points $P'$.

\emph{The fixed points.}
The points $P'\in\mathcal B^H$ correspond to the decompositions $I\sqcup J$.
For such a point, $\mathfrak p'$ is block triangular up to a permutation of the basis, and the diagonal part of $\mathfrak p'$ factors through $\mathfrak l'$.
So $\Lambda(\mathfrak h^*)$ acts on \eqref{eq:flag-pieces} only through $\cF_0$, and $\cO(\Omega_{\mathfrak p'})=\cO(\Omega_{\mathfrak l'})\otimes\Lambda((\mathfrak n')^*)$ as a representation of $H$.
Let $u$ be the value of $z^{-1}$ on the root space of $\mathfrak g/\mathfrak p'$ for a pair $i\in I$, $l\in J$, so that $u=(z_i/z_l)^{\pm1}$.
The value of $z^{-1}$ on the opposite root space in $\mathfrak n'$ is $u^{-1}$.
The pair contributes the following factors, where the last one comes from $\Delta_a(z_I)\,\Delta_b(z_J)\,\Delta_n(z)^{-1}$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Origin & Factor\\
\midrule
$((\mathfrak g/\mathfrak p')\otimes\C^2)^*$ & $(1-\lambda u^{-1})(1-\lambda^{-1}u^{-1})$\\
$(\mathfrak n')^*$ & $1-u$\\
$T^*_{P'}\mathcal B$ & $(1-u^{-1})^{-1}$\\
the denominators $\Delta$ & $(1-u)^{-1}(1-u^{-1})^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
The product of the factors is $\omega(u^{-1})=\omega(z_i/z_l)$.
The remaining factors give the values for $\GL_a$ and $\GL_b$ at $z_I$ and $z_J$.

\ref{it:val-classes} The scalars of $\GL_r$ act on objects of $\mathbb W_{r,e}$ with the weight $-e$, and $x(z)$ uses $z^{-1}$.
So $x(z)$ is homogeneous of degree $e$.
Let $k=\gcd(r,e)$, and let $S=\mathcal X_{(r,e)/k}^{*k}$ be the generator of \cref{thm:one-slope}.
It is equivariant for $\SL_2(\C)$, which fixes $S_k\subset H^0\End(S)$.
So $v(S)$ is a finite-dimensional representation of $\SL_2(\C)\times H\times S_k$, and $\psi$ acts through it.
So the supertrace is a regular function of $\psi$ that is invariant under conjugation, that is, a polynomial in $\tr\psi$.
\end{proof}

\subsection{The growth of a single cycle}\label{subsec:growth}

The functions of a class $\bq_{r,e}(1)$ are characterized by their growth when some of the variables tend to infinity.
The bound comes from the weights in the window category.
It is strict, because the restriction to a product of smaller groups sends a single cycle to zero.

\begin{proposition}\label{prop:growth}
Let $x=\bq_{r,e}(1)\in\mathbb V(\psi)$ and $0<i<r$.
Then
\[
\lim_{\zeta\to\infty}\zeta^{-ie/r}\,x(\zeta z_1,\dots,\zeta z_i,z_{i+1},\dots,z_r)=0 .
\]
\end{proposition}

\begin{proof}
By symmetry, we may let the last $i$ variables tend to infinity.
We use \cref{lem:restriction} for the group $L$ with the blocks $r-i$ and $i$ and the cocharacter $\theta$ with the entries $0$ and $-1$ on them.
Then $\lvert\theta\rvert=-i$ and $\varrho(\theta)=i(r-i)$.
Let $l_0=\frac{ie}r+i(r-i)$.

Let $\cF$ be a nilpotent object of $\mathbb W_{r,e}$ for the linear model.
The diagonal part $\mathfrak g\to\mathfrak h$ factors through the Lie algebra $\mathfrak l$ of $L$.
So the complex $v(\cF)$ in the proof of \cref{prop:local-values} is the complex that the same construction for $L$ gives for $\mathcal R(\cF)=\cO(\mathfrak l^2)\otimes_{\cO(\mathfrak g^2)}\cF$.
The supertrace of $z^{-1}$ on the part of weight $l$ for $\theta$ has the degree $l$ in the last $i$ variables.
By \eqref{eq:window-condition} and Nakayama's lemma over $\cO(\mathfrak l^2)$, all weights satisfy $l\le l_0$.
The function $\Delta_r(z)$ has the degree $i(r-i)$ in the last $i$ variables.
Hence the limit exists.
It is zero if $l_0\notin\Z$.

Let $l_0\in\Z$.
Then $i$ is a multiple of $r/\gcd(r,e)$.
The limit is determined by the image of $x$ under the map on traces that the functor $\mathcal R_{\max}$ induces.
By \cref{lem:restriction}, this functor is the right adjoint $m^R$ of the product, up to the tensor product with a character of $L$ and a shift.
By \cref{prop:restriction-cycles}~\ref{it:res-kernel}, $m^R$ sends the class $x$ of a single cycle to zero.
So the limit is zero.
\end{proof}

\subsection{Explicit functions}\label{subsec:explicit-functions}

We define the functions that turn out to be the values of the generators.
For $r\ge1$ and $e\in\Z$, we put
\[
b_i=\Bigl\lceil\frac{ie}r\Bigr\rceil-\Bigl\lceil\frac{(i-1)e}r\Bigr\rceil,
\]
which depends only on $i$ modulo $r$, and
\begin{equation}\label{eq:explicit}
P_{r,e}(z)=\frac1{\gcd(r,e)}\prod_{i<l}\omega\Bigl(\frac{z_i}{z_l}\Bigr)\sum_{\sigma\in S_r}\ \prod_{i\in\Z/r}\frac{1-\lambda}{1-\lambda z_{\sigma(i+1)}/z_{\sigma(i)}}\,z_{\sigma(i)}^{b_i} .
\end{equation}
For $r=1$, the quotient is $1$, and $P_{1,e}=z_1^e$.
In \cref{thm:local-algebra}, we define elements of $\mathbb V(\psi)$ with these values and denote them by the same symbol. Where both occur, we write $P_{r,e}(z)$ for the function.
For $N\in\Z$, let
\[
[N]=\frac{\lambda^{N/2}-\lambda^{-N/2}}{\lambda^{1/2}-\lambda^{-1/2}}
\]
for a fixed square root of $\lambda$, with the limit $[N]=N$ at $\lambda=1$.

\begin{lemma}\label{lem:explicit-functions}
The functions $P_{r,e}$ have the following properties for every $\lambda\in\C^\times$.
\begin{enumerate}
\item\label{it:ex-form} $P_{r,e}$ is symmetric and homogeneous of degree $e$, and $\Delta_r(z)\,P_{r,e}(z)$ is a Laurent polynomial in $z_1,\dots,z_r$ whose coefficients are polynomials in $\lambda+\lambda^{-1}$.
\item\label{it:ex-growth} For $0<i<r$, $\zeta^{-ie/r}P_{r,e}(\zeta z_1,\dots,\zeta z_i,z_{i+1},\dots,z_r)$ tends to $0$ for $\zeta\to\infty$.
\item\label{it:ex-nonzero} If $\lambda\ne1$, then $P_{r,e}\ne0$.
\item\label{it:ex-string} If $\lambda$ is not a root of unity, then $P_{r,e}(y,\lambda y,\dots,\lambda^{r-1}y)=a\,\lambda^{a'}[\gcd(r,e)]^{-1}y^e$, where $a\ne0$ depends only on $r$ and $\lambda$, and $a'\in\frac12\Z$.
\item\label{it:ex-one} For the shuffle product, $\sum_{n\ge0}1_n=\exp\bigl(\sum_{k\ge1}(-1)^{k-1}P_{k,0}\bigr)$, where $1_n$ is the constant function $1$ of $n$ variables.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $k=\gcd(r,e)$.

\ref{it:ex-form} The function is symmetric by definition, and $\sum_ib_i=e$.
The function $\omega(z_i/z_l)=\omega(z_l/z_i)$ has the numerator $(1-\lambda z_i/z_l)(1-\lambda z_l/z_i)$ up to a unit.
In each term of \eqref{eq:explicit}, the denominators belong to different ordered pairs of indices.
So they are cancelled, and only the squares of the $1-z_i/z_l$ remain in the denominator.
The coefficients are Laurent polynomials in $\lambda$.
To see that they are invariant under $\lambda\mapsto\lambda^{-1}$, we use
\[
\prod_{i\in\Z/r}\frac{1-\lambda^{-1}}{1-\lambda^{-1}z_{\sigma(i+1)}/z_{\sigma(i)}}=\prod_{i\in\Z/r}\frac{1-\lambda}{1-\lambda z_{\sigma(i)}/z_{\sigma(i+1)}} .
\]
So the substitution replaces the word $(b_i)$ by the reversed word, which is $a_i=\lfloor ie/r\rfloor-\lfloor(i-1)e/r\rfloor$.
Choose $l$ with $le\equiv-k$ modulo $r$.
Since $ie$ is a multiple of $k$ modulo $r$, we have $\lfloor(i+l)e/r\rfloor=\frac{le+k}r-1+\lceil ie/r\rceil$, and $a_{i+l}=b_i$.
The sum in \eqref{eq:explicit} depends only on the cyclic word, and the invariance follows.

\ref{it:ex-growth} Consider one term of \eqref{eq:explicit}, and let $I\subset\Z/r$ be the set of positions of the variables that tend to infinity.
It is a union of $c\ge1$ cyclic intervals with gaps between them.
At each passage from a position outside $I$ to a position in $I$, the denominator grows like $\zeta$.
All other factors without the $z_{\sigma(i)}^{b_i}$ are bounded.
So the term grows at most like $\zeta^{\sum_Ib_i-c}$.
An interval of length $l$ contributes less than $le/r+1$ to $\sum_Ib_i$.
Hence the exponent is less than $ie/r$.

\ref{it:ex-nonzero} We evaluate $\Delta_r(z)P_{r,e}(z)$ at $z_1=\dots=z_r=1$.
For each pair $i<l$, the product of the two factors of $\Delta_r$ with $\omega(z_i/z_l)$ has the value $-(1-\lambda)(1-\lambda^{-1})$, and each of the $r!$ terms of the sum has the value $1$.
So the result is $\frac{r!}k\bigl(-(1-\lambda)(1-\lambda^{-1})\bigr)^{r(r-1)/2}\ne0$.

\ref{it:ex-string} At $z_i=\lambda^{i-1}y$, the product of the $\omega(z_i/z_l)$ has a simple zero for each of the $r-1$ pairs $(i,i+1)$.
A term of the sum has a pole for each $i$ with $z_{\sigma(i)}=\lambda z_{\sigma(i+1)}$.
So only the terms with $r-1$ such $i$ contribute, and these are the $r$ rotations of the order $r,r-1,\dots,1$.
The remaining denominator is $1-\lambda^r$.
For the rotation by $l$, we have $\sigma(i)-1\equiv l-i$ modulo $r$, and the product of the $z_{\sigma(i)}^{b_i}$ is $\lambda^{d(l)}y^e$ with $d(l)=\sum_ib_i(\sigma(i)-1)$.
The step from $l$ to $l+1$ adds $1$ to each $\sigma(i)-1$, except that $r-1$ is replaced by $0$ at $i=l+1$.
So $d(l+1)-d(l)=e-rb_{l+1}$, and $d(l)=d(0)+le-r\lceil le/r\rceil$.
For $l=0,\dots,r-1$, the numbers $r\lceil le/r\rceil-le$ take the values $0,k,\dots,r-k$, each $k$ times.
Hence
\[
\frac1k\sum_{l=0}^{r-1}\lambda^{d(l)}=\lambda^{d(0)}\,\frac{1-\lambda^{-r}}{1-\lambda^{-k}} ,
\]
which is $[r]/[k]$ up to a power of $\lambda^{1/2}$.
The other factors depend only on $r$ and $\lambda$, and they are not zero.

\ref{it:ex-one} By Cauchy's determinant,
\[
\prod_{i<l}\omega\Bigl(\frac{z_i}{z_l}\Bigr)^{-1}=\det\Bigl(\frac{1-\lambda}{1-\lambda z_l/z_i}\Bigr)_{i,l} .
\]
We expand the determinant over the permutations of $\{1,\dots,n\}$ and multiply by the product on the left-hand side without the exponent.
For a cycle on a subset of $k$ elements, the sum over all cyclic orders and the product of the $\omega(z_i/z_l)$ inside the subset give $P_{k,0}$, because each cyclic order occurs $k$ times in \eqref{eq:explicit}.
The sign of the cycle is $(-1)^{k-1}$.
So $1$ is the sum over the partitions of $\{1,\dots,n\}$ into subsets of the products of the functions $(-1)^{k-1}P_{k,0}$, with the factors $\omega(z_i/z_l)$ for $i$ and $l$ in different subsets.
This is the part with $n$ variables of the exponential.
\end{proof}

The growth separates products of these functions.

\begin{lemma}\label{lem:independence}
Let $\lambda\in\C^\times$ with $\lambda\ne1$.
Then the functions $P_{r,e}$ with $r\ge1$ and $e\in\Z$ are algebraically independent for the shuffle product.
\end{lemma}

\begin{proof}
Suppose that there is a nontrivial relation $\sum_Ma_MM=0$ between monomials in the $P_{r,e}$ with $n$ variables, where $n$ is minimal and all $a_M$ are nonzero.
We use limits as in \cref{lem:explicit-functions}~\ref{it:ex-growth}.
For $\mu\in\mathbb Q$ and $0\le i\le n$, let
\[
\ell_i(F)=\lim_{\zeta\to\infty}\zeta^{-\mu i}F(\zeta z_1,\dots,\zeta z_i,z_{i+1},\dots,z_n),
\]
if the limit exists.
Since $\omega(\zeta)$ tends to $1$ for $\zeta\to0$ and for $\zeta\to\infty$, $\ell_i(F*F')$ is the sum over $i'+i''=i$ of the products of $\ell_{i'}(F)$ and $\ell_{i''}(F')$, where we multiply the functions of the first variables and those of the other variables.

Let $\mu$ be the largest slope $e/r$ of a factor in the relation.
By \cref{lem:explicit-functions}~\ref{it:ex-growth}, $\ell_i(P_{r,e})=0$ for $0<i<r$ if $e/r\le\mu$.
Moreover, $\ell_r(P_{r,e})$ is $P_{r,e}$ for $e/r=\mu$ and $0$ for $e/r<\mu$.
We write $M=M'*M''$, where $M'$ is the product of the factors of slope $\mu$, and we let $i$ be the largest number of variables of the $M'$.
Then $\ell_i$ maps $M$ to $M'\otimes M''$ if $M'$ has $i$ variables and to $0$ otherwise.
If $i<n$, then the functions $M'\otimes M''$ are linearly independent, because $n$ is minimal.
This contradicts the relation.

So $i=n$, and after applying $\ell_n$, we may assume that all factors have the slope $\mu$.
Let $P$ be one of them that occurs in a monomial with at least two factors, and let $d$ be its number of variables.
The functions $\ell_d(M)$ are sums of tensor products of monomials, where each factor of $M$ goes to one side.
Since $n$ is minimal, we can take the coefficient of $P\otimes-$.
It is $\sum_Ma_M\,\partial M/\partial P=0$, a relation with fewer variables between different monomials.
So $a_M=0$ for all $M$ that contain $P$ and another factor, which is a contradiction.
Hence the relation has the form $aP_{r,e}=0$, and this contradicts \cref{lem:explicit-functions}~\ref{it:ex-nonzero}.
\end{proof}

\subsection{The wheel condition}\label{subsec:wheel}

If $\lambda$ is not a root of unity, then the growth determines $P_{r,e}$ up to a factor, within the following space.
Let $\mathcal W_n$ be the space of the symmetric rational functions $F$ of $n$ variables such that $\Delta_n(z)F(z)$ is a Laurent polynomial that satisfies the \emph{wheel condition}
\[
\Delta_n(z)F(z)=0\quad\text{if}\quad z_i=z_l=\lambda^{\pm1}z_m\ \text{for three different indices }i,l,m .
\]
This condition is known for shuffle algebras with other parameters, and the proof of \cref{lem:primitive} follows \cite[Proposition~2.9 and Remark~2.10]{Neg14}.

\begin{lemma}\label{lem:wheel-algebra}
Let $\lambda\in\C^\times$ not be a root of unity.
The direct sum of the spaces $\mathcal W_n$ over all $n$ is closed under the shuffle product and under multiplication by symmetric Laurent polynomials, and it contains all $P_{r,e}$.
If $F\in\mathcal W_a$ and $F'\in\mathcal W_b$ with $a,b\ge1$, then $F*F'$ vanishes at $(y,\lambda y,\dots,\lambda^{a+b-1}y)$.
\end{lemma}

\begin{proof}
The function $F*F'$ has at most double poles at $z_i=z_l$ and no other poles.
So its product with $\Delta_{a+b}$ is a Laurent polynomial.
Consider a term of \eqref{eq:shuffle} at a general point with $z_1=z_2=\lambda^{\pm1}z_3$.
If $1,2,3$ belong to the same set $I$ or $J$, then the term vanishes by the wheel condition.
If $1$ and $2$ belong to one set and $3$ to the other, then $\omega(z_1/z_3)=0$.
If $1$ and $2$ belong to different sets, then the double pole of $\omega(z_1/z_2)$ is cancelled by $\Delta_{a+b}$, and $\omega(z_1/z_3)=0$ or $\omega(z_2/z_3)=0$ for the variable that is not in the same set as $z_3$.
So the wheel condition holds.

For $P_{r,e}$, the product of the $\omega(z_i/z_l)$ has a double zero at $z_1=z_2=\lambda^{\pm1}z_3$ from the pairs $\{1,3\}$ and $\{2,3\}$.
The cyclic denominator cancels at most one of them, because $z_3$ has only one predecessor and one successor in the cyclic order.

At the point $(y,\lambda y,\dots)$, the variables are different, and all factors are finite.
For each decomposition $I\sqcup J$ into nonempty sets, two neighbors are in different sets, and $\omega$ vanishes there.
\end{proof}

\begin{lemma}\label{lem:wheel-zeros}
Let a finite interval of integers be given, and let one or two variables belong to each of its elements, which we call single or double levels.
Let $f$ be a power series in all these variables that is symmetric in the two variables of each double level.
Let $K$ be a set of pairs $(i,j)$ of adjacent levels with $i$ double, such that $f=0$ if the two variables of the level $i$ are equal to one variable of the level $j$.
Then $f$ vanishes to the order at least $\lvert K\rvert$ at the origin.
\end{lemma}

\begin{proof}
The conditions are homogeneous and linear, so that they hold for every homogeneous part of $f$, and we may assume that $f$ is a homogeneous polynomial and not zero.
We show that $\deg f\ge\lvert K\rvert$, by induction on the number of levels $i$ that occur in $K$ as first entries.
If there is none, nothing is to be shown.
Let $i$ be such a level with the variables $x,x'$, and let $u=\frac12(x+x')$ and $\delta=(x-x')^2$.
We write $f=f_0+\delta f_1$, where $f_0$ does not contain $\delta$.

Let $f_0\ne0$.
For each $(i,j)\in K$, $f_0$ is divisible by the product of $u-y$ over the variables $y$ of the level $j$.
We divide by these factors and regard $i$ as a single level with the variable $u$.
The quotient satisfies the conditions in $K$ that do not involve $i$ as the first entry, except for $(j,i)$ with $(i,j)\in K$, because a factor $u-y$ does not vanish identically where another condition is imposed.
If $j$ is double, we lose at most two conditions, and the degree drops by two.
If $j$ is single, we lose one condition, and the degree drops by one.
So the claim follows by induction.

Let $f_0=0$.
Then $f=\delta f_1$, and $f_1$ satisfies all conditions in $K$ whose first entry is not $i$, because $\delta$ does not vanish identically where they are imposed.
At most two conditions are lost, and $\delta$ has degree two.
\end{proof}

\begin{lemma}\label{lem:primitive}
Let $\lambda$ not be a root of unity.
Let $F\in\mathcal W_r$ be homogeneous of degree $e$, and suppose that $\zeta^{-ie/r}F(\zeta z_1,\dots,\zeta z_i,z_{i+1},\dots,z_r)$ tends to $0$ for $\zeta\to\infty$ and all $0<i<r$.
If $F(y,\lambda y,\dots,\lambda^{r-1}y)=0$, then $F=0$.
In particular, $F$ is a multiple of $P_{r,e}$.
\end{lemma}

\begin{proof}
Let $f(z)=\prod_{i<l}(z_i-z_l)^2F(z)$, which is $\Delta_r(z)F(z)$ up to a unit.
A \emph{string} of length $a$ is a sequence $y,\lambda y,\dots,\lambda^{a-1}y$.
For a partition $p$ of $r$, let $f_p$ be the restriction of $f$ to the unions of strings whose lengths are the parts of $p$, as a function of their first points $y_1,y_2,\dots$.
We show that $f_p=0$ for all $p$, by induction on the number of parts.
The last case, where all parts are $1$, is the claim.
For one part, $f_p=0$ by assumption.

Let $p$ have at least two parts, and let $a$ be the length of the first string.
We count the zeros of $f_p$ as a function of $y_1$, for general values of the other $y_j$.
Let $b$ be the length of the $j$-th string, and consider $y_1=\lambda^cy_j$ with $-a\le c\le b$.
For $c=-a$ and $c=b$, the two strings form a string of length $a+b$.
So $f_p=0$ there by induction.
For $-a<c<b$, the two strings overlap.
We call the exponents of $\lambda$ that occur levels; each has one or two points, and the levels form an interval.
After rescaling each level, the wheel condition says that $f$ vanishes if the two points of a double level are equal to a point of an adjacent level.
By \cref{lem:wheel-zeros}, $f_p$ has at $y_1=\lambda^cy_j$ a zero whose order is at least the number of pairs of a double level and an adjacent occupied level.
We sum these numbers over $c$.
A double level corresponds to a point of the first string and a point of the $j$-th string, so that there are $ab$ of them for all $c$ together.
The level above it is occupied unless both points are the last ones of their strings, and the level below it is occupied unless both are the first ones.
So the sum is $2(ab-1)$.
With the two values $c=-a$ and $c=b$, we find at least $2ab$ zeros for the $j$-th string.
These zeros are at different places for different $c$ and $j$, since $\lambda$ is not a root of unity.
In total, $f_p$ has at least $2a(r-a)$ zeros $y_1\in\C^\times$.

On the other hand, by the growth condition, the degree of $f_p$ in $y_1$ is less than $\frac{ae}r+a(a-1)+2a(r-a)$.
Since $F$ is homogeneous of degree $e$, the growth condition for the other $r-a$ variables shows that all exponents of $y_1$ in $f_p$ are greater than $\frac{ae}r+a(a-1)$.
So $f_p$ has fewer than $2a(r-a)$ zeros in $\C^\times$ unless $f_p=0$.
Hence $f_p=0$.

The value of $F$ at the string of length $r$ is a multiple of $y^e$.
By \cref{lem:wheel-algebra,lem:explicit-functions}, $P_{r,e}$ satisfies the assumptions on $F$, and its value at the string is not zero.
So a combination of $F$ and $P_{r,e}$ vanishes at the string, and it is zero.
\end{proof}

\subsection{The local algebra for all monodromies}\label{subsec:local-algebra}

For general $\psi$, the operators generate all classes from those of slope zero, and this shows that the values satisfy the wheel condition.
The other $\psi$ follow, because the structure constants are polynomials in $\tr\psi$.

\begin{lemma}\label{lem:family}
In the basis of \cref{prop:local-model}~\ref{it:lm-weights}, the matrix coefficients of the product and of the derivations $\partial_j$ of $\mathbb V(\psi)$ are polynomials in $\tr\psi$ that do not depend on $\psi$ otherwise.
\end{lemma}

\begin{proof}
We consider all $\psi$ at once.
On the product of $\mathrm{Com}_n$ with the variety $\SL_2(\C)$, there is the automorphism that is $\psi$ over the point $\psi$.
It is linear over $\cO(\SL_2(\C))$, and we take its trace on nilpotent ind-coherent sheaves relative to this ring.
The generators and their products are equivariant for $\SL_2(\C)\times\C^\times$ (\cref{subsec:one-slope-trace}).
So the endomorphism algebra of a finite sum of them is a rational representation.
Its twisted Hochschild complex is defined over $\cO(\SL_2(\C))$, and its derived restriction to a point $\psi$ is the complex for $\psi$.

As in \cref{thm:slopes}, the trace is a sum over the sequences of slopes, and each summand is the Hochschild homology of an algebra in degrees $\le0$.
So there is no cohomology in positive degrees, and $H^0$ commutes with the restriction to $\psi$.
The part of scalar weight zero of $H^0$ is a free $\cO(\SL_2(\C))$-module with the products of the classes $\bq_{r,e}(1)$ as a basis.
Indeed, for one slope, $H^0$ is the quotient of $(\cO(\C^{2k})\rtimes S_k)\otimes\cO(\SL_2(\C))$ by the twisted commutators.
Functions on $\C^{2k}$ have weights $\ge0$, so that in weight zero only the commutators of elements of $S_k$ occur.

The product is induced by a functor that is equivariant for $\SL_2(\C)$ and linear over $\cO(\SL_2(\C))$, and $\partial_j$ is induced by the tensor product with the bundles in \cref{lem:functions-classes}, on which $\SL_2(\C)$ acts as the identity.
Hence their matrix coefficients are regular functions on $\SL_2(\C)$.
Conjugation by an element of $\SL_2(\C)$ carries the trace of $\psi$ to that of its conjugate, and it fixes the classes $\bq_{r,e}(1)$.
So the coefficients are invariant under conjugation, and the invariant regular functions on $\SL_2(\C)$ are the polynomials in the trace.
\end{proof}

\begin{theorem}\label{thm:local-algebra}
Let $\psi\in\SL_2(\C)$ have the eigenvalues $\lambda^{\pm1}$.
For $r\ge1$ and $e\in\Z$, there are constants $\varsigma_{r,e}\in\C^\times$ that do not depend on $\psi$, with the following properties of the elements
\[
P_{r,e}=\frac{\varsigma_{r,e}}{\gcd(r,e)}\,\bq_{r,e}(1)\in\mathbb V(\psi).
\]
\begin{enumerate}
\item\label{it:alg-poly} $\mathbb V(\psi)$ is the commutative polynomial algebra on the $P_{r,e}$.
\item\label{it:alg-der} The matrix coefficients of the derivations $\partial_j$ in the monomials in the $P_{r,e}$ are polynomials in $\tr\psi$. If $\tr\psi=2$, then $\partial_j\bigl(\gcd(r,e)P_{r,e}\bigr)=r\gcd(r,e+j)P_{r,e+j}$.
\item\label{it:alg-one} $\sum_n\one_n=\exp\bigl(\sum_{k\ge1}(-1)^{k-1}P_{k,0}\bigr)$.
\item\label{it:alg-values} The value of $P_{r,e}$ is the function \eqref{eq:explicit}. If $\tr\psi\ne2$, then the map $x\mapsto x(z)$ of \cref{prop:local-values} is injective. It carries the product to the shuffle product \eqref{eq:shuffle} and $\partial_j$ to the multiplication by $\sum_iz_i^j$.
\end{enumerate}
\end{theorem}

For $\psi=\varphi^\nu$ and an orbit $\orb$ of length $\nu$, we write $P^\orb_{r,e}$ for $P_{r,e}$.

\begin{proof}
\emph{Step 1: $\lambda$ is not a root of unity.}
We show that the value of $\bq_{r,e}(1)$ is a nonzero multiple of the function $P_{r,e}(z)$.
Let $e=0$.
By \cref{prop:structure-sheaf} and \cref{prop:local-values}, the constant functions $1_n$ satisfy $\sum_n1_n=\exp\bigl(\sum_k\frac1k\bq_{k,0}(1)(z)\bigr)$.
We compare this with \cref{lem:explicit-functions}~\ref{it:ex-one} and take logarithms.
So
\begin{equation}\label{eq:slope-zero-values}
\bq_{k,0}(1)(z)=(-1)^{k-1}k\,P_{k,0}(z).
\end{equation}

Let $e\ne0$.
We use induction on $r$.
By the basis in \cref{prop:local-model}~\ref{it:lm-weights} and the degrees,
\[
\partial_e\bq_{r,0}(1)=a\,\bq_{r,e}(1)+x,
\]
where $a\in\C$ and $x$ is a combination of products of at least two classes of smaller rank.
By induction and \cref{lem:wheel-algebra}, $x(z)$ belongs to $\mathcal W_r$ and vanishes at the string $(y,\lambda y,\dots,\lambda^{r-1}y)$.
By \eqref{eq:slope-zero-values}, the left-hand side has the value $(-1)^{r-1}r\sum_iz_i^e\cdot P_{r,0}(z)$.
It belongs to $\mathcal W_r$, and it does not vanish at the string, because $\sum_i\lambda^{(i-1)e}\ne0$.
Hence $a\ne0$, and the value of $\bq_{r,e}(1)$ belongs to $\mathcal W_r$ and is not zero.
By \cref{prop:growth}, it satisfies the growth condition of \cref{lem:primitive}, and it is a multiple of $P_{r,e}(z)$.

\emph{Step 2: the factor is constant.}
By Step 1, for all $\lambda$ that are not roots of unity,
\begin{equation}\label{eq:rescaling}
\bq_{r,e}(1)(z)=c_{r,e}\,P_{r,e}(z)
\end{equation}
with $c_{r,e}\ne0$.
For these $\lambda$, we put $P_{r,e}=c_{r,e}^{-1}\bq_{r,e}(1)$.
By \cref{prop:local-values}~\ref{it:val-classes} and \cref{lem:explicit-functions}~\ref{it:ex-form}, $c_{r,e}$ is a rational function of $\lambda+\lambda^{-1}$.
We show that it has no zeros and no poles for $\lambda\in\C^\times$, so that it is constant.
By \eqref{eq:slope-zero-values}, $c_{r,0}=(-1)^{r-1}r$.

We compare the values at the string on the two sides of $(\partial_jP_{r,e})(z)=\sum_iz_i^j\cdot P_{r,e}(z)$.
Products vanish there.
By \cref{lem:explicit-functions}~\ref{it:ex-string}, the coefficient of $P_{r,e+j}$ in $\partial_jP_{r,e}$ for these $\lambda$ is
\begin{equation}\label{eq:string-coefficient}
\frac{[jr]}{[j]}\cdot\frac{[\gcd(r,e+j)]}{[\gcd(r,e)]} ,
\end{equation}
up to a power of $\lambda^{1/2}$.
Here, $\sum_i\lambda^{(i-1)j}$ is $[jr]/[j]$ up to such a power.
The coefficient is invariant under $\lambda^{1/2}\mapsto\lambda^{-1/2}$, and so is \eqref{eq:string-coefficient}.
Hence the power is $1$.

Let $\lambda_0\in\C^\times$, and suppose first that $[r]\ne0$ at $\lambda_0$, which includes $\lambda_0=1$.
Let $g=\gcd(r,e)$ and $g'=\gcd(r,e+1)$.
By \cref{lem:family}, the coefficient of $\bq_{r,e+1}(1)$ in $\partial_1\bq_{r,e}(1)$ and that of $\bq_{r,e}(1)$ in $\partial_{-1}\bq_{r,e+1}(1)$ are regular at $\lambda_0$.
They are
\[
[r]\,\frac{[g']}{[g]}\cdot\frac{c_{r,e}}{c_{r,e+1}}\qquad\text{and}\qquad[r]\,\frac{[g]}{[g']}\cdot\frac{c_{r,e+1}}{c_{r,e}} .
\]
Since $g$ and $g'$ divide $r$, $[g]$ and $[g']$ are not zero at $\lambda_0$.
So $c_{r,e}/c_{r,e+1}$ has neither a zero nor a pole at $\lambda_0$.
Starting from $c_{r,0}$, we obtain the claim for all $e$.

Suppose now that $[r]=0$ at $\lambda_0$.
Then $\lambda_0\ne1$ is a root of unity whose order $d$ divides $r$.
By \cref{lem:explicit-functions}~\ref{it:ex-nonzero}, $P_{r,e}(z)\ne0$ at $\lambda_0$, and the left-hand side of \eqref{eq:rescaling} is regular.
So $c_{r,e}$ has no pole at $\lambda_0$.
For $e\ne0$, the coefficient of $\bq_{r,e}(1)$ in $\partial_e\bq_{r,0}(1)$ is regular at $\lambda_0$, and it is
\[
\frac{[er]\,[g]}{[e]\,[r]}\cdot\frac{c_{r,0}}{c_{r,e}} .
\]
At $\lambda_0$, $[N]$ has a simple zero if $d\mid N$ and no zero otherwise.
Since $d\mid r$, we have $d\mid g$ if and only if $d\mid e$.
So the first factor has neither a zero nor a pole at $\lambda_0$, and $c_{r,e}$ has no zero there.

\emph{Step 3: the theorem.}
We put $\varsigma_{r,e}=\gcd(r,e)/c_{r,e}$, so that $P_{r,e}=c_{r,e}^{-1}\bq_{r,e}(1)$ in $\mathbb V(\psi)$ for every $\psi$.
Both sides of \eqref{eq:rescaling} are rational in $z$ with coefficients that are polynomials in $\tr\psi$.
So the value of $P_{r,e}$ is the function \eqref{eq:explicit} for every $\psi$.

\ref{it:alg-poly}, \ref{it:alg-values}
By \cref{prop:local-model}~\ref{it:lm-weights}, the products of the $P_{r,e}$ in the order of increasing slopes form a basis of $\mathbb V(\psi)$.
Classes of one slope commute by \cref{prop:spectral-sectors}.
If $\tr\psi\ne2$, then $\lambda\ne1$, and by \cref{lem:independence}, the values of the basis elements are linearly independent.
So the map to functions is injective, and $\mathbb V(\psi)$ is commutative, because the shuffle product is.
This proves \ref{it:alg-poly} for $\tr\psi\ne2$.
By \cref{lem:family}, commutativity holds for all $\psi$, and the basis consists of the monomials.
The other claims of \ref{it:alg-values} are contained in \cref{prop:local-values}.

\ref{it:alg-one} This is \cref{prop:structure-sheaf} with $\bq_{k,0}(1)=(-1)^{k-1}k\,P_{k,0}$.

\ref{it:alg-der} The first claim is \cref{lem:family}.
For the second, the coefficients depend only on $\tr\psi$, and we may take $\psi=1$.
Before we pass to the quotient, we consider $y=\partial_j\bq_{r,e}(1)$ in the part of scalar weight zero of the trace.
Let $f$ be a symmetric function on $(\C^2)^r$ that vanishes on the small diagonal.
It acts on the objects of one slope through the map that repeats each of the $k$ points $r/k$ times, $k=\gcd(r,e)$, and for $\psi=1$, the fixed locus of a $k$-cycle is the small diagonal of $(\C^2)^k$.
So $f\bq_{r,e}(1)=0$ by \cref{prop:one-slope-trace}.
Functions commute, so that $fy=0$.
The decomposition by slopes is linear over these functions, by the version of \cref{thm:slopes}~\ref{it:slopes-sod} for the linear model, and so is the decomposition by conjugacy classes.
In the summand of a product of $l$ cycles, they act on polynomial functions on $\C^{2l}$ by restriction along a finite map from $\C^{2l}$ to $(\C^2)^r/S_r$.
If $l\ge2$, then the image of this map is not contained in the small diagonal, and some $f$ does not vanish on it.
So the component of $y$ in this summand is zero.
Hence $\partial_jP_{r,e}$ is a multiple of $P_{r,e+j}$, and the factor is the value of \eqref{eq:string-coefficient} at $\lambda=1$, which is $r\gcd(r,e+j)/\gcd(r,e)$.
\end{proof}

The constants $\varsigma_{r,e}$ with $r\nmid e$ are not needed explicitly.
We record the coefficient computed above.

\begin{lemma}\label{lem:single-coefficient}
Let $\psi\in\SL_2(\C)$ have the eigenvalues $\lambda^{\pm1}$, where $\lambda$ is not a root of unity.
For $j\ne0$, the coefficient of $\gcd(r,e+j)P_{r,e+j}$ in $\partial_j\bigl(\gcd(r,e)P_{r,e}\bigr)$ is
\[
\frac{[jr]}{[j]}\cdot\frac{\gcd(r,e)}{[\gcd(r,e)]}\cdot\frac{[\gcd(r,e+j)]}{\gcd(r,e+j)} .
\]
For all other $\psi$, it is the limit of this expression.
\end{lemma}

\begin{proof}
The first claim is \eqref{eq:string-coefficient}.
The second follows from \cref{thm:local-algebra}~\ref{it:alg-der}.
\end{proof}

\subsection{Endomorphisms that are linear over functions}\label{subsec:torsion-free}

In small rank, an element of $\Vspecz_n$ is determined by its values at general local systems.
There, $\Vspecz_n$ is generated by $\one_n$ over the functions.
This gives the uniqueness that we need for \cref{thm:fixed-rank}.
The proof uses \cref{lem:evaluation,lem:functions}, whose proofs do not depend on this subsection.

\begin{proposition}\label{prop:torsion-free}
Let $n<2s_0$.
Then the identity is the only $\cO(\Loc_n(M))$-linear endomorphism of $\Vspecz_n$ that fixes $\one_n$.
\end{proposition}

\begin{proof}
Let $n\ge1$ and $s=s_0$.
We show that for every $x\in\Vspecz_n$, there are $f,g\in\cO(\Loc_n(M))$ such that $fx=g\one_n$ and $f$ is injective on $\Vspecz_n$.
This suffices.
Indeed, if $\vartheta$ is such an endomorphism, then $f\vartheta(x)=\vartheta(g\one_n)=g\one_n=fx$, and $\vartheta(x)=x$.

\emph{Values.}
Let $\mathfrak P=\sum_\orb n_\orb\orb$ be a stable multiset of $n$ characters.
If $\tau_\nu=2$ for an orbit $\orb$ of length $\nu$ in $\mathfrak P$, then $s\mid\nu$, since $s$ is the order of the eigenvalues of $\varphi$.
Since $n<2s$, this happens for at most one orbit, and then $\nu=s$ and $n_\orb=1$.
In rank one, the local algebra is $\C[z^{\pm1}]$ by \cref{thm:local-algebra}~\ref{it:alg-poly}, and $x\mapsto x(z)$ is injective.
For all other orbits, this map is injective by \cref{thm:local-algebra}~\ref{it:alg-values}.
So the part of $\mathfrak P$ of $\ev(x)$ is given by a rational function $x_{\mathfrak P}$ of variables $z_{\orb,i}$ with $1\le i\le n_\orb$.
By \cref{lem:evaluation}~\ref{it:ev-injective}, $x=0$ if all $x_{\mathfrak P}$ vanish.
The function for $\one_n$ is $1$.
By \cref{lem:evaluation}~\ref{it:ev-operators}, $f\in\cO(\Loc_n(M))$ acts on $x_{\mathfrak P}$ as the multiplication by its value at the semisimple local system
\[
\rho_{\mathfrak P,z}=\bigoplus_\orb\bigoplus_i\rho_{\orb,z_{\orb,i}},
\]
where $\rho_{\orb,z}$ is the irreducible local system with the characters in $\orb$ on which $\rho(t^\nu)$ acts by $z$.
Indeed, $\cO(\Loc_n(M))$ is generated by traces of elements of $\pi_1(M)$ (\cref{lem:functions}).

\emph{Families.}
If $\tau_\nu\ne2$, then $\dual E^{\varphi^\nu}$ is finite.
So there are finitely many multisets $\mathfrak P$ without an orbit of length $s$, and we regard each as a family of one element.
The others are of the form $\mathfrak P'+\orb$, where $\mathfrak P'$ is one of finitely many multisets and $\orb$ is an orbit of length $s$.
For each $\mathfrak P'$ and each connected component $C$ of $\dual E^{\varphi^s}$ that contains orbits of length $s$, up to the action of $\varphi$, we obtain a family with the parameter $\chi\in C$.
By \cref{lem:evaluation}~\ref{it:ev-product} and~\ref{it:ev-generators}, $x_{\mathfrak P}$ depends on $\chi$ as a regular function on $C$.
So $x$ defines a rational function $x_Y$ on the irreducible variety $Y$ of all parameters $(\chi,z)$ of a family.

Let $Y_1,\dots,Y_l$ be the families, and let $Z_i\subset\operatorname{Spec}\cO(\Loc_n(M))$ be the closure of the set of the points $\rho_{\mathfrak P,z}$ for $Y_i$.
Traces separate semisimple local systems, and $\rho_{\mathfrak P,z}$ determines $\mathfrak P$ and the numbers $z_{\orb,i}$ up to permutations.
So $Z_i$ is birational to the quotient of $Y_i$ by the finite group of these permutations and of the action of $\varphi$ on the parameter $\chi$.
The function $x_{Y_i}$ is invariant under this group, and it is a rational function on $Z_i$.

\emph{No $Z_i$ contains another one.}
Suppose that $Z_i\subset Z_j$ with $i\ne j$.
The characters of the fiber in $\rho_{\mathfrak P,z}$ vary in $Z_j$ as in the family, where $\chi$ may be any point of $C$.
If $Y_i$ has a parameter $\chi$, then a general $\chi$ does not belong to the finitely many characters in the multisets $\mathfrak P'$.
So $Y_j$ has the same component $C$ and the same $\mathfrak P'$, and $i=j$.
If neither $Y_i$ nor $Y_j$ has a parameter $\chi$, then the two multisets agree, and $i=j$.
In the remaining case, $Y_j$ has a parameter $\chi$ and $Y_i$ has none.
On $Z_j$, the matrix $\rho(t)^s$ has an eigenvalue of multiplicity at least $s$, because it acts on $\rho_{\orb,z}$ by the scalar $z$ if $\orb$ has length $s$.
At a general point of $Y_i$, all orbits have lengths $\nu$ with $s\nmid\nu$.
Then the multiplicity of every eigenvalue of $\rho(t)^s$ on $\rho_{\orb,z}$ is the greatest common divisor of $\nu$ and $s$, which is less than $s$.
For general $z$, different summands have different eigenvalues.
This is a contradiction.

\emph{Conclusion.}
Let $x\in\Vspecz_n$.
For each $i$, there are $a_i,b_i\in\cO(\Loc_n(M))$ with $a_ix_{Y_i}=b_i$ on $Z_i$ and $a_i\ne0$ on $Z_i$.
There is also $h_i\in\cO(\Loc_n(M))$ that vanishes on all $Z_j$ with $j\ne i$ and not on $Z_i$.
Let $f=\sum_ia_ih_i$ and $g=\sum_ib_ih_i$.
Then $fx$ and $g\one_n$ have the same functions on all families, and hence $fx=g\one_n$.
Since $f$ is not zero on any $Z_i$, it is injective on $\Vspecz_n$.
\end{proof}
\section{The comparison in degree zero}\label{sec:degree-zero}

In this section, we prove \cref{thm:degree-zero,thm:fixed-rank}.
Both sides are polynomial algebras with matching generators, so that an isomorphism of algebras is easy to write down.
The work lies in the operators.
We compare them at the orbits of $\varphi$ on the characters of the fiber, where the two sides become the same algebra for every monodromy.

\subsection{The statements used}\label{subsec:used}

We first list what we use from \cref{sec:basis,sec:hecke,sec:slopes,sec:spectral-operators}.
\Cref{fig:dependence} shows how the statements enter.
For a vector $x=(r,e)$ with $r\ge1$, we write $\gcd(x)=\gcd(r,e)$.

On the automorphic side, we use the following statements.
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*,widest=5]
\item\label{it:use-basis} The multisets of triples form a basis of $\bigoplus_n\Vautz_n$ (\cref{thm:basis}), and the product defined by parabolic induction is the union of multisets (\cref{thm:product}). Hence $\bigoplus_n\Vautz_n$ is the polynomial algebra on the classes $\br{r,e,c}$.
\item\label{it:use-whittaker} The classes of the Whittaker sheaves are given by $\sum_nv_n=\exp\sum_{k\ge1}\frac{(-1)^{k-1}}k\br{k,0,0}$ (\cref{prop:whittaker-class}).
\item\label{it:use-loops} The operators $T_{m,\gamma}$ with $m\ne0$ are derivations (\cref{thm:product-rule}). On a single class, they are given by \cref{thm:all-loops}. Its coefficients $\Gamma^{(j)}_p$ are polynomials in one variable, indexed by an integer $j\ne0$ and a multiset $p$ of vectors.
\item\label{it:use-realization} If $\varphi$ is hyperbolic, then the classes $\br{r,e,c}$ have a realization by functions of $z_1,\dots,z_r$ (\cref{thm:realization}), which we recall in the proof of \cref{lem:local-comparison}.
\item\label{it:use-exterior} For $\gamma\in\Z^2$, let $\gamma_j\in\Z^2$ be given by $(\gamma t)^j=\gamma_jt^j$. By \cref{prop:exterior-powers},
\[
\sum_{i\ge0}\Lambda^i_\gamma w^i=\exp\sum_{j\ge1}\frac{(-1)^{j-1}}jT_{j,\gamma_j}w^j .
\]
\end{enumerate}

On the spectral side, $\bq_{r,e}$ is a linear map on the functions on $\dual E^{\varphi^k}$ with $k=\gcd(r,e)$, and $\bq_{r,e}(f)=\bq_{r,e}(f\circ\varphi)$.
We use the following statements.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=*,widest=5]
\item\label{it:use-sectors} The classes $\bq_{r,e}(f)$ of one slope $e/r$ commute. The products in the order of increasing slopes give an isomorphism of vector spaces
\[
\bigotimes_{\text{slopes}}\Sym\Bigl(\bigoplus_{(r,e)}\cO\bigl(\dual E^{\varphi^{\gcd(r,e)}}\bigr)_\varphi\Bigr)\longrightarrow\bigoplus_{n\ge0}\Vspecz_n ,
\]
where the sum is over the vectors of the given slope, and the index $\varphi$ denotes coinvariants (\cref{prop:spectral-sectors}).
\item\label{it:use-derivation} The multiplications by the functions $\tr\rho(\kappa)$ are derivations (\cref{thm:spectral-product-rule}).
\item\label{it:use-structure} The classes of the structure sheaves are given by $\sum_n\one_n=\exp\sum_{k\ge1}\frac1k\bq_{k,0}(1)$ (\cref{prop:structure-sheaf}).
\item\label{it:use-local} The trace has a local description at every finite orbit of $\varphi$ on $\dual E$ (\cref{prop:local-model,thm:local-algebra,lem:single-coefficient}), which we recall in \cref{subsec:evaluation}.
\item\label{it:use-torsion} If $n<2s_0$, then the identity is the only $\cO(\Loc_n(M))$-linear endomorphism of $\Vspecz_n$ that fixes $\one_n$ (\cref{prop:torsion-free}).
\end{enumerate}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt,text width=3.55cm,minimum height=0.95cm},
  main/.style={box,very thick}]
\node[font=\small] at (0,1.05) {automorphic side};
\node[font=\small] at (4.9,1.05) {comparison};
\node[font=\small] at (9.8,1.05) {spectral side};
\node[box] (basis) at (0,0) {basis, product,\\Whittaker class\\\ref{it:use-basis}, \ref{it:use-whittaker}};
\node[box] (loops) at (0,-2) {operators along loops\\\ref{it:use-loops}, \ref{it:use-realization}};
\node[box] (sect) at (9.8,0) {generators, $\one_n$\\\ref{it:use-sectors}, \ref{it:use-derivation}, \ref{it:use-structure}};
\node[box] (local) at (9.8,-2) {algebra at one orbit\\\ref{it:use-local}};
\node[box] (ev) at (9.8,-4) {evaluation is injective,\\one constant for all orbits\\\cref{lem:evaluation,prop:constants}};
\node[box] (loc) at (4.9,-2) {same coefficients\\\cref{lem:local-comparison}};
\node[box] (map) at (4.9,-4) {explicit isomorphism\\\cref{prop:explicit}};
\node[box] (gen) at (9.8,-6) {generation by $\one_n$\\\cref{thm:generation}};
\node[main] (main) at (4.9,-6) {degree zero\\\cref{thm:degree-zero}};
\node[main] (rank) at (0,-6) {a fixed rank\\\cref{thm:fixed-rank}};
\draw[->] (basis) -- (map);
\draw[->] (loops) -- (loc);
\draw[->] (loops) -- (map);
\draw[->] (local) -- (loc);
\draw[->] (local) -- (ev);
\draw[->] (sect.east) -- ++(0.35,0) |- (ev.east);
\draw[->] (loc) -- (map);
\draw[->] (ev) -- (map);
\draw[->] (ev) -- (gen);
\draw[->] (map) -- (main);
\draw[->] (gen) -- (main);
\draw[->] (map) -- (rank);
\end{tikzpicture}
\caption{The proof of \cref{thm:degree-zero}. An arrow from one box to another means that the first is used in the proof of the second. The boxes in the two upper rows at the left and at the right are the statements from \cref{sec:basis,sec:hecke,sec:slopes,sec:spectral-operators}. The proof of \cref{thm:fixed-rank} also uses \ref{it:use-torsion} and the evaluation. Nothing from \cref{sec:negative-automorphic,sec:negative-spectral,sec:all-degrees} is used.}
\label{fig:dependence}
\end{figure}

\subsection{Evaluation at orbits of characters}\label{subsec:evaluation}

We replace an element of $\Vspecz_n$ by its leading terms at the points of the coarse space of $\Loc_n$ that $\varphi$ fixes.
These terms lie in an algebra with the same generators for every $\varphi$, and they determine the element.

Let $\orb$ be a finite orbit of $\varphi$ on $\dual E$, and let $\nu$ be its length.
Near a character $\chi\in\orb$, the stack $\Loc_n$ is described by pairs of commuting matrices, on which $\varphi^\nu$ acts through its action on $\C^2$.
We call this the linear model.
By \cref{prop:local-model}, the trace of $\varphi^\nu$ on the linear model is graded by the weights of the scalars $\C^\times\subset\GL_2(\C)$.
In cohomological degree zero, the weights are $\ge0$, and the elements of positive weight form an ideal that is stable under multiplication by functions.
By \cref{thm:local-algebra}, the quotient by this ideal has the following properties for every $\varphi$ and $\orb$.
\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=*,widest=4]
\item\label{it:local-poly} It is the commutative polynomial algebra on generators $P^\orb_{r,e}$ with $r\ge1$ and $e\in\Z$.
\item\label{it:local-const} The class of a single cycle with the function $1$ is $\varsigma_{r,e}^{-1}\gcd(r,e)P^\orb_{r,e}$, where $\varsigma_{r,e}\in\C^\times$ depends neither on $\varphi$ nor on $\orb$.
\item\label{it:local-der} For $j\ne0$, the trace of the $j$-th power of the holonomy along $t^\nu$ acts as a derivation $\partial^\orb_j$. Its matrix coefficients in the monomials in the $P^\orb_{r,e}$ are polynomials in $\tau_\nu$ that do not depend on $\varphi$ and $\orb$ otherwise. If $\tau_\nu=2$, then $\partial^\orb_j\bigl(\gcd(r,e)P^\orb_{r,e}\bigr)=r\gcd(r,e+j)P^\orb_{r,e+j}$.
\item\label{it:local-one} The local classes of the structure sheaves are the terms of $\exp\sum_{k\ge1}(-1)^{k-1}P^\orb_{k,0}$.
\end{enumerate}

Let $\mathfrak P=\sum_\orb n_\orb\orb$ be a finite multiset of characters that is stable under $\varphi$.
Near the corresponding point of the coarse space, $\Vspecz_n$ with $n=\sum_\orb n_\orb\nu$ maps to the tensor product of the local traces of rank $n_\orb$ over the orbits $\orb$ (\cref{prop:local-model}).
We divide by the elements of positive weight and take all $\mathfrak P$ together.
This gives a linear map $\ev$ from $\bigoplus_n\Vspecz_n$ to the completed polynomial algebra in all $P^\orb_{r,e}$.
In this algebra, we allow infinite sums of monomials, but only finitely many monomials for each $\mathfrak P$.
The monomial $\prod_iP^{\orb_i}_{r_i,e_i}$ belongs to $\mathfrak P=\sum_ir_i\orb_i$.

\begin{lemma}\label{lem:evaluation}
The map $\ev$ has the following properties.
\begin{enumerate}
\item\label{it:ev-product} It is a homomorphism of algebras.
\item\label{it:ev-operators} For $m\ne0$ and $\gamma\in\Z^2$, it carries the multiplication by $\tr\rho(\gamma t^m)$ to the derivation $\sum_{\orb:\,\nu\mid m}\bigl(\sum_{\chi\in\orb}\chi(\gamma)\bigr)\partial^\orb_{m/\nu}$. It carries the multiplication by $\tr\rho(\gamma)$ to the multiplication of the part of $\mathfrak P$ by $\sum_\orb n_\orb\sum_{\chi\in\orb}\chi(\gamma)$.
\item\label{it:ev-generators} The coefficient of $P^\orb_{r,e}$ in $\ev(\bq_{\nu r,\nu e}(f))$ is
\[
\Bigl(\sum_{\chi\in\orb}f(\chi)\Bigr)\varsigma_{r,e}^{-1}\gcd(r,e) .
\]
All monomials that are not of this form for some $\orb$ have the coefficient zero.
\item\label{it:ev-injective} An element is zero if all its parts for multisets $\mathfrak P$ of characters of finite order are zero.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:ev-product} The scalars act on the linear models compatibly with the products.
Objects supported at different characters have no extensions, and their products are external products.
Hence the part of $\mathfrak P$ of a product is the sum over the decompositions $\mathfrak P=\mathfrak P'+\mathfrak P''$ into stable multisets.
The other decompositions are permuted by $\varphi$ without fixed points and do not contribute to the trace.

\ref{it:ev-operators} Near $\mathfrak P$, the universal local system is the sum of its parts at the characters, and $\rho(t)$ permutes these parts as $\varphi$ permutes the characters.
Only the characters fixed by $\varphi^m$ contribute to the trace of $\rho(\gamma t^m)$.
On the part at $\chi$, the matrix $\rho(\gamma)$ is $\chi(\gamma)$ times the exponential of a linear form in the two commuting matrices.
Hence, up to terms that raise the weight, the trace on this part is $\chi(\gamma)$ times the trace of the power $m/\nu$ of the holonomy along $t^\nu$.
For $m=0$, all characters contribute, and the trace on the part at $\chi$ is $n_\orb\chi(\gamma)$ up to terms that raise the weight.

\ref{it:ev-generators} Let $k=\gcd(\nu r,\nu e)$, and let $X$ be the object of rank $\nu r/k$ whose $k$-th power carries the cycle.
Near $r\orb$, this power is the sum over the maps $\{1,\dots,k\}\to\orb$ whose fibers all have $k/\nu$ elements.
The cycle, twisted by $\varphi$, fixes exactly $\nu$ of them, one for each value at $1$.
By \cref{lem:cyclic}~\ref{it:cyc-iso}, each of the $\nu$ maps contributes the class of one cycle of length $k/\nu=\gcd(r,e)$ for $\varphi^\nu$.
No sign occurs.
Indeed, $S_k$ acts on the powers of $X$ by the symmetry of the external product (see the proof of \cref{lem:endomorphisms}).
We group the factors by their characters with the same symmetry.
Then the cycle becomes the external product of maps of degree zero between the groups, as in \cref{lem:cyclic}, and their composite is the cycle of the $k/\nu$ factors at one character.

To see that no other constant enters, we fix the isomorphism between $X$ and its image under $\varphi$, because a scalar $a$ in it would change the class by $a^k$.
The object $X$ is the external product of the structure sheaf of $\dual E$ of the algebra $\C[\varepsilon]$ and of an object of the trace-zero part of the linear model.
The latter has a unique $\SL_2(\C)$-equivariant structure, since $\SL_2(\C)$ has no nontrivial characters.
Translations of $\dual E$ carry $X$ from one character to another, and $\varphi$ permutes them.
So the isomorphism is determined, and its composite along $\orb$ is the corresponding isomorphism for $\varphi^\nu$.
The $\nu$ maps give the sum over $\orb$, and \ref{it:local-const} gives the class of the cycle.

For $e=0$, the classes of the structure sheaves determine the constants.
The coefficient of $P^\orb_{r,0}$ in the evaluation of $\sum_k\frac1k\bq_{k,0}(1)$ is $\frac1{\nu r}\cdot\nu r\,\varsigma_{r,0}^{-1}$.
By \ref{it:use-structure} and \ref{it:local-one}, it is $(-1)^{r-1}$, so that
\begin{equation}\label{eq:constant-slope-zero}
\varsigma_{r,0}=(-1)^{r-1} .
\end{equation}

\ref{it:ev-injective} By \ref{it:use-sectors}, an element is a sum over multisets $\{(r_1,e_1),\dots,(r_l,e_l)\}$ of terms given by functions $F$ on $\prod_i\dual E^{\varphi^{k_i}}$, where $k_i=\gcd(r_i,e_i)$.
We may choose $F$ invariant under $\varphi$ in each factor and under the permutations of equal vectors.
Let $\orb_i\subset\dual E^{\varphi^{k_i}}$ be orbits of lengths $\nu_i$.
By \ref{it:ev-product} and \ref{it:ev-generators}, the coefficient of $\prod_iP^{\orb_i}_{(r_i,e_i)/\nu_i}$ in the evaluation is a nonzero multiple of the value of $F$ at the points of $\prod_i\orb_i$.
Indeed, the monomial determines the vectors $(r_i,e_i)$ and the orbits up to a permutation.
The group $\dual E^{\varphi^{k_i}}$ is diagonalizable.
Hence its functions are reduced, and its points of finite order are dense.
So $F=0$ if all these coefficients vanish for orbits of characters of finite order.
\end{proof}

\begin{proposition}\label{prop:commutative}
The algebra $\bigoplus_n\Vspecz_n$ is commutative.
It is the symmetric algebra of $\bigoplus_{r\ge1,\,e\in\Z}\cO\bigl(\dual E^{\varphi^{\gcd(r,e)}}\bigr)_\varphi$, embedded by the maps $\bq_{r,e}$.
\end{proposition}

\begin{proof}
By \cref{lem:evaluation}~\ref{it:ev-product} and~\ref{it:ev-injective}, the algebra embeds into a commutative algebra.
Hence the symmetric algebra maps to it, and this map is an isomorphism by \ref{it:use-sectors}.
\end{proof}

\subsection{The local comparison}\label{subsec:local-comparison}

Next, we show that the derivations $\partial^\orb_j$ have the same coefficients as the operators $T_{m,\gamma}$ on the automorphic side.

\begin{lemma}\label{lem:local-comparison}
Let $\orb$ be a finite orbit of length $\nu$, let $j\ne0$, and let $x=(r,e)$ with $r\ge1$.
With the coefficients $\Gamma^{(j)}_p$ of \cref{thm:all-loops} for the vector $x$,
\[
\partial^\orb_j\bigl(\gcd(x)P^\orb_x\bigr)=\sum_p\Gamma^{(j)}_p(\tau_\nu)\prod_i\gcd(x_i)P^\orb_{x_i} ,
\]
where the sum is over the multisets $p=\{x_1,\dots,x_l\}$ of vectors with the sum $(r,e+j)$.
\end{lemma}

\begin{proof}
For each $p$, the coefficients on both sides are polynomials in $\tau_\nu$, by \ref{it:local-der} and \ref{it:use-loops}.
So it suffices to compare them for infinitely many values of $\tau_\nu$.
We take $\nu=1$, a hyperbolic matrix $\varphi$ with the eigenvalues $\lambda^{\pm1}$, and the orbit of the trivial character.
Both sides are then realized by symmetric functions of $z_1,\dots,z_r$.

By \cref{thm:realization}, $\br{r,e,c}$ is realized by
\[
\sum_{\sigma\in S_r}\ \prod_{i\in\Z/r}\frac{1-\lambda}{1-\lambda z_{\sigma(i+1)}/z_{\sigma(i)}}\,z_{\sigma(i)}^{a_i},\qquad a_i=\Bigl\lfloor\frac{ie}r\Bigr\rfloor-\Bigl\lfloor\frac{(i-1)e}r\Bigr\rfloor ,
\]
the product is the shuffle product without a factor, and $T_{j,\gamma}$ is the multiplication by $\sum_iz_i^j$.
By \cref{thm:local-algebra}, $\gcd(r,e)P_{r,e}$ is realized by the product of $\prod_{i<l}\omega(z_i/z_l)$ and the same sum with the exponents $b_i=\lceil ie/r\rceil-\lceil(i-1)e/r\rceil$ in place of $a_i$.
There, the product is the shuffle product with the factors $\omega(z_i/z_l)$ for pairs of variables in different groups, and $\partial_j$ is the multiplication by $\sum_iz_i^j$.

The sum depends only on the cyclic word of the exponents.
By the proof of \cref{lem:explicit-functions}~\ref{it:ex-form}, $(a_i)$ is a rotation of $(b_i)$.
So multiplication by $\prod_{i<l}\omega(z_i/z_l)$ carries the realization of $\br{r,e,c}$ to that of $\gcd(r,e)P_{r,e}$, and one product to the other.
It commutes with the multiplication by $\sum_iz_i^j$.
The realization of $\br{r,e,c}$ does not depend on $c$.
If we forget the displacements, then $T_{j,\gamma}$ has the coefficients $\Gamma^{(j)}_p(\tau)$ by \eqref{eq:no-displacements}.
The realization of the algebra generated by the $P_{r,e}$ is injective, and the claim follows for hyperbolic $\varphi$.
The traces of hyperbolic matrices in $\SL_2(\Z)$ take infinitely many values.
\end{proof}

If $\tau_\nu=2$, then \cref{lem:local-comparison} is an identity between elements of the algebra in \ref{it:local-poly}.
The functions that realize $P_{r,e}$ for $\tau_\nu\ne2$ vanish in the limit if $r\ge2$.

\subsection{One constant for all orbits}\label{subsec:constants}

A class $\bq_{r,e}(f)$ has values at orbits of several lengths.
We show that the constant $\varsigma_{r,e}$ normalizes all of them at once.
If this failed, then the operators could not agree where orbits of length $\nu$ tend to a shorter orbit.

\begin{proposition}\label{prop:constants}
Let $f$ be a function on $\dual E^{\varphi^k}$ with $k=\gcd(r,e)$.
Then
\[
\varsigma_{r,e}\,\ev\bigl(\bq_{r,e}(f)\bigr)=\sum_{\orb:\,\nu\mid k}(-1)^{(\nu-1)\frac r\nu(\frac e\nu+1)}\Bigl(\sum_{\chi\in\orb}f(\chi)\Bigr)\frac k\nu\,P^\orb_{r/\nu,\,e/\nu} .
\]
\end{proposition}

\begin{proof}
By \cref{lem:evaluation}~\ref{it:ev-generators}, we have to show for all $\nu\ge1$ and $x=(r,e)$ that
\begin{equation}\label{eq:constants}
\varsigma_{\nu x}\,\varsigma_x^{-1}=(-1)^{(\nu-1)r(e+1)} .
\end{equation}
For $\nu=1$, both sides are $1$.
For $e=0$, \eqref{eq:constant-slope-zero} gives $(-1)^{\nu r-1}(-1)^{r-1}=(-1)^{(\nu-1)r}$ on the left.
Let $\nu\ge2$ and $e\ne0$.
The idea is to compute one constant both at a free orbit and at a fixed point to which free orbits tend.

Let $\xi\in\SL_2(\C)$ be diagonalizable with the eigenvalues $\lambda_0^{\pm1}$, where $\lambda_0$ is a root of unity of exact order $\nu$.
We consider the trace of $\xi$ on the linear model, without completion.
The proofs of \cref{prop:local-model} and of \cref{lem:evaluation}~\ref{it:ev-product}--\ref{it:ev-generators} are local.
They apply to $\mathrm{Com}_n$ in place of $\Loc_n$, with the points of $\C^2$ in place of characters and the translation by a point in place of the tensor product with a character.
Indeed, two modules over $\C[x_1,x_2]$ with disjoint supports have no extensions.
The fixed point $0$ has the local monodromy $\xi$.
All other points have free orbits of length $\nu$, with the local monodromy $\xi^\nu=1$.
Since $\xi^\nu=1$, the classes of single cycles for the vectors $(\nu r,0)$ and $\nu x$ are given by the functions on $\C^2$ modulo $\xi$.

We multiply $\bq_{\nu r,0}(1)$ by the trace of the $\nu e$-th power of the holonomy along $t$.
Modulo products of classes of smaller rank, the result is $\bq_{\nu x}(g)$ for a function $g$ on $\C^2$ that is invariant under $\xi$.
The multiplication preserves the weight, so that $g$ is a constant.
We compute it twice, modulo products.

\emph{At a free orbit,} the operator is $\nu\partial_e$.
It sends $\nu\,\varsigma_{r,0}^{-1}\,rP_{r,0}$ to $\nu^2r\,\varsigma_{r,0}^{-1}\gcd(x)P_x$ by \ref{it:local-der} for the trace $2$.
The class $\bq_{\nu x}(g)$ has the value $\nu g\,\varsigma_x^{-1}\gcd(x)P_x$.
Hence
\[
g=\nu r\,\varsigma_x\,\varsigma_{r,0}^{-1} .
\]

\emph{At the point $0$,} the operator is $\partial_{\nu e}$.
By \cref{lem:single-coefficient}, the coefficient of $\gcd(\nu r,\nu e)P_{\nu x}$ in $\partial_{\nu e}(\nu rP_{\nu r,0})$ is the limit for $\lambda\to\lambda_0$ of the expression given there.
We put $l=\gcd(r,e)$.
All four brackets vanish to first order at $\lambda_0$, and the limit is $\nu r\,\lambda_0^{\nu(\nu er+l-e-r)/2}$.
Modulo $2$, we have $l\equiv re+r+e$.
If $\nu$ is even, then $\lambda_0^{\nu/2}=-1$, and the limit is $(-1)^{re}\nu r$.
If $\nu$ is odd, then $\nu er+l-e-r$ is even, and the limit is $\nu r$.
In both cases, it is $(-1)^{(\nu-1)re}\nu r$.
Comparing the coefficients of $P_{\nu x}$, we obtain $g=(-1)^{(\nu-1)re}\nu r\,\varsigma_{\nu x}\,\varsigma_{\nu r,0}^{-1}$.

The two values of $g$ give
\[
\varsigma_{\nu x}\,\varsigma_x^{-1}=(-1)^{(\nu-1)re}\,\varsigma_{\nu r,0}\,\varsigma_{r,0}^{-1} .
\]
By \eqref{eq:constant-slope-zero}, the right-hand side is $(-1)^{(\nu-1)re}(-1)^{(\nu-1)r}$.
This proves \eqref{eq:constants}.
\end{proof}

\subsection{The isomorphism}\label{subsec:isomorphism}

We define the comparison on generators.
For $c\in A_k/\varphi$, the function $\chi\mapsto\chi(c)$ on $\dual E^{\varphi^k}$ is defined up to composition with $\varphi$, so that its class in the coinvariants is well defined.
Let
\begin{equation}\label{eq:theta}
\Theta^0\colon\bigoplus_n\Vautz_n\to\bigoplus_n\Vspecz_n,\quad
\Theta^0\bigl(\br{r,e,c}\bigr)=\varsigma_{r,e}\,\bq_{r,e}\bigl(\chi\mapsto\chi(c)\bigr),
\end{equation}
be the homomorphism of algebras with these values on the generators.
It exists and is unique by \ref{it:use-basis} and \cref{prop:commutative}.

\begin{lemma}\label{lem:automorphic-evaluation}
Let $m\ne0$ and $\gamma\in\Z^2$.
On the parts for characters of finite order,
\[
\ev\circ\Theta^0\circ T_{m,\gamma}=\sum_{\orb:\,\nu\mid m}\Bigl(\sum_{\chi\in\orb}\chi(\gamma)\Bigr)\partial^\orb_{m/\nu}\circ\ev\circ\Theta^0 .
\]
\end{lemma}

\begin{proof}
The map $\ev\circ\Theta^0$ is a homomorphism of algebras.
By \ref{it:use-loops}, both sides are derivations along it, and it suffices to compare them on a class $\br{r,e,c}$.
The idea is to evaluate the formula of \cref{thm:all-loops} by Fourier analysis on finite groups.

We use \eqref{eq:loop-formula} modulo $N$, and we write $q=\{y_1,\dots,y_l\}$ with $y_i=(r_i,e_i)$ for the multiset and $\nu'$ for the index $\nu$ there.
So $\delta$ divides $\nu'$, and $\nu'$ divides $m$, $r$, $e$ and all $y_i$.

Let $\mathfrak P$ be a multiset of characters of finite order.
We choose $N$ such that $\chi^N=1$ for all $\chi\in\mathfrak P$.
Then the part of $\mathfrak P$ of $\ev\circ\Theta^0$ depends only on the displacements modulo $N$.
By \cref{prop:constants}, a class $\br{y_i,c_i}$ has the value
\begin{equation}\label{eq:value-class}
\sum_{\orb:\,\nu\mid\gcd(y_i)}\Bigl(\sum_{\chi\in\orb}\chi(c_i)\Bigr)\,(-1)^{(\nu-1)\frac{r_i}\nu(\frac{e_i}\nu+1)}\,\gcd\Bigl(\frac{y_i}\nu\Bigr)P^\orb_{y_i/\nu} .
\end{equation}
The average of $\prod_i\chi_i(c_i)$ over $\sum_ic_i=a$ is zero unless the character $(\chi_i)$ is trivial on the kernel of the surjection $\prod_iA_{\gcd(y_i)}/N\to A_\delta/N$.
In that case, all $\chi_i$ are equal to one character $\chi$ of $A_\delta/N$, and the average is $\chi(a)$.
So only the orbits with $\nu\mid\delta$ occur in the value of $\mathrm{Av}^\delta_q[a]$, and there are no products of generators at different orbits.
For such an orbit,
\[
\sum_{j=0}^{\delta-1}\sum_{\chi\in\orb}\chi\bigl(c+\varphi^j(\gamma)\bigr)=\frac\delta\nu\Bigl(\sum_{\chi\in\orb}\chi(c)\Bigr)\Bigl(\sum_{\chi\in\orb}\chi(\gamma)\Bigr) .
\]
We fix $q$ and an orbit $\orb$ of length $\nu$.
In \eqref{eq:loop-formula}, the sum over $\delta$ contains the factor $\frac{\nu'}\nu\sum_{\nu\mid\delta\mid\nu'}\mu(\nu'/\delta)$, which is $1$ for $\nu'=\nu$ and zero otherwise.

Put $x=(r,e)/\nu=(r',e')$ and $x_i=y_i/\nu=(r'_i,e'_i)$.
Thus, the value of $T_{m,\gamma}\br{r,e,c}$ at $\orb$ is zero if $\nu\nmid\gcd(m,r,e)$.
Otherwise, it is the product of $\sum_{\chi\in\orb}\chi(c)$, of $\sum_{\chi\in\orb}\chi(\gamma)$ and of
\[
\sum_p\varepsilon_\nu(\nu p)\Gamma^{(m/\nu)}_p(\tau_\nu)\prod_i(-1)^{(\nu-1)r'_i(e'_i+1)}\gcd(x_i)P^\orb_{x_i} .
\]
Since $\sum_ir'_i=r'$ and $\sum_ie'_i=e'+m/\nu$, we have
\[
\frac m\nu+e'(r'+1)+\sum_ie'_i(r'_i+1)+\sum_ir'_i(e'_i+1)\equiv r'(e'+1)\pmod2 .
\]
So all signs together are $(-1)^{(\nu-1)r'(e'+1)}$, the sign of $\br{r,e,c}$ at $\orb$ in \eqref{eq:value-class}.
By \cref{lem:local-comparison}, the value is the one on the right-hand side of the claim.
\end{proof}

\begin{proposition}\label{prop:explicit}
The map $\Theta^0$ of \eqref{eq:theta} is an isomorphism of graded algebras for every $\varphi\in\SL_2(\Z)$, and the following statements hold for all $n\ge0$ and $\gamma\in\Z^2$.
\begin{enumerate}
\item\label{it:explicit-class} $\Theta^0(v_n)=\one_n$.
\item\label{it:explicit-loops} $\Theta^0\circ T_{m,\gamma}=\tr\rho(\gamma t^m)\,\Theta^0$ for all $m\ne0$.
\item\label{it:explicit-exterior} $\Theta^0\circ\Lambda^i_\gamma=\tr\Lambda^i\rho(\gamma t)\,\Theta^0$ for all $i\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
The functions on $\dual E^{\varphi^k}$ are the group ring $\C[A_k]$, so that the functions $\chi\mapsto\chi(c)$ with $c\in A_k/\varphi$ give a basis of its coinvariants.
By \cref{prop:commutative}, $\Theta^0$ maps free generators to free generators, up to nonzero constants.
Hence it is an isomorphism.

\ref{it:explicit-class} By \eqref{eq:constant-slope-zero}, $\Theta^0$ maps $\frac{(-1)^{k-1}}k\br{k,0,0}$ to $\frac1k\bq_{k,0}(1)$.
The claim follows from \ref{it:use-whittaker} and \ref{it:use-structure}.

\ref{it:explicit-loops} By \cref{lem:automorphic-evaluation} and \cref{lem:evaluation}~\ref{it:ev-operators}, both sides have the same parts under $\ev$ for all multisets of characters of finite order.
By \cref{lem:evaluation}~\ref{it:ev-injective}, they are equal.

\ref{it:explicit-exterior} By Newton's identities, the functions $\tr\Lambda^i\rho(\gamma t)$ are given by the $\tr\rho((\gamma t)^j)$ as the $\Lambda^i_\gamma$ by the $T_{j,\gamma_j}$ in \ref{it:use-exterior}.
So the claim follows from \ref{it:explicit-loops}.
\end{proof}

\subsection{Generation and the proof of the theorem for degree zero}\label{subsec:generation}

For uniqueness, we show that the operators and the products generate everything from the classes $\one_n$.
The operators alone do not suffice, by \cref{thm:fixed-rank}.

\begin{lemma}\label{lem:functions}
For $n\ge1$, the functions $\tr\rho(\gamma t^m)$ with $m\ne0$ and $\gamma\in\Z^2$ generate the algebra $\cO(\Loc_n(M))$.
\end{lemma}

\begin{proof}
By the first fundamental theorem of invariant theory for matrices \cite[Theorem~1.3]{Pro76} and since $\GL_n$ is reductive, $\cO(\Loc_n(M))$ is generated by the traces of the elements of $\pi_1(M)$.
Here, we apply the theorem to the matrices of generators of $\pi_1(M)$ and their inverses.
Each element is of the form $\gamma t^m$, and we have to express $\tr\rho(\gamma)$.
Let $a_i$ be the $i$-th elementary symmetric function of the eigenvalues of $\rho(t)$.
We multiply the Cayley--Hamilton identity for $\rho(t)$ by $\rho(\gamma)$ and take the trace.
This gives
\[
\sum_{i=0}^n(-1)^ia_i\tr\rho(\gamma t^{n-i})=0 .
\]
The term for $i=n$ is $\pm\det\rho(t)\tr\rho(\gamma)$.
By Newton's identities, the $a_i$ are polynomials in the $\tr\rho(t^j)$ with $1\le j\le n$, and $\det\rho(t)^{-1}$ is a polynomial in the $\tr\rho(t^{-j})$ with $1\le j\le n$.
\end{proof}

\begin{theorem}\label{thm:generation}
The algebra $\bigoplus_n\Vspecz_n$ is generated by the subspaces $\cO(\Loc_n(M))\,\one_n$ with $n\ge1$.
The algebra $\bigoplus_n\Vautz_n$ is generated by the elements that are obtained from the $v_n$ by the operators $T_{m,\gamma}$ with $m\ne0$.
\end{theorem}

\begin{proof}
By \cref{prop:explicit} and \cref{lem:functions}, the two statements are equivalent, and we prove the first.
Let $B$ be the subalgebra generated by the subspaces $\cO(\Loc_n(M))\,\one_n$.
By \ref{it:use-derivation}, it is stable under multiplication by functions.
By \ref{it:use-structure}, each $\bq_{n,0}(1)$ is a polynomial in the $\one_i$, and hence it lies in $B$.

We show by induction on $n$ that $B$ contains $\Vspecz_n$.
Let $I\subset\Vspecz_n$ be the span of the products of elements of smaller positive rank.
By induction, $I\subset B$, and by \ref{it:use-derivation}, $I$ is stable under functions.
By \cref{prop:commutative}, $\Vspecz_n/I$ is the direct sum over $e\in\Z$ of the spaces of functions on $\dual E^{\varphi^k}$ with $k=\gcd(n,e)$ that are invariant under $\varphi$.
Here, we identify coinvariants with invariants, because $\varphi$ acts on $\dual E^{\varphi^k}$ through a finite group.
Let $J$ be the image of $B\cap\Vspecz_n$ in this sum.
The multiplication by $\tr\rho(\gamma t^m)$ raises $e$ by $m$, and $\one_i$ has $e=0$.
Hence $J$ is the direct sum of its parts $J_e$.

\emph{The space $J_e$ is an ideal.}
By \cref{lem:evaluation}~\ref{it:ev-operators} and~\ref{it:ev-injective}, the multiplication by $\tr\rho(\gamma)$ acts on $\bq_{n,e}(f)$ as the multiplication of $f$ by the function $\chi\mapsto\frac nk\sum_{i<k}\chi(\varphi^i(\gamma))$.
The characters $\chi\mapsto\chi(\gamma)$ span the functions on $\dual E^{\varphi^k}$.
So these functions, for all $\gamma$, span the invariant functions.

\emph{The ideal $J_e$ is the unit ideal.}
The maximal ideals of the ring of invariant functions are the orbits $\orb$ of $\varphi$ in $\dual E^{\varphi^k}$.
We fix such an orbit, of length $\nu\mid k$, and show that some element of $J_e$ does not vanish at $\orb$.
Put $r=n/\nu$ and $j=e/\nu$, and let $s$ be the smallest positive integer with $\tau_{\nu s}=2$, or $s=\infty$ if there is none.
This is the order of the eigenvalues of $\varphi^\nu$.
We evaluate at $\mathfrak P=r\orb$, modulo products of at least two generators.
By \cref{lem:evaluation}~\ref{it:ev-product} and~\ref{it:ev-generators}, $I$ becomes zero, and $\bq_{n,e}(f)$ with $f$ invariant becomes a nonzero multiple of $f(\orb)P^\orb_{r,j}$.
By \cref{lem:evaluation}~\ref{it:ev-operators}, the multiplication by $\tr\rho(t^{\nu i})$ becomes $\nu\partial^\orb_i$.
So it is enough to reach a nonzero multiple of $P^\orb_{r,j}$ from $P^\orb_{r,0}$ by the derivations $\partial^\orb_i$ with $i\ne0$.
The coefficients are given by \cref{lem:single-coefficient}, where $\lambda$ is an eigenvalue of $\varphi^\nu$, and by their limits at roots of unity.
\begin{itemize}
\item If $j=0$, there is nothing to do.
\item If $s\mid r$ and $j\ne0$, we apply $\partial^\orb_j$ once. With $l=\gcd(r,j)$, the coefficient is $\frac{[jr]}{[j]}\cdot\frac r{[r]}\cdot\frac{[l]}l$. For $s=1$, its limit is $r$. For $s\ge2$, $[N]$ has a simple zero if $s\mid N$ and no zero otherwise. Since $s\mid r$, we have $s\mid l$ if and only if $s\mid j$. So the zeros cancel, and the limit is finite and nonzero.
\item If $s\nmid r$, we apply $\partial^\orb_1$ or $\partial^\orb_{-1}$ repeatedly, $|j|$ times. The step from $i$ to $i\pm1$ has as coefficient a nonzero multiple of $[r][\gcd(r,i\pm1)]/[\gcd(r,i)]$. The three indices divide $r$, and $s$ divides none of them. So no bracket vanishes.
\end{itemize}
Therefore, $J_e$ is the whole ring of invariant functions for every $e$, and $\Vspecz_n\subset B$.
\end{proof}

Both cases in the last step are needed.
For example, if $\varphi$ has order $6$, then the coefficient of $\br{3,2,0}$ in $T_{2,0}\br{3,0,0}$ is $3(\tau-1)=0$, and one has to pass through $e=1$.

\begin{proof}[Proof of \cref{thm:degree-zero}]
The free homotopy class of a closed braid $\kappa$ is that of $\gamma t^m$ for some $m\ne0$ and $\gamma\in\Z^2$.
So \cref{prop:explicit} gives a homomorphism with the required properties, and it is an isomorphism.

Let $\Theta'$ be another homomorphism with these properties, and let $\vartheta=\Theta'\circ(\Theta^0)^{-1}$.
This is an endomorphism of the graded algebra $\bigoplus_n\Vspecz_n$ that fixes all $\one_n$.
It commutes with the multiplications by $\tr\rho(\gamma t^m)$ for $m\ne0$, and hence with $\cO(\Loc_n(M))$ on $\Vspecz_n$ by \cref{lem:functions}.
So $\vartheta$ is the identity on the subspaces $\cO(\Loc_n(M))\,\one_n$, and on the algebra that they generate.
By \cref{thm:generation}, $\vartheta$ is the identity.
\end{proof}

\subsection{A fixed rank}\label{subsec:fixed-rank}

We drop the products and fix $n$.
Then the comparison can fail to be unique, because classes at an orbit of length $s_0$ can be merged without changing the action of the functions.

\begin{proposition}\label{prop:other-maps}
Let $s_0<\infty$ and $n\ge2s_0$.
Then there is an $\cO(\Loc_n(M))$-linear endomorphism of $\Vspecz_n$ that fixes $\one_n$ and is not the identity.
It can be chosen bijective if $n\ge3s_0$, if $s_0=1$, or if $\varphi$ is conjugate to $-\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)$ with $|b|\ge2$.
\end{proposition}

\begin{proof}
Let $s=s_0$.
We construct operators on the algebra $\bigoplus_n\Vspecz_n$ that replace several generators by one.

\emph{The operators at one orbit.}
Let $\orb$ be an orbit of length $s$, and put $Y_x=\gcd(x)P^\orb_x$.
Let $w$ be a symmetric function of $l$ positive integers.
We define $R^\orb_w$ on a monomial in the $Y_x$ as the sum over all choices of $l$ of its factors $Y_{x_1},\dots,Y_{x_l}$, with $x_i=(r_i,e_i)$, where these factors are replaced by $w(r_1,\dots,r_l)\,Y_{x_1+\dots+x_l}$.
Since $\tau_s=2$, \ref{it:local-der} gives $\partial^\orb_j(Y_x)=rY_{x+(0,j)}$ for $x=(r,e)$.
This does not change $r$, and the factor $r$ is additive.
Hence $R^\orb_w$ commutes with all $\partial^\orb_j$.

\emph{The global operators.}
Let $a$ be a function on $\dual E^{\varphi^s}$ that is invariant under $\varphi$ and vanishes at all orbits of length less than $s$.
We claim that there is a linear operator $R_{w,a}$ on $\bigoplus_n\Vspecz_n$ that preserves the rank and satisfies
\begin{equation}\label{eq:global-merge}
\ev\circ R_{w,a}=\Bigl(\sum_\orb a(\orb)R^\orb_w\Bigr)\circ\ev ,
\end{equation}
where the sum is over the orbits of length $s$.
To define it, let $y_1,\dots,y_l$ be vectors that are divisible by $s$, let $y$ be their sum, and let $f_i$ be a function on $\dual E^{\varphi^{\gcd(y_i)}}$.
If $s\mid k$, then $\dual E^{\varphi^s}$ has finite index in $\dual E^{\varphi^k}$, because $\varphi^s$ is unipotent.
So it is open and closed, and there is a function $F$ on $\dual E^{\varphi^{\gcd(y)}}$ that is zero outside $\dual E^{\varphi^s}$ and has the value $\frac1s\,a(\chi)\prod_i\sum_{j<s}f_i(\varphi^j\chi)$ at $\chi\in\dual E^{\varphi^s}$.
The operator $R_{w,a}$ replaces $l$ factors $\varsigma_{y_i}\bq_{y_i}(f_i)$ of a product by $\pm w(r_1,\dots,r_l)\,\varsigma_y\bq_y(F)$, where $r_i$ is the rank of $y_i$ divided by $s$.
The sign is the product of the signs in \cref{prop:constants} at orbits of length $s$ for $y_1,\dots,y_l$ and $y$.
As before, we sum over all choices of $l$ factors, where choices with a vector that is not divisible by $s$ contribute zero.
This is well defined by \cref{prop:commutative}, because $F$ depends only on the classes of the $f_i$ in the coinvariants.
\Cref{prop:constants} gives \eqref{eq:global-merge}, because $F$ vanishes at all orbits whose length is not $s$.

By \eqref{eq:global-merge} and \cref{lem:evaluation}~\ref{it:ev-operators} and~\ref{it:ev-injective}, $R_{w,a}$ commutes with the multiplication by $\tr\rho(\gamma t^m)$ for $m\ne0$.
By \cref{lem:functions}, it is linear over $\cO(\Loc_n(M))$ on $\Vspecz_n$.

\emph{An endomorphism for $n\ge2s$.}
Let $R_a$ be the sum of two operators $R_{w,a}$, one with $l=1$ and $w(r)=\sum_{i<r}\frac1i$, and one with $l=2$ and $w=1$.
We show that $R_a$ kills $\one_n$.
At an orbit $\orb$ of length $s$, the classes $\one_n$ have the factor $\exp\sum_k\frac{(-1)^{k-1}}kY_{k,0}$ by \ref{it:local-one}.
The operator with $l=2$ multiplies it by
\[
\frac12\sum_{i,j\ge1}\frac{(-1)^{i+j}}{ij}Y_{i+j,0}=\sum_{k\ge2}\frac{(-1)^k}k\Bigl(\sum_{i<k}\frac1i\Bigr)Y_{k,0} .
\]
The operator with $l=1$ multiplies it by the negative of this sum.
So $\ev(R_a\one_n)=0$, and $R_a\one_n=0$.

Next, we choose $a\ne0$.
For $s=1$, let $a=1$.
For $s\ge2$, the orbits of length less than $s$ in $\dual E^{\varphi^s}$ are contained in the groups $\dual E^{\varphi^i}$ for the proper divisors $i$ of $s$.
These are finite, since $\tau_i\ne2$, and every component of $\dual E^{\varphi^s}$ has positive dimension, since $\tau_s=2$.
So there is a function that vanishes on these finite sets and on no component, and $a$ is the product of its translates under $\varphi$.
We apply $R_a$ to $\bq_{2s,0}(1)\,\bq_{1,0}(1)^{n-2s}$.
The result is $\bq_{2s,0}(F)\,\bq_{1,0}(1)^{n-2s}$ plus products with fewer factors, where $F$ is the extension of $a$ by zero.
Hence $R_a\ne0$ on $\Vspecz_n$, and $1+R_a$ is the required endomorphism.

\emph{Bijective examples for $n<3s$.}
Let $2s\le n<3s$.
At an orbit of length $s$, a monomial of rank $n$ has total multiplicity at most $2$, and no two orbits of length $s$ have multiplicity $2$.
Hence, for two functions $a$ and $a'$ as above, $R_a$ acts on the image of $R_{a'}$ by multiplying $F$ by $a$, and $R_aR_{a'}=R_{aa'}$ on $\Vspecz_n$.
It follows that $(1+R_a)(1+R_{a'})=1+R_{a+a'+aa'}$.
If $1+a$ is invertible, then $a'=-a(1+a)^{-1}$ gives the inverse of $1+R_a$.
Suppose that a component of $\dual E^{\varphi^s}$ contains no orbit of length less than $s$.
Then we may choose $a$ with the value $1$ on this component and its translates under $\varphi$, and $0$ on the other components.
For $s=1$, there are no shorter orbits.
For $\varphi=-\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)$, we have $s=2$.
Let $\gamma$ be the first basis vector.
Then $\dual E^{\varphi^2}$ is defined by $\chi(\gamma)^{2b}=1$, and $\chi(\gamma)=\pm1$ for all $\chi\in\dual E^\varphi$.
If $|b|\ge2$, then there are components with $\chi(\gamma)\ne\pm1$.

\emph{Bijective examples for $n\ge3s$.}
Let $R$ be the sum of $R_{w,a}$ with $l=2$ and $3R_{w',a}$ with $l=3$.
Here, $w(r_1,r_2)=1$ if $\{r_1,r_2\}=\{1,2\}$, and $w'(1,1,1)=1$.
In all other cases, $w$ and $w'$ are zero.
On the exponential above, $R_{w,a}$ contributes $-\frac12a(\orb)Y_{3,0}$ and $R_{w',a}$ contributes $\frac16a(\orb)Y_{3,0}$.
So $R$ kills $\one_n$.
It lowers the number of factors, so that it is nilpotent and $1+R$ is bijective.
On $\bq_{s,0}(1)\,\bq_{2s,0}(1)\,\bq_{1,0}(1)^{n-3s}$, its terms with a factor $\bq_{3s,0}$ and $n-3s$ factors $\bq_{1,0}(1)$ add up to a nonzero element.
Hence $R\ne0$ on $\Vspecz_n$.
\end{proof}

\begin{proposition}\label{prop:no-other-isomorphism}
Let $\varphi\ne1$ have finite order or be conjugate to $-\bigl(\begin{smallmatrix}1&\pm1\\0&1\end{smallmatrix}\bigr)$, and let $2s_0\le n<3s_0$.
Then the identity is the only bijective $\cO(\Loc_n(M))$-linear endomorphism of $\Vspecz_n$ that fixes $\one_n$.
\end{proposition}

\begin{proof}
The idea is that such an endomorphism differs from the identity only at the multisets with a double orbit of length $s=s_0$, where it is given by an invertible function that has the value $1$ at the shorter orbits.

\emph{The orbits.}
Let $C$ be a connected component of $\dual E^{\varphi^s}$.
If $\varphi$ has finite order, then $C=\dual E$.
For $\varphi=-\bigl(\begin{smallmatrix}1&\pm1\\0&1\end{smallmatrix}\bigr)$, we have $s=2$, and there are two components $C\simeq\C^\times$, on which $\varphi$ acts by $y\mapsto\pm y^{-1}$.
In all cases, $\varphi$ preserves $C$, and $C$ contains an orbit whose length is less than $s$.
We call the orbits whose length is not divisible by $s$ \emph{short}.
There are finitely many of them, and their lengths are proper divisors of $s$.
In the second case, this holds because $\varphi^\nu$ with $\nu$ odd has the same fixed characters as $\varphi$.
Since $n<3s$, a stable multiset of $n$ characters that contains an orbit $\orb$ of length $s$ twice has the form $\mathfrak Q+2\orb$, where $\mathfrak Q$ is one of finitely many multisets of short orbits.

\emph{Values.}
At all other multisets, every orbit $\orb$ with $\tau_\nu=2$ has the multiplicity one.
As in the proof of \cref{prop:torsion-free}, the evaluation of an element $x$ is given there by rational functions $x_Y$ on finitely many families $Y$.
The families have at most two varying orbits of length $s$, or one of length $2s$.
The latter occurs only for infinite order, and its component of $\dual E^{\varphi^{2s}}$ does not meet $\dual E^{\varphi^s}$.
At $\mathfrak Q+2\orb$, let $z'$ be the variables for $\mathfrak Q$, let $V(\mathfrak Q)$ be the space of the values at $\mathfrak Q$, and put $Y_{r,e}=\gcd(r,e)P^\orb_{r,e}$.
The evaluation of $x$ is a combination of products of elements of $V(\mathfrak Q)$ with $Y_{1,a}Y_{1,b}$ or $Y_{2,e}$.
We replace $Y_{1,a}Y_{1,b}$ by $z_1^az_2^b+z_1^bz_2^a$ and $Y_{2,e}$ by $z^e$.
This gives two functions $x_1(\orb,z_1,z_2,z')$ and $x_2(\orb,z,z')$, which determine the evaluation.
By \cref{prop:commutative}, we can compute them for products of elements $\bq_{r,e}(f)$.
By \cref{lem:evaluation}, $x_1$ is the restriction to $\orb_1=\orb_2=\orb$ of the function of $x$ for the family of the multisets $\mathfrak Q+\orb_1+\orb_2$.

By \cref{thm:local-algebra}~\ref{it:alg-der}, $\partial^\orb_j(Y_{2,e})=2Y_{2,e+j}$, and $\partial^\orb_j$ maps the products $Y_{1,a}Y_{1,b}$ to combinations of such products.
So with \cref{lem:functions}, a function $f\in\cO(\Loc_n(M))$ multiplies $x_2$ by its value at $2\rho_{\orb,z}\oplus\rho_{\mathfrak Q,z'}$.
For $x=\one_n$, we have $x_1=1$ and $x_2=-\frac12$ by \cref{thm:local-algebra}~\ref{it:alg-one}.
Hence the map
\[
L(x)=x_2+\tfrac12\,x_1|_{z_1=z_2=z}
\]
is linear over $\cO(\Loc_n(M))$, and $L(\one_n)=0$.

\emph{Loci.}
Let $Z_Y\subset\operatorname{Spec}\cO(\Loc_n(M))$ be the closure of the set of the semisimple local systems for a family $Y$, and let $W=W_{C,\mathfrak Q}$ be the closure of the set of all $2\rho_{\orb,z}\oplus\rho_{\mathfrak Q,z'}$ with $\orb\subset C$.
No $Z_Y$ contains another one or is contained in some $W$, and no $W$ contains another one.
Moreover, $W_{C,\mathfrak Q}$ is contained in $Z_Y$ only if $Y=Y_{C,\mathfrak Q}$ is the family of the $\mathfrak Q+\orb_1+\orb_2$ with $\orb_1,\orb_2\subset C$.
To see this, we use two invariants of the points of these loci.

The first is the multiset of the characters of the fiber.
Since the components $C$ are closed, its form for a family also holds on the closure, where the characters $\chi\in C$ that define the varying orbits are arbitrary.
We call a character of $\dual E^{\varphi^s}$ general if it does not belong to a short orbit.
Suppose that one locus is contained in another one, and consider a general point of the smaller one.
\begin{itemize}
\item The characters of an orbit of length $2s$ do not belong to $\dual E^{\varphi^s}$, and no other orbit contains such characters. So if one of the two loci belongs to a family with such an orbit, then both do, the orbits vary in the same component, and the remaining short orbits agree. Hence the loci are equal. In particular, neither of them is a $W$.
\item Otherwise, every general character at the point belongs to a varying orbit of the larger locus. If the smaller locus is $W_{C,\mathfrak Q}$, then the characters of $\orb\subset C$ are general and have multiplicity two. So the larger locus is either a $W_{C',\mathfrak Q'}$ or belongs to a family with two varying orbits, which are both equal to $\orb$ at this point. In both cases, the components are $C$, and the remaining characters give $\mathfrak Q$.
\item If the smaller locus is $Z_Y$, then its varying orbits are different at the point and have multiplicity one. If $Y$ has a varying orbit, then the larger locus is a $Z_{Y'}$, because every general character at a point of a $W$ has multiplicity at least two, and the varying orbits of $Y$ occur among those of $Y'$, with the same components. If the larger locus is a $Z_{Y'}$ and $Y'$ has the same number of varying orbits as $Y$, then the remaining characters agree, and $Y=Y'$.
\end{itemize}
In the remaining case, the smaller locus $Z_Y$ has fewer varying orbits than the larger one, where we count the orbit of a $W$ twice.
Here, we use the second invariant, the multiplicities of the eigenvalues of $\rho(t)^s$.
If the larger locus has $a$ varying orbits, then the eigenvalues of multiplicity at least $s$ have total multiplicity at least $as$ at all of its points.
At a general point of $Z_Y$, each varying orbit gives one eigenvalue of multiplicity $s$, and the eigenvalues of the short orbits have multiplicities less than $s$, as in the proof of \cref{prop:torsion-free}.
So the total multiplicity is smaller than $as$, which is a contradiction.

\emph{Functions near $W$.}
Let $B$ be the ring of the regular functions of $(\orb,z,z')$ on $C$ that are invariant under $\varphi$ and under the permutations of the variables $z'$ for each orbit in $\mathfrak Q$.
Let $u\ne0$ be an invariant function on $C$ that vanishes at the orbits of $\mathfrak Q$ in $C$.
We extend functions on $C$ by zero to the other components.
For an invariant function $g$ of $a_i=(\orb_i,z_i)$, we put $p(g)=g(a_1)+g(a_2)$.
By \cref{lem:evaluation}~\ref{it:ev-operators}, $\cO(\Loc_n(M))$ contains the functions $p(ug)$ on $Y_{C,\mathfrak Q}$, and
\[
u(a_1)u(a_2)\bigl(g(a_1)g'(a_2)+g'(a_1)g(a_2)\bigr)=p(ug)\,p(ug')-p(u^2gg') .
\]
In the same way, we obtain the power sums of the variables $z'$ up to regular symmetric functions of $a_1$ and $a_2$.
So with $f_0=u(a_1)u(a_2)$, which is not zero on $W$, every regular symmetric function $F$ of the parameters of $Y_{C,\mathfrak Q}$ satisfies $f_0^iF\in\cO(\Loc_n(M))$ for some $i$.
In particular, the restrictions of functions to $W$ have the same field of fractions as $B$.

\emph{The torsion part.}
Let $N\subset\Vspecz_n$ be the space of the elements $x$ with $x_Y=0$ for all $Y$.
Then $x_1=0$, and $x$ is determined by the functions $x_2$.
We claim that
\[
N=\bigoplus_{C,\mathfrak Q}N_W,\qquad N_W=I_C\otimes\C[z^{\pm1}]\otimes V(\mathfrak Q),
\]
where $I_C$ is the ideal of the invariant functions on $C$ that vanish at the short orbits.
Let $x\in N$.
By the proof of \cref{lem:evaluation}~\ref{it:ev-injective}, the coefficient of $Y_{2,e}$ and of a monomial for $\mathfrak Q$ is a regular invariant function on $C$.
At a short orbit $\mathfrak p\subset C$ of length $\nu$, its value is, up to a nonzero factor, a coefficient of the evaluation at $\mathfrak Q+\frac{2s}\nu\mathfrak p$.
This multiset belongs to one of the families $Y$, so that the value is zero.
Conversely, for $f\in I_C$, extended by zero to the other components, the product of $\bq_{2s,se}(f)$ and of elements $\bq_{r,e'}(f')$ with functions $f'$ that are supported at single orbits of $\mathfrak Q$ belongs to $N_W$, and these products span $N_W$.

\emph{Reduction to $N$.}
Let $\vartheta$ be an $\cO(\Loc_n(M))$-linear endomorphism that fixes $\one_n$, and let $\delta=\vartheta-1$.
Functions that vanish on all $W$ kill $N$, and for a given $Y$, we can choose one that is not zero on $Z_Y$.
So $\vartheta(N)\subset N$.
As in the proof of \cref{prop:torsion-free}, for all $x$ and $Y$, there are functions $f$ and $g$ with $f\ne0$ on $Z_Y$ and $fx-g\one_n\in N$.
Hence $f\delta(x)\in N$ and $\delta(x)_Y=0$, so that $\delta(x)\in N$.
In the same way, $\vartheta(N_W)\subset N_W$.
Since $N_W$ is contained in the field of fractions of $B$, $\vartheta$ acts on it as the multiplication by a fraction $d_W$.

Let $x\in\Vspecz_n$.
The product of $x_{Y_{C,\mathfrak Q}}$ and a suitable symmetric polynomial in the variables $z'$ is a regular symmetric function of the parameters by \cref{prop:local-values}~\ref{it:val-basic}, also where $\orb_1=\orb_2$.
So there are functions $f$ and $g$ with $f\ne0$ on $W$ such that $fx-g\one_n$ has the value zero on $Y_{C,\mathfrak Q}$.
We multiply $f$ and $g$ by a function that vanishes on all other $Z_Y$ and on all $W_{C',\mathfrak Q'}\ne W$, but not on $W$.
It exists by the statements on the loci, and then $y=fx-g\one_n$ belongs to $N_W$.
Then the component of $f\delta(x)=\delta(y)$ in $N_W$ is $(d_W-1)L(y)=(d_W-1)fL(x)$.
Hence the component of $\delta(x)$ in $N_W$ is $(d_W-1)L(x)$.

\emph{The functions $d_W$.}
The products of $\bq_{2s,se}(f)$ for arbitrary $f\in\cO(C)^\varphi$ and of elements for $\mathfrak Q$ as in the description of $N_W$ show that $L$ maps $\Vspecz_n$ onto $V_0=\cO(C)^\varphi\otimes\C[z^{\pm1}]\otimes V(\mathfrak Q)$.
So $(d_W-1)V_0\subset N_W\subset V_0$.
The ring $B$ is a normal domain, and $V_0$ is a nonzero finitely generated module over it, because the values in $V(\mathfrak Q)$ have a common denominator.
Hence $d_W$ is integral over $B$, and $d_W\in B$.
Since $V_0$ contains $1$, we have $d_W-1\in N_W$, and therefore $d_W=1$ at every short orbit in $C$, for all $z$ and $z'$.

Now let $\vartheta$ be bijective.
Then the same holds for $\vartheta^{-1}$, and $d_W$ is a unit of $B$.
Since $C$ is isomorphic to a power of $\C^\times$, $d_W$ is a constant times a monomial in the coordinates, and it does not depend on $z$ and $z'$, by its value at a short orbit.
If $\varphi$ has finite order, then an invariant monomial on $C=\dual E$ is $\chi\mapsto\chi(\gamma_0)$ with $\varphi(\gamma_0)=\gamma_0$, and $\gamma_0=0$.
In the other case, $\varphi$ maps $y^i$ to a multiple of $y^{-i}$, and $i=0$.
So $d_W$ is constant, and it is $1$.
Therefore $\delta=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:fixed-rank}]
By \cref{prop:explicit}, the linear maps $\Vautz_n\to\Vspecz_n$ that intertwine the operators along closed braids and send $v_n$ to $\one_n$ are the maps $\vartheta\circ\Theta^0$.
Here, $\vartheta$ is a linear endomorphism of $\Vspecz_n$ that commutes with the functions $\tr\rho(\gamma t^m)$, $m\ne0$, and fixes $\one_n$.
For $n\ge1$, $\vartheta$ is linear over $\cO(\Loc_n(M))$ by \cref{lem:functions}.
If $n<2s_0$, then $\vartheta$ is the identity by \ref{it:use-torsion}.
If $n\ge2s_0$, then there is another choice of $\vartheta$ by \cref{prop:other-maps}.
\end{proof}

\Cref{thm:fixed-rank} concerns linear maps.
For isomorphisms, the answer is as follows.

\begin{corollary}\label{cor:other-isomorphisms}
Let $n\ge1$.
Then $\Theta^0$ is the only isomorphism $\Vautz_n\to\Vspecz_n$ that intertwines the operators along closed braids and sends $v_n$ to $\one_n$ if and only if $n<2s_0$, or $2s_0\le n<3s_0$ and $\varphi\ne1$ has finite order or is conjugate to $-\bigl(\begin{smallmatrix}1&\pm1\\0&1\end{smallmatrix}\bigr)$.
\end{corollary}

\begin{proof}
As in the proof of \cref{thm:fixed-rank}, these isomorphisms are the maps $\vartheta\circ\Theta^0$ for the bijective $\cO(\Loc_n(M))$-linear endomorphisms $\vartheta$ of $\Vspecz_n$ that fix $\one_n$.
The matrices with $s_0<\infty$ are those of finite order and the conjugates of $\pm\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)$ with $b\ne0$.
So the claim follows from \cref{prop:other-maps,prop:no-other-isomorphism,thm:fixed-rank}.
\end{proof}

\subsection{Finitely many loops}\label{subsec:finitely-many}

For a fixed rank, finitely many operators contain the information of all of them, and loops that wind $n$ times around the base are needed in general.

\begin{corollary}\label{cor:finitely-many}
Let $n\ge1$, and let $\gamma,\gamma'$ be a basis of $\Z^2$.
\begin{enumerate}
\item\label{it:finite-enough} Suppose that a linear map $\Vautz_n\to\Vspecz_n$ carries $T_{m,\,i\gamma+j\gamma'}$ to the multiplication by $\tr\rho((i\gamma+j\gamma')t^m)$ for $1\le m\le n$ and for all pairs $(i,j)$ in $\{0,\dots,n-1\}^2\cup\{(n,0),(0,n)\}$. Then it does so for all $m\ne0$ and $i,j\in\Z$, and it carries all operators $\Lambda^i_\gamma$ to the multiplications by $\tr\Lambda^i\rho(\gamma t)$.
\item\label{it:finite-needed} Let $\varphi=\bigl(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\bigr)$ and $n\ge2$. Then there is an isomorphism $\Vautz_n\to\Vspecz_n$ different from $\Theta^0$ that sends $v_n$ to $\one_n$ and is compatible with all $T_{m,\gamma}$ with $0<|m|<n$ and with all $\Lambda^i_\gamma$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:finite-enough} We compose the map with $(\Theta^0)^{-1}$ and obtain an endomorphism $\vartheta$ of $\Vspecz_n$.
By \cref{prop:explicit}, $\vartheta$ commutes with the multiplications by the given traces, and it suffices to show that it commutes with all $\tr\rho((i\gamma+j\gamma')t^m)$.
If $\vartheta$ commutes with an invertible function, then it commutes with the inverse.
The pair $(0,0)$ gives the traces of $\rho(t),\dots,\rho(t)^n$, and Newton's identities give the coefficients of the characteristic polynomial of $\rho(t)$.
Its constant coefficient is invertible.
So the Cayley--Hamilton identity extends the claim, for each given pair $(i,j)$, from $1\le m\le n$ to all $m\in\Z$.
For $m=0$, the pairs $(i,0)$ and $(0,j)$ with $1\le i,j\le n$ give the characteristic polynomials of $\rho(\gamma)$ and $\rho(\gamma')$.
In the same way, we extend the claim from $0\le i\le n-1$ to all $i\in\Z$, and then from $0\le j\le n-1$ to all $j\in\Z$.
The statement on exterior powers follows from \ref{it:use-exterior} and Newton's identities.

\ref{it:finite-needed} The matrix $\varphi$ is hyperbolic.
So all groups $A_k$ are finite, and all finite orbits consist of characters of finite order.
Every invariant function on $\dual E^{\varphi^k}$ is a combination of the indicator functions of orbits.
Hence, by \cref{prop:commutative,prop:constants}, $\ev$ identifies $\bigoplus_n\Vspecz_n$ with the polynomial algebra on all $P^\orb_{r,e}$.
For an orbit $\orb$ of length $n$, the elements $P^\orb_{1,e}$ with $e\in\Z$ span a direct summand of $\Vspecz_n$, whose complement is spanned by the other monomials.
We show that there are two orbits of length $n$ and that the given operators cannot distinguish them.

Let $N_k=\tau_k-2$ be the number of characters that are fixed by $\varphi^k$.
Since $\tau=3$, we have $N_0=0$, $N_1=1$ and $N_{k+1}=3N_k-N_{k-1}+2$.
By induction, $N_k$ is increasing, $N_{k+1}\ge2N_k+2$, and $N_n-\sum_{k<n}N_k\ge2n$ for $n\ge2$.
So at least $2n$ characters have orbits of length $n$, and there are at least two such orbits.

On the summand of an orbit $\orb$ of length $n$, the operators $\tr\rho(\gamma t^m)$ with $0<|m|<n$ vanish by \cref{lem:evaluation}~\ref{it:ev-operators}.
For $m=nj$ with $j\ne0$ and $\gamma\in\Z^2$, we consider $\gamma_m$ as in \ref{it:use-exterior}.
We have $\gamma_{nj}=\sum_{i<nj}\varphi^i(\gamma)$ for $j\ge1$, and for $\chi\in\orb$ it follows that $\chi(\gamma_{nj})$ is the $j$-th power of $\prod_{\chi'\in\orb}\chi'(\gamma)$.
The character $\prod_{\chi'\in\orb}\chi'$ is fixed by $\varphi$, and it is trivial because $N_1=1$.
So $\tr\rho((\gamma t)^{nj})$ acts by $P^\orb_{1,e}\mapsto nP^\orb_{1,e+j}$.
By Newton's identities, the action of the functions $\tr\Lambda^i\rho(\gamma t)$ on this summand is the same for all orbits of length $n$.
The component of $\one_n$ in the summand is $P^\orb_{1,0}$ by \ref{it:local-one}.

Let $\vartheta$ exchange $P^\orb_{1,e}$ and $P^{\orb'}_{1,e}$ for two different orbits $\orb$ and $\orb'$ of length $n$ and all $e$, and let it fix all other monomials.
Then $\vartheta\circ\Theta^0$ has the required properties.
\end{proof}

The number of loops in \cref{cor:finitely-many}~\ref{it:finite-enough} is $n(n^2+2)$.
We do not claim that it is minimal.
\section{Negative degrees: the automorphic side}\label{sec:negative-automorphic}

In this section, we determine the algebra $\bigoplus_n\Vaut_n$ in all cohomological degrees, together with the operators that act on it.
In negative degrees, there are two kinds of new operators: the twists by families of line bundles, and the operators along families of closed braids.

We write $K_k=\ker(\varphi^k-1)$ on $\C^2=H_1(E;\C)$.
Let $\Vaut_{r,e}$ be the part of $\Vaut_r$ that belongs to the bundles of degree $e$.
The \emph{sector} of $(r,e)$ is the quotient $Q^{\mathrm{aut}}_{r,e}$ of $\Vaut_{r,e}$ by the span of the products of elements of smaller positive rank.
A \emph{lift} of the sectors is a collection of linear sections $Q^{\mathrm{aut}}_{r,e}\to\Vaut_{r,e}$ that preserve the cohomological degree.
The algebra $\cS_\varphi=\Lambda[H^1(M;\C)]\otimes\C[u]$ of the twists and its element $\zeta$ are defined in \cref{subsec:twists}.
It acts on all $\Vaut_n$ and on the sectors.

\begin{theorem}\label{thm:aut-structure}
The following statements hold for every $\varphi$.
\begin{enumerate}
\item\label{it:as-commutative} The algebra $\bigoplus_n\Vaut_n$ is graded commutative, and it is zero in positive degrees.
\item\label{it:as-symmetric} For every lift of the sectors, the induced homomorphism from the graded symmetric algebra on $\bigoplus_{r,e}Q^{\mathrm{aut}}_{r,e}$ to $\bigoplus_n\Vaut_n$ is an isomorphism.
\item\label{it:as-sector} Let $k=\gcd(r,e)$. The sector $Q^{\mathrm{aut}}_{r,e}$ has a filtration by weights $w\ge0$, which is finite in every degree, with the associated graded space
\[
\bigl(\cO(\dual E^{\varphi^k})\otimes\Lambda[K_k]\bigr)_\varphi\otimes\Lambda[\zeta]\otimes\C[u] .
\]
Here, $K_k$ has degree $-1$ and weight $0$, $\zeta$ has degree $-1$ and weight $1$, and $u$ has degree $-2$ and weight $1$. The part of weight at least $1$ is $\zeta Q^{\mathrm{aut}}_{r,e}+uQ^{\mathrm{aut}}_{r,e}$. In degree zero, the class of $\br{r,e,c}$ is the function $\chi\mapsto\chi(c)$.
\item\label{it:as-twists} If $K_k=K_1$ for $k=\gcd(r,e)$, then $Q^{\mathrm{aut}}_{r,e}$ is the free module over $\cS_\varphi$ on its part of degree zero.
\end{enumerate}
\end{theorem}

If $\varphi$ is hyperbolic or $\tau=2$, then $K_k=K_1$ for all $k$, and the twists generate the sectors from degree zero.
Otherwise, $K_1=0$, and the sectors with $K_k\ne0$ contain further classes.
These sectors are those for which $s_0$ divides $k$.

The proof occupies \cref{subsec:semistable-filtration,subsec:aut-commutativity}.
Before, we construct the operators, because two of them, which come from a Chern class, are used in the proof.
\Cref{subsec:aut-exchange} extends the exchange of Hecke functors to all tuples of points, \cref{subsec:center} treats loops in the fiber, and \cref{subsec:aut-operators} contains the operators and their rules.
\Cref{subsec:aut-support,subsec:aut-trace-two} prepare the comparison in \cref{sec:all-degrees}.

All statements of this section depend on the inputs of \cref{sec:basis,sec:hecke} except \ref{in:whittaker} and \ref{in:frobenius}.
Categories and functors are as in \cref{subsec:trace-functors}, and we use the lemmas there.
Brackets $[\,\cdot\,,\cdot\,]$ of operators are graded commutators.

\subsection{Traces with parameters and twists}\label{subsec:twists}

We describe how a functor that depends on a parameter acts on traces, and we apply this to tensor products with line bundles.

\subsubsection*{Strata}
\Cref{prop:additivity} and its proof hold for the traces, not only for $H^0$.
So the trace of $\varphi$ on $\Shv_{\cN}(\Bun_n)$ is the direct sum of the traces for the strata $\Sigma$.
For the inclusions $i_\Sigma$, the functors $i_{\Sigma!}$ and $i_\Sigma^*$ preserve compact objects, and $i_{\Sigma'}^*i_{\Sigma!}$ is zero for $\Sigma\ne\Sigma'$ and the identity for $\Sigma=\Sigma'$.
Hence the summand of $\Sigma$ is embedded by $\Tr(i_{\Sigma!})$, and the projection to it is $\Tr(i_\Sigma^*)$.
On a stratum of type $(n_1,e_1),\dots,(n_l,e_l)$, the generator of \cref{thm:generator} is the external product of the generators of the factors, and its endomorphism algebra is the tensor product of those of the factors.
So the trace is the tensor product of the traces for the stacks $\Bun^{\mathrm{ss}}_{n_i,e_i}$.
If the slopes decrease, then $\CT_{\mathbf x}=i_\Sigma^!$ by \ref{it:ct-decreasing}, and by passing to left adjoints,
\begin{equation}\label{eq:decreasing-product}
\Eis\bigl(i_{\Sigma_1!}\cF_1\boxtimes i_{\Sigma_2!}\cF_2\bigr)=i_{\Sigma!}(\cF_1\boxtimes\cF_2),
\end{equation}
where $\Sigma_1$ and $\Sigma_2$ are strata such that all slopes of $\Sigma_1$ are larger than those of $\Sigma_2$, and the type of $\Sigma$ is the union of their types.
Hence every element of $\Vaut_n$ is a sum of products of elements that belong to semistable bundles, in the order of decreasing slopes.

\subsubsection*{Parameters}
Let $X$ be a space with the homotopy type of a CW complex, with an automorphism $\varphi$, and let $\Loc(X)$ be the category of local systems of complexes on $X$.
Let $\mathrm L_\varphi X$ be the space of the paths $x(b)$, $0\le b\le1$, in $X$ with $\varphi(x(1))=x(0)$.
For example, if $X$ is the space of $m$ points on $E$, we obtain closed paths as in \cref{subsec:braids}.

\begin{lemma}\label{lem:parameter}
Let $\mathcal C$ and $\mathcal C'$ be categories with automorphisms $\varphi$, and let $F\colon\mathcal C\to\mathcal C'\otimes\Loc(X)$ be a functor that commutes with $\varphi$ and whose values $F_x$ at the points $x\in X$ preserve compact objects.
Then $F$ induces a linear map
\[
H_i(\mathrm L_\varphi X;\C)\otimes H^j\Tr(\varphi;\mathcal C)\longrightarrow H^{j-i}\Tr(\varphi;\mathcal C'),\qquad z\otimes v\mapsto F_z(v).
\]
For a path $x(b)$, regarded as a class of degree zero, it is the map on traces that is induced by $F_{x(0)}$ and the isomorphism with $\varphi$ along the path.
Isomorphic functors induce the same map, the map is additive in cofiber sequences, and the composite of two such functors with the parameter spaces $X$ and $X'$ induces $F'_{z'}F_z$ on $z'\times z$.
\end{lemma}

\begin{proof}
Let $X$ be connected.
Then $\Loc(X)$ is the category of modules over the algebra of chains on the based loop space of $X$.
The trace of $\varphi$ on it is the twisted Hochschild homology of this algebra, which is the complex of chains on $\mathrm L_\varphi X$, by \cite[Corollary~A.16]{CP19} after base change to $\C$.
Since $\Loc(X)$ is self-dual, $F$ is the same as the functor $\Loc(X)\otimes\mathcal C\to\mathcal C'$ that sends the external product of the universal local system at $x$ and $Y$ to $F_x(Y)$.
This functor preserves compact objects and commutes with $\varphi$, and the map is the induced map on traces.
In general, components of $X$ that $\varphi$ does not preserve contribute zero to the trace.
The properties follow from the functoriality of traces and \cref{lem:additive-functors}.
\end{proof}

A closed oriented manifold $Z$ with a map to $\mathrm L_\varphi X$ gives an operator of degree $-\dim Z$, by its fundamental class.

\subsubsection*{Twists}
Consider the functor that sends a nilpotent sheaf $\cF$ to its pull-back along $(\mathcal L,\cE)\mapsto\cE\otimes\mathcal L^{-1}$, as a sheaf on $\Bun_1\times\Bun_n$.
The map $(\mathcal L,\cE)\mapsto(\mathcal L,\cE\otimes\mathcal L^{-1})$ is an automorphism of $\Bun_1\times\Bun_n$ over $\Bun_1$.
It moves bundles together with their flags, and a nilpotent covector vanishes along a flag.
So the pull-back of a nilpotent covector has no component along $\Bun_1$, and the values of the functor are locally constant in $\mathcal L$.
This argument also applies to translations of bundles by points of $E$.
Here and below, the parameter space $X$ depends on the curve.
If $X$ is a power of the curve, then its relative version is the product of the interval and a fixed torus, because $E_b=\mathbb R^2/\Z^2$ as real analytic tori.
If $X=\Bun_1$, then we divide a line bundle by its fiber at the origin.
This identifies every component of $\Bun_1$ with the product of the curve and the classifying stack of $\C^\times$, compatibly with $\varphi$.
So in both cases, the categories $\Shv_{\cN}(\Bun_n)\otimes\Loc(X)$ for the curves of the family are identified by \cref{prop:local-constancy} and \cite[Lemma~A.3.11]{NY21}, component by component.
The functors are defined for the family, so that they commute with $\varphi$.
Hence \cref{lem:parameter} applies.
The homotopy type of $\Bun_1$ is the space of maps from $E$ to $BU(1)$, and a closed path in it is a line bundle on $M$.
So we obtain an action on $\Vaut_n$ of the algebra
\[
\Vaut_1=H_{-\bullet}\bigl(\mathrm{Map}(M,BU(1));\C\bigr),
\]
whose product is induced by the tensor product of line bundles.
This algebra is graded commutative.
We call its elements \emph{twists}.
The components of the space are indexed by $H^2(M;\Z)\simeq\Z\oplus A$, and $\br{1,e,c}$ is the class of a point of the component of $(e,c)$.

Let $\cS_\varphi$ be the homology of the identity component.
Its homotopy groups are $\pi_1=H^1(M;\Z)$ and $\pi_2=H^0(M;\Z)$.
Hence
\[
\cS_\varphi=\Lambda[H^1(M;\C)]\otimes\C[u],\qquad\deg u=-2 ,
\]
where $u$ is the class of a family of line bundles on $M$ over a $2$-sphere whose restriction to a point of $M$ has degree $1$.
For $\lambda\in H^1(M;\C)$, we write $\kappa(\lambda)\in\cS_\varphi$ for the corresponding element of degree $-1$.
Let $\zeta=\kappa(\lambda)$ for the class $\lambda$ with $\lambda(t)=1$ that vanishes on $\Z^2$.
The elements $\kappa(\lambda)$ and $u$ are primitive for the coproduct of $\cS_\varphi$, and $\cS_\varphi=\Lambda[K]\otimes\Lambda[\zeta]\otimes\C[u]$, where $K$ is the space of the $\kappa(\lambda)$ with $\lambda(t)=0$.
We have $\Vaut_1=\C[\Z\oplus A]\otimes\cS_\varphi$.

\subsubsection*{The Chern class}
The origin $x_0$ of $E$ is fixed by $\varphi$.
The class $c_1(\cE_{x_0})\in H^2(\Bun_n)$ acts on the identity functor of $\Shv_{\cN}(\Bun_n)$, compatibly with $\varphi$.
So we obtain a functor from the tensor product of $\C[\mathsf x]$-modules with $\Shv_{\cN}(\Bun_n)$ to $\Shv_{\cN}(\Bun_n)$, where $\mathsf x$ has degree $2$.
The trace of $\C[\mathsf x]$-modules is $\C[\mathsf x]\otimes\Lambda[d\mathsf x]$.
Let $c_1$ and $dc_1$ be the operators on $\Vaut_n$ of degrees $2$ and $1$ that are induced by $\mathsf x$ and $d\mathsf x$.
They commute, and $(dc_1)^2=0$.

\begin{lemma}\label{lem:chern-operators}
The operators $c_1$ and $dc_1$ have the following properties.
\begin{enumerate}
\item\label{it:ch-families} Let $F$ be as in \cref{lem:parameter} with $\mathcal C=\mathcal C'=\Shv_{\cN}(\Bun_n)$. Suppose that $F$ changes the class $c_1(\cE_{x_0})$ by $c_1(\mathcal N)$ for a line bundle $\mathcal N$ on $X$ with an action of $\varphi$. Then $[c_1,F_z]$ and $[dc_1,F_z]$ are the operators $F_{z'}$ for the cap products $z'$ of $z$ with the following two classes: the pull-back of $c_1(\mathcal N)$ along $x(b)\mapsto x(0)$, and the integral of the Chern class of $\mathcal N$ over the closed path. The cap product with a class $a$ of degree $1$ acts from the left as a graded derivation of products of classes of circles, with the value $\langle a,z\rangle$ on a circle $z$.
\item\label{it:ch-twists} For $\lambda\in H^1(M;\C)$, on $\Vaut_n$,
\[
[c_1,u]=n,\qquad[c_1,\kappa(\lambda)]=0,\qquad[dc_1,u]=0,\qquad[dc_1,\kappa(\lambda)]=n\lambda(t) .
\]
\item\label{it:ch-kernel} Let $W$ be a graded module over $\Lambda[\zeta]\otimes\C[u]$ that is zero in positive degrees, with operators $c_1$ and $dc_1$ that satisfy the relations above with $n\ge1$, $c_1dc_1=dc_1c_1$ and $(dc_1)^2=0$. Then
\begin{equation}\label{eq:common-kernel}
W=\Lambda[\zeta]\otimes\C[u]\otimes N_W,\qquad N_W=\ker c_1\cap\ker dc_1 .
\end{equation}
The projection to $N_W$ with the kernel $\zeta W+uW$ is $(1-\frac1n\zeta\,dc_1)\sum_{j\ge0}\frac{(-1)^j}{n^jj!}u^jc_1^j$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:ch-families} By assumption, $\mathsf x$ acts after $F$ as the sum of $\mathsf x$ before $F$ and of $c_1(\mathcal N)$ on $\Loc(X)$.
So $F$ carries the functor in the definition of $c_1$ and $dc_1$ to the composite of the coproduct $\mathsf x\mapsto\mathsf x\otimes1+1\otimes\mathsf x$ and of the actions of $\C[\mathsf x]$ on $\Shv_{\cN}(\Bun_n)$ and on $\Loc(X)$.
On the trace $\C[\mathsf x]\otimes\Lambda[d\mathsf x]$, the coproduct sends $\mathsf x$ and $d\mathsf x$ to $\mathsf x\otimes1+1\otimes\mathsf x$ and $d\mathsf x\otimes1+1\otimes d\mathsf x$.
Hence the graded commutators of $c_1$ and $dc_1$ with the operators $F_z$ are given by the action of $\mathsf x$ and $d\mathsf x$ on the trace of $\Loc(X)$, which is $H_\bullet(\mathrm L_\varphi X)$.

The line bundle $\mathcal N$ with the action of $\varphi$ defines a map $X\to BU(1)$ that commutes with $\varphi$ up to a given homotopy, where $\varphi$ acts on $BU(1)$ as the identity.
It induces a map from $\mathrm L_\varphi X$ to the free loop space of $BU(1)$.
The action of $\C[\mathsf x]=C^\bullet(BU(1))$ on $\Loc(X)$ factors through the cochains of $X$.
On traces, cochains of $X$ act through the cochains of $\mathrm L_\varphi X$ by the cap product.
So $\mathsf x$ and $d\mathsf x$ act by the cap products with the pull-backs of the two generators of the cohomology of the free loop space.
These are the class of $\mathcal N$ at the starting point of the path and its integral over the closed path, that is, the two classes in the statement.

\ref{it:ch-twists} For twists, $c_1$ of the fiber at $x_0$ of $\cE\otimes\mathcal L$ is the sum of that of $\cE$ and of $n\,c_1(\mathcal L_{x_0})$.
The first class has the value $1$ on $u$ and $0$ on all products.
The second class has the value $\lambda(t)$ on $\kappa(\lambda)$.
Since $u$ is primitive of degree $-2$, its cap product with a class of degree $1$ is zero.

\ref{it:ch-kernel} The operator $c_1$ is locally nilpotent, because $W$ is zero in positive degrees.
Since $[c_1,u]=n$, we obtain $W=\C[u]\otimes\ker c_1$.
The operators $\zeta$ and $dc_1$ act on $\ker c_1$ with $[dc_1,\zeta]=n$, so that $\ker c_1=\Lambda[\zeta]\otimes N_W$.
The formula follows by evaluation on $\zeta^iu^jy$ with $y\in N_W$.
\end{proof}

\subsection{Exchange where points meet}\label{subsec:aut-exchange}

Hecke functors at different points commute.
We extend the isomorphism to all tuples of points, also for products of Hecke functors and dual Hecke functors.
This gives operators for families in which points meet.

Let $J$ be a finite set with a label $i_j\in\{1,-1\}$ for every $j\in J$.
For a tuple $x\in E^J$ and an order $o$ of $J$, we consider the composite in the order $o$ of the functors $H_{x_j}$ for $i_j=1$ and of the dual Hecke functors at $x_j$ for $i_j=-1$.
It is given by a kernel $\mathcal K_o$, a complex of sheaves on the stack of the triples of a tuple $x$ and two bundles that are isomorphic outside the points $x_j$.
By \ref{in:hecke}, applied to one point after the other, and by \cite[Lemma~A.3.11]{NY21}, these functors form a functor
\[
\mathbf H^J_o\colon\Shv_{\cN}(\Bun_n)\longrightarrow\Shv_{\cN}(\Bun_n)\otimes\Loc(E^J) .
\]
If all labels are $1$ and $J=\{1,\dots,m\}$, then we write $\mathbf H^m$ for it.

\begin{theorem}\label{thm:exchange}
Let $J$ be a finite set with labels in $\{1,-1\}$.
\begin{enumerate}
\item\label{it:ex-unique} For all orders $o$ and $o'$ of $J$, there is exactly one isomorphism of kernels $\mathcal K_o\simeq\mathcal K_{o'}$ over $E^J$ that is the identity of the constant sheaf over the tuples of different points. These isomorphisms are compatible with each other, and they make the functor $\mathbf H^J=\mathbf H^J_o$ equivariant for the permutations of $J$ that preserve the labels.
\item\label{it:ex-compatible} The isomorphisms in \ref{it:ex-unique} commute with $\varphi$. Let $\mathsf A_y$ be the translation of bundles by $y\in E$, or the tensor product with a line bundle $y\in\Bun_1$. There is an isomorphism
\begin{equation}\label{eq:moving-hecke}
\mathsf A_y\mathbf H^J_x\simeq\mathbf H^J_{x+\iota(y)}\mathsf A_y,
\end{equation}
of functors with values in local systems in $(y,x)$, where $\iota(y)=(y,\dots,y)$ for translations and $\iota(y)=0$ for twists. It commutes with the isomorphisms in \ref{it:ex-unique} and with $\varphi$.
\item\label{it:ex-sign} Let all labels be $1$, and let $J$ have $m$ elements. At a tuple $(x,\dots,x)$, the part of $\mathbf H^J$ on which the permutations act by the sign character is $H^m_x$ with the quotient $\cO_x^{\oplus m}$, up to an even shift. It is zero for $m>n$, and it is the twist by $\cO(x)$ for $m=n$.
\end{enumerate}
\end{theorem}

Here, $H^m_x$ is the functor of \cref{subsec:operators} for quotients of length $m$, and the bold letter denotes composites of functors $H_{x_j}$.

\begin{proof}
The idea is that the map from chains of modifications to the total modification is small over $E^J$, although it need not be small for a fixed tuple $x$.

\emph{Reduction to one kind.}
A step $\cE_a\subset\cE_{a-1}$ with the quotient $\cO_y$ is the same as a step $\cE_{a-1}\subset\cE_a(y)$ with the quotient $\cO_y^{\oplus(n-1)}$.
We replace every bundle in a chain by its tensor product with $\cO(\sum y)$, where the sum is over the dual steps up to this bundle.
This changes the last bundle by a twist that does not depend on the order.
So it suffices to consider chains
\[
\cE_0\subset\cE_1\subset\dots\subset\cE_m,\qquad\cE_a/\cE_{a-1}\simeq\cO_{x_a}^{\oplus i_a},\qquad0\le i_a\le n ,
\]
over all of $E^m$.
The stack of these chains is smooth over $\Bun_n$ of relative dimension $m+\sum_ai_a(n-i_a)$.
Let $\varpi$ be the map that keeps only $x$ and $\cE_0\subset\cE_m$.
It is proper and representable, and the kernel is $\varpi_*\C$.
Over the tuples of different points, a chain is determined by $\cE_0\subset\cE_m$, so that $\varpi$ is a closed immersion, whose image does not depend on the order.

\emph{The map $\varpi$ is small.}
We stratify its target by the coincidences among the $x_a$, which leave $l$ different points, and by the types of the quotient at these points.
At one of them, let the quotient have the length $h$ and the type $\mu=(\mu_1\ge\mu_2\ge\cdots)$, a partition of $h$ with at most $n$ parts, and let $\mathrm n(\mu)=\sum_s(s-1)\mu_s$.
For a given $\cE_0$, the inclusions with such a quotient at a given point form a variety of dimension $(n-1)h-2\mathrm n(\mu)$, an orbit in the affine Grassmannian \cite[Proposition~2.1.5]{Zhu16}.
Let $y$ be a nilpotent matrix of type $\mu$.
The fiber of $\varpi$ is the variety of the flags in $\C^h$ for which $y$ maps every term to the previous one and the steps have the dimensions $i_a$ of the points that meet there.
This is the fiber over $y$ of the moment map $T^*(G/P)\to\mathfrak{gl}_h$, where $G=\GL_h$ and $P$ is the stabilizer of a flag.
The variety of the full flags that $y$ preserves has the dimension $\mathrm n(\mu)$.
By \cite[Corollary~3.5]{BM83}, the dimension $f$ of the fiber is at most the difference of $\mathrm n(\mu)$ and the dimension $\sum_a\frac{i_a(i_a-1)}2$ of the variety of the full flags that refine a given flag.
Since $\sum_ai_a=h$, we obtain
\[
2f\le h+2\mathrm n(\mu)-\sum_ai_a^2 .
\]
We add the dimension of the stratum and sum over the $l$ points.
For a stratum $\Sigma$ with fibers of dimension $f$, we obtain, relative to $\Bun_n$,
\[
2f+\dim\Sigma\le l+\sum_ai_a(n-i_a) .
\]
The right side is smaller than the dimension of the stack of chains by $m-l$.
So $\varpi$ is small, and $\varpi_*\C$ is, up to a shift, the intermediate extension of its restriction to the tuples of different points.

\ref{it:ex-unique} Restriction to this open set is bijective on maps between such intermediate extensions.
So the identity over different points extends uniquely to isomorphisms $\mathcal K_o\simeq\mathcal K_{o'}$.
They are compatible, because this holds over different points.
In the same way, the action of the permutations extends uniquely.
An isomorphism of kernels gives an isomorphism of functors, because the functor is given by pull-back, the tensor product with the kernel, and push-forward.

\ref{it:ex-compatible} For an algebraic family of curves, all stacks are smooth over the base, and the dimension count does not change.
By proper base change and uniqueness, the isomorphisms restrict to those of each curve.
We pull them back to the path of the curves $E_b$.
The gluing maps chains to chains, and hence it preserves the isomorphisms.

The map that sends $(y,x)$ and a chain $(\cE_a)_a$ to $(y,x+\iota(y))$ and the chain $(\mathsf A_y\cE_a)_a$ is an isomorphism of the stack of chains over the product of the parameter spaces, and it commutes with $\varpi$.
This gives \eqref{eq:moving-hecke}.
Over different points, it is the identity of constant sheaves.
The product of a small map with a smooth variety is small, so that the uniqueness also holds with the parameter $y$.
It follows that \eqref{eq:moving-hecke} commutes with the isomorphisms in \ref{it:ex-unique} and with $\varphi$.

\ref{it:ex-sign} This is \cref{lem:exchange}, because the two actions of the permutations agree by uniqueness.
A quotient $\cO_x^{\oplus m}$ of $\cE'$ is a quotient of the fiber of $\cE'$ at $x$, which has the dimension $n$.
\end{proof}

Diagrams of isomorphisms of these kernels commute if they commute over different points.
Since there are no maps of negative degree between perverse sheaves, no further choices enter.

Next, we describe Hecke functors after parabolic induction.
Let $n=n_1+n_2$.
For a subset $I\subset\{1,\dots,m\}$ with complement $I'$, the functor $\mathbf H^I\boxtimes \mathbf H^{I'}$ on $\Shv_{\cN}(\Bun_{n_1}\times\Bun_{n_2})$ has values in local systems on $E^m$.

\begin{proposition}\label{prop:hecke-eisenstein}
Let $m\ge1$.
The functor $\mathbf H^m\circ\Eis$ has a filtration with the pieces
\[
\Eis\circ\bigoplus_{\lvert I\rvert=j}\bigl(\mathbf H^I\boxtimes \mathbf H^{I'}\bigr),\qquad0\le j\le m ,
\]
up to even shifts, as a functor with values in local systems on $E^m$.
The filtration is compatible with $\varphi$, twists and translations, and with the group $S_m$, which permutes the summands of a piece as it permutes the subsets $I$.
For $m=1$, this is a cofiber sequence
\begin{equation}\label{eq:hecke-eisenstein}
\Eis\circ(\mathrm{id}\boxtimes H_x)\longrightarrow H_x\circ\Eis\longrightarrow\Eis\circ(H_x\boxtimes\mathrm{id})[-2n_2] .
\end{equation}
The same statements hold for dual Hecke functors, with the two factors exchanged.
\end{proposition}

\begin{proof}
We prove the statement for the right adjoints, which are given by geometry, and then pass to left adjoints.

Consider an inclusion $\cE\subset\cE'$ as in the definition of the kernel $\mathcal K$ of $\mathbf H^m$, and a subbundle $\cE_1\subset\cE$ with the quotient $\cE_2$.
Let $\cE_1'$ be the saturation of $\cE_1$ in $\cE'$, let $\cE_2'=\cE'/\cE_1'$, and let $j$ be the length of $\cE_1'/\cE_1$.
This number depends on $\cE_1$, $\cE$ and $\cE'$, and not on a chain between $\cE$ and $\cE'$.
So the sets of given $j$ are strata of the stack of the triples $\cE_1\subset\cE\subset\cE'$, to which we pull back $\mathcal K$, and every endomorphism of $\mathcal K$ preserves the resulting filtration.
Let $\varrho$ be the map from the stratum of $j$ to the stack of the data $(\cE_1\subset\cE_1',\ \cE_2\subset\cE_2',\ \cE')$.
Its fibers are torsors under $\Hom(\cE_2,\cE_1'/\cE_1)$, and they have the dimension $n_2j$.

We claim that $\varrho_!\mathcal K$ is $\bigoplus_{\lvert I\rvert=j}\mathcal K_I\boxtimes\mathcal K_{I'}$, shifted by $-2n_2j$, where $\mathcal K_I$ is the kernel of $\mathbf H^I$ on $\Bun_{n_1}$ and $\mathcal K_{I'}$ that of $\mathbf H^{I'}$ on $\Bun_{n_2}$.
A chain determines the set $I$ of the steps in which the intersection with $\cE_1'$ changes, and chains for $\cE_1\subset\cE_1'$ and $\cE_2\subset\cE_2'$.
The chains with a given $I$ form a locally closed subset.
We show that it is an iterated bundle of affine spaces over the product of the two stacks of chains.
For a step $\cE\subset\cE'$ that changes the subbundle, the bundles $\cE$ that belong to given $\cE_1'\subset\cE'$ and $\cE_1\subset\cE_1'$ are the kernels of the functionals on $\cE'_x$ that extend a given functional on $\cE'_{1,x}$.
They form an affine space of dimension $n_2$.
For a step that changes the quotient, $\cE$ is the preimage of $\cE_2$ in $\cE'$.
So the total dimension of the fibers is $n_2j$, and $\varrho_!\mathcal K$ is an iterated extension of the sheaves $\mathcal K_I\boxtimes\mathcal K_{I'}$ with the same shift.
By the proof of \cref{thm:exchange}, they are, up to a common shift, intermediate extensions of their restrictions to the tuples of $m$ different points.
This includes the tuples where a point of $I$ meets a point of $I'$, because there the product is locally a constant sheaf on a smooth stack.
A perverse sheaf is an intermediate extension of this kind if and only if it has no subobject and no quotient that is supported on the complement.
This property is stable under extensions, so that $\varrho_!\mathcal K$ has it.
Over different points, $I$ is determined by the inclusions and is locally constant, and $\varrho_!\mathcal K$ is the direct sum, whose summands are permuted by $S_m$.
This proves the claim.

The right adjoint of $\mathbf H^m$ at $x$ sends $\cF$ to the push-forward along $(\cE\subset\cE')\mapsto\cE$ of $\mathcal Hom(\mathcal K,\cF')$, where $\cF'$ is the pull-back of $\cF$ by $(-)^!$ along $(\cE\subset\cE')\mapsto\cE'$.
So by base change, the strata give a filtration of the composite of $\CT$ with this right adjoint, and the stratum of $j$ contributes the functor that is defined by $\mathcal Hom(\varrho_!\mathcal K,-)$.
By the claim, this is the composite of the right adjoint of $\bigoplus_I(\mathbf H^I\boxtimes \mathbf H^{I'})$ with $\CT$, up to an even shift.
By \cref{prop:constant-terms} and \ref{in:hecke}, all these functors preserve nilpotent sheaves and commute with colimits of nilpotent sheaves, and they are locally constant along $E^m$.
Hence we can pass to left adjoints, which gives the filtration.
For $m=1$, the stratum of $j=1$ is closed, and this gives the order in \eqref{eq:hecke-eisenstein}.
The construction is defined over the path of curves and commutes with the isomorphisms \eqref{eq:moving-hecke}.
For dual Hecke functors, we apply the duality $\cE\mapsto\cE^\vee$, which exchanges the two factors.
\end{proof}

\subsection{Loops in the fiber}\label{subsec:center}

A loop $\gamma\in\pi_1(E)$ acts on all nilpotent sheaves by endomorphisms of the identity functor.
On the spectral side, this is the multiplication by $\tr\rho(\gamma)$.
We construct it from the monodromy of the points of a Hecke functor.

Let $n\ge1$ and $x\in E$, and let $\mathbf H^m_{(x,\dots,x)}$ be the value of $\mathbf H^m$ at the point $(x,\dots,x)$.
For $\gamma\in\Z^2$, let $\mu_a(\gamma)$ be the inverse of the transport of this functor when the $a$-th point moves along the loop $\gamma$.
We take the inverse for the same reason as in the definition of the class of a loop in \cref{subsec:loops}.
The $\mu_a(\gamma)$ commute, and by \cref{thm:exchange}~\ref{it:ex-unique}, $\sigma\mu_a(\gamma)\sigma^{-1}=\mu_{\sigma(a)}(\gamma)$ for $\sigma\in S_m$.
We write $\gamma_{(a)}\in\C[\Z^{2n}]$ for the element $\gamma$ in the $a$-th factor of $(\Z^2)^n$, and $\mathbf e_i(\gamma)$ for the $i$-th elementary symmetric function of $\gamma_{(1)},\dots,\gamma_{(n)}$.
The algebra $\C[\Z^{2n}]^{S_n}$ is the algebra $\cO(\dual E^n/S_n)$ of functions of multisets of $n$ characters.

\begin{proposition}\label{prop:center}
There is a homomorphism of algebras
\[
z\colon\cO(\dual E^n/S_n)\longrightarrow H^0\End\bigl(\mathrm{id}_{\Shv_{\cN}(\Bun_n)}\bigr)
\]
such that for every $x\in E$, $z(f)$ acts on the sign part of $\mathbf H^n_{(x,\dots,x)}$, which is the twist by $\cO(x)$ up to an even shift, as $f(\mu_1,\dots,\mu_n)$.
It has the following properties.
\begin{enumerate}
\item\label{it:ce-commutes} $z(f)$ commutes with Hecke functors, dual Hecke functors and twists, and $\varphi z(f)\varphi^{-1}=z(\varphi f)$, where $\varphi$ acts on $\Z^{2n}$.
\item\label{it:ce-induction} For $n=n_1+n_2$, $z(f)\circ\Eis=\Eis\circ z(f')$, where $f'$ is the image of $f$ in $\cO(\dual E^{n_1}/S_{n_1})\otimes\cO(\dual E^{n_2}/S_{n_2})$. For $n=1$, $z(\gamma)$ is the action of $\gamma\in\pi_1(E)$ on local systems on the Picard variety.
\item\label{it:ce-equation} On the functor $H_x$ with the monodromy $\mu(\gamma)=\mu_1(\gamma)$,
\begin{equation}\label{eq:hecke-equation}
\sum_{i=0}^n(-1)^iz\bigl(\mathbf e_i(\gamma)\bigr)\,\mu(\gamma)^{n-i}=0 .
\end{equation}
On the dual Hecke functor at $x$, the same equation holds with $\mu(-\gamma)$ in place of $\mu(\gamma)$.
\end{enumerate}
\end{proposition}

We put $S_\gamma=z\bigl(\sum_a\gamma_{(a)}\bigr)$ for $n\ge1$ and $S_\gamma=0$ for $n=0$.

\begin{proof}
Let $D_x$ be the twist by $\cO(x)$.
By \cref{thm:exchange}~\ref{it:ex-sign}, the sign part of $\mathbf H^n_{(x,\dots,x)}$ is $D_x$ up to an even shift.
Symmetric functions of the $\mu_a$ commute with $S_n$ and act on it.
Since $D_x$ is an equivalence, $\End(\mathrm{id})=\End(D_x)$, and this defines $z$.
The transport of all points together from $(x,\dots,x)$ to $(x',\dots,x')$ commutes with $S_n$ and with the $\mu_a$, because $\pi_1(E)$ is commutative.
So $z$ does not depend on $x$.

\ref{it:ce-commutes} Let $F$ be a Hecke functor or a dual Hecke functor at a point $y$.
The exchange $\mathbf H^n_{(x,\dots,x)}F\simeq F\mathbf H^n_{(x,\dots,x)}$ is defined over $E^n\times E$ and equivariant for $S_n$.
So it commutes with the $\mu_a$, and on the sign part it carries $z(f)D_xF$ to $Fz(f)D_x$.
By naturality, it also carries $z(f)D_xF$ to $z(f)FD_x$.
Hence $Fz(f)D_x=z(f)FD_x$, and we can cancel $D_x$.
The statements on twists and on $\varphi$ follow in the same way from \cref{thm:exchange}~\ref{it:ex-compatible}.

\ref{it:ce-induction} We apply \cref{prop:hecke-eisenstein} with $m=n$ at the point $(x,\dots,x)$.
The piece of $j$ is the representation of $S_n$ that is induced from $S_j\times S_{n-j}$.
So its sign part is the sign part for the subgroup, which is zero unless $j\le n_1$ and $n-j\le n_2$, by \cref{thm:exchange}~\ref{it:ex-sign}.
Hence only $j=n_1$ contributes, and the sign part of $\mathbf H^n_{(x,\dots,x)}\circ\Eis$ is $\Eis\circ(D_x\boxtimes D_x)=D_x\circ\Eis$.
On it, $f(\mu_1,\dots,\mu_n)$ acts as $f'$ in the monodromies of the two factors.
We cancel $D_x$.
For $n=1$, $H_x=D_x$ moves the object of a line bundle $\mathcal L$ to that of $\mathcal L(x)$.
So $\mu(\gamma)$ is the inverse of the transport along the loop $\gamma$ in the Picard variety, which is the element $\gamma$ of the group algebra by \cref{thm:generator}~\ref{it:gen-algebra}.

\ref{it:ce-equation} Consider $\mathbf H^{n+1}_{(x,\dots,x)}$, and write $\mu_a=\mu_a(\gamma)$.
Let $\varepsilon$ be the projection to the sign part for the group that permutes $2,\dots,n+1$.
The sign projection for $S_{n+1}$ is $\frac1{n+1}\bigl(1-\sum_{b\ge2}(1\,b)\bigr)\varepsilon$, and it is zero by \cref{thm:exchange}~\ref{it:ex-sign}.
For $i\ge0$, $\mu_1^i$ commutes with $\varepsilon$, so that
\[
0=\Bigl(1-\sum_{b\ge2}(1\,b)\Bigr)\mu_1^i\varepsilon=\mu_1^i\varepsilon-\sum_{b\ge2}\mu_b^i(1\,b)\varepsilon .
\]
We take the linear combination of these equations with the coefficients of the polynomial $g(w)=\prod_{a\ge2}(w-\mu_a)$.
Since $g(\mu_b)=0$ for $b\ge2$, we obtain $\prod_{a\ge2}(\mu_1-\mu_a)\,\varepsilon=0$.
The image of $\varepsilon$ is the composite of $H_x$ and $D_x$.
On it, the elementary symmetric functions of $\mu_2,\dots,\mu_{n+1}$ act as the $z(\mathbf e_i(\gamma))$.
We move them past $H_x$ by \ref{it:ce-commutes} and cancel $D_x$.

The dual Hecke functor is the right adjoint of $H_x$ up to an even shift, also as a functor with values in local systems on $E$.
Under the adjunction, the transport along $\gamma$ corresponds to the inverse of the transport, and hence $\mu(\gamma)$ to $\mu(-\gamma)$.
By \ref{it:ce-commutes}, $z(f)$ corresponds to $z(f)$.
\end{proof}

\subsection{The operators and their rules}\label{subsec:aut-operators}

We define the operators along families of closed braids, where strands may meet, and collect the relations between all operators.

Let $k\ge1$, and let the cyclic group permute the points of $E^k$.
We consider the closed paths $x(b)=(x_1(b),\dots,x_k(b))$ of \cref{subsec:braids} with $\varphi(x_a(1))=x_{a+1}(0)$ for $a\in\Z/k$.
They form the space $\mathrm L_{\varphi'}E^k$ for the automorphism $\varphi'(x)_{a+1}=\varphi(x_a)$ of $E^k$.
By \cref{thm:exchange}, $\mathbf H^k$ commutes with $\varphi$ over this automorphism, and we can apply \cref{lem:parameter}.
The components of this space correspond to the loops $\gamma t^k$ with $\gamma\in A_k$, where $\gamma$ is given by \eqref{eq:strand-class} for the cycle that starts with $x_1$.

The strands of a closed path can be moved together.
Let $c'\in\Z^2$ with $\varphi^k(c')=c'$.
For $\theta\in\mathbb R/\Z$, the points
\begin{equation}\label{eq:moved-strands}
x_a(b)+\theta\,\varphi^{a-1}(c'),\qquad1\le a\le k ,
\end{equation}
again form a closed path, because $\varphi$ maps the displacement of the $a$-th strand to that of the next one.
If $\varphi^k=1$, then the same formula with $y\in E$ in place of $\theta c'$ gives a family over $E$.
These families describe the whole space.
Indeed, a component is a classifying space of the group $\ker(\varphi^k-1)$ on $\Z^2$, and hence its homology is $\Lambda[K_k]$.

\begin{definition}\label{def:families-of-braids}
Let $k\ge1$ and $\gamma\in\Z^2$, and let $Z$ be a homogeneous element of $\Lambda[K_k]$.
The operator $T^{(k)}_{\gamma,Z}$ on $\Vaut_n$ is the operator of $\mathbf H^k$ for the class $Z$ in the homology of the component of $\gamma$ in the space of closed paths of $k$ points that are permuted cyclically (\cref{lem:parameter}).
If $Z$ has the degree $i$ in $\Lambda[K_k]$, then $T^{(k)}_{\gamma,Z}$ has the degree $-i$, and we write $\dim Z=i$.
For an integral vector $c'\in K_k$, $T^{(k)}_{\gamma,c'}$ is the operator of the circle \eqref{eq:moved-strands}.
If $\varphi^k=1$, then $T^{(k)}_{\gamma,E}$ is the operator of the family over $E$ with its complex orientation.
\end{definition}

For $Z=1$, we obtain $T^{(k)}_{\gamma,1}=T_{k,\gamma}$.
Operators of negative degree exist only if $K_k\ne0$, that is, if $s_0$ divides $k$.
A family $f\colon Z\times S^1\to M$ as in \cref{subsec:results} has a first strand, which depends continuously on the point of $Z$, so that it is a family of such closed paths.
In contrast to a single closed braid, the strands may meet, and some of the families that we use require this.
For example, if $\varphi=-1$ and $k=2$, then a translation by $y\in E$ moves the two strands by $y$ and $-y$, so that they meet for some $y$.
If the strands are numbered from the second one, then $\gamma$ and $Z$ are replaced by $\varphi(\gamma)$ and $\varphi(Z)$, so that
\begin{equation}\label{eq:family-rotation}
T^{(k)}_{\varphi(\gamma),\varphi(Z)}=T^{(k)}_{\gamma,Z} .
\end{equation}

Let $\langle\,\cdot\,,\cdot\,\rangle$ be the determinant on $\Z^2$ up to a sign, which we fix by the first formula in \ref{it:op-commutators} below.

\begin{theorem}\label{thm:aut-operators}
The following statements hold for every $\varphi$, on $\Vaut_n$ for all $n\ge0$ and in all degrees.
\begin{enumerate}
\item\label{it:op-commute} The operators $T_{m,\gamma}$ with $m\ne0$, $\Lambda^i_\gamma$, $S_\gamma$, $T^{(k)}_{\gamma,Z}$ and the twists commute with each other in the graded sense. Moreover, $S_{\varphi(\gamma)}=S_\gamma$.
\item\label{it:op-product} Let $x\in\Vaut_{n_1}$ and $y\in\Vaut_{n_2}$. The operators $T_{m,\gamma}$, $S_\gamma$ and $c_1$ are derivations for the product $*$. The operators $T^{(k)}_{\gamma,Z}$ satisfy the product rule
\[
T^{(k)}_{\gamma,Z}(x*y)=T^{(k)}_{\gamma,Z}(x)*y+(-1)^{\dim Z\cdot\lvert x\rvert}\,x*T^{(k)}_{\gamma,Z}(y),
\]
and $dc_1$ is an odd derivation. A twist acts on a product through the coproduct of $\Vaut_1$, and $\Lambda^i_\gamma(x*y)=\sum_j\Lambda^j_\gamma(x)*\Lambda^{i-j}_\gamma(y)$.
\item\label{it:op-fiber} For $n\ge1$,
\[
S_\gamma=(\Lambda^n_0)^{-1}\sum_{j=1}^n(-1)^{j-1}\,T_{j,\gamma}\,\Lambda^{n-j}_0 .
\]
\item\label{it:op-commutators} For $c'\in K_k$,
\[
[dc_1,T^{(k)}_{\gamma,c'}]=\langle\gamma,c'\rangle\,T_{k,\gamma},\qquad[c_1,T^{(k)}_{\gamma,c'}]=0 ,
\]
and if $\varphi^k=1$, then
\[
[c_1,T^{(k)}_{\gamma,E}]=k\,T_{k,\gamma},\qquad[dc_1,T^{(k)}_{\gamma,E}]=\pm T^{(k)}_{\gamma,\gamma},
\]
with a sign that depends only on the orientations. It is $-\langle c_1',c_2'\rangle$ if the fundamental class of $E$ is the product of $c_1',c_2'\in\Z^2$. The operators $T_{m,\gamma}$, $\Lambda^i_\gamma$ and $S_\gamma$ commute with $c_1$ and $dc_1$.
\end{enumerate}
\end{theorem}

\begin{proof}
\ref{it:op-commute} For two families of closed braids, the composites of the two functors in both orders are isomorphic over the product of the parameter spaces, compatibly with $\varphi$ and with the cyclic permutations, by \cref{thm:exchange}.
This includes composites of Hecke functors and dual Hecke functors.
By \cref{lem:parameter}, the operators commute up to the sign for the exchange of the two parameter spaces.
For twists, we use \eqref{eq:moving-hecke}, and for $S_\gamma$, we use \cref{prop:center}~\ref{it:ce-commutes}.
The $\Lambda^i_\gamma$ are polynomials in the operators $T_{j,\gamma'}$ by \cref{prop:exterior-powers}.
On a trace of $\varphi$, a natural endomorphism $s$ of the identity and $\varphi s\varphi^{-1}$ act in the same way, so that $S_{\varphi(\gamma)}=S_\gamma$.

\ref{it:op-product} We apply \cref{prop:hecke-eisenstein} with $m=k$ and \cref{lem:additive-functors}.
The isomorphism with $\varphi$ contains the cyclic permutation of the $k$ points, so that it permutes the subsets $I$ cyclically.
For $0<j<k$, no subset with $j$ elements is fixed, and the piece contributes zero.
The pieces for $j=k$ and $j=0$ give the two terms of the product rule.
For $T_{m,\gamma}$ with $m<0$, we use the statement on dual Hecke functors.
The rule for $S_\gamma$ is \cref{prop:center}~\ref{it:ce-induction}.
On the stack of extensions, $c_1(\cE_{x_0})$ is the sum of the classes of the two factors, which gives the rules for $c_1$ and $dc_1$.
The twist of an extension by $\mathcal L$ is an extension of the twists of the two factors, which gives the rule for twists.
The rule for $\Lambda^i_\gamma$ follows from \cref{prop:exterior-powers}, because the exponential of a derivation is multiplicative.

\ref{it:op-fiber} Let $x_0$ be the origin, and consider the constant closed path $(x_0,\dots,x_0)$ of $n$ points.
By \cref{prop:center}, $S_\gamma\Lambda^n_0$ is the operator of the sign part of $\mathbf H^n_{(x_0,\dots,x_0)}$ with $\sum_a\mu_a(\gamma)$ inserted in the isomorphism with $\varphi$.
The insertion of $\mu_a(\gamma)$ adds $\gamma$ to the strand $a$.
So as in the proof of \cref{prop:exterior-powers},
\[
S_\gamma\Lambda^n_0=\frac1{n!}\sum_{\sigma\in S_n}\mathrm{sgn}(\sigma)\sum_{a=1}^nO_{\sigma,a},
\]
where $O_{\sigma,a}$ is the operator along the constant closed path with the permutation $\sigma$ and with $\gamma$ added to the strand $a$.
By \cref{prop:braids}, $O_{\sigma,a}$ is the product of $T_{j,\gamma}$, where $j$ is the length of the cycle of $a$, and of the operators $T_{j',0}$ for the lengths $j'$ of the other cycles.
For given $a$ and $j$, there are $(n-1)!/(n-j)!$ cycles, and they have the sign $(-1)^{j-1}$.
The sum over the permutations of the other $n-j$ strands is $(n-j)!\,\Lambda^{n-j}_0$.
Since $a$ takes $n$ values, this gives the formula.

\ref{it:op-commutators} For a modification $\cE'$ of $\cE$ at the points $x_1,\dots,x_k$, $\det\cE'=\det\cE\otimes\cO(\sum_ax_a)$, also where points meet.
So \cref{lem:chern-operators}~\ref{it:ch-families} applies with the line bundle $\mathcal N$ on $E^k$ with the fiber $\cO(\sum_ax_a)_{x_0}$, and we have to evaluate the two classes on the families.
The first class has degree $2$ and is zero on circles.
On the family over $E$, its value is the number of the pairs of $y\in E$ and $a$ with $x_a(0)+\varphi^{a-1}(y)=x_0$, which is $k$.

The second class has degree $1$.
On the circle of $c'$, it is the number, counted with signs, of the pairs of $\theta$ and a point of the closed path at which a strand passes $x_0$.
Let $c'\ne0$ be integral.
In the coordinates of the fiber at the beginning of the first strand, the $k$ strands form one path $\ell(b)\in\mathbb R^2$, $0\le b\le1$, with $\ell(1)=\varphi^{-k}\bigl(\ell(0)+\gamma'\bigr)$, where $\gamma'\in\Z^2$ represents the class of $\gamma$ in $A_k$.
We count the pairs $(b,\theta)$ with $\ell(b)+\theta c'\in\Z^2$.
Let $g\Z$ be the set of the values $\langle v,c'\rangle$ for $v\in\Z^2$.
If $\ell(0)$ is general, then each passage of $\langle\ell(b),c'\rangle$ through $g\Z$ gives $g$ values of $\theta$, with the sign of the passage.
Since $\varphi^k$ preserves the form and fixes $c'$, the total change is $\langle\ell(1),c'\rangle-\langle\ell(0),c'\rangle=\langle\gamma',c'\rangle=\langle\gamma,c'\rangle$.
It lies in $g\Z$.
So the number is $\langle\gamma,c'\rangle$ up to a sign that depends only on the orientations, and we fix the sign of the form such that it is $\langle\gamma,c'\rangle$.
Hence on the family over $E$, the second class is the linear form $\langle\gamma,\cdot\,\rangle$ on $H_1(E)$, and its cap product with the fundamental class $c_1'c_2'$ of $E$ is $\langle\gamma,c_1'\rangle c_2'-\langle\gamma,c_2'\rangle c_1'=-\langle c_1',c_2'\rangle\gamma$.
For the operators in the last statement, the parameter space is a point.
For $S_\gamma$, the statement holds because $c_1(\cE_{x_0})$ and $S_\gamma$ are commuting endomorphisms of the identity functor, and by \ref{it:op-fiber}.
\end{proof}

In rank one, all operators are multiplications.

\begin{lemma}\label{lem:rank-one-families}
On $\Vaut_1$, $T^{(k)}_{\gamma,Z}$ is the multiplication by $\br{1,k,\gamma}\,\alpha_Z$ for an element $\alpha_Z\in\cS_\varphi$ that depends on $\gamma$, $k$ and $Z$.
For $c'\in K_k$, $\alpha_{c'}=\kappa(\lambda)$ with
\begin{equation}\label{eq:circle-class}
\lambda(t)=\langle\gamma,c'\rangle,\qquad\lambda(\delta)=\Bigl\langle\sum_{i<k}\varphi^i(c'),\delta\Bigr\rangle\quad\text{for }\delta\in\Z^2 .
\end{equation}
In particular, for $c'\in K_1$, let $\kappa_{c'}=\kappa(\lambda)$ for the class $\lambda$ with $\lambda(t)=0$ and $\lambda(\delta)=\langle c',\delta\rangle$. Then
\begin{equation}\label{eq:circle-class-fixed}
\alpha_{c'}=k\,\kappa_{c'}+\langle\gamma,c'\rangle\,\zeta .
\end{equation}
If $\varphi^k=1$ and the fundamental class of $E$ is the product of $c_1',c_2'\in\Z^2$, then $\alpha_E=k\,u+\alpha_{c_1'}\alpha_{c_2'}$.
\end{lemma}

\begin{proof}
For $n=1$, $\mathbf H^k$ at $x$ is the twist by $\cO(\sum_ax_a)$.
So the operator is the multiplication by the image of $Z$ under the map from closed paths to line bundles on $M$.
This defines $\alpha_Z$.
By \cref{lem:chern-operators}~\ref{it:ch-twists} and \cref{thm:aut-operators}~\ref{it:op-commutators}, $\lambda(t)=\langle\gamma,c'\rangle$.
This formula holds for every section of $M$ over the circle in place of the section through the origins, if the displacement is measured relative to it.
Relative to the section $\delta t$, the loop $\gamma t^k$ has the displacement $\gamma-\sum_{i<k}\varphi^i(\delta)$.
Hence $\lambda(\delta)=\lambda(\delta t)-\lambda(t)=-\bigl\langle\sum_{i<k}\varphi^i(\delta),c'\bigr\rangle$.
Since $\varphi$ preserves the form and $\varphi^k(c')=c'$, this is the second formula.

The class $\alpha_E$ is the sum of a multiple of $u$ and of the product of the classes of the two circles.
The multiple is the value of $[c_1,\cdot\,]$, which is $k$ by \cref{thm:aut-operators}~\ref{it:op-commutators}, and $c_1$ commutes with $\alpha_{c_1'}\alpha_{c_2'}$.
\end{proof}

\subsection{Semistable bundles of one slope}\label{subsec:semistable-filtration}

We compute the trace for the semistable bundles of one slope.
It is filtered by weights, and the associated graded space is the trace for the cohomology of the endomorphism algebra of the generator.
In particular, we do not need to know whether this algebra is formal.

We fix coprime integers $r_0\ge1$ and $e_0$ and write
\[
\Vss h=H^\bullet\Tr\bigl(\varphi;\Shv_{\cN}(\Bun^{\mathrm{ss}}_{hr_0,he_0})\bigr),\qquad h\ge0 .
\]
Let $L$ be a composition $h=h_1+\dots+h_l$, and let $S_L=\prod_iS_{h_i}$.
We write $\Lambda_L$ for the tensor product of the algebras $\Lambda_{h_i}$ of \cref{thm:generator}.
The stack of semistable bundles with a flag whose graded pieces are semistable of the type $(h_ir_0,h_ie_0)$ has a proper map $p$ to $\Bun^{\mathrm{ss}}_{hr_0,he_0}$ and a smooth map $q$ of relative dimension zero to the product of the $\Bun^{\mathrm{ss}}_{h_ir_0,h_ie_0}$.
Let $\Ind_L=p_!q^*=p_*q^!$, and let $\mathrm{Res}_L=q_*p^!$ be its right adjoint.
It preserves nilpotent sheaves by \cref{lem:one-slope-restriction}.
An extension of semistable bundles of one slope is semistable, and a subbundle of the same slope of a semistable bundle is semistable, as is the quotient.
So for the inclusions of the semistable bundles into all bundles, $\Eis$ carries extensions by zero to the extension by zero of $\Ind_L$.
Hence $\Ind_L$ induces the restriction of the product $*$ to the spaces $\Vss{h_i}$.

\begin{lemma}\label{lem:wreath-algebra}
The cohomology of $\Lambda_h$ is the smash product
\[
B_h=\bigl(\C[\Z^{2h}]\otimes\Lambda[\varepsilon_1,\dots,\varepsilon_h]\bigr)\rtimes S_h,\qquad\deg\varepsilon_i=-1 ,
\]
where $S_h$ permutes the factors $\Z^2$ and the $\varepsilon_i$ without a sign, and $\varphi$ acts on $\Z^{2h}$ and fixes $S_h$ and the $\varepsilon_i$.
The functor $\Ind_L$ is the extension of scalars for a homomorphism $\Lambda_L\to\Lambda_h$ that induces the inclusion $B_L=\bigotimes_iB_{h_i}\subset B_h$ on cohomology.
The functor $\mathrm{Res}_L$ is the restriction of scalars, and it preserves compact objects.
\end{lemma}

\begin{proof}
We continue the proof of \cref{thm:generator}~\ref{it:gen-algebra}.
There, $\Lambda_h$ is the sum over the $h!$ orderings of the chains on the loop space of $J$, and $J$ has the homotopy type of the product of $h$ copies of $E\times BU(1)$.
Transport over $Y^{\mathrm{rs}}$ defines a map from the chains on the loop space of $Y^{\mathrm{rs}}$ to $\Lambda_h$, up to passing to the opposite algebra, and it is surjective on cohomology.
Let $\varepsilon_i$ be the class of the loop of the scalars in the $i$-th stable summand.
In the source, loops in $Y^{\mathrm{rs}}$ act on the $\varepsilon_i$ by the permutation of the summands.
So this relation holds in $H^\bullet(\Lambda_h)$, and $\varphi$ preserves scalars.

By the transitivity of flags, $\Ind_L$ sends the generator to the generator.
So it is the extension of scalars for a map $\Lambda_L\to\Lambda_h$, which is determined on cohomology by the transport over $Y^{\mathrm{rs}}$.
Its right adjoint is the restriction of scalars.
Since $B_h$ is free of finite rank over $B_L$, $\Lambda_h$ is a free module of finite rank over $\Lambda_L$, and $\mathrm{Res}_L$ preserves compact objects.
\end{proof}

\subsubsection*{The filtration by weights}
We filter $\Lambda_h$ by the truncations $\tau^{\le-w}\Lambda_h$ for $w\ge0$.
This is a filtration of algebras that $\varphi$ preserves, and the associated graded algebra is concentrated in the degree $-w$ for every weight $w$.
Hence it is $B_h$ without higher products, where $\varepsilon_i$ has the weight $1$ and the group elements have the weight $0$.
We obtain a filtration of the trace and a spectral sequence with the first page $HH(B_h,\varphi)$, the Hochschild homology with coefficients twisted by $\varphi$, whose $j$-th differential raises the weight by $j$ and the degree by $1$.
The part of weight $w$ is zero in degrees larger than $-w$.
So only finitely many weights occur in every degree, and the spectral sequence converges to $\Vss h$.
Over a field, the truncation of a tensor product is the sum of the products of the truncations.
So the same holds for $\Lambda_L$.
The algebra $B_h$ is free over $B_L$ on representatives of the cosets of $S_L$ in $S_h$, which have the weight $0$.
Hence $\Lambda_h$ is a free filtered module of finite rank over $\Lambda_L$, and $\mathrm{Res}_L$ preserves compact objects also for filtered modules.
Therefore, $\Ind_L$ and $\mathrm{Res}_L$ induce maps of spectral sequences.
The twists by line bundles of degree zero are given by an algebra map to $\Lambda_h$ from the tensor product of $\Lambda_h$ with the chains on the loop space of $E\times BU(1)$.
On cohomology, it sends the class $\varepsilon$ of the scalars to $\sum_i\varepsilon_i$, and $\gamma\in\Z^2$ to $(r_0\gamma,\dots,r_0\gamma)$.
Hence $\cS_\varphi$ acts on the spectral sequence, where $\zeta$ and $u$ raise the weight by $1$ and the $\kappa(\lambda)$ with $\lambda(t)=0$ preserve it.

\begin{lemma}\label{lem:first-page}
Let $\mathcal Q_k=\bigl(\C[A_k]\otimes\Lambda[K_k]\bigr)_\varphi\otimes\Lambda[\zeta]\otimes\C[u]$ for $k\ge1$.
\begin{enumerate}
\item\label{it:fp-symmetric} The sum of the first pages over $h\ge0$, with the product induced by $\Ind$, is the graded symmetric algebra on $\bigoplus_{k\ge1}\mathcal Q_k$, where $\mathcal Q_k$ belongs to $h=k$.
\item\label{it:fp-restriction} In the first page for $h$, $\mathcal Q_h$ is the intersection of the kernels of the maps that are induced by $\mathrm{Res}_L$ for the compositions $L$ of $h$ with at least two parts.
\item\label{it:fp-twists} The elements $\zeta$ and $u$ of $\cS_\varphi$ act on $\mathcal Q_h$ as the multiplications by $h\zeta$ and $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:fp-symmetric} Let $B=\C[\Z^2]\otimes\Lambda[\varepsilon]$.
The twisted Hochschild homology of the smash product $B^{\otimes h}\rtimes S_h$ is the sum over the conjugacy classes of $\sigma\in S_h$ of the coinvariants of $HH(B^{\otimes h},\sigma\varphi)$ under the centralizer of $\sigma$, by the proof of \cite[Proposition~3]{DE04}, which also applies to graded algebras.
For a cycle of length $k$, $HH(B^{\otimes k},\sigma\varphi)=HH(B,\varphi^k)$ by \cref{lem:cyclic}, and the cycle acts on it through $\varphi$.
This is the homology of the space of the closed paths for $\varphi^k$ in $E\times BU(1)$.
It is $\C[A_k]\otimes\Lambda[K_k]$ for the factor $E$ and $\Lambda[\zeta]\otimes\C[u]$ for the factor $BU(1)$, on which $\varphi$ acts as the identity.
Cycles of equal length are permuted with the Koszul signs.

\ref{it:fp-restriction} The functor $\mathrm{Res}_L$ corresponds to the restriction of $B_h$-modules to $B_L$.
So the proof of \cref{prop:restriction-cycles}~\ref{it:res-kernel} applies in all degrees.
It uses only that $S_L$ contains no $h$-cycle if $L$ has at least two parts, and that the transfer from the coinvariants under $C(\sigma)$ to those under $C(\sigma)\cap S_L$ is injective.

\ref{it:fp-twists} In the description by closed paths, $\mathcal Q_h$ is the homology of a space of line bundles on the mapping torus of $\varphi^h$, modulo deck transformations, and twists act through the pull-back of line bundles to this covering of $M$.
The pull-back multiplies the class dual to the base circle by $h$ and preserves the class in $H^0$.
\end{proof}

The next lemma controls $c_1$ and $dc_1$.
It is why no term of the spectral sequence is lost.

\begin{lemma}\label{lem:chern-weight}
The operators $c_1$ and $dc_1$ come from maps of filtered complexes that lower the weight by $1$.
So they act on the spectral sequence and commute with its differentials up to sign.
On the first page, they satisfy the relations in \cref{lem:chern-operators}~\ref{it:ch-twists} with $n=hr_0$.
\end{lemma}

\begin{proof}
The class $c_1(\cE_{x_0})$ is an element of the Hochschild cohomology $HH^2(\Lambda_h)$, and its compatibility with $\varphi$ is given by a cochain of total degree $1$.
This cochain has values in the bimodule $\Lambda_h$ that is twisted by $\varphi$, and its boundary is the difference of the class and its image under $\varphi$.
We replace $\Lambda_h$ by a model without elements of positive degree, filtered by its truncations.
On the associated graded algebra $B_h$, the weight is the negative of the degree.

For $p\ge1$, let $\mathcal C_p$ be the complex of the Hochschild cochains that change the weight by at least $-p$, with values in $\Lambda_h$ or in the twisted bimodule.
A cochain with $a$ arguments and total degree $m$ has the internal degree $m-a$.
So it changes the weight by at least $a-m-1$, where the $1$ accounts for the elements of the highest degree of a truncation, which have to be cocycles.
Hence every cochain belongs to some $\mathcal C_p$.
The quotient $\mathcal C_{p+1}/\mathcal C_p$ has the cohomology of the complex of the cochains of $B_h$ that change the weight by exactly $-(p+1)$, so that $a=m-p-1$.
It is zero in total degrees $m<p+1$, and for $m=p+1$, it consists of the elements of $B_h$ of degree $p+1$, which are zero.
So $\mathcal C_1$ and the complex of all cochains have the same cohomology in total degrees at most $2$.
Hence the class and its compatibility with $\varphi$ lift to cochains that change the weight by at least $-1$, and the lifts are unique up to homotopy.
They define a filtered version of the functor in the definition of $c_1$ and $dc_1$, in which $\mathsf x$ has the weight $-1$.

On $B_h$, the class is given by cochains with one argument, that is, by a derivation of degree $1$.
Since transport over $Y^{\mathrm{rs}}$ is surjective on cohomology, we can compute it there.
For a sum of stable bundles, $c_1(\cE_{x_0})$ is the sum of the classes of the summands, and the loop of scalars in a summand of rank $r_0$ has the winding number $r_0$ on its determinant.
So the derivation sends every $\varepsilon_i$ to $r_0$, and it is zero on the group elements.
In particular, it sends $\sum_i\varepsilon_i$, by which the scalars act through twists, to $hr_0$.
This gives the relations, as in the proof of \cref{lem:chern-operators}.
\end{proof}

\begin{proposition}\label{prop:degeneration}
The spectral sequence for $\Vss h$ degenerates at the first page, for all $h$ and all $\varphi$.
\end{proposition}

\begin{proof}
We use induction on $h$.
For $h=0$, there is nothing to show.
Let $h\ge1$, and assume that the claim holds for all smaller numbers, and hence for all compositions $L$ of $h$ with at least two parts.
Suppose that the differentials before the $j$-th one are zero, and let $d_j$ be the $j$-th differential.
It commutes with the maps induced by $\Ind_L$ and $\mathrm{Res}_L$ and with $\cS_\varphi$.
By \cref{lem:first-page}~\ref{it:fp-symmetric}, the first page is the sum of $\mathcal Q_h$ and of the images of the maps induced by the $\Ind_L$, on which $d_j$ is zero.
By \cref{lem:first-page}~\ref{it:fp-restriction}, $d_j$ maps $\mathcal Q_h$ to itself.
By \cref{lem:first-page}~\ref{it:fp-twists}, $\mathcal Q_h$ is generated by its part of weight zero under $\zeta$ and $u$.
So let $y\in\mathcal Q_h$ have the weight $0$.
There are no elements of negative weight, and hence $c_1y=0$ and $dc_1y=0$ by \cref{lem:chern-weight}.
Therefore $c_1$ and $dc_1$ vanish on $d_jy$.
By the relations in \cref{lem:chern-weight} and by \cref{lem:first-page}~\ref{it:fp-twists}, $c_1$ and $dc_1$ act on $\mathcal Q_h$ as nonzero multiples of the derivatives with respect to $u$ and $\zeta$.
So their common kernel in $\mathcal Q_h$ is the part of weight $0$.
Since $d_jy$ has the weight $j\ge1$, it is zero.
\end{proof}

\subsection{Commutativity and the structure theorem}\label{subsec:aut-commutativity}

We first exchange two factors with different slopes, then two factors with the same slope, and then prove \cref{thm:aut-structure}.

\begin{proposition}\label{prop:different-slopes}
Let $x$ and $y$ be elements of the traces for semistable bundles of two different slopes.
Then $x*y=(-1)^{\lvert x\rvert\lvert y\rvert}\,y*x$.
\end{proposition}

\begin{proof}
Let $x$ and $y$ belong to the types $(n_1,e_1)$ and $(n_2,e_2)$.
We can assume that $e_1/n_1<e_2/n_2$.
Let $i$ be the inclusion of the stratum $\Sigma$ of type $(n_2,e_2),(n_1,e_1)$.
By \ref{it:ct-ascent}, the functor $\CT_{\mathbf x}$ for $\mathbf x=((n_1,e_1),(n_2,e_2))$ is $i^*$ up to an even shift.
So $x*y$ is the image of $x\otimes y$ under the trace of the left adjoint $\mathsf E$ of $i^*$ on nilpotent sheaves.
We compute its components $\Tr(i_{\Sigma'}^*\mathsf E)$ for the strata $\Sigma'$.

The functor $i^*$ has the fully faithful right adjoint $i_*$.
So $\mathsf E$ is also fully faithful, and $i^*\mathsf E$ is the identity.
The exchange of the two factors gives the component $(-1)^{\lvert x\rvert\lvert y\rvert}y*x$ by \eqref{eq:decreasing-product}.
It remains to show that the component of every other stratum $\Sigma'$ is zero.

Let $i'=i_{\Sigma'}$.
The functor $i'^*\mathsf E$ is left adjoint to $i^*i'_*$, which is given, up to an even shift, by the stack $Z'$ of the extensions $0\to\cE_1\to\cE\to\cE_2\to0$ of semistable bundles of the types $(n_1,e_1)$ and $(n_2,e_2)$ with $\cE\in\Sigma'$.
Since $\Hom(\cE_2,\cE_1)=0$, the fiber over $(\cE_1,\cE_2)$ is a locally closed subset of the vector space $\mathrm{Ext}^1(\cE_2,\cE_1)$.
It does not contain $0$, because $\cE_1\oplus\cE_2$ belongs to $\Sigma$.
The scalars $\C^\times$ in the automorphism group of $\cE_1$ act freely on it.

Let $Y'$ be the product of the two stacks of semistable bundles, where in the first one the scalars are removed from the automorphism groups.
The line bundle $\det\cE_{1,x_0}$ has a nonzero weight for the scalars, and it is defined over the path and preserved by $\varphi$.
It identifies the sheaves on the product of the two stacks with those on $BU(1)\times Y'$, compatibly with $\varphi$, because finite groups that act through connected groups do not change sheaves of complex vector spaces.
So the source of $i'^*\mathsf E$ is $\Loc(BU(1))\otimes\mathcal C$, where $\mathcal C$ is the category of nilpotent sheaves on $Y'$.

The category $\Loc(BU(1))$ consists of the modules over $\Lambda[\varepsilon]$.
The endomorphisms of the trivial local system are $\C[\mathsf x]$ with $\deg\mathsf x=2$, and the universal local system $\mathcal U=\Lambda[\varepsilon]$ is the cone of $\mathsf x$ on the trivial one, up to a shift.
Let $g\colon Z'\to Y'$ be the projection, and let $p'\colon Z'\to\Sigma'$ be the map $(\cE_1\subset\cE)\mapsto\cE$.
The functor $\cF\mapsto g_*p'^!\cF$ is, up to an even shift, the composite of $i^*i'_*$ with the push-forward along $BU(1)$, and so it preserves nilpotent sheaves.
Since the fibers of $g$ are locally closed subsets of projective spaces, it also commutes with colimits of nilpotent sheaves.
The left adjoint $F_0$ of this functor preserves compact objects, $\mathsf x$ acts on it through the line bundle $\det\cE_{1,x_0}$ on $Z'$, and by adjunction $i'^*\mathsf E$ sends the external product of the trivial local system and $\cF$ to $F_0(\cF)$.
The trivial local system generates a subcategory of $\Loc(BU(1))$ that is equivalent to the category of perfect $\C[\mathsf x]$-modules and contains $\mathcal U$.
On the tensor product of this subcategory with $\mathcal C$, $i'^*\mathsf E$ is the functor given by $F_0$.
So $i'^*\mathsf E$ is the composite of a functor from the tensor product of $\C[\mathsf x]$-modules with $\mathcal C$, which is given by $F_0$, and of the functor from $\Lambda[\varepsilon]$-modules to $\C[\mathsf x]$-modules that sends $\Lambda[\varepsilon]$ to the trivial module $\C[\mathsf x]/\mathsf x$.
Both preserve compact objects and commute with $\varphi$, which fixes $\mathsf x$.

The trace of the second functor is zero.
Indeed, the Hochschild homology of $\Lambda[\varepsilon]$ is in degrees at most $0$, and that of $\C[\mathsf x]$ in degrees at least $0$.
In degree zero, the map sends $1$ to the class of $\C[\mathsf x]/\mathsf x$, which is the difference of two equal classes.
Hence the component of $\Sigma'$ is zero.
\end{proof}

For equal slopes, we compare both products after restriction to smaller ranks.

\begin{lemma}\label{lem:aut-mackey}
Let $L=(h_1,\dots,h_l)$ and $L'=(h'_1,\dots,h'_{l'})$ be compositions of $h$.
The functor $\mathrm{Res}_{L'}\Ind_L$ has a finite filtration that is compatible with $\varphi$.
Its pieces are indexed by the matrices $(h_{ij})$ of nonnegative integers with the row sums $h'_i$ and the column sums $h_j$.
The piece of $(h_{ij})$ is the composite of the restriction of every factor $j$ to the composition $(h_{ij})_i$, the permutation of the factors, and the induction from $(h_{ij})_j$ to $h'_i$ for every $i$.
\end{lemma}

\begin{proof}
By base change, the functor is given by the stack of the semistable bundles $\cE$ with two flags, of the types $L$ and $L'$.
Semistable bundles of one slope form an abelian category, so that the flags induce flags on the graded pieces of each other.
We stratify by the lengths $h_{ij}$ of the pieces $\cE_{ij}$, which are graded for both flags.
A stratum maps to the stack of the flags that are induced on the graded pieces of the two flags, with the same pieces $\cE_{ij}$.
The fibers of this map are iterated quotients of vector spaces $\mathrm{Ext}^1(\cE_{ij},\cE_{i'j'})$ by the action of $\Hom(\cE_{ij},\cE_{i'j'})$.
These two spaces have the same dimension, because the slopes are equal.
So for this map $f$, the functor $f_*f^!$ is the identity, without a shift.
The strata define the filtration, and by base change, the piece of a stratum is the functor in the lemma.
All stacks are defined over the path.
\end{proof}

\begin{proposition}\label{prop:equal-slopes}
Let $x\in\Vss{h_1}$ and $y\in\Vss{h_2}$.
Then $x*y=(-1)^{\lvert x\rvert\lvert y\rvert}\,y*x$.
\end{proposition}

\begin{proof}
Let $h=h_1+h_2$ and $\mathsf d(x,y)=x*y-(-1)^{\lvert x\rvert\lvert y\rvert}y*x\in\Vss h$.
We use induction on $h$ and, for fixed $h$, descending induction on $\lvert x\rvert+\lvert y\rvert$.
We can assume that $h_1,h_2\ge1$.

\emph{Restrictions.}
Let $L'$ be a composition of $h$ with at least two parts.
By \cref{lem:aut-mackey} and the additivity of traces, $\Tr(\mathrm{Res}_{L'})(x*y)$ is a sum over matrices with two columns.
In each term, we restrict $x$ and $y$ and multiply the two results in every factor of $L'$.
For $y*x$, we obtain the same terms with the opposite order of the two factors.
All these products have a total length smaller than $h$, so that they commute by induction.
Hence $\Tr(\mathrm{Res}_{L'})\mathsf d(x,y)=0$.

\emph{Weights.}
On the associated graded space, the product is that of a graded symmetric algebra, by \cref{lem:first-page,prop:degeneration}.
So the images of $x*y$ and $(-1)^{\lvert x\rvert\lvert y\rvert}y*x$ in the part of weight $0$ agree, and $\mathsf d(x,y)$ has weight at least $1$.

\emph{Chern classes.}
By \cref{thm:aut-operators}~\ref{it:op-product}, $c_1$ and $dc_1$ are derivations.
So they map $\mathsf d(x,y)$ to combinations of elements $\mathsf d(x',y')$ of larger degree, which are zero by induction.

\emph{Conclusion.}
Suppose that $\mathsf d=\mathsf d(x,y)$ is not zero.
Let $w\ge1$ be its weight and $\bar{\mathsf d}$ its leading term.
The restrictions vanish on $\bar{\mathsf d}$, so that $\bar{\mathsf d}\in\mathcal Q_h$ by \cref{lem:first-page}~\ref{it:fp-restriction}.
By \cref{lem:first-page}~\ref{it:fp-twists}, $\bar{\mathsf d}$ is a combination of elements $\zeta^iu^j\bar y$ with $i+j=w$, where $\bar y$ has the weight $0$.
We lift the elements $\bar y$ to $\Vss h$ and obtain $\mathsf d=\mathsf d'+\mathsf d''$ with $\mathsf d'\in\zeta\Vss h+u\Vss h$ and $\mathsf d''$ of weight at least $w+1$.
Let $\Pi$ be the projection in \cref{lem:chern-operators}~\ref{it:ch-kernel}, with $n=hr_0$.
Then $\Pi(\mathsf d)=\mathsf d$, because $c_1$ and $dc_1$ vanish on $\mathsf d$, and $\Pi(\mathsf d')=0$.
By \cref{lem:chern-weight}, $c_1$ and $dc_1$ lower the weight by at most $1$, and $u$ and $\zeta$ raise it by $1$, so that $\Pi$ does not lower the weight.
So $\mathsf d=\Pi(\mathsf d'')$ has weight at least $w+1$, in contradiction to the choice of $w$.
\end{proof}

\begin{proof}[Proof of \cref{thm:aut-structure}]
\ref{it:as-commutative} By \eqref{eq:decreasing-product}, the algebra is generated by the elements that belong to semistable bundles.
They commute in the graded sense by \cref{prop:different-slopes,prop:equal-slopes}.
There are no positive degrees, because $\Lambda_h$ has no cohomology in positive degrees.

\ref{it:as-symmetric}, \ref{it:as-sector}
First, we consider one slope.
For every $k$, we choose a linear map $\mathcal Q_k\to\Vss k$ that sends an element of weight $w$ to an element of weight at least $w$ with this leading term.
By \ref{it:as-commutative}, these maps define a homomorphism of algebras from the graded symmetric algebra on $\bigoplus_k\mathcal Q_k$ to $\bigoplus_h\Vss h$.
It preserves the filtrations by weights and induces an isomorphism on the associated graded spaces, by \cref{lem:first-page}~\ref{it:fp-symmetric} and \cref{prop:degeneration}.
The filtrations are finite in every degree, and hence it is an isomorphism.
By \eqref{eq:decreasing-product}, the product over all slopes, in decreasing order, is an isomorphism from the tensor product of these algebras to $\bigoplus_n\Vaut_n$.
So $\bigoplus_n\Vaut_n$ is the graded symmetric algebra on the sum of the $\mathcal Q_k$ for all pairs $(r,e)=(kr_0,ke_0)$.
The span of the products of elements of smaller positive rank corresponds to the symmetric powers of degree at least $2$.
Hence $\mathcal Q_k\to Q^{\mathrm{aut}}_{r,e}$ is an isomorphism for $k=\gcd(r,e)$.
We transport the filtration.
Since $\C[A_k]=\cO(\dual E^{\varphi^k})$, this gives the description in \ref{it:as-sector}.
An element of weight $w\ge1$ is, modulo elements of larger weight, in $\zeta Q^{\mathrm{aut}}_{r,e}+uQ^{\mathrm{aut}}_{r,e}$, by \cref{lem:first-page}~\ref{it:fp-twists}, and the weights in a given degree are bounded.
The statement on degree zero is \cref{prop:strata-basis} and its proof.

Two lifts of the sectors differ by maps to products of elements of smaller rank.
So by induction on the rank, every lift induces an isomorphism.

\ref{it:as-twists} Let $K_k=K_1$.
Then $\varphi$ is the identity on $K_k$.
The pull-back of line bundles from $M$ to the mapping torus of $\varphi^k$ induces an isomorphism on $H^1(\,\cdot\,;\C)$, and multiplication by $r_0$ is invertible.
So the associated graded space of $Q^{\mathrm{aut}}_{r,e}$ is the free module over $\cS_\varphi$ on its part of degree zero, and the claim follows.
\end{proof}

By \cref{lem:chern-operators}~\ref{it:ch-kernel}, \eqref{eq:common-kernel} holds for $W=\Vaut_n$ with $n\ge1$ and for the sectors, because $c_1$ and $dc_1$ are derivations and preserve the span of the products.

\subsection{Supports}\label{subsec:aut-support}

By \cref{prop:center}, $\Vaut_n$ is a module over the algebra $\cO(\dual E^n/S_n)$ of functions of multisets of $n$ characters.
We determine where the elements are supported.
An element is \emph{supported} on a closed subset if a power of the ideal of the subset is zero on it.
It is zero \emph{near} a point if a function that does not vanish at the point is zero on it.

Since $S_{\varphi(\gamma)}=S_\gamma$ on $\Vaut_n$, only the multisets that are stable under $\varphi$ occur.
Let $\mathfrak P=\sum_\orb n_\orb\orb$ be a stable multiset with $n$ elements.
We call it \emph{mixed} if it contains at least two orbits.
Otherwise, $\mathfrak P=r\orb$ with $n=r\nu$, where $\nu$ is the length of $\orb$.
In this case, we call it \emph{good} if $\tau_\nu=2$ or $r=1$, and \emph{isolated} if $\tau_\nu\ne2$ and $r\ge2$.

\begin{lemma}\label{lem:aut-support}
Let $n\ge1$, and let $\Dec_n\subset\Vaut_n$ be the span of the products of elements of smaller positive rank.
\begin{enumerate}
\item\label{it:su-value} Let $h=\gcd(n,v)$ and $r_0=n/h$. On the semistable bundles of rank $n$ and degree $v$, $z(f)$ acts through the central element of $H^0(\Lambda_h)=\C[\Z^{2h}\rtimes S_h]$ that is the function $(\chi_1,\dots,\chi_h)\mapsto f\bigl(r_0(\chi_1+\dots+\chi_h)\bigr)$. In particular, $S_\gamma$ acts as $r_0\sum_{i\le h}\gamma_{(i)}$.
\item\label{it:su-sector} On the associated graded space of $Q^{\mathrm{aut}}_{n,v}$, $f$ acts as the function $\chi\mapsto f\bigl(r_0\sum_{i<h}\varphi^i\chi\bigr)$ on $\dual E^{\varphi^h}$. In particular, $S_\gamma\br{n,v,c}=r_0\sum_{i<h}\br{n,v,c+\varphi^i(\gamma)}$. In every degree, the trace for the semistable bundles of rank $n$ and degree $v$ is a finitely generated module over $\cO(\dual E^n/S_n)$.
\item\label{it:su-mixed} Near a mixed multiset, $\Vaut_n=\Dec_n$.
\item\label{it:su-good} Near a good multiset, $\Dec_n$ has no nonzero element that is supported on the set of the multisets with a single orbit.
\item\label{it:su-isolated} Let $r\orb$ be isolated. Let $G_\orb$ be the span of the elements of degree zero and arbitrary positive rank that are combinations of classes $\br{d,v,c}$, are supported at a multiple of $\orb$, and belong to pairs $(d,v)$ for which $\dual E^{\varphi^{\gcd(d,v)}}$ is finite. Then every element of $\Vaut_n$ that is supported at $r\orb$ lies in the subalgebra generated by $\cS_\varphi G_\orb$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:su-value} For $v=nd$, the category is generated by the sheaves that are induced from local systems on $n$-tuples of line bundles of degree $d$.
So the claim follows from \cref{prop:center}~\ref{it:ce-induction} for a full flag.

Now let $n$ and $v$ be coprime.
Nilpotent sheaves on the stable bundles are local systems, and we consider a local system $\cF$ of rank one with the character $\chi$ of $\pi_1(E)$.
On it, $z(f)$ is a number $f_\chi$.
Let $\cE'$ be a stable bundle of rank $n$ and degree $v$.
For a sufficiently small $d$, we can choose pairwise nonisomorphic line bundles $\mathcal L_1,\dots,\mathcal L_n$ of degree $d$ such that all $\cE'\otimes\mathcal L_i^{-1}$ are generated by global sections.
For general maps $\mathcal L_i\to\cE'$, the cokernel of $\bigoplus_i\mathcal L_i\to\cE'$ has length one at each of $m=v-nd$ different points $x_1,\dots,x_m$.
Indeed, by global generation, general maps are transverse to the sets of matrices of given corank, the matrices of corank at least $2$ have codimension at least $4$, and those of corank $1$ form a smooth hypersurface.
Let $\mathcal G'$ be the image of $\cF$, extended by the functor $i_*$ from the stable bundles to all bundles, under the right adjoint of $H_{x_1}\cdots H_{x_m}$.
Let $\cE$ be a sum of $n$ pairwise nonisomorphic line bundles of degree $d$.
By base change, $i_\cE^!\mathcal G'$ is, up to a shift, the cohomology, with coefficients in the pull-back of $\cF$, of the open subset of $\prod_a\mathbb P(\cE_{x_a})$ on which the modification is stable.
This subset is not empty for one $\cE$.
The determinant of the modification is $\det\cE\otimes\cO(\sum_ax_a)$, so that the pull-back of $\cF$ is constant on the subset.
The sheaf $\mathcal G'$ is nilpotent by \cref{prop:six-functors} and \ref{in:hecke}.
By the local charts in \cref{subsec:semistable}, it is locally constant along the bundles $\cE$ of this form, which form a connected stack, and so the subset is not empty for any of them.
It is connected.
Hence the lowest cohomology sheaf of $\mathcal G'$ is the pull-back of $\cF$ along $\cE\mapsto\det\cE\otimes\cO(\sum_ax_a)$.
On the group $(\Z^2)^n$, it has the character $(\chi,\dots,\chi)$.
By the first case, $z(f)$ acts on it as $f(n\chi)$.
Since $z(f)$ commutes with the right adjoint of a Hecke functor and is natural, $f_\chi=f(n\chi)$.
So $z(f)$ is the function $\chi\mapsto f(n\chi)$ in the group algebra $\C[\Z^2]$.

In general, the category is generated by the sheaves that are induced from $h$-tuples of stable bundles of rank $r_0$.
We apply \cref{prop:center}~\ref{it:ce-induction} again.

\ref{it:su-sector} By \ref{it:su-value}, $S_\gamma$ acts on the part of the first page that belongs to an $h$-cycle as the element $r_0\sum_i\gamma_{(i)}$, and the $i$-th position contributes $\varphi^i(\gamma)$ to the displacement, by \eqref{eq:displacement}.
This gives the first two statements.
In degree zero, the trace is that of the group algebra, so that the formula for $S_\gamma\br{n,v,c}$ holds without passing to the associated graded space.
For the last statement, the map $\dual E^h\to\dual E^n/S_n$, $(\chi_i)\mapsto r_0\sum_i\chi_i$, is finite, and the first page is finitely generated over $\cO(\dual E^h)^{S_h}$ in every degree.

\ref{it:su-mixed} The sector $Q^{\mathrm{aut}}_{n,v}$ is supported on the image of $\chi\mapsto r_0\sum_{i<h}\varphi^i\chi$, whose points contain a single orbit.

\ref{it:su-good} Let $r\orb$ be good.
If $r=1$, then $\orb$ is not the sum of two nonempty stable multisets, and $\Dec_n$ is zero near it.
Let $\tau_\nu=2$.
By \cref{thm:aut-structure}, $\Dec_n$ has a filtration whose associated graded space is the part of the symmetric algebra on the sectors with at least two factors.
Consider a product of $l\ge2$ sectors, for the pairs $(d_i,v_i)$ with $g_i=\gcd(d_i,v_i)$.
Near $r\orb$, all its characters are close to characters of $\orb$.
So $\nu$ divides all $g_i$, and $\dual E^{\varphi^{g_i}}$ is smooth of the dimension $d=\dim\ker(\varphi^\nu-1)\ge1$ near $\orb$, because $\varphi^\nu$ is unipotent.
Hence near $r\orb$, the product of the sectors is a direct summand of a free module over the functions on a smooth variety of dimension $ld$.
The points of this variety for which all characters are in one orbit form a closed subset of dimension $d<ld$.
So no nonzero element is supported on it, and the same holds for $\Dec_n$.

\ref{it:su-isolated} Let $x\in\Vaut_n$ be homogeneous and supported at $r\orb$, and consider its leading term for the filtration by strata and weights.
It lies in a sum of products of sectors, each of which is torsion-free over the functions on a product of varieties $\dual E^{\varphi^{g_i}}$, and only finitely many points of this product lie over $r\orb$.
All components of $\dual E^{\varphi^g}$ have the dimension $\dim K_g$.
So the leading term lies in products of sectors with $K_{g_i}=0$.
For these, $K_1=0$, and by \cref{thm:aut-structure}~\ref{it:as-twists}, they are generated by their elements of degree zero under $\cS_\varphi$.
Hence the leading term is that of a combination $x'$ of products of elements of $\cS_\varphi G_\orb$.
Twists commute with $z(f)$, and so $x'$ is supported at $r\orb$.
The difference $x-x'$ is also supported at $r\orb$, and it has a larger weight or belongs to fewer strata.
Since there are finitely many weights in a given degree and finitely many strata occur in $x$ and $x'$, the claim follows by induction.
\end{proof}

\subsection{Trace two and rank one}\label{subsec:aut-trace-two}

If $\tau=2$, then the families of closed braids act on a sector through twists.
We show this with the operators of translations.

Let $c'\in\Z^2$ with $\varphi(c')=c'$.
The translations of bundles by the points $\theta c'$ with $\theta\in\mathbb R/\Z$ commute with $\varphi$.
By \cref{lem:parameter} for the parameter space $E$, the circle of these translations defines an operator $\transl{c'}$ of degree $-1$ on every $\Vaut_n$.
It is linear in $c'$, and we extend it to $c'\in K_1$.

For $(e,c)\in\Z\oplus A$, let $\lambda_{c'}(e,c)\in H^1(M;\C)$ be the class for which $\kappa(\lambda_{c'}(e,c))$ is the class of the circle of the translates of a line bundle $\mathcal L$ on $M$ of the type $(e,c)$, divided by the class of $\mathcal L$.
It is additive in $(e,c)$, because translations commute with tensor products.

\begin{lemma}\label{lem:translations}
Let $c'\in K_1$.
\begin{enumerate}
\item\label{it:tr-product} The operator $\transl{c'}$ is an odd derivation for the product $*$.
\item\label{it:tr-families} For $j\ge1$, $[\transl{c'},T_{j,\gamma}]=T^{(j)}_{\gamma,c'}$. If $\varphi=1$ and the fundamental class of $E$ is the product of $c_1',c_2'\in\Z^2$, then $[\transl{c_1'},T^{(j)}_{\gamma,c_2'}]=T^{(j)}_{\gamma,E}$.
\item\label{it:tr-value} Let $\tau=2$. In $Q^{\mathrm{aut}}_{r,e}$, $\transl{c'}\br{r,e,c}=\frac1r\,\kappa\bigl(\lambda_{c'}(e,c)\bigr)\br{r,e,c}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:tr-product} Translations commute with $\Eis$, and the class of a circle is primitive.

\ref{it:tr-families} By \eqref{eq:moving-hecke}, a Hecke functor at $x$ followed by the translation by $y$ is the translation by $y$ followed by the Hecke functor at $x+y$, over the product of the parameter spaces.
Since the class of a circle is primitive, $\transl{c'}T_{j,\gamma}=T^{(j)}_{\gamma,c'}+T_{j,\gamma}\transl{c'}$.
The second formula follows in the same way with the sign of the exchange of two circles.

\ref{it:tr-value} By \cref{thm:aut-structure}~\ref{it:as-twists}, the degree $-1$ of the sector is $\kappa\bigl(H^1(M;\C)\bigr)$ applied to the degree zero.
So the two sides are determined by their parts of weight zero and by their images under $dc_1$, because $dc_1$ is injective on $\zeta$ times the degree zero.

\emph{Weight zero.}
Let $k=\gcd(r,e)$ and $(r_0,e_0)=(r/k,e/k)$.
Translation by $y$ changes the determinant of a stable bundle of the type $(r_0,e_0)$ as it changes a line bundle of degree $e_0$.
So on the group algebra $H^0(\Lambda_k)$, the circle of translations along $c'$ moves every stable summand by $e_0$ times the circle for a line bundle of degree $1$.
The twist by a circle of line bundles moves the determinant of every stable summand by $r_0$ times this circle.
For $\kappa(\lambda_{c'}(e,c))$, the restriction of $\lambda_{c'}(e,c)$ to $\Z^2$ is $e$ times that for a line bundle of degree $1$.
Since $\frac1r\cdot r_0e=e_0$, both sides have the same part of weight zero.

\emph{The operator $dc_1$.}
By \cref{lem:chern-operators}~\ref{it:ch-twists}, $dc_1$ maps the right side to $\lambda_{c'}(e,c)(t)\,\br{r,e,c}$.
Let $\Pi$ be the object of a loop of bundles $\cE(b)$ whose class is $\br{r,e,c}$.
Its translates define a functor from $\Loc(E)$ to $\Shv_{\cN}(\Bun_r)$.
On this functor, $\mathsf x$ acts through the Chern class of the line bundle on $E$ whose fiber at $y$ is the determinant of the fiber at $x_0$ of the translate by $y$.
As in the proof of \cref{lem:chern-operators}~\ref{it:ch-families}, $dc_1\transl{c'}$ multiplies the class of the loop by the integral of this Chern class over the circle and the closed path.
This number depends only on the loop of the determinants.
For a line bundle of the type $(e,c)$, it is the number $\lambda_{c'}(e,c)(t)$, again by \cref{lem:chern-operators}~\ref{it:ch-twists}.
The determinant of the loop $\br{r,e,c}$ has the type $(e,c)$.
Hence both sides have the same image.
\end{proof}

Let $m_{1/r}$ be the automorphism of the algebra $\cS_\varphi$ that divides the primitive elements $\kappa(\lambda)$ and $u$ by $r$.

\begin{proposition}\label{prop:aut-trace-two}
Let $\tau=2$, or let $r=1$ and let $\varphi$ be arbitrary.
Let $j\ge1$ and $\gamma\in\Z^2$, let $Z\in\Lambda[K_j]$ be homogeneous, and let $\alpha_Z\in\cS_\varphi$ be the element for $k=j$ in \cref{lem:rank-one-families}.
For $a\in\cS_\varphi$ and $q\in\bigoplus_eQ^{\mathrm{aut}}_{r,e}$ of degree zero,
\begin{equation}\label{eq:aut-trace-two}
T^{(j)}_{\gamma,Z}(aq)=(-1)^{\lvert a\rvert\dim Z}\,a\,m_{1/r}(\alpha_Z)\,T_{j,\gamma}(q)
\end{equation}
in $\bigoplus_eQ^{\mathrm{aut}}_{r,e}$.
\end{proposition}

\begin{proof}
For $r=1$, this is \cref{lem:rank-one-families}.
Let $\tau=2$.
Then $K_j=K_1$.
By \cref{thm:aut-operators}~\ref{it:op-commute}, all operators commute with twists, so that we can assume $a=1$.
For $\dim Z=0$, there is nothing to show.

Let $Z=c'\in K_1$.
The operator $T_{j,\gamma}$ adds $(j,\gamma)$ to the type of the determinant, and it commutes with twists.
So by \cref{lem:translations}~\ref{it:tr-families} and~\ref{it:tr-value} and the additivity of $\lambda_{c'}$,
\[
T^{(j)}_{\gamma,c'}(q)=[\transl{c'},T_{j,\gamma}](q)=\tfrac1r\,\kappa\bigl(\lambda_{c'}(j,\gamma)\bigr)T_{j,\gamma}(q) .
\]
For $r=1$, this is the multiplication by $\alpha_{c'}$ after $T_{j,\gamma}$, and hence $\alpha_{c'}=\kappa(\lambda_{c'}(j,\gamma))$.
This proves the claim for circles.
It also shows with \eqref{eq:circle-class-fixed} that $\kappa(\lambda_{c'}(e,c))=e\,\kappa_{c'}+\langle c,c'\rangle\,\zeta$ for all $(e,c)$, by additivity.

Let $\varphi=1$ and let $Z=E$ with the fundamental class $c_1'c_2'$.
We write $\alpha_i=\alpha_{c_i'}$.
The operator $\beta=[\transl{c_1'},\alpha_2]$ is the twist by the family of the translates along $c_1'$ of a circle of line bundles of degree zero.
This family contains the constant circle of the translates of the trivial bundle, so that its class is a multiple of $u$.
It does not depend on $r$.
Let $q=\br{r,e,c}$ and $\beta_1=\kappa(\lambda_{c_1'}(e,c))$.
By \cref{lem:translations} and the formula for circles,
\begin{align*}
T^{(j)}_{\gamma,E}(q)&=\transl{c_1'}\bigl(\tfrac1r\alpha_2T_{j,\gamma}(q)\bigr)+T^{(j)}_{\gamma,c_2'}\bigl(\tfrac1r\beta_1q\bigr)\\
&=\Bigl(\tfrac1r\beta-\tfrac1{r^2}\alpha_2(\beta_1+\alpha_1)-\tfrac1{r^2}\beta_1\alpha_2\Bigr)T_{j,\gamma}(q)
=\Bigl(\tfrac1r\beta+\tfrac1{r^2}\alpha_1\alpha_2\Bigr)T_{j,\gamma}(q) .
\end{align*}
This is $m_{1/r}$ of the value for $r=1$, which is $\alpha_E$.
\end{proof}

We also need the commutator of a translation with a function.
Let $\tau=2$ and $k=\gcd(r,e)$.
The invariant elements $f=\sum_\delta f_\delta\,\delta$ of $\C[A_k]=\cO(\dual E^{\varphi^k})$ act on $Q^{\mathrm{aut}}_{r,e}=\cS_\varphi\otimes\C[A_k]_\varphi$ by multiplication on the second factor.
By \cref{lem:translations}~\ref{it:tr-value} and the formula for $\lambda_{c'}$ in the proof of \cref{prop:aut-trace-two},
\begin{equation}\label{eq:translation-function}
[\transl{c'},f]=\tfrac1r\,\zeta\sum_\delta\langle\delta,c'\rangle f_\delta\,\delta .
\end{equation}
\section{Negative degrees: the spectral side}\label{sec:negative-spectral}

In this section, we describe the algebra $\bigoplus_n\Vspec_n$ in all degrees, and the operators of negative degree on it.
The algebra is again a symmetric algebra on single cycles (\cref{thm:spec-structure}), and a family of loops acts on it by the integral of the trace over the family (\cref{thm:spec-operators}).
We first define the operators.
We then compute the associated graded space for one slope, localize at the orbits of characters, and prove commutativity.

The main tool is the tensor product with local systems of rank one.
It makes each space in question a comodule over a Hopf algebra, and a map between such comodules is determined by very little.

All results depend on the inputs of \cref{sec:slopes}, and on \ref{in:qcoh} and \ref{in:basechange}.
Signs are Koszul signs, and $\Sym$ and $\Lambda$ denote graded symmetric and exterior algebras.

\subsection{Derived functions and families of loops}\label{subsec:derived-functions}

By \ref{in:qcoh}, the trace of $\varphi$ on quasi-coherent sheaves on $\Loc_n$ is, in all degrees, the graded commutative algebra $H^\bullet\cO(\Loc_n(M))$ of the \emph{derived functions} on $\Loc_n(M)$.
It acts on $\Vspec_n$.
Its part of degree zero is $\cO(\Loc_n(M))$.

\begin{definition}\label{def:derived-functions}
Let $Z$ be a closed oriented manifold, and let $f\colon Z\times S^1\to M$ be a continuous map, that is, a \emph{family of loops} with the parameter space $Z$.
The universal local system on $\Loc_n(M)\times M$, pulled back to $\Loc_n(M)\times Z$ along $f|_{Z\times\{0\}}$, is a vector bundle, and the holonomy along the circles is an automorphism of it.
Its trace $\tr\rho(f)$ is an element of $H^\bullet(Z)\otimes H^\bullet\cO(\Loc_n(M))$.
The \emph{function of the family} is the integral
\[
\int_Z\tr\rho(f)\in H^{-\dim Z}\cO(\Loc_n(M)) .
\]
Here and below, $\int_Z$ is the evaluation on the fundamental class with the Koszul sign, so that $\int_{Z\times Z'}a\times b=(-1)^{\lvert b\rvert\dim Z}\int_Za\int_{Z'}b$.
For $k\ge1$ with $K_k\ne0$, we consider the following families of the loop $\gamma t^k$, as in \cref{def:families-of-braids}.
The parameter space $Z$ is the circle of the translations of $E$ along an element $c'\in K_k\cap\Z^2$, or $Z=E$ if $\varphi^k=1$, and the strands of a closed braid in the class of $\gamma t^k$ are moved by these translations as in \eqref{eq:moved-strands}.
On $\Vspec_n$, the operator $T^{(k)}_{\gamma,Z}$ is the multiplication by the function of this family.
\end{definition}

If $Z$ is a point, then the function is $\tr\rho(\gamma t^k)$.
Here, $K_k=\ker(\varphi^k-1)$ on $\C^2=H_1(E;\C)$, and $K_k\ne0$ if and only if $\tau_k=2$.

\subsubsection*{Rank one and twists}
Let $\mathrm{Map}(M,BU(1))$ be the space of line bundles on $M$.
By \cref{subsec:twists}, its homology, with homological degrees counted negatively, is the Hopf algebra
\begin{equation}\label{eq:map-homology}
H_\bullet\bigl(\mathrm{Map}(M,BU(1))\bigr)=\C[H^2(M;\Z)]\otimes\cS_\varphi,\qquad\cS_\varphi=\Lambda[H^1(M;\C)]\otimes\C[u],
\end{equation}
with the elements $\kappa(\lambda)$, $\zeta$ and $u$ defined there.
The elements of $H^2(M;\Z)$ are group-like.

The stack $\Loc_1(M)$ is a group under the tensor product, so that $H^\bullet\cO(\Loc_1(M))$ is also a Hopf algebra.
For $h\in H_1(M;\Z)$, the holonomy along $h$ is a group-like element.

\begin{lemma}\label{lem:rank-one}
The following statements hold.
\begin{enumerate}
\item\label{it:one-functions} The algebra $H^\bullet\cO(\Loc_1(M))$ is $\C[H_1(M;\Z)]\otimes\Lambda[H_2(M;\C)]\otimes\Sym[H_3(M;\C)]$, where $H_i(M)$ has the degree $1-i$ and consists of primitive elements for $i=2,3$.
\item\label{it:one-pd} Poincar\'e duality induces an isomorphism of Hopf algebras
\[
\mathrm{PD}\colon H_\bullet\bigl(\mathrm{Map}(M,BU(1))\bigr)\longrightarrow H^\bullet\cO(\Loc_1(M)) .
\]
For $j=2,3$, let $\ell_j\in H^j(M)\otimes H_j(M;\C)$ be the canonical element, where $H_j(M;\C)$ is the space of primitive elements in \ref{it:one-functions}. Let $a\colon Z\to\mathrm{Map}(M,BU(1))$ be a connected closed oriented manifold with the line bundle $\cL$ on $Z\times M$, let $d\in H^2(M;\Z)$ be the Chern class of $\cL$ on $\{z\}\times M$, and let $c^{(i)}\in H^i(Z)\otimes H^{2-i}(M)$ be the components of $c_1(\cL)$ with complex coefficients. Then
\begin{equation}\label{eq:pd}
\mathrm{PD}\bigl(a_*[Z]\bigr)=[\mathrm{PD}(d)]\cdot\int_Z\exp\Bigl(\int_M\bigl(c^{(1)}\cup\ell_2+c^{(2)}\cup\ell_3\bigr)\Bigr),
\end{equation}
where $[\mathrm{PD}(d)]\in\C[H_1(M;\Z)]$ is the element of the integral Poincar\'e dual of $d$.
\item\label{it:one-families} Let $f\colon Z\times S^1\to M$ be a family of closed braids, where $Z$ is connected and strands may meet, and let $\cL$ be the line bundle on $Z\times M$ that is given by the divisor of the braid in each fiber, with multiplicities. Then the function of the family on $\Loc_1(M)$ is $\mathrm{PD}$ of the class of $\cL$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:one-functions} The derived group $\Loc_1(M)$ consists of the maps from the complex of chains of $M$ to $\C^\times$, placed in degree one.
So its functions are the chains with complex coefficients on a simplicial abelian group with the homotopy groups $H_{i+1}(M;\Z)$ in the degrees $i\ge0$.
The group $H_0(M)$ gives the automorphisms of a local system, which have no functions.
The homology of this simplicial group with the Pontryagin product is the algebra in the statement.

\ref{it:one-pd} Poincar\'e duality identifies $H^{2-i}(M;\Z)$ with $H_{i+1}(M;\Z)$ for $i=0,1,2$.
Hence it identifies the simplicial groups of \ref{it:one-functions} and of \eqref{eq:map-homology}.
The element of the component of $d$ corresponds to $[\mathrm{PD}(d)]$, also if $d$ has finite order.
Dividing $\cL$ by the pull-back of its restriction to $\{z\}\times M$, we may assume that $d=0$, so that $a$ is a map to the identity component.
The homology of this component is the graded symmetric algebra on its primitive elements.
So the pull-back to $Z$ of its canonical element is group-like, and it is the exponential of its primitive part, which is linear in $c^{(1)}$ and $c^{(2)}$ and is given by the duality.
The exponential is a finite sum, because its argument has positive degree on $Z$.
This is \eqref{eq:pd}, where the signs of the duality for $i=1,2$ are fixed by the formula.

\ref{it:one-families} The class $c_1(\cL)$ is Poincar\'e dual to the image of the fundamental class of $Z\times S^1$ in $Z\times M$, with integral coefficients.
On $\{z\}\times M$, this shows that $\mathrm{PD}(d)$ is the class of the closed curve $f(z,\cdot)$ in $H_1(M;\Z)$.
For the other components, it gives $\int_Mc^{(j-1)}\cup\ell_j=\int_{S^1}f^*\ell_j$ for $j=2,3$.
The holonomy of the universal local system along the curves of the family is the product of the group-like element of $f(z,\cdot)$ and of $\exp\int_{S^1}f^*(\ell_2+\ell_3)$.
Its integral over $Z$ is the right side of \eqref{eq:pd}.
\end{proof}

So with the normalization \eqref{eq:pd}, the families of closed braids have the same classes in rank one on both sides.
The \emph{twist} by $a\in H_\bullet(\mathrm{Map}(M,BU(1)))$ on $\Vspec_n$ is the multiplication by $\det^*\mathrm{PD}(a)$, the pull-back along $\det\colon\Loc_n(M)\to\Loc_1(M)$.
We write $ax$ for the twist of $x\in\Vspec_n$.

\begin{theorem}\label{thm:spec-operators}
The derived functions on $\Loc_n(M)$ act on $\Vspec_n$ and commute in the graded sense.
Let $x\in\Vspec_{n_1}$ and $y\in\Vspec_{n_2}$ be homogeneous, and let $\lvert x\rvert$ be the degree of $x$.
\begin{enumerate}
\item\label{it:op-families} The function of a family of loops acts as a graded derivation. In particular,
\[
T^{(k)}_{\gamma,Z}(x*y)=T^{(k)}_{\gamma,Z}x*y+(-1)^{\lvert x\rvert\dim Z}x*T^{(k)}_{\gamma,Z}y .
\]
\item\label{it:op-twists} If the coproduct of $a\in H_\bullet(\mathrm{Map}(M,BU(1)))$ is $\sum a'\otimes a''$, then $a(x*y)=\sum(-1)^{\lvert a''\rvert\lvert x\rvert}(a'x)*(a''y)$. So $\kappa(\lambda)$ and $u$ act as graded derivations.
\item\label{it:op-exterior} The function $\tr\Lambda^i\rho(\gamma t)$ sends $x*y$ to $\sum_{j+l=i}\tr\Lambda^j\rho(\gamma t)\,x*\tr\Lambda^l\rho(\gamma t)\,y$.
\end{enumerate}
\end{theorem}

\begin{proof}
The first claim is \ref{in:qcoh}.
Let $n=n_1+n_2$, and let $\Loc_P(M)$ be the stack of the extensions of local systems on $M$, which is the fixed stack of $\varphi$ on $\Loc_P$.
The product is induced by $q^*$ and $p_*$ for $\Loc_{n_1}\times\Loc_{n_2}\xleftarrow{\,q\,}\Loc_P\xrightarrow{\,p\,}\Loc_n$ (\cref{lem:hall-functor}).
As in \ref{in:qcoh}, $H^\bullet\cO(\Loc_P(M))$ acts on the trace for $\Loc_P$.
The functor $q^*$ is linear over quasi-coherent sheaves on $\Loc_{n_1}\times\Loc_{n_2}$, and by the projection formula, $p_*$ is linear over those on $\Loc_n$.
So for a derived function $h$ on $\Loc_n(M)$, the element $h(x*y)$ is the image under $p_*$ of $p^*h\cdot q^*(x\otimes y)$.
If $p^*h=q^*(\sum h'\otimes h'')$, then
\begin{equation}\label{eq:function-product}
h(x*y)=\sum(-1)^{\lvert h''\rvert\lvert x\rvert}(h'x)*(h''y).
\end{equation}

\ref{it:op-families} On $\Loc_P(M)\times Z$, the universal local system has a subobject and a quotient that are pulled back from the two factors, and the holonomy preserves the subobject.
Since traces are additive, $p^*$ of the function of the family is the sum of its functions for the two factors.

\ref{it:op-twists}, \ref{it:op-exterior} On $\Loc_P(M)$, the determinant of $\rho$ is the tensor product of the determinants of $\rho_1$ and $\rho_2$.
The pull-back along the tensor product of $\Loc_1(M)$ is the coproduct.
The bundle $\Lambda^i\rho$ is filtered with the graded pieces $\Lambda^j\rho_1\otimes\Lambda^l\rho_2$.
\end{proof}

\subsection{The coaction of rank-one local systems}\label{subsec:coaction}

The tensor product with local systems of rank one acts on all categories in question.
On traces, it gives a structure that is dual to the twists.

Let $g$ be the map $\Loc_1\times\Loc_n\to\Loc_1\times\Loc_n$ that sends $(\rho_1,\rho)$ to $(\rho_1,\rho_1\otimes\rho)$.
It is an automorphism, and it commutes with $\varphi$.
It also preserves the nilpotent condition, because it preserves the endomorphisms of $\rho$, and the component of the pull-back of a covector $y$ along $\Loc_1$ is $\tr y$, which is zero for nilpotent $y$.
So $\cF\mapsto g^*(\cO_{\Loc_1}\boxtimes\cF)$ is a functor from $\IndCoh_{\cN}(\Loc_n)$ to the tensor product of $\mathrm{QCoh}(\Loc_1)$ and $\IndCoh_{\cN}(\Loc_n)$, and it preserves compact objects.
On traces, it induces a map from $\Vspec_n$ to $H^\bullet\cO(\Loc_1(M))\otimes\Vspec_n$.
By \cref{lem:rank-one}, $H^\bullet\cO(\Loc_1(M))$ has the Hopf algebra $\cS_\varphi$ as a quotient, in which all holonomies are $1$.
We denote the composite by
\[
\coact\colon\Vspec_n\longrightarrow\cS_\varphi\otimes\Vspec_n .
\]

For $n\ge1$, let $m_n$ be the automorphism of the Hopf algebra $\cS_\varphi$ that multiplies $u$ and the $\kappa(\lambda)$ by $n$, and let $m_{1/n}$ be its inverse.
It is induced by the $n$-th tensor power of line bundles.
For a subquotient $W$ of $\Vspec_n$ that is stable under twists and $\coact$, let $W^{\mathrm{co}}$ be the space of the $x\in W$ with $\coact(x)=1\otimes x$.

\begin{lemma}\label{lem:coaction}
The map $\coact$ has the following properties.
\begin{enumerate}
\item\label{it:co-product} It is a coaction of $\cS_\varphi$ and a homomorphism of algebras on $\bigoplus_n\Vspec_n$. It is linear over the symmetric functions on $\dual E^n$.
\item\label{it:co-twist} If $x\in\Vspec_n$ and $a\in\cS_\varphi$ has the coproduct $\sum a'\otimes a''$, then $\coact(ax)=\bigl(\sum m_n(a')\otimes a''\bigr)\coact(x)$.
\item\label{it:co-family} Let $f$ be a family of loops with the connected parameter space $Z$ in the class of $\gamma t^k$, let $\alpha_f\in\cS_\varphi$ be the image of its function for $n=1$, and let $x\in\Vspec_n$ with $\coact(x)=1\otimes x$. Then
\[
\coact\Bigl(\int_Z\tr\rho(f)\,x\Bigr)\in \alpha_f\otimes\tr\rho(\gamma t^k)\,x+\cS_\varphi\otimes\bigoplus_{i<0}H^i\cO(\Loc_n(M))\,x .
\]
\item\label{it:co-free} Let $n\ge1$. Every subquotient $W$ of $\Vspec_n$ that is stable under twists and $\coact$ is $\cS_\varphi\otimes W^{\mathrm{co}}$. The same holds for $W=\Vspec_{n_1}\otimes\Vspec_{n_2}$ with $n_1+n_2=n$.
\end{enumerate}
The statement \ref{it:co-free} also holds for $\Lambda[\zeta]\otimes\C[u]$ in place of $\cS_\varphi$, which is the quotient of $\cS_\varphi$ by the $\kappa(\lambda)$ with $\lambda(t)=0$.
\end{lemma}

\begin{proof}
\ref{it:co-product} The tensor product of local systems is associative, and a pair of extensions can be multiplied by one local system $\rho_1$.
So the functors that define $\coact$ are compatible with the group structure of $\Loc_1$ and with products.
A symmetric function on $\dual E^n$ acts through an endomorphism of the identity functor.
Its pull-back along $(\rho_1,\rho)\mapsto\rho_1\otimes\rho$ becomes the function itself if the character of $\rho_1$ is trivial.

\ref{it:co-twist}, \ref{it:co-family} The functor that defines $\coact$ carries the action of a derived function $h$ to that of its pull-back along $(\rho_1,\rho)\mapsto\rho_1\otimes\rho$.
For $h=\det^*\mathrm{PD}(a)$, we use that $\det(\rho_1\otimes\rho)=\rho_1^{\otimes n}\otimes\det\rho$.
For a family, the pull-back is the integral over $Z$ of the product of the holonomy of $\rho_1$ and $\tr\rho(f)$.
Since $Z$ is connected, the part of $\tr\rho(f)$ of degree zero for $\Loc_n(M)$ is $1\otimes\tr\rho(\gamma t^k)$ in $H^0(Z)\otimes\cO(\Loc_n(M))$.
It contributes the integral of the holonomy of $\rho_1$ over $Z$, whose image in $\cS_\varphi$ is $\alpha_f$.

\ref{it:co-free} We replace $\coact$ by its composite with $m_{1/n}$.
By \ref{it:co-twist}, the action and the coaction then make $W$ a Hopf module over $\cS_\varphi$.
Every Hopf module is free on its space $W^{\mathrm{co}}$, as one sees here as follows.
Dually to $\kappa(\lambda)$ and $u$, the coaction defines graded derivations of $\cS_\varphi$ that act on $W$ and lower the absolute value of the degree.
Since $W$ has no cohomology in positive degrees by \cref{prop:spectral-sectors}, they act locally nilpotently, and the relations of the Weyl and the Clifford algebra give the claim.
On a tensor product, $\cS_\varphi$ acts through its coproduct, and the coaction is the product of the two coactions.
Here, we use that $m_n$ is the $n$-th convolution power of the identity, so that the convolution product of $m_{n_1}$ and $m_{n_2}$ is $m_n$.
\end{proof}

We use \cref{lem:coaction} as follows.
Let $W$ and $W'$ be two such comodules, and let $X\colon W\to W'$ be a map that commutes with the coaction.
Then $X(W^{\mathrm{co}})\subset W'^{\mathrm{co}}$.
If $W'^{\mathrm{co}}$ has only few degrees, then $X$ is often zero.

\subsection{The structure theorem}\label{subsec:spec-structure}

The index $e$ of a class in $\Vspec_n$ is minus the weight of the scalars, as in \cref{subsec:spectral-slopes}.
Let $\Dec_n\subset\Vspec_n$ be the span of the products of elements of smaller positive rank.
The \emph{sector} of $(r,e)$ is the quotient
\[
Q^{\mathrm{spec}}_{r,e}
\]
of the part of $\Vspec_r$ of index $e$ by its intersection with $\Dec_r$.
We denote its part of degree zero by $Q^{\mathrm{spec},0}_{r,e}$.
By \cref{prop:commutative}, it is $\cO(\dual E^{\varphi^k})_\varphi$ with $k=\gcd(r,e)$, embedded by $\bq_{r,e}$.

\begin{theorem}\label{thm:spec-structure}
The following statements hold for every $\varphi\in\SL_2(\Z)$.
\begin{enumerate}
\item\label{it:spec-commutative} The algebra $\bigoplus_n\Vspec_n$ is graded commutative, and it has no cohomology in positive degrees.
\item\label{it:spec-sym} For all $(r,e)$ with $r\ge1$, let $L_{r,e}$ be a graded subspace of the part of $\Vspec_r$ of index $e$ that maps isomorphically to $Q^{\mathrm{spec}}_{r,e}$. Then the inclusions of the $L_{r,e}$ induce an isomorphism of algebras
\[
\Sym\Bigl(\bigoplus_{(r,e)}L_{r,e}\Bigr)\longrightarrow\bigoplus_{n\ge0}\Vspec_n .
\]
\item\label{it:spec-sector} Let $k=\gcd(r,e)$. The sector $Q^{\mathrm{spec}}_{r,e}$ has a filtration by weights $w\ge0$, which is finite in every degree, with the associated graded space
\[
\bigl(\cO(\dual E^{\varphi^k})\otimes\Lambda[K_k]\bigr)_\varphi\otimes\Lambda[\zeta]\otimes\C[u].
\]
Here, $K_k$ has the degree $-1$ and the weight $0$, and $\zeta$ and $u$ have the weight $1$. The sector is free over the algebra $\Lambda[\zeta]\otimes\C[u]$ of twists, and its part of weight at least $1$ is $\zeta Q^{\mathrm{spec}}_{r,e}+uQ^{\mathrm{spec}}_{r,e}$.
\item\label{it:spec-twists} If $K_k=K_1$, then $Q^{\mathrm{spec}}_{r,e}=\cS_\varphi\otimes Q^{\mathrm{spec},0}_{r,e}$, where $\cS_\varphi$ acts by twists.
\end{enumerate}
\end{theorem}

The assumption in \ref{it:spec-twists} holds if $\tau_k\ne2$ or $\tau=2$.
The space in \ref{it:spec-sector} does not consist of differential forms on $\dual E^{\varphi^k}$ in general.
The cotangent space of this group is $\C^2/(\varphi^k-1)\C^2$, and $K_k$ maps to it by zero if $\varphi^k$ is unipotent and not $1$.

The proof is given in \cref{subsec:spec-commutativity}.

\subsection{One slope in all degrees}\label{subsec:one-slope-all}

The endomorphism algebra of the generator $\mathcal X_{r,e}$ need not be quasi-isomorphic to its cohomology.
We filter it by truncations and show that the resulting spectral sequence degenerates.

For $j\ge1$, we consider the space
\begin{equation}\label{eq:cycle-space}
\cO(\dual E^{\varphi^j})\otimes\Lambda[K_j]\otimes\Lambda[\zeta]\otimes\C[u].
\end{equation}
We give $\zeta$ and $u$ the \emph{weight} $1$, and $\cO(\dual E^{\varphi^j})\otimes\Lambda[K_j]$ the weight $0$.
This weight is a filtration index, not a weight of the scalars.

\begin{proposition}\label{prop:one-slope-all}
Let $(r,e)=k(r_0,e_0)$ with coprime $r_0$ and $e_0$.
There is a decreasing filtration $F^w$, $w\ge0$, of $H^\bullet\Tr(\varphi;\Ind\mathbb W_{r,e}^{\cN})$ that is finite in every degree and has the following properties.
\begin{enumerate}
\item\label{it:osa-graded} The associated graded space is the sum over representatives $g$ of the conjugacy classes of $S_k$ of the coinvariants under $C(g)$ of the tensor product of the spaces \eqref{eq:cycle-space} for the lengths $j$ of the cycles of $g$. In particular, there is no cohomology in positive degrees.
\item\label{it:osa-compatible} The products and the maps induced by the functors $m^R$ of \cref{prop:restriction-cycles} are compatible with the filtrations. On the associated graded spaces, they are induced by the inclusions $S_a\times S_b\subset S_k$, by the formula in \cref{prop:restriction-cycles}~\ref{it:res-transfer}.
\item\label{it:osa-functions} The symmetric functions on $\dual E^r$ preserve the filtration. On the associated graded space, they act by their restriction to the multisets in which, for each cycle of length $j$ and $\chi\in\dual E^{\varphi^j}$, each of the characters $\chi,\varphi\chi,\dots,\varphi^{j-1}\chi$ occurs $r_0$ times.
\item\label{it:osa-coaction} The map $\coact$ and the twists by $\cS_\varphi$ are compatible with the filtrations, if $\zeta$ and $u$ have the weight $1$ in $\cS_\varphi$ and the other $\kappa(\lambda)$ the weight $0$. In the summand of a $k$-cycle, $\zeta$, $u$ and $v\in K_1\subset K_k$ are primitive up to nonzero factors for $\coact$, and the corresponding elements of $\cS_\varphi$ act as nonzero multiples of them.
\end{enumerate}
The same holds for the linear model with any $\psi\in\SL_2(\C)$ in place of $\varphi$, with $\C^2$ in place of $\dual E$ and $\ker(\psi^j-1)$ in place of $K_j$.
\end{proposition}

\begin{proof}
\emph{The filtration.}
Let $\mathcal Q_k=\End(\mathcal X_{r,e})$, a differential graded algebra with an action of $\varphi$ and the cohomology $\mathcal A_k\rtimes S_k$, by \cref{thm:one-slope}.
The construction of \cref{subsec:semistable-filtration} applies to $\mathcal Q_k$ in place of $\Lambda_h$, because it uses only that there is no cohomology in positive degrees.
So the truncations $\tau^{\le-w}\mathcal Q_k$ induce a filtration $F^w$ of the trace that is finite in each degree, and a convergent spectral sequence.
Its first page $E_1(k)$ is the twisted Hochschild homology of $\mathcal A_k\rtimes S_k$, where $\varepsilon_i$ has the weight $1$, and the differentials $d_i$, $i\ge1$, raise the degree by one and the weight by $i$.

\emph{The first page.}
The twisted Hochschild homology of a crossed product is the sum over the classes of $g\in S_k$ of the coinvariants under $C(g)$ of that of $\mathcal A_k$, twisted by $\varphi$ and $g$, as in the proof of \cref{lem:first-page}.
It is a tensor product over the cycles of $g$.
By \cref{lem:cyclic}, the factor of a cycle of length $j$ is the Hochschild homology of $\mathcal A_1=\cO(\dual E)\otimes\Lambda(\varepsilon)$ twisted by $\varphi^j$.
For $\Lambda(\varepsilon)$, on which $\varphi$ acts as the identity, it is $\Lambda[\zeta]\otimes\C[u]$, where $\zeta$ is the class of $\varepsilon$ and $u$ that of $d\varepsilon$.
For $\cO(\dual E)$, it is the algebra of functions on the derived kernel of the endomorphism $\varphi^j-1$ of the group $\dual E$.
This endomorphism is flat over its image, a subtorus.
So the algebra is $\cO(\dual E^{\varphi^j})$, tensored with the exterior algebra of the conormal space of this subtorus at $1$.
The cotangent space of $\dual E$ at $1$ is $\Z^2\otimes\C=\C^2$, and the conormal space is $\ker(\varphi^j-1)=K_j$.
So $E_1(k)$ is the space in \ref{it:osa-graded}.

\emph{Products and restrictions.}
For $a+b=k$, the product functor gives a homomorphism $\mathcal Q_a\otimes\mathcal Q_b\to\mathcal Q_k$, which on cohomology is the inclusion for $S_a\times S_b\subset S_k$ (\cref{lem:endomorphisms}).
Since the cohomology of a tensor product is the tensor product of the cohomologies, the filtration of $\mathcal Q_a\otimes\mathcal Q_b$ by truncations is the product filtration.
So there are products on all pages, and the $d_i$ are derivations.
The functor $m^R$ is the restriction of modules along $\mathcal Q_a\otimes\mathcal Q_b\to\mathcal Q_k$.
As in the proof of \cref{prop:restriction-cycles}, $\mathcal Q_k$ is a free module on representatives of the cosets, which have degree zero.
So $m^R$ corresponds to a homomorphism from $\mathcal Q_k$ to an algebra of matrices over $\mathcal Q_a\otimes\mathcal Q_b$.
Homomorphisms are compatible with truncations.
This gives maps from the pages for $k$ to those for $(a,b)$, which on $E_1$ are given by the formula in \cref{prop:restriction-cycles}~\ref{it:res-transfer}.
Since the symmetric functions act by endomorphisms of the identity functor, they act on all pages, and \ref{it:osa-functions} follows from \cref{thm:one-slope}~\ref{it:one-generator}.

\emph{The coaction.}
Let $Y=\dual E\times\operatorname{Spec}\C[\varepsilon]$, which is $\Loc_1$ without its automorphisms.
Under \cref{lem:linear-model}~\ref{it:lin-one}, the tensor product with $\rho_1\in Y$ is the translation by $\rho_1$ on the factor $Y$ of the completion of $\Loc_{r_0}$.
So the pull-back of $\mathcal X_{r_0,e_0}=\cO_Y\boxtimes X^0$ along $Y\times\Loc_{r_0}\to\Loc_{r_0}$ is $\cO_Y\boxtimes\mathcal X_{r_0,e_0}$, compatibly with $\varphi$.
Since the tensor product with $\rho_1$ commutes with the product functor, the same holds for $\mathcal X_{r,e}$.
Hence $\coact$ is induced by a homomorphism $\mathcal Q_k\to\mathcal A_1\otimes\mathcal Q_k$ that commutes with $\varphi$.
On cohomology, it is the pull-back along the diagonal translations of $\dual E^k$ on functions, it fixes $S_k$, and it sends $\varepsilon_i$ to $\varepsilon\otimes1+1\otimes\varepsilon_i$.
In the same way, the twists are induced by the functor $(\cF',\cF)\mapsto\det^*\cF'\otimes\cF$, and hence by a homomorphism $\mathcal A_1\otimes\mathcal Q_k\to\mathcal Q_k$ that sends $\varepsilon$ to $r_0\sum_i\varepsilon_i$.

The Hochschild homology of $\mathcal A_1$ twisted by $\varphi$ is the sum of its parts of fixed weight already as a complex, because $\mathcal A_1$ is graded and $\varphi$ preserves the grading.
So $\coact$ defines maps from the pages $E_i(k)$ to $\cS_\varphi\otimes E_i(k)$, where the differential is $1\otimes d_i$.
Let $g$ be the cycle $i\mapsto i+1$ modulo $k$.
In its summand, $\zeta$, $u$ and $v\in K_k$ are represented, up to nonzero factors, by $\varepsilon_i$ for any $i$, by $\sum_id\varepsilon_i$ and by $\sum_id\log\chi_i(\varphi^{-i}v)$.
These chains are closed, because $\chi_{i+1}=\varphi\chi_i$ on the fixed locus and $\varphi^kv=v$.
On them, the formulas for $\varepsilon_i$ and for functions give
\[
\begin{aligned}
\varepsilon_i&\mapsto\varepsilon\otimes1+1\otimes\varepsilon_i,\\
\textstyle\sum_id\varepsilon_i&\mapsto\textstyle k\,d\varepsilon\otimes1+1\otimes\sum_id\varepsilon_i,\\
\textstyle\sum_id\log\chi_i(v)&\mapsto\textstyle k\,d\log\chi(v)\otimes1+1\otimes\sum_id\log\chi_i(v)\qquad(v\in K_1).
\end{aligned}
\]
This proves \ref{it:osa-coaction} on the first page.

\emph{Degeneration.}
We show by induction on $k$ that all $d_i$ vanish.
Let $d_{i'}=0$ for $i'<i$, and let $W\subset E_1(k)$ be the summand of the $k$-cycles.
As in the proof of \cref{prop:degeneration}, with $m^R$ in place of $\mathrm{Res}_L$, $d_i$ vanishes on the other summands, which are spanned by products, and $d_i(W)\subset W$.
Here, $W$ is the intersection of the kernels of the restrictions by the proof of \cref{prop:restriction-cycles}~\ref{it:res-kernel}, which applies in all degrees.

Now we use the coaction of $\Lambda[\zeta]\otimes\C[u]$ on $W$.
It preserves the total weight, and $\zeta$ and $u$ are primitive up to factors.
So for a nonzero $y\in W$ of weight $w$, the component of $\coact(y)$ in the product of the weights $w$ and $0$ is not zero.
For $y=d_i(x)$, it is the image under $1\otimes d_i$ of the component of $\coact(x)$ in the product of the weights $w$ and $-i$.
There are no negative weights, and hence $d_i(x)=0$.

For the linear model, the proof is the same, with the additive group $\C^2$ in place of $\dual E$ and $dx$ in place of $d\log\chi$.
\end{proof}

With \cref{thm:slopes}~\ref{it:slopes-trace}, we obtain a filtration $F^w$ of $\Vspec_n$.
Its associated graded space is the sum over the multisets of vectors $(r_i,e_i)$ with $\sum_ir_i=n$ of the corresponding parts of
\begin{equation}\label{eq:graded-all}
\bigoplus_n\operatorname{gr}\Vspec_n\simeq\Sym\Bigl(\bigoplus_{(r,e)}\bigl(\cO(\dual E^{\varphi^{k}})\otimes\Lambda[K_{k}]\bigr)_\varphi\otimes\Lambda[\zeta]\otimes\C[u]\Bigr),\qquad k=\gcd(r,e).
\end{equation}
Indeed, as in the proof of \cref{prop:spectral-sectors}, the group $C(g)$ acts on a cycle of length $j$ through $\varphi$, and it permutes equal cycles.
The isomorphism is one of vector spaces, and ordered products of elements of increasing slopes correspond to products.
In particular, $\Vspec_n$ has no cohomology in positive degrees.

\subsection{Localization at orbits}\label{subsec:spec-localization}

We describe $\Vspec_n$ near a point of the coarse space of $\Loc_n$.
In negative degrees, the completion of a category is not suitable for this, since Hochschild homology does not commute with completions of rings.
We use objects with support instead.

We use the notation $\mathcal C\langle f\rangle$ and $R\Gamma_f$ of \cref{subsec:local-model} and \cref{lem:spec-trace-support}.

Let $R_n$ be the algebra of the symmetric functions on $\dual E^n$.
It acts on $\Vspec_n$, and $h$ and $h\circ\varphi$ act in the same way.
So the \emph{support} of an element, the closed subset of $\dual E^n/S_n$ defined by its annihilator, consists of multisets that are stable under $\varphi$.
Such a multiset is a sum $\mathfrak P=\sum_\orb n_\orb\orb$ of orbits.
If we admit only the sequences with slopes in a bounded interval in \cref{thm:slopes}, which are finitely many for a given $n$, then we obtain subspaces of $\Vspec_n$ that are finitely generated over $R_n$ in each degree, by \cref{prop:one-slope-all}.
We write $(\Vspec_n)^\wedge_{\mathfrak P}$ for the union of the completions of these subspaces at $\mathfrak P$.
An element of $\Vspec_n$ is zero if its image in $(\Vspec_n)^\wedge_{\mathfrak P}$ is zero for all $\mathfrak P$, and the elements supported at $\mathfrak P$ are the same in $\Vspec_n$ and in $(\Vspec_n)^\wedge_{\mathfrak P}$.
We use the same notation for quotients of $\Vspec_n$ and for tensor products.
\emph{Near $\mathfrak P$}, a statement holds if it holds after multiplication by an element $h\in R_n$ with $h(\mathfrak P)\ne0$.

For $\psi\in\SL_2(\Z)$, we write $\Vspec_n(\psi)$, $\Dec_n(\psi)$ and $Q^{\mathrm{spec}}_{r,e}(\psi)$ for the spaces with $\psi$ in place of $\varphi$.

\begin{proposition}\label{prop:spec-completion}
Let $\mathfrak P=\sum_\orb n_\orb\orb$ be a multiset of $n$ characters with orbits $\orb$ of length $\nu=\nu(\orb)$, and choose a character $\chi_\orb$ in each orbit.
\begin{enumerate}
\item\label{it:comp-iso} There is an isomorphism of $(\Vspec_n)^\wedge_{\mathfrak P}$ with the completed tensor product over $\orb$ of the spaces $\bigl(\Vspec_{n_\orb}(\varphi^\nu)\bigr)^\wedge_{n_\orb\chi_\orb}$. It carries a product $x*y$ to the sum, over the decompositions $\mathfrak P=\mathfrak P'+\mathfrak P''$ into stable multisets, of the products of the images of $x$ and $y$ for $\mathfrak P'$ and $\mathfrak P''$. The corresponding statement holds for the maps induced by the functors $m^R$ of \cref{prop:restriction-cycles}.
\item\label{it:comp-functions} Under this isomorphism, a derived function on $\Loc_n(M)$ acts through its pull-back along the map that sends local systems $\rho_\orb$ on the mapping tori $M_\nu$ of $\varphi^\nu$ to the sum over $\orb$ of the local systems on $M$ induced by the $\rho_\orb$. In particular, twists by $a\in\cS_\varphi$ act as twists by the pull-backs of $a$ to the $M_\nu$. For $\mathfrak P=r\orb$, the operator $T^{(k)}_{\gamma,Z}$ is zero near $\mathfrak P$ if $\nu\nmid k$, and for $k=\nu j$, it acts as the sum over $0\le s<\nu$ of the operators $T^{(j)}_{\varphi^s(\gamma),\varphi^s(Z)}$ for $\varphi^\nu$. The same holds for $\tr\rho(\gamma t^k)$ with $k\ne0$.
\item\label{it:comp-sector} Let $\mathfrak P=r\orb$ and $\psi=\varphi^\nu$. The isomorphism in \ref{it:comp-iso} induces an isomorphism
\[
Q^{\mathrm{spec}}_{n,\nu e}(\varphi)^\wedge_{\mathfrak P}\simeq Q^{\mathrm{spec}}_{r,e}(\psi)^\wedge_{r\chi_\orb},
\]
and $Q^{\mathrm{spec}}_{n,e'}(\varphi)^\wedge_{\mathfrak P}=0$ if $\nu\nmid e'$. Modulo $(\zeta,u)$, it is the restriction of functions to a neighborhood of $\chi_\orb$, multiplied by a nonzero constant that depends only on $r$, $e$ and $\nu$.
\item\label{it:comp-linear} For a character $\alpha$ fixed by $\psi\in\SL_2(\Z)$, $\bigl(\Vspec_r(\psi)\bigr)^\wedge_{r\alpha}$ is isomorphic to the completion at the origin of $H^\bullet\Tr(\psi;\IndCoh_{\cN}(\mathrm{Com}_r))$, compatibly with products and with the maps induced by the $m^R$. In degree zero, this is the map in \cref{prop:local-model}.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:comp-iso}, \ref{it:comp-linear}
Let $f_1,\dots,f_q$ generate the maximal ideal of $\mathfrak P$ in $R_n$, and let $\mathcal C$ be one of the subcategories of $\IndCoh_{\cN}(\Loc_n)$ for a bounded interval of slopes.
We know $T=\Tr(\varphi;\mathcal C)$ near $\mathfrak P$ if we know $\Tr(\varphi;\mathcal C\langle f\rangle)$.
Indeed, by \cref{lem:spec-trace-support}, the latter is $R\Gamma_fT$, which has the same derived completion along the $f_i$ as $T$.
The cohomology of $T$ is finitely generated over $R_n$ in each degree, so that the cohomology of the derived completion is $H^\bullet(T)^\wedge_{\mathfrak P}$ \cite[Tags~0A6W and~0A06]{Stacks}.

Objects supported at $\mathfrak P$ depend only on an \'etale neighborhood or on the completion of $\Loc_n$ at $\mathfrak P$.
So by the \'etale map in the proof of \cref{prop:local-model}~\ref{it:lm-map}, $\mathcal C\langle f\rangle$ is the tensor product, over the characters $\chi$ in $\mathfrak P$, of the categories of the objects on $\Loc_{n_\chi}$ supported at $n_\chi\chi$.
The windows correspond to each other by \cref{lem:linear-model}~\ref{it:lin-many}, where the terms of a sequence of slopes are split among the characters.
So the subcategories with slopes in a bounded interval correspond.
The element $\varphi$ permutes the factors, and by \cref{lem:cyclic}~\ref{it:cyc-iso}, the factors of an orbit contribute the trace of $\varphi^\nu$ on one factor.
This gives the isomorphism.
In the same way, the identification of the completions in \cref{lem:linear-model} gives \ref{it:comp-linear}.

The functors below map the subcategory for an interval to that for a larger interval, as in the proof of \cref{prop:local-model}, and we pass to the union.
The product functor becomes the sum over the decompositions $n_\chi=n'_\chi+n''_\chi$ of the product functors for the factors (\cref{lem:linear-model}~\ref{it:lin-many}), and its right adjoint becomes the sum of the right adjoints.
By \cref{lem:additive-functors}~\ref{it:add-permuted}, only the decompositions that are stable under $\varphi$ contribute.
For these, \cref{lem:cyclic}~\ref{it:cyc-natural} identifies the maps.

\ref{it:comp-functions} All functors commute with the tensor product with quasi-coherent sheaves.
A fixed point of $\varphi$ near $\mathfrak P$ is a sum of parts at the characters, which $\rho(t)$ permutes as $\varphi$ permutes the characters, and the parts of one orbit form the induced local system.
The trace of the holonomy of an induced local system along a loop is the sum of the holonomies along the closed lifts of the loop to $M_\nu$.
For $\gamma t^k$, there are none if $\nu\nmid k$, and for $k=\nu j$, they are the loops $\varphi^s(\gamma)(t^\nu)^j$.
This also holds in families, where $\varphi^s$ acts on the translations.
The determinant of the induced local system is, up to a sign character, the local system that corresponds to the pull-back of line bundles.

\ref{it:comp-sector} A decomposition $r\orb=\mathfrak P'+\mathfrak P''$ into nonempty stable multisets has the form $r'\orb+r''\orb$.
So by \ref{it:comp-iso}, products correspond to products, and we obtain the isomorphism.
The scalars of $\GL_n$ act on a product of $\nu$ factors by the sum of the weights, and after the identification in \cref{lem:cyclic}, these weights are equal.
So the index $e$ for $\psi$ corresponds to $\nu e$ for $\varphi$.

The space modulo $(\zeta,u)$ is the part of weight zero, by \cref{thm:spec-structure}~\ref{it:spec-sector}, whose proof does not use the present claim.
For the last claim, we argue as in the proof of \cref{lem:evaluation}~\ref{it:ev-generators}.
Near $\mathfrak P$, the generator $\mathcal X_{n,\nu e}$ is the sum over the maps from $\{1,\dots,k\}$ to $\orb$ whose fibers have $k/\nu$ elements.
The cycle, combined with $\varphi$, fixes $\nu$ of them, and each contributes the class of one cycle of length $k/\nu$ for $\psi$.
The isomorphism in \ref{it:comp-iso} is compatible with the filtrations by truncation.
Indeed, \cref{lem:cyclic,lem:spec-trace-support} also hold, with the same proofs, for modules over algebras in filtered complexes, where the $f_i$ have the weight $0$.
Near $\mathfrak P$, the filtered algebra of the truncations of $\mathcal Q_k$ is an algebra of matrices over the tensor product of those for the factors, because truncation commutes with tensor products over $\C$ and with matrices.
So we can compute on $E_1$.
There, the function becomes its restriction to a neighborhood of one of the characters in $\orb$, and $\sum_id\log\chi_i(\varphi^{-i}v)$ becomes the corresponding class for $\psi$, because the isomorphism in \cref{lem:cyclic} keeps only the differentials in one of the $\nu$ factors.
The $\nu$ contributions agree in the coinvariants under $\varphi$.
\end{proof}

\subsection{Values in all degrees}\label{subsec:spec-values}

At an orbit with $\tr\varphi^\nu\ne2$, we describe elements by functions, as in \cref{subsec:local-values}.
Besides the variables $z_i$, there are now odd variables $\zeta_i$ of degree $-1$ and even variables $u_i$ of degree $-2$.

\begin{proposition}\label{prop:spec-values}
Let $\psi\in\SL_2(\C)$, with the eigenvalues $\lambda^{\pm1}$.
There are linear maps $x\mapsto x(z,\zeta,u)$ from $H^\bullet\Tr(\psi;\IndCoh_{\cN}(\mathrm{Com}_n))$ to the algebra
\[
\C(z_1,\dots,z_n)\otimes\Lambda[\zeta_1,\dots,\zeta_n]\otimes\C[u_1,\dots,u_n]
\]
that agree with those of \cref{prop:local-values} in degree zero and have the following properties.
\begin{enumerate}
\item\label{it:va-basic} The values are invariant under simultaneous permutations of the $(z_i,\zeta_i,u_i)$, and their products with $\Delta_n(z)$ are Laurent polynomials in the $z_i$. Symmetric functions on $(\C^2)^n$ act on them through their value at the origin, and $\tr\rho(t^j)$ acts as $\sum_iz_i^j$. The twists by $\zeta$ and $u$ act as the multiplications by $\sum_i\zeta_i$ and $\sum_iu_i$. In general, a derived function acts through its restriction to the sums of $n$ local systems of rank one that are supported at the origin.
\item\label{it:va-product} The product becomes the shuffle product
\[
(x*y)(z,\zeta,u)=\sum_{I\sqcup J}x(z_I,\zeta_I,u_I)\,y(z_J,\zeta_J,u_J)\prod_{i\in I,\,l\in J}\omega\Bigl(\frac{z_i}{z_l}\Bigr),
\]
which is graded commutative.
\item\label{it:va-free} Let $\tr\psi\ne2$. The values of the elements $\zeta^iu^j\bq_{r,e}(1)$ with $i\in\{0,1\}$, $j\ge0$, $r\ge1$ and $e\in\Z$ are free generators of a graded commutative algebra for the shuffle product.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:va-basic} We use the notation of the proof of \cref{prop:local-values}.
For a coherent nilpotent object $\cF$ on $\mathrm{Com}_n$, the restriction $\cF_0$ to $x_1=x_2=0$ is perfect over $\Lambda(\mathfrak h^*)$.
There, we passed to $\cF_0\otimes_{\Lambda(\mathfrak h^*)}\C$.
Now we keep $\cF_0$ itself, as an object of the category of perfect $\Lambda(\mathfrak h^*)$-modules with an action of $H$.
The functor $\cF\mapsto\cF_0$ commutes with $\psi$, which acts as the identity on the target.
The trace of the identity on the target is the product of $\cO(H)$ and the Hochschild homology of $\Lambda(\mathfrak h^*)$, which is $\Lambda[\zeta_1,\dots,\zeta_n]\otimes\C[u_1,\dots,u_n]$ with the classes $\zeta_i$ of the coordinates and $u_i$ of their differentials.
We replace $z$ by $z^{-1}$ and divide by $\Delta_n(z)$, as before.
The augmentation of $\Lambda(\mathfrak h^*)$ gives the earlier definition in degree zero.
The functor $\cF\mapsto\cF_0$ is linear over quasi-coherent sheaves, so that the claims on functions follow as before.
The determinant restricts to the map $\Lambda(\C)\to\Lambda(\mathfrak h^*)$ that sends the generator to the trace.
This gives the formula for twists.

\ref{it:va-product} We repeat the proof of \cref{prop:local-values}~\ref{it:val-product} without the tensor product with $\C$ over $\Lambda(\mathfrak h^*)$.
At a fixed point $P'$ of $H$ on the flag variety, $\Lambda(\mathfrak h^*)$ acts on the pieces \eqref{eq:flag-pieces} only through $\cF_0$.
So the factors in the table of that proof are the same and contain no $\zeta_i$ and $u_i$.
Since $\omega(x)=\omega(x^{-1})$, the product is graded commutative.

\ref{it:va-free} By \ref{it:va-basic} and \cref{thm:local-algebra}, the values are nonzero multiples of $P_{r,e}(z)(\sum_l\zeta_l)^i(\sum_lu_l)^j$.
The factors $\sum_l\zeta_l$ and $\sum_lu_l$ do not change the growth in the $z_l$.
So the proof of \cref{lem:independence} applies, with the graded derivative of monomials in place of the derivative.
It reduces the claim to relations between generators with the same $(r,e)$, and these do not exist, because $P_{r,e}\ne0$ and the elements $(\sum_l\zeta_l)^i(\sum_lu_l)^j$ are linearly independent.
\end{proof}

Let $\orb$ be an orbit of length $\nu$, and let $n=r\nu$.
The \emph{value at $\orb$} of an element of $\Vspec_n$ is the value of its image under \cref{prop:spec-completion} for the point $r\orb$, in the trace of $\psi=\varphi^\nu$ on the linear model of rank $r$.
Here, $z_1,\dots,z_r$ are eigenvalues of $\rho(t^\nu)$.
A function $h\in\cO(\Loc_n(M))$ acts on it through its value $h_\orb(z)$ at the sum of the irreducible local systems with the characters in $\orb$ on which $\rho(t^\nu)$ acts by the scalars $z_i$.

Let $\tr\varphi^\nu\ne2$.
Let $G_\orb$ be the span of the classes $\bq_{r',e'}(f)$ for which $k=\gcd(r',e')$ is a multiple of $\nu$ with $\tau_k\ne2$ and the function $f$ on the finite group $\dual E^{\varphi^k}$ vanishes outside $\orb$.
These classes are supported at the points $\frac{r'}\nu\orb$.

\begin{lemma}\label{lem:spec-isolated}
Let $\orb$ be an orbit of length $\nu$ with $\tr\varphi^\nu\ne2$, and let $x\in\Vspec_n$ be supported at $r\orb$, $n=r\nu$.
Then $x$ is a linear combination of products, in the order of increasing slopes, of twists by $\Lambda[\zeta]\otimes\C[u]$ of elements of $G_\orb$.
If the value of $x$ at $\orb$ is zero, then $x=0$.
The same holds for elements of $\Vspec_{n_1}\otimes\Vspec_{n_2}$ supported at $(r_1\orb,r_2\orb)$ and their values in two groups of variables.
\end{lemma}

\begin{proof}
By \cref{prop:spec-completion}, we may assume that $\nu=1$ and $\orb=\{\alpha\}$.
Here, $\zeta\in\cS_\varphi$ goes to $\nu$ times the element $\zeta$ for $\varphi^\nu$, and $u$ goes to $u$.
By the proof of \cref{lem:evaluation}~\ref{it:ev-generators}, the image of a class in $G_\orb$ is the class of a single cycle for $\varphi^\nu$ with a function supported at $\chi_\orb$, up to the factor $\nu$.
The idea is to compare $x$ with its leading term in \eqref{eq:graded-all}.

The leading term is supported at $r\alpha$.
In \eqref{eq:graded-all}, the part of vectors $(r_1,e_1),\dots,(r_l,e_l)$ with $k_i=\gcd(r_i,e_i)$ is a direct summand of a free module over the functions on $\prod_i\dual E^{\varphi^{k_i}}$.
By \cref{prop:one-slope-all}~\ref{it:osa-functions}, $R_n$ acts on it through a finite map from this group to $\dual E^n/S_n$.
So its elements supported at $r\alpha$ come from the components of the group that are points, and these exist only if $\tau_{k_i}\ne2$ for all $i$.
Then all characters are equal to $\alpha$, and $K_{k_i}=0$.
Hence the leading terms of elements supported at $r\alpha$ are spanned by the leading terms of the ordered products of elements $ay$, where $a=\zeta^iu^j$ and $y=\bq_{r',e'}(f)$ is the element of $G_\orb$ with $f(\alpha)=1$.
Here, we use that twists act on the associated graded space by nonzero multiples of $\zeta$ and $u$ (\cref{prop:one-slope-all}~\ref{it:osa-coaction}).
These products are themselves supported at $r\alpha$.
Since the filtration is finite in each degree, they span the elements supported at $r\alpha$.
By \cref{prop:spec-values}~\ref{it:va-free}, their values are linearly independent, where equal odd factors give zero on both sides.
This proves the claims.
For the tensor product, we use products of such elements in both factors.
\end{proof}

\subsection{Commutativity and proof of the structure theorem}\label{subsec:spec-commutativity}

We prove commutativity at each point of the coarse space.
At points with characters in several orbits, we use induction.
At an orbit whose characters are isolated, we compare values.
Where the trace is $2$, there are no such values, and the coaction of $\cS_\varphi$ gives the result.

\begin{proof}[Proof of \cref{thm:spec-structure}]
\ref{it:spec-commutative} We have seen that there is no cohomology in positive degrees.
For commutativity, we use induction on $n=n_1+n_2$, for all $\varphi$ at once.
For $x\in\Vspec_{n_1}$ and $y\in\Vspec_{n_2}$ with $n_1,n_2\ge1$, let
\[
X(x\otimes y)=x*y-(-1)^{\lvert x\rvert\lvert y\rvert}y*x .
\]

\emph{Step 1: reduction to fixed characters.}
Let $\mathfrak P$ be a stable multiset that is not of the form $n\alpha$ with $\varphi\alpha=\alpha$.
In \cref{prop:spec-completion}~\ref{it:comp-iso}, all ranks $n_\orb$ are then smaller than $n$.
So the image of $X(x\otimes y)$ at $\mathfrak P$ is a graded commutator in a completed tensor product of algebras that are graded commutative in these ranks, and it is zero.
Hence the support of $X(x\otimes y)$ is contained in the set of the points $n\alpha$.

\emph{Step 2: $\tau\ne2$.}
Then there are finitely many $\alpha$, and $X(x\otimes y)$ is a sum of elements $x_\alpha$ supported at $n\alpha$.
By \cref{prop:spec-values}~\ref{it:va-product}, the value of $X(x\otimes y)$ at $\alpha$ is zero.
The $x_{\alpha'}$ with $\alpha'\ne\alpha$ have the value zero at $\alpha$.
So $x_\alpha=0$ by \cref{lem:spec-isolated}.

\emph{Step 3: $\tau=2$.}
Let $W\subset\Vspec_n$ be the space of the elements that are supported on the set of the points $n\alpha$.
By \cref{lem:coaction}, $W$ is stable under $\cS_\varphi$ and $\coact$, and $X\colon\Vspec_{n_1}\otimes\Vspec_{n_2}\to W$ commutes with both, where $\cS_\varphi$ acts on the source through its coproduct (\cref{thm:spec-operators}~\ref{it:op-twists}).

We claim that $W^{\mathrm{co}}$ is concentrated in degree zero.
Since $\tau=2$, all $K_j$ are equal to $K_1$, and the groups $\dual E^{\varphi^j}$ have the same dimension $d=\dim K_1\ge1$.
We count dimensions as in the proof of \cref{lem:aut-support}~\ref{it:su-good}.
A part of \eqref{eq:graded-all} with $l\ge2$ vectors is a direct summand of a free module over the functions on a smooth group of dimension $ld$, and the tuples of equal characters have the dimension $d<ld$.
So it has no nonzero elements supported on the points $n\alpha$, and the leading term of an element of $W$ lies in the parts with one vector.
They are the spaces
\[
\cO(\dual E^{\varphi^k})_\varphi\otimes\Lambda[K_1]\otimes\Lambda[\zeta]\otimes\C[u],
\]
because $\varphi$ acts as the identity on $K_1$.
By \cref{prop:one-slope-all}~\ref{it:osa-coaction}, the elements with $\coact(y)=1\otimes y$ in this space are those of $\cO(\dual E^{\varphi^k})_\varphi$, which have degree zero.
The leading term of an element of $W^{\mathrm{co}}$ has this property, and the claim follows.

By \cref{lem:coaction}~\ref{it:co-free}, the source of $X$ is generated over $\cS_\varphi$ by the elements on which the coaction is trivial.
The map $X$ sends them to $W^{\mathrm{co}}$.
So it vanishes on those of negative degree.
Since there are no positive degrees, the part of degree zero is $\Vspecz_{n_1}\otimes\Vspecz_{n_2}$, where $X$ vanishes by \cref{prop:commutative}.
Hence $X=0$.

\ref{it:spec-sym}, \ref{it:spec-sector}
For each $(r,e)$, we first choose a graded subspace $L'_{r,e}$ of the part of slope $e/r$ and index $e$ in $\Vspec_r$ whose leading terms form the part of \eqref{eq:graded-all} with the single vector $(r,e)$.
We argue as in the proof of \cref{thm:aut-structure}~\ref{it:as-symmetric}, with \eqref{eq:graded-all} for the associated graded spaces.
By commutativity, $\Sym(\bigoplus L'_{r,e})\to\bigoplus_n\Vspec_n$ is an isomorphism, $L'_{r,e}$ maps isomorphically to $Q^{\mathrm{spec}}_{r,e}$, and the first statement also holds for every family $L_{r,e}$ as in \ref{it:spec-sym}.

The filtration of $\Vspec_r$ induces one of $Q^{\mathrm{spec}}_{r,e}$, whose associated graded space is the part of \eqref{eq:graded-all} with one vector.
By \cref{lem:coaction}~\ref{it:co-free}, the sector is free over $\Lambda[\zeta]\otimes\C[u]$.
Twists by $\zeta$ and $u$ raise the filtration by one and act on the associated graded space by nonzero multiples of $\zeta$ and $u$.
So the part of weight at least $1$ is $\zeta Q^{\mathrm{spec}}_{r,e}+uQ^{\mathrm{spec}}_{r,e}$, because the filtration is finite in each degree.

\ref{it:spec-twists} By \cref{lem:coaction}~\ref{it:co-free}, $Q^{\mathrm{spec}}_{r,e}=\cS_\varphi\otimes(Q^{\mathrm{spec}}_{r,e})^{\mathrm{co}}$.
If $K_k=K_1$, then $\varphi$ acts as the identity on $K_k$.
As in Step 3, the leading terms show that $(Q^{\mathrm{spec}}_{r,e})^{\mathrm{co}}$ is concentrated in degree zero.
\end{proof}

\subsubsection*{Elements with small support}
The following lemma collects what \cref{sec:all-degrees} uses about supports.
We say that a stable multiset $\mathfrak P$ \emph{has one orbit} if $\mathfrak P=r\orb$.

\begin{lemma}\label{lem:spec-support}
The following statements hold for every $n\ge1$.
\begin{enumerate}
\item\label{it:sup-mixed} Let $\mathfrak P$ be a stable multiset with at least two orbits. Near $\mathfrak P$, every element of $\Vspec_n$ lies in $\Dec_n$.
\item\label{it:sup-good} Let $\mathfrak P=r\orb$, where $\orb$ has the length $\nu$, and let $r=1$ or $\tr\varphi^\nu=2$. An element of $\Dec_n$ that is supported on the set of the points with one orbit is zero near $\mathfrak P$.
\item\label{it:sup-isolated} Let $\mathfrak P=r\orb$ with $\tr\varphi^\nu\ne2$. Every element of $\Vspec_n$ supported at $\mathfrak P$ lies in the subalgebra generated by the twists by $\cS_\varphi$ of elements of $G_\orb$, and it is zero if its value at $\orb$ is zero.
\item\label{it:sup-rank} There is a function $h\in\cO(\Loc_n(M))$, a polynomial in the $\tr\rho(t^j)$ with $j\ne0$, such that $h\Vspecz_n\subset\Dec_n$ and $h_\orb(z)\ne0$ for every orbit $\orb$ of length $\nu=n/r$ with $r\ge2$ and $\tr\varphi^\nu\ne2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:sup-mixed} By \cref{prop:one-slope-all}~\ref{it:osa-functions}, the associated graded space of $Q^{\mathrm{spec}}_{n,e}$ is supported on the multiples of single orbits.
So the completion of $Q^{\mathrm{spec}}_{n,e}$ at $\mathfrak P$ is zero.

\ref{it:sup-good} If $r=1$, then $\mathfrak P$ is not a sum of two nonempty stable multisets, and by \cref{prop:spec-completion}~\ref{it:comp-iso}, $\Dec_n$ is zero near $\mathfrak P$.
Let $\psi=\varphi^\nu$ have the trace $2$.
By \cref{prop:spec-completion}, we may replace $\varphi$ by $\psi$, $n$ by $r$ and $\mathfrak P$ by $r\chi_\orb$.
By \cref{thm:spec-structure}~\ref{it:spec-sym}, the leading term of an element of $\Dec_r(\psi)$ lies in the parts of \eqref{eq:graded-all} with at least two vectors.
By Step 3 of the proof of \cref{thm:spec-structure}, these parts have no nonzero elements supported on the set of the points $r\alpha$ with $\psi\alpha=\alpha$.
This also holds after completion, because the functions on a smooth variety have no zero divisors in the completion at a point.
Near $r\chi_\orb$, all points with one orbit for $\psi$ have this form, since a character near $\chi_\orb$ that is fixed by a power of $\psi$ is fixed by $\psi$.

\ref{it:sup-isolated} This is \cref{lem:spec-isolated}.

\ref{it:sup-rank} Let $w_1,\dots,w_n$ be the eigenvalues of $\rho(t)$, and let
\[
h=\bigl(n\tr\rho(t^{2n})-(\tr\rho(t^n))^2\bigr)\prod_{i<l}\Bigl(\tau-\frac{w_i}{w_l}-\frac{w_l}{w_i}\Bigr).
\]
By Newton's identities, $h$ is a polynomial in the $\tr\rho(t^j)$ with $j\ne0$.

We first show that $h_\orb\ne0$ for $\orb$ as in the statement.
The $w_i$ are the $\nu$-th roots of $z_1,\dots,z_r$.
For general $z$, the eigenvalues $z_i^r$ of $\rho(t^n)$ are not all equal, since $r\ge2$.
So the first factor is not zero.
A factor of the product for two roots of different $z_i$ is not zero for general $z$.
For two roots of the same $z_i$, the quotient $w_i/w_l$ is a $\nu$-th root of unity.
If the factor were zero, then an eigenvalue of $\varphi$ would be a $\nu$-th root of unity, and $\varphi^\nu$ would have the trace $2$.

Let $x\in\Vspecz_n$.
To show that $hx\in\Dec_n$, we use the map $\ev$ of \cref{subsec:evaluation}.
By \cref{prop:commutative} and \cref{lem:evaluation}~\ref{it:ev-generators} and~\ref{it:ev-injective}, it suffices that for each orbit $\orb$ of length $\nu$ with $n=r\nu$, the part of $\ev(hx)$ for $r\orb$ is a combination of products of at least two generators $P^\orb_{r',e'}$.
By \cref{lem:evaluation}~\ref{it:ev-operators}, $h$ acts on this part through the symmetric function $h_\orb$ of the eigenvalues $z_i$ of $\rho(t^\nu)$, where $\sum_iz_i^j$ acts as $\partial^\orb_j$.

Let $\lambda^{\pm1}$ be the eigenvalues of $\psi=\varphi^\nu$, and let $\tr\psi\ne2$.
If $r=1$, then the first factor of $h_\orb$ is zero.
Let $r\ge2$.
For $i\ne l$, the product of $1-\mu w/w'$ over the $\nu$-th roots $w$ of $z_i$ and $w'$ of $z_l$ is $(1-\mu^\nu z_i/z_l)^\nu$.
We apply this to the eigenvalues $\mu$ of $\varphi$.
So $h_\orb$ is the product of a symmetric Laurent polynomial and
\[
\prod_{i<l}\Bigl(\tr\psi-\frac{z_i}{z_l}-\frac{z_l}{z_i}\Bigr)=\Delta_r(z)\prod_{i<l}\omega\Bigl(\frac{z_i}{z_l}\Bigr),
\]
since both sides have the same factor for each pair.
By \cref{prop:local-values}~\ref{it:val-basic}, the function of the part of $hx$ for $r\orb$ is the product of a symmetric Laurent polynomial and $\prod_{i<l}\omega(z_i/z_l)$.
It is a combination of shuffle products of the functions $P_{1,e}=z^e$.
By \cref{thm:local-algebra}~\ref{it:alg-values}, this part is a combination of products of $r$ generators.

Let $\tr\psi=2$.
By \cref{thm:local-algebra}~\ref{it:alg-der}, $\partial^\orb_j$ sends $\gcd(r,e)P^\orb_{r,e}$ to $r\gcd(r,e+j)P^\orb_{r,e+j}$.
So modulo products, a symmetric Laurent polynomial acts on these elements through its restriction to $z_1=\dots=z_r$.
There, $\rho(t^n)$ is a scalar, and $h_\orb$ vanishes.
\end{proof}

\subsection{The Mackey formula}\label{subsec:mackey}

The restriction functors make the trace of one slope a bialgebra.
This gives canonical lifts of the sectors.

Let $(r_0,e_0)$ be coprime.
We consider the algebra
\[
\bigoplus_{k\ge0}H^\bullet\Tr\bigl(\varphi;\Ind\mathbb W_{kr_0,ke_0}^{\cN}\bigr),
\]
which is $\C$ for $k=0$.
For $a+b=k$, the functor $m^R$ of \cref{prop:restriction-cycles} induces a map from its part $k$ to the tensor product of its parts $a$ and $b$, where $m^R$ is the identity if $a=0$ or $b=0$.
We write $\Tr(m^R)$ for the sum of these maps over all $(a,b)$.

\begin{theorem}\label{thm:mackey-trace}
For all $x$ and $y$ in the trace of one slope,
\[
\Tr(m^R)(x*y)=\Tr(m^R)(x)*\Tr(m^R)(y),
\]
where $(x'\otimes x'')*(y'\otimes y'')=(-1)^{\lvert x''\rvert\lvert y'\rvert}(x'*y')\otimes(x''*y'')$.
So the trace of one slope is a graded commutative and connected bialgebra, in all degrees.
\end{theorem}

\begin{proof}
Coassociativity holds, because adjoints of composites are composites of adjoints.
We show the formula by induction on the rank $n$ of $x*y$, for all $\varphi$ at once.
Let $X$ be the difference of the two sides in the summand for the ranks $n_1$ and $n_2$ with $n_1,n_2\ge1$.
All maps are linear over $R_n$.

As in Step 1 of the proof of \cref{thm:spec-structure}, \cref{prop:spec-completion}~\ref{it:comp-iso} and the induction show that $X$ is supported at points of $\dual E^{n_1}/S_{n_1}\times\dual E^{n_2}/S_{n_2}$ over the points $n\alpha$ with $\varphi\alpha=\alpha$, that is, at points $(n_1\alpha,n_2\alpha)$.
If $\tau=2$, then the associated graded space of the target consists of summands with at least two cycles.
By Step 3 of that proof, it has no nonzero elements with this support, and $X=0$.

Let $\tau\ne2$.
By \cref{lem:spec-isolated}, it suffices that the value of $X$ at each $\alpha$ is zero.
We show that the value of $\Tr(m^R)(x)$ is the leading coefficient of that of $x$.
Let $\cF$ be a nilpotent object of the window for the linear model, and let $L$ be the group with blocks of the sizes $n_1$ and $n_2$.
We use the cocharacter $\theta$ of \cref{lem:restriction} with the entries $0$ and $-1$.
As in the proof of \cref{prop:growth}, the restriction $\cF_0$, as a module over $\Lambda(\mathfrak h^*)$, is the same for $\cF$ and for the restriction of $\cF$ to $L$.
So all weights of $\theta$ on it satisfy \eqref{eq:window-condition}.
Let $\mu=e_0/r_0$.
The function $x(z,\zeta,u)$ grows at most like $s^{\mu n_2}$ if the last $n_2$ of the $z_i$ are multiplied by $s\to\infty$, and the limit
\[
\lim_{s\to\infty}s^{-\mu n_2}\,x(z_1,\dots,z_{n_1},sz_{n_1+1},\dots,sz_n,\zeta,u)
\]
is given by the part of the largest weight.
By \cref{lem:restriction}, $m^R(\cF)$ is this part, tensored with $\det(\mathfrak n)^{-1}[-N]$, where $N=n_1n_2$.
The character $\det(\mathfrak n)$ has the value $\prod_{i\le n_1<l}z_l/z_i$ at $z^{-1}$.
Hence the twist and the shift cancel the leading term $(-1)^N\prod_{i\le n_1<l}z_l/z_i$ of $\Delta_n(z)\Delta_{n_1}(z)^{-1}\Delta_{n_2}(z)^{-1}$.
So the limit is the value of $\Tr(m^R)(x)$ in the two groups of variables.

Since $\omega(s)$ tends to $1$ for $s\to0$ and for $s\to\infty$, the limit of a shuffle product is the sum over the decompositions of the two groups of variables of the products of the limits.
The factors $\omega(z_i/z_l)$ with $i$ and $l$ in one of the two groups remain, and they belong to the products in the two factors.
The sign comes from the exchange of the odd variables.
Hence $X$ has the value zero.
\end{proof}

\begin{corollary}\label{cor:canonical-lifts}
Let $H$ be the trace of one slope, as a bialgebra, and let $H_+$ be its part with $k\ge1$.
The logarithm of the identity for the convolution product is a projection of $H_+$ with the kernel $H_+*H_+$.
Its images $L$ for the different slopes give a canonical isomorphism of $\Sym(\bigoplus L)$ with $\bigoplus_n\Vspec_n$.
\end{corollary}

\begin{proof}
Let $\pi$ be this logarithm, which is a finite sum on every element, because $H$ is connected.
Since $H$ is graded commutative, the convolution powers of the identity are homomorphisms of algebras.
The $i$-th power is $\exp(i\pi)$, and it is a polynomial in $i$ on every element.
So $\exp(s\pi)$ is a homomorphism for all $s\in\C$, and its derivative at $s=0$ shows that $\pi$ vanishes on $H_+*H_+$.
Moreover, $\pi$ differs from the identity on $H_+$ by products of elements of $H_+$.
So $\pi^2=\pi$, and the kernel is $H_+*H_+$.
The image is a complement of the products in $H$, and the claim follows from \cref{thm:spec-structure}~\ref{it:spec-sym}.
\end{proof}

\Cref{sec:all-degrees} does not use these lifts.

\subsection{Sectors that are generated by twists}\label{subsec:spec-trace-two}

If $\tau=2$, then the twists generate all sectors from their parts of degree zero.
We determine the families of loops there.

For a family of closed braids in the class of $\gamma t^j$ with the connected parameter space $Z$, let $[\gamma t^j]$ be the component of $\mathrm{Map}(M,BU(1))$ that is dual to $\gamma t^j$.
As on the automorphic side, the class of the family in $H_\bullet(\mathrm{Map}(M,BU(1)))$ is the product of $[\gamma t^j]$ and an element $\alpha_Z\in\cS_\varphi$.
For $c'\in K_1$, let $\kappa_{c'}=\kappa(\lambda)$ be the element for which $\mathrm{PD}(\kappa(\lambda))$ is given by the class in $H_2(M)$ that $t$ sweeps out when it is moved along $c'$.

\begin{proposition}\label{prop:spec-trace-two}
Let $r\ge1$, and let $r=1$ or $\tau=2$.
Then $Q^{\mathrm{spec}}_{r,e}=\cS_\varphi\otimes Q^{\mathrm{spec},0}_{r,e}$ for all $e$.
\begin{enumerate}
\item\label{it:tt-formula} Let $j\ge1$ with $K_j\ne0$, and let $Z$ be a parameter space as in \cref{def:derived-functions}. For $a\in\cS_\varphi$ and $q\in Q^{\mathrm{spec},0}_{r,e}$,
\[
T^{(j)}_{\gamma,Z}(aq)=(-1)^{\lvert a\rvert\dim Z}\,a\,m_{1/r}(\alpha_Z)\,\tr\rho(\gamma t^j)\,q\in Q^{\mathrm{spec}}_{r,e+j} .
\]
\item\label{it:tt-classes} Let $\tau=2$. For the circle of a translation $c'\in K_1\cap\Z^2$, $\alpha_Z=j\kappa_{c'}\pm\langle\gamma,c'\rangle\zeta$. If $\varphi=1$ and $Z=E$, then $\alpha_Z\equiv\pm j^2\kappa_{c_1'}\kappa_{c_2'}$ modulo $u$ and $\zeta$, where $c'_1,c'_2$ is a basis of $\Z^2$. The signs depend only on the orientations, and $\alpha_Z$ is the element in \cref{lem:rank-one-families}.
\item\label{it:tt-loops} If $\tau=2$, $\varphi\alpha=\alpha$ and $j\ne0$, then near $r\alpha$, $\tr\rho(\gamma t^j)$ sends the class of $\varsigma_{r,e}\bq_{r,e}(f)$ to that of $\varsigma_{r,e+j}\bq_{r,e+j}(f')$ with $f'(\chi)=r\chi(\gamma)f(\chi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first claim is \cref{thm:spec-structure}~\ref{it:spec-twists}, since $K_k=K_1$ for all $k=\gcd(r,e)$.

\ref{it:tt-formula} The functions commute in the graded sense, and we may assume that $a=1$.
The coaction $\coact$ is defined on the sectors, because it is multiplicative.
Let $y=T^{(j)}_{\gamma,Z}q$.
By \cref{lem:coaction}~\ref{it:co-family}, the component of $\coact(y)$ in $\cS_\varphi\otimes Q^{\mathrm{spec},0}_{r,e+j}$ is $\alpha_Z\otimes\tr\rho(\gamma t^j)q$.
Here, the image in $\cS_\varphi$ of the function of the family in rank one is $\alpha_Z$ by \cref{lem:rank-one}~\ref{it:one-families}.
On the other hand, for $a'\in\cS_\varphi$ and $q'\in Q^{\mathrm{spec},0}_{r,e+j}$, \cref{lem:coaction}~\ref{it:co-twist} shows that this component of $\coact(a'q')$ is $m_r(a')\otimes q'$.
So an element of $\cS_\varphi\otimes Q^{\mathrm{spec},0}_{r,e+j}$ is determined by this component, and $y=m_{1/r}(\alpha_Z)\tr\rho(\gamma t^j)q$.

\ref{it:tt-classes} By \eqref{eq:pd}, $\mathrm{PD}(\alpha_Z)$ for a circle is the element of degree $-1$ given by the class in $H_2(M)$ of the torus that the loop sweeps out.
This class is additive in the loop.
A loop in the class of $t^j$ contributes $j$ times the class for $t$, and the loop $\gamma$ in the fiber contributes $\langle\gamma,c'\rangle[E]$ up to the orientation.
The class $[E]$ is dual to the generator of $H^1(S^1)$, which gives $\zeta$.
For $Z=E$, the exponent in \eqref{eq:pd} has a component in $H^2(E)$, which gives a multiple of $u$, and a component in $H^1(E)$.
The square of the latter gives the product of the elements for the two circles, up to a sign.

\ref{it:tt-loops} Since $\tau=2$, all $\dual E^{\varphi^k}$ agree with $\dual E^\varphi$ near $\alpha$.
So the sectors of degree zero near $r\alpha$ consist of functions near $\alpha$ on this group, and they are determined by their values at the characters $\chi$ fixed by $\varphi$.
At $\chi$, \cref{lem:evaluation}~\ref{it:ev-operators} and~\ref{it:ev-generators} reduce the claim to the formula in \cref{thm:local-algebra}~\ref{it:alg-der}.
\end{proof}
\section{The comparison in all degrees}\label{sec:all-degrees}

In this section, we prove \cref{thm:all-degrees} for every $\varphi\in\SL_2(\Z)$.
On both sides, the twists and the operators along families of closed braids generate all classes from classes of degree zero.
So there is at most one extension of $\Theta^0$, and it is well defined if the two sides have the same relations.
We compare the relations at the points of the coarse space that $\varphi$ fixes.
The work lies at the points where one orbit of characters occurs, possibly with a multiplicity.

\subsection{The operators on the two sides}\label{subsec:operator-algebra}

We use the notation of \cref{sec:negative-automorphic,sec:negative-spectral}.
Let $\opalg$ be the free graded algebra on the symbols in \cref{tab:operators}.
It acts on both sides, and \emph{intertwining} in \cref{thm:all-degrees} means linearity over $\opalg$.
For $T^{(k)}_{\gamma,Z}$, $Z$ is a homogeneous element of $\Lambda[K_k]$.
It is $1$, the circle of the translations along some $c'\in K_k\cap\Z^2$, or the surface $E$ if $\varphi^k=1$, up to linear combinations, and $T^{(k)}_{\gamma,1}=T_{k,\gamma}$.
As in the theorem, families of positive dimension consist of closed curves in the direction of $t$, whose strands may meet, and for $k<0$, we use only $T^{(k)}_{\gamma,1}=T_{k,\gamma}$.
We write $T^{(k)}_{\gamma,Z}(\psi)$ for the operator for a matrix $\psi$ in place of $\varphi$, and similarly for other objects.

\begin{table}[tb]
\centering
\caption{The generators of the algebra of operators and their actions. Here, $m\ne0$, $k\ge1$ with $s_0\mid k$, and $\gamma\in\Z^2$, and $\infty$ divides no integer. The map $\mathrm{PD}$ is that of \cref{lem:rank-one}.}
\label{tab:operators}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Symbol & Degree & Action on $\Vaut_n$ & Action on $\Vspec_n$\\
\midrule
$T_{m,\gamma}$ & $0$ & closed braid in the class of $\gamma t^m$ & $\tr\rho(\gamma t^m)$\\
$S_\gamma$ & $0$ & loop $\gamma$ in the fiber & $\tr\rho(\gamma)$\\
$a\in\cS_\varphi$ & $\le0$ & twist by the family $a$ of line bundles & $\det^*\mathrm{PD}(a)$\\
$T^{(k)}_{\gamma,Z}$ & $-\dim Z$ & closed braid of $\gamma t^k$, moved along $Z$ & function of the same family of loops\\
\bottomrule
\end{tabular}
\end{table}

These symbols cover all families that the theorem allows.
On both sides, the operator of a family depends only on its homology class, and linearly.
On the automorphic side, this is \cref{lem:parameter}, and on the spectral side, the function is the pairing of the image of the fundamental class with a cohomology class on the space of closed paths.
Now, $\cS_\varphi$ is the homology of the identity component of the space of line bundles on $M$.
The group of components is $\Z\oplus A$, and it is generated by the classes of the closed curves $\gamma t$.
The corresponding twists are the operators $\Lambda^n_\gamma$, which are polynomials in the $T_{m,\gamma}$ by \cref{prop:exterior-powers}.
In the same way, the closed curves with $k$ strands that a family can contain, with a first strand, form the space of the paths in $E$ that are closed up by $\varphi^k$.
Its components are indexed by $A_k$, and they are aspherical with the fundamental group $\ker(\varphi^k-1)$ on $\Z^2$.
So the complex homology of a component is $\Lambda[K_k]$, which is given by translations.

By \cref{thm:aut-operators}~\ref{it:op-fiber} on the automorphic side and by the Cayley--Hamilton identity for $\rho(t)$ on the spectral side,
\begin{equation}\label{eq:fiber-loops}
S_\gamma=(\Lambda^n_0)^{-1}\sum_{j=1}^n(-1)^{j-1}T_{j,\gamma}\Lambda^{n-j}_0\qquad\text{in rank }n ,
\end{equation}
where $\Lambda^i_0$ acts on $\Vspec_n$ as the multiplication by $\tr\Lambda^i\rho(t)$.
So the $S_\gamma$ are not needed in the theorem.
We include them because they describe supports.

\subsection{Points of the coarse space}\label{subsec:points}

Let $R_n=\cO(\dual E^n/S_n)$ be the algebra of the functions on the coarse space of $\Loc_n$.
It is generated by the functions $\{\chi_1,\dots,\chi_n\}\mapsto\sum_i\chi_i(\gamma)$, and it acts on the two sides in rank $n$, where these generators act as the $S_\gamma$ (\cref{prop:center} on the automorphic side).
So a map that commutes with the $S_\gamma$ is linear over $R_n$.
Since $S_{\varphi(\gamma)}=S_\gamma$, only the multisets $\mathfrak P=\sum_\orb n_\orb\orb$ that are stable under $\varphi$ occur in the supports.
As in \cref{subsec:aut-support}, $\mathfrak P$ is \emph{mixed} if it contains at least two orbits.
A point $\mathfrak P=r\orb$ with an orbit $\orb$ of length $\nu$ is \emph{good} if $\tau_\nu=2$ or $r=1$, and \emph{isolated} if $\tau_\nu\ne2$ and $r\ge2$.
For fixed $n$, there are finitely many isolated points.
Let $\Delta\subset\dual E^n/S_n$ be the closed set of the points $r\orb$ with $r\nu=n$.
We write $(-)^\wedge_{\mathfrak P}$, or only $(-)^\wedge$, for completions at $\mathfrak P$.

For $n\ge1$, let $\Dec_n$ be the span of the products of elements of smaller positive rank, on either side.
Let $C_n$ be the span of the classes of single cycles of rank $n$ in degree zero, that is, of the $\br{n,e,c}$ on the automorphic side and of the $\bq_{n,e}(f)$ on the spectral side.
\Cref{tab:points} shows what happens at the three kinds of points.

\begin{table}[tb]
\centering
\caption{The points of the coarse space and the argument that is used at each of them in the proof of \cref{thm:all-degrees}. The second and the third column concern a neighborhood of the point.}
\label{tab:points}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Point & Single cycles & Products & Argument\\
\midrule
mixed & none & everything & induction on the rank\\
good & supported on $\Delta$ & none supported on $\Delta$ & equal local forms (\cref{prop:good-points})\\
isolated & supported on $\Delta$ & also supported on $\Delta$ & values at $\orb$ (\cref{lem:spec-support})\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The statements used}\label{subsec:ad-used}

From \cref{sec:negative-automorphic,sec:negative-spectral}, we use the following statements on the automorphic side.
\begin{enumerate}[label=\textup{(NA\arabic*)},leftmargin=*,widest=6]
\item\label{it:ad-aut-structure} \emph{Structure.} The algebra $\bigoplus_n\Vaut_n$ is the graded symmetric algebra on any lifts of the sectors $Q^{\mathrm{aut}}_{n,e}$ (\cref{thm:aut-structure}). With $h=\gcd(n,e)$, the sector has a finite filtration by weights in every degree, with the graded space
\begin{equation}\label{eq:sector}
\bigl(\cO(\dual E^{\varphi^h})\otimes\Lambda[K_h]\bigr)_\varphi\otimes\Lambda[\zeta]\otimes\C[u],
\end{equation}
and $\zeta Q^{\mathrm{aut}}_{n,e}+uQ^{\mathrm{aut}}_{n,e}$, which we denote by $(\zeta,u)Q^{\mathrm{aut}}_{n,e}$, is the part of weight at least $1$. If $K_h=K_1$, then $Q^{\mathrm{aut}}_{n,e}$ is free over $\cS_\varphi$ on its part of degree zero. The traces of the unstable strata consist of products (\cref{subsec:twists}).
\item\label{it:ad-exchange} \emph{Exchange.} The composites of Hecke functors and dual Hecke functors form functors $\mathbf H^J$ with values in local systems on $E^J$. They are equivariant for permutations and compatible with $\varphi$, translations and twists, also where points meet (\cref{thm:exchange}).
\item\label{it:ad-eisenstein} \emph{Induction.} The functor $H_x\circ\Eis$ has a filtration with two pieces, and so has the dual Hecke functor (\cref{prop:hecke-eisenstein}).
\item\label{it:ad-center} \emph{The action of functions.} The symmetric functions act on the identity functor by $f\mapsto z(f)$, compatibly with Hecke functors, twists and induction, and the monodromy of $H_x$ satisfies an equation of degree $n$ (\cref{prop:center}). On semistable bundles, $z(f)$ is the function in \cref{lem:aut-support}~\ref{it:su-value}.
\item\label{it:ad-aut-operators} \emph{Operators.} The rules for products and all commutators of the generators of $\opalg$, $c_1$ and $dc_1$ (\cref{lem:chern-operators,thm:aut-operators}). In particular,
\begin{equation}\label{eq:chern-families}
\begin{gathered}
{}[c_1,T_{k,\gamma}]=[dc_1,T_{k,\gamma}]=[c_1,T^{(k)}_{\gamma,c'}]=0,\quad
[dc_1,T^{(k)}_{\gamma,c'}]=\langle\gamma,c'\rangle T_{k,\gamma},\\
[c_1,T^{(k)}_{\gamma,E}]=k\,T_{k,\gamma},\quad[dc_1,T^{(k)}_{\gamma,E}]=\pm T^{(k)}_{\gamma,\gamma} ,
\end{gathered}
\end{equation}
where the sign does not depend on $\varphi$. They come from a relation of functors: $\mathbf H^k$ changes $c_1(\cE_{x_0})$ by the first Chern class of a line bundle on $E^k$ (\cref{lem:chern-operators}~\ref{it:ch-families}).
\item\label{it:ad-aut-trace-two} \emph{Trace $2$.} If $\tau=2$ or $r=1$, then \eqref{eq:aut-trace-two} gives $T^{(j)}_{\gamma,Z}$ on $Q^{\mathrm{aut}}_{r,e}$. If $\tau=2$, then \cref{lem:translations} and \eqref{eq:translation-function} give the commutators with the translation operators $\transl{c'}$.
\end{enumerate}
On the spectral side, we use the following statements.
\begin{enumerate}[label=\textup{(NS\arabic*)},leftmargin=*,widest=4]
\item\label{it:ad-spec-structure} \emph{Structure and operators.} The statements in \ref{it:ad-aut-structure} on lifts, weights and sectors hold for $\bigoplus_n\Vspec_n$ and $Q^{\mathrm{spec}}_{n,e}$ (\cref{thm:spec-structure}). The generators of $\opalg$ commute in the graded sense and satisfy the same rules for products as on the automorphic side (\cref{thm:spec-operators}).
\item\label{it:ad-spec-local} \emph{Localization.} Near $r\orb$, the trace for $\varphi$ is that for $\varphi^\nu$ in rank $r$, compatibly with products and functions, and with a description of the sectors modulo $(\zeta,u)$ (\cref{prop:spec-completion}).
\item\label{it:ad-spec-trace-two} \emph{Trace $2$.} If $\tau=2$ or $r=1$, then $T^{(j)}_{\gamma,Z}$ is given on $Q^{\mathrm{spec}}_{r,e}$ by the same formula as on the automorphic side, with the same elements $\alpha_Z$ (\cref{prop:spec-trace-two}).
\item\label{it:ad-spec-values} \emph{Values.} Elements of $\Vspec_n$ have values at the orbits $\orb$ with $\tau_\nu\ne2$ (\cref{prop:spec-values}), and \cref{lem:spec-support} relates them to supports.
\end{enumerate}
We omit the upper indices $\mathrm{aut}$ and $\mathrm{spec}$ in statements that hold on both sides.

\begin{lemma}\label{lem:points}
The following statements hold on both sides.
\begin{enumerate}
\item\label{it:pt-mixed} Near a mixed point, $C_n=0$, and every element of rank $n$ lies in $\Dec_n$.
\item\label{it:pt-good} Near a good point, $\Dec_n$ has no nonzero element that is supported on $\Delta$.
\item\label{it:pt-isolated} Let $r\orb$ be isolated. Let $G_\orb$ be the span of the elements of degree zero in all $C_d$ that are supported at a multiple of $\orb$ and have types $(d,e)$ for which $\dual E^{\varphi^{\gcd(d,e)}}$ is finite. Every element of rank $n$ that is supported at $r\orb$ lies in the subalgebra generated by $\cS_\varphi G_\orb$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is contained in \cref{lem:aut-support,lem:spec-support}.
In \ref{it:pt-isolated}, $\dual E^{\varphi^k}$ with $k=\gcd(d,e)$ is finite if and only if $\tau_k\ne2$, so that $G_\orb$ is the space that is used in both lemmas.
For $C_n$ near a mixed point, we use that $C_n$ is supported on $\Delta$, by the formula for $S_\gamma\br{n,e,c}$ in \cref{lem:aut-support}~\ref{it:su-sector} and by \cref{lem:evaluation}.
\end{proof}

By \eqref{eq:theta}, $\Theta^0$ maps $C_n$ onto $C_n$ and the part of degree zero of $\Dec_n$ onto that of $\Dec_n$, and in degree zero, the part of rank $n$ is the direct sum of these two.
By \cref{prop:explicit} and \eqref{eq:fiber-loops}, $\Theta^0$ commutes with all $T_{m,\gamma}$ and $S_\gamma$.

\subsection{Traces, supports and insertions}\label{subsec:ad-traces}

The comparison at a good point takes place in a completion.
To connect completions with categories, we use objects with support.
With the notation $\mathcal C\langle f\rangle$ and $R\Gamma_f$ of \cref{subsec:local-model}, \cref{lem:spec-trace-support} gives $\Tr(\varphi;\mathcal C\langle f\rangle)=R\Gamma_f\Tr(\varphi;\mathcal C)$.
Suppose that the $f_i$ generate a maximal ideal of a noetherian ring over which the cohomology of $\Tr(\varphi;\mathcal C)$ is finitely generated in every degree.
Then $R\Gamma_f\Tr(\varphi;\mathcal C)$ and $\Tr(\varphi;\mathcal C)$ have the same derived completion, whose cohomology is the completion of $H^\bullet\Tr(\varphi;\mathcal C)$ \cite[Tags~0A6W and~0A06]{Stacks}.

The first of two general statements allows us to pass from a functor on $\mathcal C\langle f\rangle$ to a module over a complete ring.

\begin{lemma}\label{lem:torsion-functors}
Let $\Lambda$ be an algebra without cohomology in positive degrees, $f_1,\dots,f_q$ commuting endomorphisms of the identity of $\mathcal C=\Lambda\text{-mod}$, and $B$ a complete regular local ring with the maximal ideal $\mathfrak m$.
Consider the $\Lambda\otimes B$-modules $Y$ that are perfect over $B$ and for which $f_i^NH^\bullet(Y)\subset\mathfrak mH^\bullet(Y)$ for some $N$.
Let $G_Y$ be the restriction of $-\otimes_\Lambda Y$ to $\mathcal C\langle f\rangle$.
Then $Y\mapsto G_Y$ is fully faithful on these modules, also for semilinear maps with respect to automorphisms of $\Lambda$ and $B$ that preserve $\mathcal C\langle f\rangle$.
In particular, $Y=0$ if $G_Y=0$.
\end{lemma}

\begin{proof}
The idea is that $Y$ and its torsion part determine each other.
Let $Y^\vee=R\Hom_B(Y,B)$, an object of $\mathcal C$ with an action of $B$, where left and right modules are exchanged.
For compact $X\in\mathcal C$,
\[
\Hom_{\mathcal C}(X,Y^\vee)=R\Hom_B(X\otimes_\Lambda Y,B) .
\]
We show that this complex is derived complete with respect to each $f_i$.
For a perfect complex $Z$ over $B$ on which $f_i$ acts, consider the condition that $f_i$ is nilpotent on the finite-dimensional space $H^\bullet(Z\otimes_B^LB/\mathfrak m)$.
It holds for $Z=Y$.
Indeed, high powers of $f_i$ map $H^\bullet(Y)$ into high powers of $\mathfrak m$ times itself, and by the Artin--Rees lemma, they are zero on the groups $\mathrm{Tor}^B_\bullet(H^\bullet(Y),B/\mathfrak m)$.
The condition passes to shifts, cones and direct summands, and hence to $X\otimes_\Lambda Y$, and it passes to the dual over $B$, and hence to the complex above.
Let $Z$ be a complex that satisfies it.
Then $Z$ is the limit over $l$ of its derived tensor products with the Koszul complexes of the $l$-th powers of a system of parameters of $B$.
These are finite iterated extensions of shifts of direct sums of $Z\otimes_B^LB/\mathfrak m$, so that $f_i$ is nilpotent on them.
Hence $Z$ is derived complete with respect to $f_i$.
It follows that $\Hom_{\mathcal C}(X,Y^\vee)=0$ for every $X\in\mathcal C$ on which some $f_i$ is invertible.
Let $Y^f=R\Gamma_fY^\vee\in\mathcal C\langle f\rangle$.
The cofiber of $Y^f\to Y^\vee$ is built from finitely many objects on each of which some $f_i$ is invertible.
For two modules $Y$ and $Y_1$, we obtain
\begin{equation}\label{eq:torsion-complete}
\Hom_{\mathcal C}(Y_1^\vee,Y^\vee)=\Hom_{\mathcal C}(Y^f_1,Y^\vee)=\Hom_{\mathcal C}(Y^f_1,Y^f) ,
\end{equation}
where the last equality holds because $Y^f_1\in\mathcal C\langle f\rangle$.
The same is true over $B$.

For compact $X\in\mathcal C\langle f\rangle$, $\Hom_{\mathcal C}(X,Y^f)=R\Hom_B(G_Y(X),B)$, and $G_Y(X)$ is perfect over $B$.
So transformations $G_Y\to G_{Y_1}$ are the same as $B$-linear maps $Y^f_1\to Y^f$.
By \eqref{eq:torsion-complete} and duality, they are the same as maps $Y\to Y_1$.
For semilinear maps, we apply this to $Y$ and its twist.
If $G_Y=0$, then the identity of $Y$ is zero.
\end{proof}

The second statement says that insertions of negative degree do not contribute to a linear form with values in the trace of a regular ring.
We use filtered complexes, that is, decreasing filtrations indexed by $\Z$, with the convolution product.

\begin{lemma}\label{lem:insertions}
Let $\Lambda$ be an algebra without cohomology in positive degrees with an action of $\varphi$, and let $B$ be a regular noetherian ring with an automorphism $\vartheta$.
Let $G\colon\Lambda\text{-mod}\to B\text{-mod}$ be a functor that preserves colimits and compact objects, with an isomorphism $\beta\colon G\varphi\simeq\vartheta G$.
\begin{enumerate}
\item\label{it:ins-negative} For $i\ge1$ and $\theta\in H^{-i}\End(G)$, the map $\Tr(\varphi;\Lambda\text{-mod})\to\Tr(\vartheta;B\text{-mod})$ that is defined by $G$ and $\theta\beta$ is zero.
\item\label{it:ins-product} Let $\Lambda=A\otimes\Lambda_1$ with $A$ in degree zero, and let $a\in HH^i(A)$ with $i\ge1$. Then \ref{it:ins-negative} also holds for $a\theta$ in place of $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a complex $Y$, let $\mathsf fY$ be the filtered complex with the steps $\mathrm{Fil}^w\mathsf fY=\tau^{\le-w}Y$.
The functor $\mathsf f$ is lax symmetric monoidal.
Indeed, the constant filtration is the right adjoint of the passage to the underlying complex.
The filtered complexes with $\mathrm{Fil}^w$ in degrees $\le-w$ are closed under colimits and products and contain the unit.
The right adjoint of their inclusion truncates each step.
Both right adjoints are lax symmetric monoidal, and $\mathsf f$ is their composite.

\ref{it:ins-negative} The functor $G$ is $-\otimes_\Lambda Y$ for the module $Y=G(\Lambda)$ over $\Lambda\otimes B$, which is perfect over $B$.
So $\mathsf f\Lambda$ is a filtered algebra with an action of $\varphi$, $\mathsf fB$ is $B$ with the trivial filtration, and $\mathsf fY$ is a module over both, compatible with $\beta$.
The module $\mathsf fY$ is a finite iterated extension of the objects $H^b(Y)[-b]$ with one step.
These are perfect over $B$ up to a shift of the filtration, since $B$ is regular.
Hence $\mathsf fY$ is dualizable over $\mathsf fB$.
By the functoriality of traces for categories that are linear over filtered complexes \cite[Theorem~1.7 and Section~4.4]{HSS17}, we obtain a filtered map from the Hochschild complex of $\mathsf f\Lambda$ twisted by $\varphi$ to that of $\mathsf fB$ twisted by $\vartheta$.
Its underlying map is the trace of $G$, because the passage to the underlying complex is symmetric monoidal.
Since $\Lambda$ has no cohomology in positive degrees, $\mathrm{Fil}^0$ of the source is the whole complex.
On the target, $\mathrm{Fil}^w=0$ for $w>0$.

The element $\theta$ is a map $Y\to Y[-i]$ of modules.
Since $\tau^{\le-w}(Y[-i])=(\tau^{\le-w-i}Y)[-i]$, the map $\mathsf f\theta$ raises the filtration by $i$.
So the trace defined by $\theta\beta$ maps $\mathrm{Fil}^0$, which is everything, to $\mathrm{Fil}^i=0$.

\ref{it:ins-product} The class $a$ is a map $A\to A[i]$ of $A$-bimodules, and $\mathsf fA$ is $A$ with the trivial filtration.
Hence $a$ acts on $\mathsf fY$ by a map to $(\mathsf fY)[i]$ that preserves the filtration, and $a\theta$ raises it by $i$.
\end{proof}

\subsection{The sectors at one orbit}\label{subsec:one-orbit}

Let $\mathfrak P=r\orb$ with $\orb=\{\chi_0,\dots,\chi_{\nu-1}\}$ and $\chi_s=\chi_0\circ\varphi^s$.
We put $n=r\nu$ and $\psi=\varphi^\nu$.
For a semistable stack, we write
\[
\Css_{n,e}=\Shv_{\cN}(\Bun^{\mathrm{ss}}_{n,e}),\qquad\Vss{n,e}(\varphi)=H^\bullet\Tr(\varphi;\Css_{n,e}) .
\]
Let $h=\gcd(n,e)$.
By \cref{thm:generator}, $\Css_{n,e}$ is the category of modules over $\Lambda_h$, and $H^0(\Lambda_h)=\C[W_h]$.
The filtration by weights on $\Vss{n,e}(\varphi)$ comes from the truncations of $\Lambda_h$ (\cref{subsec:semistable-filtration}).
We show that near $\mathfrak P$, the sectors for $\varphi$ in rank $n$ are those for $\psi$ in rank $r$.

\begin{proposition}\label{prop:local-sectors}
Let $\mathfrak P=r\orb$ be as above, and let $e\in\Z$.
\begin{enumerate}
\item\label{it:ls-trace} On the automorphic side, $\Vss{n,e}(\varphi)^\wedge_{\mathfrak P}=0$ if $\nu\nmid e$. If $e=\nu e'$, then there is an isomorphism $\Vss{n,e}(\varphi)^\wedge_{\mathfrak P}\simeq\Vss{r,e'}(\psi)^\wedge_{r\chi_0}$.
\item\label{it:ls-sector} Let $\mathfrak P$ be good. On both sides, $Q_{n,e}(\varphi)^\wedge_{\mathfrak P}=0$ if $\nu\nmid e$, and if $e=\nu e'$, there is an isomorphism
\begin{equation}\label{eq:local-sector}
Q_{n,e}(\varphi)^\wedge_{\mathfrak P}\simeq Q_{r,e'}(\psi)^\wedge_{r\chi_0} .
\end{equation}
On the automorphic side, it is induced by that in \ref{it:ls-trace}.
\end{enumerate}
The isomorphisms carry $S_\gamma$ to $\sum_sS_{\varphi^s(\gamma)}$, and they are compatible with the pull-back $\cS_\varphi\to\cS_\psi$ of line bundles to the mapping torus of $\psi$.
\end{proposition}

On the spectral side, \ref{it:ls-sector} is \cref{prop:spec-completion}~\ref{it:comp-functions} and~\ref{it:comp-sector}.
In the rest of this subsection, we prove the automorphic statements.
At isolated points, \ref{it:ls-trace} does not say how products correspond, and we do not need this.

\begin{proof}[Proof of \cref{prop:local-sectors}~\ref{it:ls-trace}]
\emph{Step 1: the category.}
Let $\Css_{n,e}\langle\mathfrak P\rangle\subset\Css_{n,e}$ be the subcategory of the objects on which the ideal of $\mathfrak P$ in $R_n$ acts locally nilpotently.
It is generated by compact objects, and $\varphi$ preserves it.
A semistable bundle of this type has $h$ stable blocks with characters $\chi'_1,\dots,\chi'_h$, and the corresponding point is $\frac nh\sum_i\chi'_i$ by \ref{it:ad-center}.
If this is $\mathfrak P$, then every $\chi_s$ occurs $h/\nu$ times.
So the category is zero unless $\nu\mid h$, that is, $\nu\mid e$.
Let $e=\nu e'$, and let $L=\GL_r^\nu$.
We claim that parabolic induction
\[
\Ind_P\colon\bigotimes_{s<\nu}\Css_{r,e'}\langle r\chi_s\rangle\longrightarrow\Css_{n,e}\langle\mathfrak P\rangle
\]
is an equivalence, where $P$ stands for an order of the factors.
In the notation of \cref{subsec:semistable-filtration}, $\Ind_P=\Ind_L$ has the right adjoint $\mathrm{Res}_L=q_*p^!$.
By \cref{lem:aut-mackey}, $\mathrm{Res}_L\Ind_L$ has a finite filtration, whose pieces are indexed by the matrices of the ranks of the intersections of two flags.
By \ref{it:ad-center}, a piece distributes the characters over the factors according to this matrix.
Apply it to an object with the characters $(r\chi_0,\dots,r\chi_{\nu-1})$.
Since the $\chi_s$ are different, only the diagonal matrix gives an object with the same characters in the same factors.
Objects with different characters have no morphisms in any degree, so that the filtration splits.
Let $\mathrm{pr}$ be the projection to the part with the characters $(r\chi_0,\dots,r\chi_{\nu-1})$.
The stratum of the diagonal matrix is the locus where the two flags agree, which is closed, because $p$ is proper and representable.
The unit of the adjunction is the composite
\[
\mathrm{id}\to q_*q^!\to q_*p^!p_*q^! .
\]
The first map is an isomorphism, as in the proof of \cref{lem:aut-mackey}, and by base change, the second is the inclusion of the piece of the closed stratum.
So the unit $\mathrm{id}\to\mathrm{pr}\,\mathrm{Res}_L\Ind_L$ is an isomorphism, and $\Ind_P$ is fully faithful.

Let $\mathrm{pr}\,\mathrm{Res}_L\cF=0$ for $\cF\in\Css_{n,e}\langle\mathfrak P\rangle$.
By \cref{lem:wreath-algebra}, $\mathrm{Res}_L$ is the restriction of scalars.
So the $\C[W_h]$-module $H^\bullet\Hom(\mathcal G,\cF)$ has no generalized weight for $(\Z^2)^h$ in one order of the characters.
By the action of $S_h$, it has none, and $\cF=0$.
This proves the claim.

\emph{Step 2: the order of the factors.}
Let $P'$ be another order.
The same argument shows that the composite of $\Ind_P$ with the projected right adjoint of $\Ind_{P'}$ consists of one piece, the permutation of the factors.
By adjunction, we obtain isomorphisms
\begin{equation}\label{eq:reordering}
\Ind_P(\boxtimes_sX_s)\simeq\Ind_{P'}(\boxtimes_sX_s)
\end{equation}
that are natural in $X_s\in\Css_{r,e'}\langle r\chi_s\rangle$ and defined over the path of curves.
Twists of the whole bundle, the symmetric elements in \ref{it:ad-center} and $c_1$ act on both sides through the $X_s$, and \eqref{eq:reordering} commutes with them.
We claim nothing about its compatibility with Hecke functors.

\emph{Step 3: the trace.}
We have $\varphi\Ind_P(\boxtimes_sX_s)=\Ind_{P'}(\boxtimes_s\varphi X_s)$, where the order $P'$ is that of $P$ rotated by one step.
With \eqref{eq:reordering}, $\varphi$ becomes the endofunctor $\Phi$ of $\bigotimes_s\Css_{r,e'}\langle r\chi_s\rangle$ that combines $\varphi$ with the cyclic permutation of the factors.
By \cref{lem:cyclic}~\ref{it:cyc-iso}, its trace is that of $\psi$ on $\Css_{r,e'}\langle r\chi_0\rangle$.
By \cref{lem:spec-trace-support}, the two traces are $R\Gamma_f$ of the traces on $\Css_{n,e}$ and $\Css_{r,e'}$, for generators $f$ of the ideals of the two points.
By \cref{lem:aut-support}~\ref{it:su-sector}, the cohomology of these traces is finitely generated over $R_n$ in every degree.
So their completions agree.
By \cref{lem:cyclic}~\ref{it:cyc-endo}, $S_\gamma$ in the factor $s$ acts as $S_{\varphi^s(\gamma)}$.
A twist acts on every factor, which gives the map $\cS_\varphi\to\cS_\psi$.
\end{proof}

For \ref{it:ls-sector}, we have to show that products correspond to products.
A comparison of functors is not enough, because it determines the structure maps for $\varphi$ only up to a unit.
We use two tools that do not see this unit: the operators $c_1$ and $dc_1$, and a linear form.

\begin{lemma}\label{lem:rigidity}
Let $W$ and $W'$ be graded modules over $\Lambda[\zeta]\otimes\C[u]$ with operators $c_1$ and $dc_1$ as in \cref{lem:chern-operators}~\ref{it:ch-kernel}, for the same $n\ge1$.
Let $X\colon W\to W'$ be a linear map that commutes in the graded sense with $\zeta$, $u$, $c_1$ and $dc_1$.
If $X(W)\subset(\zeta,u)W'$, then $X=0$.
\end{lemma}

\begin{proof}
By \eqref{eq:common-kernel}, the common kernel $N_W$ of $c_1$ and $dc_1$ generates $W$, and $N_{W'}\cap(\zeta,u)W'=0$.
Since $X(N_W)\subset N_{W'}$, the claim follows.
\end{proof}

By \ref{it:ad-aut-structure}, the part of weight at least $1$ of $Q_{n,e}$ is $(\zeta,u)Q_{n,e}$.
Next, we construct a linear form that detects the part of weight zero.
Let $e=\nu e'$ and $h=\gcd(n,e)$, and let $\cO_0$ be the completion of the functions on $\dual E^{\varphi^h}$ at $\chi_0$.
Let $\mathfrak P$ be good.
Then $K_h=K_\nu$, since $h=\nu$ for $r=1$, and $\varphi^h$ is a power of the unipotent matrix $\psi$ for $\tr\psi=2$.
So $\cO_0$ is a regular local ring on which $\psi$ acts as the identity, and it does not depend on $e'$.
The part of weight zero of $Q_{n,e}(\varphi)^\wedge_{\mathfrak P}$ is
\begin{equation}\label{eq:weight-zero}
\bigl(\cO(\dual E^{\varphi^h})\otimes\Lambda[K_h]\bigr)_\varphi^\wedge=\cO_0\otimes\Lambda[K_\nu] ,
\end{equation}
by restriction to the germ at $\chi_0$, because $\varphi$ permutes the germs at $\chi_0,\dots,\chi_{\nu-1}$.
Here, we identify coinvariants with invariants by averaging over the group of order $h$ through which $\varphi$ acts.

\begin{lemma}\label{lem:linear-form}
Let $\mathfrak P=r\orb$ be good and $e=\nu e'$.
There are a complete regular local ring $B$ with an automorphism $\vartheta$ and a functor $F\colon\Css_{n,e}\to B\text{-mod}$ that preserves colimits and compact objects, with $F\varphi\simeq\vartheta F$, such that the induced map
\[
\Tr(F)\colon\Vss{n,e}(\varphi)^\wedge_{\mathfrak P}\longrightarrow\cO_0\otimes\Lambda[K_\nu]
\]
kills products and the part of weight at least $1$, and is $h$ times the identification \eqref{eq:weight-zero} on $Q^{\mathrm{aut}}_{n,e}(\varphi)^\wedge_{\mathfrak P}/(\zeta,u)$.
\end{lemma}

\begin{proof}
For $i\in\Z/h$, let $\chi_i=\chi_0\circ\varphi^i$, which is well defined because $\nu\mid h$.
Let $B$ be the completed local ring of $\dual E^h$ at the point $(\chi_i)_{i\in\Z/h}$, and let $(\chi'_i)_{i\in\Z/h}$ be the universal point.
Let $\sigma_0$ be the cyclic permutation $i\mapsto i-1$.
The automorphism $\vartheta$ with $\vartheta(\chi'_i(\gamma))=\chi'_{\sigma_0(i)}(\varphi(\gamma))$ fixes the point.
Let $V=\bigoplus_bB\,\mathbf v_b$, where $b$ runs through the bijections from the set of the $h$ positions to $\Z/h$.
Here, $(\Z^2)^h$ acts on $\mathbf v_b$ through the characters $\chi'_{b(1)},\dots,\chi'_{b(h)}$, and $S_h$ permutes the positions.
This is a module over $H^0(\Lambda_h)=\C[W_h]$, and hence over $\Lambda_h$.
The $\vartheta$-semilinear map $\mathbf v_b\mapsto\mathbf v_{\sigma_0b}$ is compatible with the action of $\varphi$ on $W_h$ in \cref{thm:generator}.
We define $F$ by $F(\mathcal G)=V$.

Since $V$ is in degree zero, $\Tr(F)$ factors through the group algebra, and it kills the part of weight at least $1$.
In the sector of $g\in S_h$, the operators in the Hochschild complex map lines $B\,\mathbf v_b$ to lines, and only closed paths contribute.
A line returns to itself only if $b^{-1}\sigma_0b$ is $g$ or $g^{-1}$, according to the convention, and then $g$ is a full cycle.
So all other sectors, and hence all products, go to zero in all degrees.
For a full cycle, exactly $h$ lines are fixed.

On a fixed line, we obtain the map from the twisted Hochschild homology of $\C[(\Z^2)^h]$ to that of $B$.
We compose it with the map to the version of the latter that is continuous in $B$.
The fixed points of $\vartheta$ near $(\chi_i)$ are the points $(\chi'\circ\varphi^i)_i$ with $\chi'\in\dual E^{\varphi^h}$.
They form a smooth germ, and $\vartheta-1$ has the kernel $K_h$ on the cotangent space $(\C^2)^h$.
So the continuous version is $\cO_0\otimes\Lambda[K_h]=\cO_0\otimes\Lambda[K_\nu]$.
On the class of $f\otimes a$, for a function $f$ on $\dual E^{\varphi^h}$ and $a\in\Lambda[K_h]$, the $h$ lines contribute the restrictions of the $\varphi^i(f\otimes a)$ with $i\in\Z/h$ to the germ at $\chi_0$.
The sum is $h$ times the restriction of the average, which is the image under \eqref{eq:weight-zero}.
\end{proof}

The argument uses only the permutation of the $\mathbf v_b$, and the values $\chi_i$ may be repeated.
By \ref{it:ad-center}, $S_\gamma$ acts on $V$ by the element $\frac nh\sum_i\chi'_i(\gamma)$ of $B$, whose residue is its value at $\mathfrak P$.

\begin{lemma}\label{lem:products-correspond}
Let $\mathfrak P=r\orb$ be good.
The isomorphism in \cref{prop:local-sectors}~\ref{it:ls-trace} maps products in $\Vss{r,e'}(\psi)^\wedge$ to products in $\Vss{n,e}(\varphi)^\wedge$.
\end{lemma}

\begin{proof}
For $r=1$, there are no products in $\Vss{1,e'}(\psi)$.
Let $r\ge2$, so that $\tr\psi=2$.
Near $r\chi_0$, the products are spanned by products of classes of types $(r_1,e_1)$ and $(r_2,e_2)$ of slope $e'/r$ near $r_1\chi_0$ and $r_2\chi_0$, where $r_1+r_2=r$.
We consider
\[
\begin{aligned}
&\textstyle\bigotimes_s\bigl(\Css_{r_1,e_1}\langle r_1\chi_s\rangle\otimes\Css_{r_2,e_2}\langle r_2\chi_s\rangle\bigr)\\
&\qquad\xrightarrow{\ \bigotimes_s\Ind\ }\ \textstyle\bigotimes_s\Css_{r,e'}\langle r\chi_s\rangle\xrightarrow{\ \Ind_P\ }\Css_{n,e}\langle\mathfrak P\rangle ,
\end{aligned}
\]
with $\Phi$ on the first two categories and $\varphi$ on the third.
By \cref{lem:cyclic}~\ref{it:cyc-natural}, the map on traces is the product for $\psi$, followed by the isomorphism of \cref{prop:local-sectors}~\ref{it:ls-trace}.
Let $W$ be the completed trace of $\Phi$ on the first category, and let $X\colon W\to Q^{\mathrm{aut}}_{n,e}(\varphi)^\wedge_{\mathfrak P}$ be the induced map.
We have to show that $X=0$.

\emph{The linear form.}
By transitivity, the composite of the two inductions is the induction from the group $L'$ of block diagonal matrices with the $2\nu$ blocks $(s,1)$ and $(s,2)$ of ranks $r_1$ and $r_2$, and it maps the generator to $\mathcal G$.
So the composite of $\Tr(F)$ and $X$ is given by the module $V$ of \cref{lem:linear-form} over the endomorphism algebra $\Lambda_{L'}$ of the generator for $L'$.
The symmetric functions for $L'$ act on each line $B\,\mathbf v_b$ by elements of $B$, and $V$ is the direct sum of its parts for the different residues.
By \cref{lem:torsion-functors}, only the part with the residues of the first category contributes.
This is
\[
V'=\bigoplus_bB\,\mathbf v_b,\qquad\chi_{b(i)}=\chi_s\text{ for every position }i\text{ in the blocks }(s,1)\text{ and }(s,2).
\]
By \cref{lem:torsion-functors}, the structure map for $\Phi$ is a semilinear automorphism $\beta$ of $V'$.

\emph{The structure map permutes the lines.}
Since $V'$ is in degree zero, $\beta$ is semilinear for $H^0(\Lambda_{L'})$, which is the group algebra of $(\Z^2)^h\rtimes S_{L'}$.
Its automorphism combines $\varphi$ with a permutation $\sigma_L$ of the positions that maps the block $(s,i)$ to the block $(s-1,i)$.
Over the field of fractions of $B$, the lines are the weight spaces of $(\Z^2)^h$, with pairwise different characters, because the $\chi'_i$ are independent.
So $\beta$ maps $B\,\mathbf v_b$ to $B\,\mathbf v_{b'}$ with $b'=\sigma_0b\sigma_L^{-1}$.
Only factors in $B^\times$ remain unknown.

\emph{No line is fixed.}
In the sector of $g\in S_{L'}$, a line $B\,\mathbf v_b$ contributes to the trace only if $b^{-1}\sigma_0b=g\sigma_L$, where $g$ is replaced by its inverse for the other convention.
The right-hand side preserves the set of the positions in the blocks $(s,1)$, $s\in\Z/\nu$, which is neither empty nor everything.
The left-hand side is a cycle of full length.
So no line is fixed, and $\Tr(F)\circ X=0$ in all degrees.
By \cref{lem:linear-form}, $X(W)\subset(\zeta,u)Q^{\mathrm{aut}}_{n,e}(\varphi)^\wedge_{\mathfrak P}$.

\emph{Rigidity.}
The functors above commute with twists of the whole bundle and with $c_1$, which is the sum of the classes of the blocks.
So $X$ commutes with $\zeta$, $u$, $c_1$ and $dc_1$ for bundles of rank $n$, and $X=0$ by \cref{lem:rigidity}.
\end{proof}

\begin{proof}[Proof of \cref{prop:local-sectors}~\ref{it:ls-sector}]
We consider the automorphic side.
If $\nu\nmid e$, then the claim follows from \ref{it:ls-trace}.
Let $e=\nu e'$.
By \cref{lem:products-correspond}, the isomorphism in \ref{it:ls-trace} induces a surjection
\[
\pi\colon Q^{\mathrm{aut}}_{r,e'}(\psi)^\wedge_{r\chi_0}\longrightarrow Q^{\mathrm{aut}}_{n,e}(\varphi)^\wedge_{\mathfrak P} .
\]
It is linear over $R_n$, where $S_\gamma$ acts on the source by the function $r\sum_s\chi\circ\varphi^s(\gamma)$ of $\chi$.
These functions span the functions on $\dual E^{\varphi^h}$ that are invariant under $\varphi$, and the completion of the latter at $\orb$ is $\cO_0$.
So $\pi$ is linear over $\cO_0$.
By \ref{it:ad-aut-structure} for $\psi$, the source is $\cS_\psi$ tensored with its part of degree zero, which is free of rank one over $\cO_0$.
By \eqref{eq:weight-zero} and \ref{it:ad-aut-structure}, the graded space of the target is $\cO_0\otimes\Lambda[K_\nu]\otimes\Lambda[\zeta]\otimes\C[u]$.
Since $\cS_\psi=\Lambda[H^1(M_\psi)]\otimes\C[u]$ for the mapping torus $M_\psi$ of $\psi$, and $H^1(M_\psi;\C)\simeq\C\oplus K_\nu$, source and target are free over $\cO_0$ of the same finite rank in each degree.
So $\pi$ is an isomorphism.
\end{proof}

For the operators, we use the following description of the right-hand side of \eqref{eq:local-sector}.
Let $\mathfrak P$ be good.
For $c'\in K_\nu$, let $\kappa_{c'}\in\cS_\psi$ be as in \cref{lem:rank-one-families} for $\psi$.
We identify $K_\nu$ with the span of the $\kappa_{c'}$, so that $\cS_\psi=\Lambda[K_\nu]\otimes\Lambda[\zeta]\otimes\C[u]$.
For both sides, let
\begin{equation}\label{eq:local-frame}
M_{e'}=Q_{n,\nu e'}(\varphi)^\wedge_{\mathfrak P}=\cS_\psi\otimes\cO_0\cdot\br{r,e',0} ,
\end{equation}
where on the spectral side, the class is its image under the map $\Theta^0$ for $\psi$.
All maps between the $M_{e'}$ that commute with the $S_\gamma$ are linear over $\cO_0$, as in the previous proof.
In this frame, $T_{j,\gamma}(\psi)$ is the multiplication by $r\chi_0(\gamma)$ with the shift $e'\mapsto e'+j$, by \cref{prop:constants}, \cref{lem:automorphic-evaluation} and \ref{it:local-der}, where $\chi_0(\gamma)$ stands for the function $\chi\mapsto\chi(\gamma)$ in $\cO_0$.

On the automorphic side, the operators $c_1$ and $dc_1$ on $M_{e'}$ are those for $\varphi$ in rank $n$.
Since $c_1$ of a sum of blocks is the sum of their classes, \cref{lem:cyclic} identifies them with multiples of the operators for $\psi$ in rank $r$.
They have positive degrees, so that they are zero in degree zero, and they commute with $K_\nu$ by \cref{lem:chern-operators}~\ref{it:ch-twists} for $\psi$.
Under $\cS_\varphi\to\cS_\psi$, $u$ is mapped to $u$ and $\zeta$ to $\nu\zeta$, because the base circle for $\psi$ covers that for $\varphi$ with the degree $\nu$.
By \cref{lem:chern-operators}~\ref{it:ch-twists},
\begin{equation}\label{eq:chern-orbit}
c_1=r\nu\,\partial_u=\nu\,c_1^\psi,\qquad dc_1=r\,\partial_\zeta=dc_1^\psi ,
\end{equation}
where $\zeta$ belongs to $\cS_\psi$, and $c_1^\psi$ and $dc_1^\psi$ are the operators for $\psi$ in rank $r$.

\subsection{Hecke functors near one orbit}\label{subsec:hecke-orbit}

To compare the operators, we decompose the Hecke functors themselves.
Near $r\orb$, a product of $k$ Hecke functors is a direct sum over the words that say which character each point modifies.
The classes of unstable strata are products, and the operators preserve products.
So we need only the components between semistable strata, and on $\Vss{n,e}(\varphi)$, we write $T^{(k)}_{\gamma,Z}$ for the component with values in $\Vss{n,e+k}(\varphi)$.
Let $i$ be the inclusion of $\Bun^{\mathrm{ss}}_{n,e}$ into $\Bun_{n,e}$, for every $e$.
For a finite set $I$ with $k$ elements, we put
\[
\mathbf T_I=i^*\,\mathbf H^I\,i_!\colon\Css_{n,e}\longrightarrow\Css_{n,e+k}\otimes\Loc(E^I) ,
\]
where $\Loc(E^I)$ is the category of modules over $\C[\pi_1(E^I)]$.
For a word $w\colon I\to\Z/\nu$, let $\chi_w$ be the character $(\chi_{w(i)})_{i\in I}$ of $\pi_1(E^I)=(\Z^2)^I$.

\begin{proposition}\label{prop:words}
Let $\mathfrak P=r\orb$, $n=r\nu$ and $e=\nu e'$.
\begin{enumerate}
\item\label{it:words-compact} The functor $\mathbf T_I$ preserves colimits and compact objects. Its restriction to $\Css_{n,e}\langle\mathfrak P\rangle$ has values in the category $\Css_{n,e+k}\langle\mathfrak P\rangle\otimes\Loc(E^I)$.
\item\label{it:words-split} On $\Css_{n,e}\langle\mathfrak P\rangle$, there is a canonical decomposition $\mathbf T_I=\bigoplus_w\mathbf T_w$ over the words, where $\mathbf T_w$ has values in the local systems on $E^I$ with the generalized character $\chi_w$.
\item\label{it:words-induction} Let $w$ be a word in which every $s\in\Z/\nu$ occurs $j=k/\nu$ times. For $X_s\in\Css_{r,e'}\langle r\chi_s\rangle$ and every order $P$ of the factors,
\[
\mathbf T_w\Ind_P(\boxtimes_sX_s)\simeq\Ind_P\bigl(\boxtimes_s\mathbf T_{w^{-1}(s)}X_s\bigr)[-jr\nu(\nu-1)] ,
\]
naturally in the $X_s$ and over $E^I$.
\end{enumerate}
\end{proposition}

\begin{proof}
The idea is to move the Hecke functors through $\Eis$ and to use that all steps of the flags have one slope.

\emph{A base change.}
Let $i_L$ be the inclusion of $\prod_s\Bun^{\mathrm{ss}}_{r,e'}$ into $\prod_s\Bun_{r,e'}$.
We claim that
\begin{equation}\label{eq:semistable-base-change}
i^*\Eis(\cF)\simeq\Ind_P(i_L^*\cF),\qquad\Eis(i_{L!}X)\simeq i_!\Ind_P(X)
\end{equation}
for nilpotent $\cF$ on $\prod_s\Bun_{r,e'}$ and $X$ on $\prod_s\Bun^{\mathrm{ss}}_{r,e'}$.
Let $p$ and $q$ be the maps from the stack of flags to the middle term and to the graded pieces.
All pieces have the same slope as the middle term.
So the middle term is semistable if and only if all pieces are, and the preimages of the two semistable stacks under $p$ and $q$ agree.
For $\cF'\in\Css_{n,\nu e'}$, base change gives $q_*p^!i_*\cF'=i_{L*}q_*p^!\cF'$, where $q_*p^!$ on the right is the right adjoint of $\Ind_P$.
By \cref{prop:six-functors,prop:constant-terms}, all sheaves are nilpotent.
Hence
\[
\Hom(i^*\Eis(\cF),\cF')=\Hom(\cF,q_*p^!i_*\cF')=\Hom(\Ind_P(i_L^*\cF),\cF') .
\]
The second formula follows in the same way from $i_L^!q_*p^!=q_*p^!i^!$.

\ref{it:words-compact} The functor $i_!$ is left adjoint to $i^!=i^*$, and $i^*$ is left adjoint to $i_*$, which preserves colimits of nilpotent sheaves.
So $i_!$ and $i^*$ preserve colimits and compact objects, and so do Hecke functors.
This also holds over $E^I$, because $\C[\pi_1(E^I)]$ is smooth, so that a module over it in $\Css_{n,e+k}$ is compact if the underlying object is.
The $S_\gamma$ commute with $\mathbf T_I$.
If $f\in R_n$ vanishes at $\mathfrak P$ and $X\in\Css_{n,e}\langle\mathfrak P\rangle$ is compact, then a power of $f$ is zero on $X$, and hence on $\mathbf T_I(X)$.
Since $\Css_{n,e}\langle\mathfrak P\rangle$ is generated by compact objects, this proves the claim.

\ref{it:words-split} By Step 1 of the proof of \cref{prop:local-sectors}~\ref{it:ls-trace}, the objects $X=\Ind_P(\boxtimes_sX_s)$ with compact $X_s$ generate $\Css_{n,e}\langle\mathfrak P\rangle$.
By \eqref{eq:semistable-base-change}, $i_!X=\Eis(\boxtimes_si_!X_s)$.
We apply \eqref{eq:hecke-eisenstein} for each of the $k$ points and each step of the flag.
So $\mathbf H^Ii_!X$ is a finite iterated extension, functorial in the $X_s$ and over $E^I$, of the objects
\begin{equation}\label{eq:word-piece}
\Eis\bigl(\boxtimes_s\mathbf H^{w^{-1}(s)}i_!X_s\bigr)
\end{equation}
for the words $w$, up to even shifts.

We determine the characters of $\pi_1(E^I)$ on \eqref{eq:word-piece}, which can be done at one point of $E^I$.
Let $\mu_\delta$ be the monodromy of the point $x_i$ along $\delta\in\Z^2$, and let $s=w(i)$.
By \eqref{eq:hecke-equation} in rank $r$, $\sum_{l=0}^r(-1)^lz(\mathbf e_l(\delta))\mu_\delta^{r-l}=0$, where $\mathbf e_l(\delta)$ is the elementary symmetric function of the $r$ elements $\delta$ in $(\Z^2)^r$, and $z(\mathbf e_l(\delta))$ acts through $X_s$.
On the compact object $X_s$, they are the numbers $\binom rl\chi_s(\delta)^l$ plus commuting nilpotent operators.
So $\mu_\delta-\chi_s(\delta)$ is nilpotent on \eqref{eq:word-piece}, which has the generalized character $\chi_w$.
The characters $\chi_w$ are different for different words, since the $\chi_s$ are.
So the iterated extension splits canonically.
The local systems with generalized characters among the $\chi_w$ form a category that is closed under colimits and is the direct sum of the categories for the single $\chi_w$.
This gives the decomposition on all of $\Css_{n,e}\langle\mathfrak P\rangle$, and $\mathbf T_w(X)$ is $i^*$ of \eqref{eq:word-piece}.

\ref{it:words-induction} For this word, every factor $\mathbf H^{w^{-1}(s)}i_!X_s$ lies on $\Bun_{r,e'+j}$.
So \eqref{eq:semistable-base-change} gives the formula without the shift.
A point that modifies the factor with $b$ factors after it contributes the shift by $-2rb$ in \eqref{eq:hecke-eisenstein}.
Each of the $\nu$ factors is modified by $j$ points, and the sum is $-2rj\frac{\nu(\nu-1)}2$.
\end{proof}

The shift is even and is the same for all words in \ref{it:words-induction}, so that it does not affect traces.
We next find the words that contribute to the trace, and we show that the operators determine the contribution of each word.

\begin{lemma}\label{lem:word-operators}
Let $\mathfrak P=r\orb$, $e=\nu e'$ and $k\ge1$.
\begin{enumerate}
\item\label{it:wo-sum} If $\nu\nmid k$, then the operators $T^{(k)}_{\gamma,Z}$ are zero on $\Vss{n,e}(\varphi)^\wedge$. If $k=\nu j$, then $T^{(k)}_{\gamma,Z}=\sum_{s\in\Z/\nu}T^{(k),s}_{\gamma,Z}$, where $T^{(k),s}_{\gamma,Z}$ is the contribution of a word $w_s$ with $w_s(1)=s$ in which every element of $\Z/\nu$ occurs $j$ times.
\item\label{it:wo-nilpotent} Fix a degree of the source and $N\ge1$, and let $\mathfrak p\subset R_n$ be the ideal of $\mathfrak P$. For $\delta\in\Z^2$, let $\sigma_\delta$ be the shift $\gamma\mapsto\gamma+\delta$ on functions of $\gamma\in\Z^2$ with values in the linear maps from this degree of $\Vss{n,e}(\varphi)^\wedge$ to $\Vss{n,e+k}(\varphi)^\wedge/\mathfrak p^N$. Then $\sigma_\delta-\chi_s(\delta)$ is nilpotent on $\gamma\mapsto T^{(k),s}_{\gamma,Z}$, where $\chi_s(\delta)\in\C$ is the value of the character.
\item\label{it:wo-separate} If $\sum_sf_s=0$ for functions $f_s$ such that $\sigma_\delta-\chi_s(\delta)$ is nilpotent on $f_s$ for all $\delta$, then all $f_s$ are zero. The $T^{(k),s}_{\gamma,Z}$ preserve products, and they commute with the $S_\delta$, $\zeta$ and $u$. Each $s$ satisfies the relations \eqref{eq:chern-families} separately.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:wo-sum} The structure map of the trace is an isomorphism $\varphi\mathbf T_I\simeq\mathbf T_I\varphi$ over the automorphism of $E^I$ that combines $\varphi$ with the cyclic permutation of $I=\{1,\dots,k\}$.
It permutes the characters $\chi_w$, and hence the summands $\mathbf T_w$.
A word is fixed if and only if $w(i+1)=w(i)\pm1$ for all $i$ modulo $k$, with one sign that is given by the cyclic order.
This requires $\nu\mid k$, and then there is one such word for every value $s$ of $w(1)$.
By \cref{lem:additive-functors}~\ref{it:add-permuted}, the other words contribute zero.

\ref{it:wo-nilpotent} If the component of the braid is changed by $\delta$ at the first strand, then the monodromy $\mu_\delta$ of $x_1$ is inserted, for every $Z$, since $\pi_1(E^I)$ is commutative.
On $\mathbf T_{w_s}$, the point $x_1$ modifies the factor $s$.
Consider the endomorphism $g=\sum_{l=0}^r(-1)^lz(\mathbf e_l(\delta))\mu_\delta^{r-l}$ of $\mathbf T_{w_s}$, with the $z(\mathbf e_l(\delta))$ of this factor.
It is zero at every point of $E^I$, by the proof of \cref{prop:words}~\ref{it:words-split}.
It need not be zero over $E^I$, because there are endomorphisms in $H^i(E^I)\otimes H^{-i}$ with $i\ge1$.
The endomorphisms of degree zero that vanish at points form an ideal, the part of positive degree for the filtration by the degree in $H^\bullet(E^I)$.
This filtration is multiplicative, and $E^I$ has dimension $2k$, so that $g^{2k+1}=0$.

By \cref{lem:cyclic}~\ref{it:cyc-endo}, the $z(\mathbf e_l(\delta))$ of the factor $s$ act on the completed trace through the coarse ring for $\psi$ at $r\chi_0$, with the values $\binom rl\chi_s(\delta)^l$.
On the graded space for the weights, this ring acts through functions, and in each degree there are finitely many weights.
So modulo $\mathfrak p^N$ and in a fixed degree, the $z(\mathbf e_l(\delta))$ are these numbers plus commuting nilpotent operators.
Hence $g^{2k+1}=0$ implies that $\sigma_\delta-\chi_s(\delta)$ is nilpotent.

\ref{it:wo-separate} Let $\delta_1,\delta_2$ be a basis of $\Z^2$.
The function $f_s$ belongs to the joint generalized eigenspace of $\sigma_{\delta_1}$ and $\sigma_{\delta_2}$ for the pair $(\chi_s(\delta_1),\chi_s(\delta_2))$.
These pairs are different for different $s$, because a character is determined by its values on a basis.
So the $f_s$ are independent.

The projection to one of finitely many joint generalized eigenspaces is a polynomial in $\sigma_{\delta_1}$ and $\sigma_{\delta_2}$.
So for every $N$ and finitely many degrees, there are finitely many $\delta\in\Z^2$ and $a_\delta\in\C$ such that in these degrees and for all $\gamma$,
\[
T^{(k),s}_{\gamma,Z}\equiv\sum_\delta a_\delta\,T^{(k)}_{\gamma+\delta,Z}\quad\text{modulo }\mathfrak p^N .
\]
The operators on the right-hand side preserve products and commute with $S_\delta$, $\zeta$ and $u$ by \ref{it:ad-aut-operators}.
So the same holds on the left-hand side modulo $\mathfrak p^N$, for all $N$.
The completed modules are finitely generated in each degree, so that the submodule of products is closed, and the claim follows.
The relation of functors in \ref{it:ad-aut-operators} is a relation for $\mathbf T_I$ with a class in $H^\bullet(E^I)$, which commutes with the projections to the $\mathbf T_w$.
So \eqref{eq:chern-families} holds for each word.
\end{proof}

One element $\delta$ is not enough in \ref{it:wo-separate}.
For example, if $\varphi$ has order $3$ and $\orb$ consists of the three nontrivial characters of order $2$, then all $\chi_s(\delta)$ are $\pm1$.

By \ref{it:wo-separate}, the $T^{(k),s}_{\gamma,Z}$ act on the modules $M_{e'}$ of \eqref{eq:local-frame} if $\mathfrak P$ is good.
For the linear form of \cref{lem:linear-form}, we need the module that represents it on a word.

\begin{lemma}\label{lem:word-module}
Let $\mathfrak P$ be good, let $\nu\mid e+k$, and let $F\colon\Css_{n,e+k}\to B\text{-mod}$ be the functor of \cref{lem:linear-form}.
For every word $w$, there is a module $Y_w$ over $\Lambda_h\otimes\C[\pi_1(E^I)]\otimes B$ with $h=\gcd(n,e)$ that is perfect over $B$, with natural isomorphisms $X\otimes_{\Lambda_h}Y_w\simeq F(\mathbf T_wX)$ for $X\in\Css_{n,e}\langle\mathfrak P\rangle$.
There is a homomorphism of algebras from the endomorphisms of the functor $\mathbf T_w$ to those of $Y_w$, in all degrees, and it is compatible with structure maps for $\varphi$.
\end{lemma}

\begin{proof}
Let $Y=F(\mathbf T_I\mathcal G)$.
By \cref{prop:words}~\ref{it:words-compact}, it is perfect over $B$, and it represents $F\mathbf T_I$.
The $S_\gamma$ commute with $\mathbf T_I$, so that they act on $H^\bullet(Y)$ through $F$, and the ideal $\mathfrak p$ acts through $\mathfrak m$.
The image of $\C[\pi_1(E^I)]\otimes B$ in $\End_B(H^\bullet(Y))$ is finite over $B$, and hence a finite product of local rings.
Its idempotents lift to $Y$, because an endomorphism of $Y$ that is zero on the finitely many cohomology groups is nilpotent.
So $Y$ is the direct sum of modules that belong to the characters of $\pi_1(E^I)$ on $H^\bullet(Y)$ modulo $\mathfrak m$.
Let $Y_w$ be the summand of $\chi_w$.
On $\Css_{n,e}\langle\mathfrak P\rangle$, only the characters $\chi_w$ occur, by \cref{prop:words}~\ref{it:words-split}.
So the other summands are zero by \cref{lem:torsion-functors}, and $Y_w$ represents $F\mathbf T_w$.
The endomorphisms of $\mathbf T_w$ act on $F\mathbf T_w$, and \cref{lem:torsion-functors} gives the homomorphism.
\end{proof}

\subsection{The operators at a good point}\label{subsec:good-operators}

Let $\mathfrak P=r\orb$ be good and $k=\nu j$.
We compare the operators on the modules $M_{e'}$ with those for $\psi$, which are given by \eqref{eq:aut-trace-two}.

\begin{proposition}\label{prop:good-operators}
On the automorphic side, there are units $a_{e',j}\in\cO_0^\times$ for $e'\in\Z$ and $j\ne0$ that depend neither on $\gamma$ nor on $Z$ such that on $M_{e'}$,
\begin{equation}\label{eq:good-operators}
T^{(\nu j)}_{\gamma,Z}=a_{e',j}\sum_{s<\nu}T^{(j)}_{\varphi^s(\gamma),\,\varphi^s(Z)}(\psi) ,
\end{equation}
where $Z=1$ if $j<0$.
If $\tr\psi=2$, then $T^{(\nu j),s}_{\gamma,Z}=a_{e',j}T^{(j)}_{\varphi^s(\gamma),\varphi^s(Z)}(\psi)$ for every $s$.
On the spectral side, \eqref{eq:good-operators} holds with $1$ in place of $a_{e',j}$.
On both sides, the operators $T^{(k)}_{\gamma,Z}$ with $\nu\nmid k$ are zero near $\mathfrak P$ modulo products.
\end{proposition}

The statements on the spectral side are part of \cref{prop:spec-completion}~\ref{it:comp-functions}.
For the automorphic side, we first control the failure of the operators on a word to commute with translations and twists of single factors.
The twists by $K_\nu\subset\cS_\psi$ and the translations $\transl{c'}$ for $\psi$ act on $M_{e'}$ through \eqref{eq:local-sector}.

\begin{lemma}\label{lem:single-factors}
Let $\mathfrak P=r\orb$ be good with $\tr\psi=2$, and let $k=\nu j$, $\kappa\in K_\nu$ and $c'\in K_\nu\cap\Z^2$.
For all $\gamma$ and $s$, the maps
\begin{gather*}
[\kappa,T^{(k),s}_{\gamma,1}],\qquad[\transl{\varphi^s(c')},T^{(k),s}_{\gamma,1}]-T^{(k),s}_{\gamma,c'},\\
[\transl{\varphi^s(c'_1)},T^{(k),s}_{\gamma,c'_2}]-T^{(k),s}_{\gamma,E}\quad(\psi=1)
\end{gather*}
from $M_{e'}$ to $M_{e'+j}$ have values in $(\zeta,u)M_{e'+j}$, where $c'_1,c'_2$ is a basis of $\Z^2$ with $E=c'_1c'_2$.
\end{lemma}

\begin{proof}
The idea is that the relations hold exactly for a structure map that is built factor by factor, and that the error is an insertion of negative degree, which the linear form does not see.

\emph{The structure map on a word.}
By the proof of \cref{prop:local-sectors}~\ref{it:ls-trace}, we identify $\Css_{n,\nu e'}\langle\mathfrak P\rangle$ with $\bigotimes_s\Css_{r,e'}\langle r\chi_s\rangle$ and $\varphi$ with $\Phi$, and in the same way for $e'+j$.
By \cref{prop:words}~\ref{it:words-induction}, $\mathbf T_{w_s}$ becomes the tensor product over the factors $b\in\Z/\nu$ of the functors $\mathbf T_{w_s^{-1}(b)}$ in rank $r$.
On it, there is the standard structure map $\beta_0$, which is built factor by factor from $\varphi$ and the exchange of the points.
The structure map that comes from $\mathbf T_I$ is $\beta=g\beta_0$ for a unit $g$ in the endomorphisms of degree zero of $\mathbf T_{w_s}$.
We use nothing else about $g$.

\emph{Translations and twists of single factors.}
We consider two cases.
In the first, $X$ is the product over $\Z/\nu$ of the groups $E$, acting on both categories by translations $\mathsf A_x$ of the single factors.
In the second, $X$ is the product of the groups of line bundles of degree zero with a trivialization at the origin $x_0$, acting by twists.
So $X$ is a torus in both cases, and since $\varphi$ fixes $x_0$, it acts on $X$.
These equivalences depend locally constantly on $x\in X$, preserve the spectrum, and commute with $\Phi$ and the corresponding automorphism of $X$.
By \cref{lem:cyclic}~\ref{it:cyc-natural} with the parameter space $X$, the circles in $X$ that are fixed by this automorphism act on $M_{e'}$ as $\transl{c'}$ or as $\kappa$.
For translations, $c'$ is the component of the circle at the factor $0$, to which $\psi$ and $\chi_0$ belong.
Since $\chi_s=\chi_0\circ\varphi^s$ and $\varphi$ acts by push-forward, it maps the factor $s$ to the factor $s-1$.
So the fixed circle with the component $c'$ at the factor $s$ has the component $\varphi^s(c')$ at the factor $0$.
This is the reason for the index of $\transl{\varphi^s(c')}$ in the lemma.
By \eqref{eq:moving-hecke}, applied to each factor, there is an isomorphism
\[
\mathsf A_x\mathbf T_{w_s,y}\simeq\mathbf T_{w_s,y+\iota(x)}\mathsf A_x
\]
of functors with values in local systems on $X\times E^I$ that commutes with $\beta_0$.
Here, $\iota(x)_i=x_{w_s(i)}$ for translations, and $\iota=0$ for twists.
The two sides carry the structure maps with $g$ at $y$ and with $g$ at $y+\iota(x)$.
So these structure maps differ by a unit $1+g'$ that is the identity at $x=0$.

Let $\mathbf T_X$ be the functor $x\mapsto\mathsf A_x\mathbf T_{w_s}$ with values in local systems on $X\times E^I$.
Since the $\mathsf A_x$ are equivalences, its endomorphisms are the cohomology of $X$ with coefficients in the endomorphisms of $\mathbf T_{w_s}$.
The loops of $X$ act on these coefficients through the automorphisms of the identity functors of the two categories that are given by the monodromy of $\mathsf A_x$.
These commute with all endomorphisms of $\mathbf T_{w_s}$, so that the loops act on their cohomology as the identity.
Moreover, $\theta\mapsto\mathsf A_x\theta$ is a homomorphism of algebras from the endomorphisms of $\mathbf T_{w_s}$ to those of $\mathbf T_X$, and the restriction to $x=0$ is a left inverse of it.
So the algebra of the endomorphisms of $\mathbf T_X$ is $H^\bullet(X)$ tensored with that of $\mathbf T_{w_s}$.
The element $g'$ is zero at $x=0$, so that
\[
g'=\sum a\,\theta,\qquad a\in H^i(X),\quad\theta\in H^{-i}\End(\mathbf T_{w_s}),\quad i\ge1 .
\]

\emph{The error.}
The structure map enters the trace linearly.
If $g'=0$, then the three maps of the lemma are zero.
Indeed, the class of a circle $c'$ in $X$ is primitive, and the translation of the strands along it gives the family $c'$ of the braid, or the family $E$ if the strands already move along $c'_2$.
So up to a sign, the maps in the lemma are the values of the map defined by $\mathbf T_X$ and $g'\beta$ on classes of families in $X\times E^I$.

We compose with the linear form $\Tr(F)$ of \cref{lem:linear-form}.
By \cref{lem:word-module}, the functor given by $\mathbf T_X$ and $F$ is represented by $Y_{w_s}$ as a module over $\C[\pi_1(X)]\otimes\C[\pi_1(E^I)]\otimes\Lambda_h\otimes B$, where $\pi_1(X)$ acts by the monodromy of $\mathsf A_x$.
This module is perfect over $B$.
The class $a$ acts through $HH^i(\C[\pi_1(X)])$, and the group algebra is in degree zero.
The element $\theta$ acts through the endomorphism of $Y_{w_s}$ of degree $-i$ that corresponds to it by \cref{lem:word-module}. It commutes with $\pi_1(X)$, because it comes from an endomorphism $\mathsf A_x\theta$ of the whole family.
By \cref{lem:insertions}~\ref{it:ins-product}, every term $a\theta$ of $g'$ gives the zero map on the trace for $\Css_{n,e}$.
By \cref{lem:spec-trace-support}, it gives the zero map on the trace for $\Css_{n,e}\langle\mathfrak P\rangle$, and hence on its completion, because the target is complete.
By \cref{lem:linear-form}, an element of the completed trace on which $\Tr(F)$ vanishes is mapped to $(\zeta,u)M_{e'+j}$.
This proves the claim.
\end{proof}

\begin{proof}[Proof of \cref{prop:good-operators} on the automorphic side]
By \cref{lem:word-operators}~\ref{it:wo-sum}, the operators are zero if $\nu\nmid k$.
For $k<0$, we use the dual functors $H_x^\vee$ and a braid in the class of $(\gamma t^k)^{-1}$.
\Cref{prop:words,lem:word-operators,lem:word-module,lem:single-factors} hold for them with the same proofs, because \ref{it:ad-exchange}, \ref{it:ad-eisenstein} and \ref{it:ad-center} include $H_x^\vee$.
On a word, $H_x^\vee$ has the characters $\chi_s^{-1}$, and the fiber class of the braid changes its sign.
So the shift of $\gamma$ by $\delta$ again has the eigenvalue $\chi_s(\delta)$.

\emph{Step 1: degree zero.}
By \cref{prop:constants} and \eqref{eq:theta}, the coefficient of $\gcd(r,e')P^\orb_{r,e'}$ in the evaluation of $\Theta^0\br{n,\nu e',c}$ is $(-1)^{(\nu-1)r(e'+1)}\sum_s\chi_s(c)$.
By \cref{lem:automorphic-evaluation} and \ref{it:local-der}, $T_{\nu j,\gamma}$ acts there modulo products as $\sum_s\chi_s(\gamma)\partial^\orb_j$, which maps $\gcd(r,e')P^\orb_{r,e'}$ to $r\gcd(r,e'+j)P^\orb_{r,e'+j}$.
For $r=1$, this holds for every $\psi$ by \cref{lem:single-coefficient}.
So near $\orb$, modulo products and on the classes $\br{n,\nu e',c}$, $T_{\nu j,\gamma}$ is the multiplication by
\begin{equation}\label{eq:degree-zero-value}
(-1)^{(\nu-1)rj}\,r\sum_{s<\nu}\chi_s(\gamma)
\end{equation}
with the shift $e'\mapsto e'+j$.
This holds at all characters of $\dual E^{\varphi^h}$ near $\chi_0$, whose orbits have the same length, and hence in $\cO_0$.
The isomorphism \eqref{eq:local-sector} is linear over $\cO_0$.
So it maps $\br{n,\nu e',0}$ to $b_{e'}\br{r,e',0}$ with a unit $b_{e'}\in\cO_0$.
Since $T_{j,\gamma}(\psi)$ is the multiplication by $r\chi_0(\gamma)$, \eqref{eq:good-operators} holds in degree zero for $Z=1$ and
\[
a_{e',j}=(-1)^{(\nu-1)rj}\,b_{e'+j}\,b_{e'}^{-1} .
\]

\emph{Step 2: $r=1$ and $\tr\psi\ne2$.}
Here, $K_\nu=0$ and $\cS_\psi=\Lambda[\zeta]\otimes\C[u]$.
So $T_{k,\gamma}$ is linear over $\cS_\psi$, and \eqref{eq:good-operators} holds for $Z=1$ by Step 1.
Since $\varphi^{\nu j}$ can have trace $2$, there can be families.
The relations \eqref{eq:chern-families} hold for $T^{(k)}_{\gamma,Z}$.
They also hold for the right-hand side of \eqref{eq:good-operators}.
Indeed, \eqref{eq:aut-trace-two} implies them for $\psi$ with the constant $j$, and by \eqref{eq:chern-orbit}, $\nu j=k$ and $\langle\varphi^s(\gamma),\varphi^s(c')\rangle=\langle\gamma,c'\rangle$, these are the relations for $\varphi$.
Let $X$ be the difference of the two sides for $Z=c'$.
It commutes with $\zeta$, $u$, $c_1$ and $dc_1$.
It has degree $-1$, so that it maps $M^0_{e'}$ to $\zeta M^0_{e'+j}$, and hence $M_{e'}$ to $(\zeta,u)M_{e'+j}$.
By \cref{lem:rigidity}, $X=0$.
Now the same argument applies to $Z=E$.

From now on, let $\tr\psi=2$.

\emph{Step 3: one strand for each word.}
For $\kappa\in K_\nu$, the commutator $[\kappa,T^{(k),s}_{\gamma,1}]$ commutes with $\zeta$, $u$, $c_1$ and $dc_1$, because both entries do.
By \cref{lem:single-factors} and \cref{lem:rigidity}, it is zero.
So $T^{(k),s}_{\gamma,1}$ is linear over $\cS_\psi$.
By Step 1, on all of $M_{e'}$ and for all $\gamma$,
\[
\sum_sT^{(k),s}_{\gamma,1}=a_{e',j}\sum_sT_{j,\varphi^s(\gamma)}(\psi) .
\]
As a function of $\gamma$, $T_{j,\varphi^s(\gamma)}(\psi)$ is the multiplication by $\chi_s(\gamma)\in\cO_0$ composed with a fixed map.
So it has the property in \cref{lem:word-operators}~\ref{it:wo-nilpotent} for $s$.
By \cref{lem:word-operators}~\ref{it:wo-separate}, modulo every power of the maximal ideal of $\cO_0$ and in each degree, $T^{(k),s}_{\gamma,1}=a_{e',j}T_{j,\varphi^s(\gamma)}(\psi)$ for every $s$.

\emph{Step 4: circles.}
Let $X=T^{(k),s}_{\gamma,c'}-a_{e',j}T^{(j)}_{\varphi^s(\gamma),\varphi^s(c')}(\psi)$.
By \cref{lem:translations}~\ref{it:tr-families} for $\psi$ and Step 3,
\[
X=\bigl(T^{(k),s}_{\gamma,c'}-[\transl{\varphi^s(c')},T^{(k),s}_{\gamma,1}]\bigr)+[\transl{\varphi^s(c')},a_{e',j}]\,T_{j,\varphi^s(\gamma)}(\psi) .
\]
The first term has values in $(\zeta,u)M_{e'+j}$ by \cref{lem:single-factors}, and the second by \eqref{eq:translation-function}.
Both terms of $X$ satisfy \eqref{eq:chern-families}, by \cref{lem:word-operators}~\ref{it:wo-separate} and as in Step 2.
With Step 3, it follows that $X$ commutes with $c_1$ and $dc_1$, and it commutes with $\zeta$ and $u$.
So $X=0$.

\emph{Step 5: the surface.}
Let $\psi=1$ and $X=T^{(k),s}_{\gamma,E}-a_{e',j}T^{(j)}_{\varphi^s(\gamma),E}(\psi)$.
The argument is that of Step 4, with the second formula in \cref{lem:translations}~\ref{it:tr-families} and with the third map in \cref{lem:single-factors}.
By Step 4, the commutators of the two terms of $X$ with $dc_1$ agree, since they are given by the families in the direction of $\gamma$.
So $X=0$.
\end{proof}

The relations \eqref{eq:chern-families} are needed here.
A unit in the endomorphisms of $\mathbf T_{w_s}$, for example a multiple of a monodromy $\mu_\delta$, can change the families and not the operators for a point.

\subsection{The comparison at a good point}\label{subsec:good-comparison}

The units in \cref{prop:good-operators} cancel, because $\Theta^0$ contains the same units.

\begin{proposition}\label{prop:good-points}
Let $\mathfrak P$ be good.
There is an isomorphism $\theta_{\mathfrak P}$ from $\bigoplus_eQ^{\mathrm{aut}}_{n,e}(\varphi)^\wedge_{\mathfrak P}$ to $\bigoplus_eQ^{\mathrm{spec}}_{n,e}(\varphi)^\wedge_{\mathfrak P}$ that commutes with $\opalg$ and agrees with $\Theta^0$ in degree zero.
Consequently, for $o_i\in\opalg$ and $y_i\in C_n^{\mathrm{aut}}$, the element $\sum_io_iy_i$ is a product near $\mathfrak P$ if and only if $\sum_io_i\Theta^0(y_i)$ is.
\end{proposition}

Here, an element $x$ of rank $n$ \emph{is a product near} $\mathfrak P$ if $fx\in\Dec_n$ for some $f\in R_n$ with $f(\mathfrak P)\ne0$.

\begin{proof}
Both completions are $\bigoplus_{e'}M_{e'}$ with the modules \eqref{eq:local-frame}.
Let $\theta'$ be the isomorphism between them that is linear over $\cS_\psi$ and is the map $\Theta^0$ for $\psi$ in degree zero.
It is linear over $\cO_0$.
By \eqref{eq:aut-trace-two} and \cref{prop:spec-trace-two}~\ref{it:tt-formula}, it commutes with all $T^{(j)}_{\gamma,Z}(\psi)$.

On $M_{e'}^0$, we have $\Theta^0=\theta'\circ b'_{e'}$ for a unit $b'_{e'}\in\cO_0$, because $\Theta^0$ commutes with the $S_\gamma$.
Both $\Theta^0$ and $\theta'$ intertwine the operators of degree zero for $\varphi$ and for $\psi$, respectively.
By \eqref{eq:good-operators} on both sides,
\[
b'_{e'+j}\,a_{e',j}\sum_sT_{j,\varphi^s(\gamma)}(\psi)=\sum_sT_{j,\varphi^s(\gamma)}(\psi)\,b'_{e'}\qquad\text{on }M^0_{e'} .
\]
For $\gamma=0$, the sum is not zero.
Hence $b'_{e'+j}a_{e',j}=b'_{e'}$.

We put $\theta_{\mathfrak P}=\theta'\circ b'_{e'}$ on all of $M_{e'}$.
It commutes with twists and with the $S_\gamma$.
By \eqref{eq:aut-trace-two}, the $T^{(j)}_{\gamma,Z}(\psi)$ are linear over $\cO_0$.
So on $M_{e'}$,
\[
\theta_{\mathfrak P}T^{(\nu j)}_{\gamma,Z}=\theta'\,b'_{e'+j}\,a_{e',j}\sum_sT^{(j)}_{\varphi^s(\gamma),\varphi^s(Z)}(\psi)=\sum_sT^{(j)}_{\varphi^s(\gamma),\varphi^s(Z)}(\psi)\,\theta'\,b'_{e'} .
\]
The right-hand side is $T^{(\nu j)}_{\gamma,Z}\theta_{\mathfrak P}$ on the spectral side.
The same holds for $T_{\nu j,\gamma}$ with $j<0$, and the operators with $\nu\nmid k$ are zero on both sides.

In each degree, $Q_{n,e}$ is finitely generated over the noetherian ring $R_n$.
So an element that is zero in the completion at $\mathfrak P$ is killed by some $f\in R_n$ with $f(\mathfrak P)\ne0$.
This gives the last statement.
\end{proof}

Finally, we describe the families on the classes of single cycles, on both sides.

\begin{theorem}\label{thm:families-cycles}
Let $\orb=\{\chi_0,\dots,\chi_{\nu-1}\}$ with $\chi_s=\chi_0\circ\varphi^s$ be an orbit, $r\ge1$ and $\psi=\varphi^\nu$, and suppose that $\tr\psi=2$ or $r=1$.
Let $n=r\nu$ and $k=j\nu$ with $j\ge1$.
Near $r\orb$ and modulo products, on both sides,
\[
T^{(k)}_{\gamma,Z}\,y=\sum_{s<\nu}m_{1/r}\bigl(\alpha_{\varphi^s(\gamma),\varphi^s(Z)}\bigr)\cdot(-1)^{(\nu-1)rj}\,r\,\chi_s(\gamma)\cdot y_{+k}\qquad\text{for }y\in C_n .
\]
Here, $\alpha_{\gamma,Z}\in\cS_\psi$ is the element $\alpha_Z$ of \cref{lem:rank-one-families} for $\psi$, $\gamma$ and $j$ strands, $m_{1/r}$ is the automorphism of $\cS_\psi$ that divides the elements $\kappa(\lambda)$ and $u$ by $r$, and $y\mapsto y_{+k}$ is the linear map with $\br{n,e,c}\mapsto\br{n,e+k,c}$, on the spectral side through $\Theta^0$. Near $r\orb$, this map is well defined, because both classes are given by the function $\chi\mapsto\chi(c)$ near the points of $\orb$.
\end{theorem}

\begin{proof}
On the automorphic side, this is \cref{prop:good-operators} with \eqref{eq:aut-trace-two}.
The factor for a point is that in \eqref{eq:degree-zero-value}.
For the spectral side, we apply \cref{prop:good-points}.
\end{proof}

\subsection{Generation}\label{subsec:ad-generation}

We show that the operators reach all sectors from degree zero.
If $K_h\ne K_1$, then the twists are not enough, and the families have to supply the factor $\Lambda[K_h]$ of \eqref{eq:sector}.

\begin{theorem}\label{thm:all-generation}
Let $n\ge1$.
On both sides, the part of rank $n$ is $\Dec_n+\opalg\,C_n$.
Hence, under products and $\opalg$, the classes $v_n$ generate $\bigoplus_n\Vaut_n$, and the classes $\one_n$ generate $\bigoplus_n\Vspec_n$.
\end{theorem}

For the proof, we need to know that \eqref{eq:local-sector} does not disturb the description \eqref{eq:weight-zero} of the part of weight zero.

\begin{lemma}\label{lem:weight-zero}
Let $\mathfrak P=r\orb$ be good and $e=\nu e'$.
We identify both sides of \eqref{eq:local-sector} modulo $(\zeta,u)$ with $\cO_0\otimes\Lambda[K_\nu]$ by \eqref{eq:weight-zero}.
Then \eqref{eq:local-sector} becomes the multiplication by a unit $a\in\cO_0^\times$.
\end{lemma}

\begin{proof}
On the spectral side, this is \cref{prop:spec-completion}~\ref{it:comp-sector}.
On the automorphic side, let $F$, $V$, $B$ and $\vartheta$ be as in \cref{lem:linear-form}.
As in the proof of \cref{lem:products-correspond}, with $L=\GL_r^\nu$ in place of $L'$, the functor $F\Ind_P$ on $\bigotimes_s\Css_{r,e'}\langle r\chi_s\rangle$ is given by a module $V'$, the sum of the lines $B\,\mathbf v_b$ with $\chi_{b(i)}=\chi_s$ for the positions $i$ in the block $s$.
Its structure map $\beta$ maps $B\,\mathbf v_b$ to $B\,\mathbf v_{\sigma_0b\sigma_L^{-1}}$.

\emph{The standard structure map.}
We divide the indices in $\Z/h$ into the classes modulo $\nu$.
Then $B$ is the completed tensor product of the rings $B_s$ for the indices in the class $s$, and $V'$ is the tensor product of modules $V_s$ over $B_s$.
The map $\vartheta$ sends $B_s$ to a neighboring ring, and $\vartheta^\nu$ on $B_0$ is the automorphism of \cref{lem:linear-form} for $\psi$ and $(r,e')$.
Let $\beta_0$ be the structure map with $\mathbf v_b\mapsto\mathbf v_{\sigma_0b\sigma_L^{-1}}$, which is built factor by factor.
By \cref{lem:cyclic}~\ref{it:cyc-natural}, the linear form of $(V',\beta_0)$ is the form of \cref{lem:linear-form} for $\psi$, composed with the isomorphism $\Tr(\vartheta;B\text{-mod})\simeq\Tr(\vartheta^\nu;B_0\text{-mod})$.
Both sides of the latter are $\cO_0\otimes\Lambda[K_\nu]$.
It is an isomorphism of algebras, by naturality for the multiplications of the $B_s$, and it is the identity on $\cO_0$.
An element of $K_\nu=\ker(\vartheta-1)$ is the sum of its $\nu$ components in the cotangent spaces of the $B_s$, and the isomorphism in \cref{lem:cyclic} keeps only the component for $B_0$.
So it is also the identity on $K_\nu$.

\emph{The units.}
We have $\beta(\mathbf v_b)=a_b\,\beta_0(\mathbf v_b)$ with $a_b\in B^\times$.
The structure map enters the Hochschild chains once, as a coefficient.
So on the sector of a full cycle, a fixed line contributes the image of $a_b$ in $\cO_0$ times its contribution for $\beta_0$, in every degree.
For $\beta_0$, the $h/\nu$ fixed lines contribute the same element, because $\psi$ exchanges their contributions and acts as the identity on $\cO_0\otimes\Lambda[K_\nu]$.
We represent all classes of the sector by one cycle.
Then the form for $\beta$ is that for $\beta_0$ times the average $a$ of the images of the $a_b$ over the fixed lines, which depends neither on the class nor on its degree.
By \cref{lem:linear-form}, the forms for $\varphi$ and for $\psi$ are $h$ and $h/\nu$ times the identifications \eqref{eq:weight-zero}.
So \eqref{eq:local-sector} is the multiplication by $\nu^{-1}a$.
Since it is an isomorphism, this is a unit.
\end{proof}

\begin{proof}[Proof of \cref{thm:all-generation}]
We consider a sector $Q_{n,e}$ with $h=\gcd(n,e)$ and show that $\opalg$ generates it from $\bigoplus_{e_1}Q^0_{n,e_1}$.
If $s_0\nmid h$ or $s_0=1$, then $K_h=K_1$, and $Q_{n,e}=\cS_\varphi Q_{n,e}^0$ by \ref{it:ad-aut-structure} and \ref{it:ad-spec-structure}.
Let $s_0\mid h$ and $s_0\ge2$.
Since $\zeta$ and $u$ belong to $\opalg$ and the weights are bounded in each degree, we can work modulo $(\zeta,u)$.
There, $Q_{n,e}$ is the space of invariants $\bigl(\cO(\dual E^{\varphi^h})\otimes\Lambda[K_h]\bigr)^\varphi$.
Here, we identify invariants and coinvariants, because $\varphi$ acts on $\dual E^{\varphi^h}$ and $K_h$ through a finite group.
We have $K_n=K_h$, since both $\varphi^n$ and $\varphi^h$ are powers of the unipotent matrix $\varphi^{s_0}$.
For $Z=c'\in K_h\cap\Z^2$, or $Z=E$ if $\varphi^n=1$, let
\[
T'_{\gamma,Z}=T^{(n)}_{\gamma,Z}\,(\Lambda^n_0)^{-1} .
\]
The twist $\Lambda^n_0$ raises $e$ by $n$, so that $T'_{\gamma,Z}$ maps $Q_{n,e}$ to itself.
We show that the images of $Q_{n,e}^0$ under the $T'_{\gamma,Z}$ span the parts $\bigl(\cO(\dual E^{\varphi^h})\otimes\Lambda^lK_h\bigr)^\varphi$ with $l=\dim Z$.

\emph{Step 1.}
The operator $T'_{\gamma,Z}$ commutes with the $S_\delta$, and these act on $Q_{n,e}$ modulo $(\zeta,u)$ by functions that span $\cO(\dual E^{\varphi^h})^\varphi$.
So on $Q_{n,e}^0=\cO(\dual E^{\varphi^h})^\varphi$, $T'_{\gamma,Z}$ is the multiplication by one element $T'_{\gamma,Z}(1)$ of $\bigl(\cO(\dual E^{\varphi^h})\otimes\Lambda[K_h]\bigr)^\varphi$.

\emph{Step 2.}
All but finitely many points of $\dual E^{\varphi^h}$ have orbits $\orb$ of a length $\nu$ with $\tau_\nu=2$, because the fixed points of $\varphi^i$ with $\tau_i\ne2$ are finite in number.
For such an orbit, $(n/\nu)\orb$ is good.
We apply \cref{thm:families-cycles} with $r=j=n/\nu$.
On the automorphic side, $\Lambda^n_0$ acts on $C_n$ by $\br{n,e,c}\mapsto\br{n,e+n,c}$.
By \cref{lem:rank-one-families} with $j=r$ strands, modulo $(\zeta,u)$, $m_{1/r}(\alpha_{\gamma,c'})=\kappa_{c'}$ and $m_{1/r}(\alpha_{\gamma,E})=\kappa_{c'_1}\kappa_{c'_2}$ for $E=c'_1c'_2$.
Since $\nu\mid h$ and $\tau_\nu=2$, we have $K_\nu=K_h$.
A twist by $\kappa_{c'}$ moves all stable blocks by the same class, so that it acts on the sector for $\psi$ modulo $(\zeta,u)$ as a nonzero multiple of $c'\in K_h$.
So near $\orb$, in the description \eqref{eq:weight-zero} for $\psi$, $T'_{\gamma,Z}(1)$ is a nonzero constant times
\begin{equation}\label{eq:spanning}
\sum_{s<\nu}\chi(\varphi^s(\gamma))\,\varphi^s(c'),\qquad\text{respectively}\qquad\sum_{s<\nu}\chi(\varphi^s(\gamma))\,c'_1\wedge c'_2 .
\end{equation}
By \cref{lem:weight-zero}, this also holds in the description for $\varphi$, with another nonzero constant.
Indeed, $T'_{\gamma,Z}$ maps $Q_{n,e}$ to itself, and the unit $a$ cancels.
The constants depend only on $n$, $e$, $\nu$ and $\dim Z$.

\emph{Step 3.}
The length of the general orbit is constant on each component of $\dual E^{\varphi^h}$ and on its images under $\varphi$.
So on a dense set, and hence everywhere, $T'_{\gamma,Z}(1)$ is the element \eqref{eq:spanning}, with the sum replaced by the average over the finite group generated by $\varphi$, times a locally constant invariant function without zeros.

\emph{Step 4.}
The functions $\chi\mapsto\chi(\gamma)$ span $\cO(\dual E^{\varphi^h})$, and the integral vectors $c'$ span $K_h$.
So the averages in Step 3 span the invariants in $\cO(\dual E^{\varphi^h})\otimes K_h$ and, if $\varphi^h=1$, in $\cO(\dual E^{\varphi^h})\otimes\Lambda^2K_h$.
An invertible invariant function does not change the span as a module over $\cO(\dual E^{\varphi^h})^\varphi$.
This proves the first claim of the theorem, since $C_n$ is the sum of the $Q^0_{n,e}$ as a complement of $\Dec^0_n$.
On the spectral side, the proof is the same, with $\Theta^0(C_n)=C_n$.

The second claim follows by induction on the rank, since $\bigoplus_n\Vautz_n$ and $\bigoplus_n\Vspecz_n$ are generated by the $v_n$ and $\one_n$ under products and the operators $T_{m,\gamma}$ (\cref{thm:generation}).
\end{proof}

\Cref{thm:structure} follows from \cref{thm:aut-structure,thm:spec-structure}, since $\C[A_k]=\cO(\dual E^{\varphi^k})$.
Indeed, the filtrations there are finite in every degree, so that the sectors are isomorphic to the associated graded spaces as graded vector spaces.

\subsection{Proof of the theorem in all degrees}\label{subsec:ad-proof}

We construct $\Theta$ by induction on the rank.
The products are determined by smaller ranks, and by \cref{thm:all-generation}, the other elements are reached from $C_n$.

\begin{proof}[Proof of \cref{thm:all-degrees}]
\emph{Uniqueness.}
A homomorphism with the properties in the theorem sends $v_n$ to $\one_n$ and commutes with $\opalg$ and products.
By \cref{thm:all-generation}, it is determined.

\emph{Construction.}
Suppose that $\Theta$ is constructed in all ranks less than $n$, as an isomorphism that is multiplicative for total rank less than $n$, is linear over $\opalg$, and equals $\Theta^0$ in degree zero.
On both sides, the subalgebra generated by the ranks less than $n$ is the symmetric algebra on lifts of the sectors of these ranks.
So $\Theta$ extends to an isomorphism $\Theta_n\colon\Dec^{\mathrm{aut}}_n\to\Dec^{\mathrm{spec}}_n$ with $\Theta_n(x*y)=\Theta(x)*\Theta(y)$.
It is linear over $\opalg$, because every generator of $\opalg$ satisfies the same rule for products on both sides.
In degree zero, it is $\Theta^0$.
By \cref{thm:all-generation}, every element of $\Vaut_n$ has the form $x=\sum_io_iy_i+d$ with $o_i\in\opalg$, $y_i\in C_n$ and $d\in\Dec_n$.
We put
\[
\Theta(x)=\sum_io_i\Theta^0(y_i)+\Theta_n(d) .
\]

\emph{The map is well defined.}
Let $\sum_io_iy_i+d=0$ and $x'=\sum_io_i\Theta^0(y_i)+\Theta_n(d)$.
We show that $x'=0$.
We use that the action of $R_n$ commutes with $\opalg$, $\Theta^0$ and $\Theta_n$, because $R_n$ is generated by the $S_\gamma$.
\begin{itemize}
\item \emph{Mixed points.} By \cref{lem:points}~\ref{it:pt-mixed}, there is $f\in R_n$ with $f(\mathfrak P)\ne0$ and $fy_i=0$ for all $i$. So $fd=0$, and $fx'=\Theta_n(fd)=0$.
\item \emph{Good points.} The $y_i$ are supported on $\Delta$, and hence so are $\sum_io_iy_i$ and $d$. By \cref{lem:points}~\ref{it:pt-good}, $d=0$ near $\mathfrak P$, and so $\Theta_n(d)=0$ near $\mathfrak P$. By \cref{prop:good-points}, $\sum_io_i\Theta^0(y_i)$ is a product near $\mathfrak P$. It is supported on $\Delta$, so that it is zero near $\mathfrak P$ by \cref{lem:points}~\ref{it:pt-good}. Hence $x'=0$ near $\mathfrak P$.
\item \emph{Isolated points.} By the first two cases, $x'$ is supported at the finitely many isolated points. So $x'=\sum x'_{\mathfrak P}$, where each $x'_{\mathfrak P}$ is supported at one isolated point and is the image of $x'$ under a polynomial in the $S_\gamma$. By \cref{lem:spec-support}~\ref{it:sup-rank}, there is a polynomial $f$ in the $T_{m,0}$, $m\ne0$, such that $f\Theta^0(y_i)\in\Dec_n$ for all $i$ and such that $f$ acts on values at $\orb$ as the multiplication by a function $f_\orb(z)\ne0$, for every isolated point $r\orb$. Since $\Theta^0$ is an isomorphism of algebras in degree zero, $fy_i\in\Dec_n$, and $\Theta_n(fy_i)=f\Theta^0(y_i)$. Hence
\[
fx'=\sum_io_i\Theta_n(fy_i)+\Theta_n(fd)=\Theta_n\Bigl(f\Bigl(\sum_io_iy_i+d\Bigr)\Bigr)=0 .
\]
So $fx'_{\mathfrak P}=0$, and $f_\orb$ kills the value of $x'_{\mathfrak P}$ at $\orb$. By \cref{prop:spec-values}, values belong to a free module over a field of rational functions. So this value is zero, and $x'_{\mathfrak P}=0$ by \cref{lem:spec-support}~\ref{it:sup-isolated}.
\end{itemize}
So $\Theta$ is well defined in rank $n$.
By construction, it is linear over $\opalg$, multiplicative, and equal to $\Theta^0$ in degree zero.
It is surjective by \cref{thm:all-generation} for the spectral side.

\emph{The map is injective.}
Let $\Theta(x)=0$ with $x=\sum_io_iy_i+d$.
Near mixed points and near good points, $x=0$ by the first two arguments above with the two sides exchanged.
Indeed, \cref{lem:points} holds on both sides, \cref{prop:good-points} is an equivalence, and $\Theta^0$ and $\Theta_n$ are isomorphisms that are linear over $R_n$.

So $x$ is supported at the isolated points, and $x=\sum x_{\mathfrak P}$ with $\Theta(x_{\mathfrak P})=0$, because the projections are polynomials in the $S_\gamma$.
Let $\mathfrak P=r\orb$.
By \cref{lem:points}~\ref{it:pt-isolated}, $x_{\mathfrak P}$ lies in the subalgebra generated by $\cS_\varphi G_\orb$.
For the types $(d,e)$ that occur in $G_\orb$, $\dual E^{\varphi^{\gcd(d,e)}}$ is finite, and hence $K_{\gcd(d,e)}=0=K_1$.
By \ref{it:ad-aut-structure} and \ref{it:ad-spec-structure}, $\cS_\varphi$ acts freely on the corresponding sectors, on both sides.
So $\cS_\varphi\otimes G_\orb$ and $\cS_\varphi\otimes\Theta^0(G_\orb)$ are parts of systems of lifts, and the subalgebras that they generate are the symmetric algebras on them.
The map $\Theta$ is multiplicative and linear over $\cS_\varphi$.
So it is an isomorphism between these subalgebras, and $x_{\mathfrak P}=0$.
This completes the induction.
\end{proof}

\begin{corollary}\label{cor:representations}
For every closed braid $\kappa$ in $M$ and every finite-dimensional algebraic representation $V$ of $\GL_n$, $\Theta$ carries the Hecke operator of $V$ along $\kappa$ to the multiplication by $\tr_V\rho(\kappa)$, in all degrees.
If $\kappa$ has the components $\kappa_1,\dots,\kappa_l$, then we put $\tr_V\rho(\kappa)=\prod_i\tr_V\rho(\kappa_i)$.
\end{corollary}

\begin{proof}
The operators are multiplicative in the components, so that we can assume that $\kappa$ is connected.
Since $\tr_V\rho(\kappa)=\tr_{V^\vee}\rho(\kappa^{-1})$, we can also assume that it goes around the base in the positive direction.
For a connected closed braid, the operators are additive in $V$, because the isomorphism with $\varphi$ permutes the strands cyclically, so that only the summands with the same representation at all strands contribute.
So we can assume that $V$ is irreducible.
Then the operator is given by \cref{prop:representations}, and $\Theta$ carries the operators $T_{\kappa^j}$ to the multiplications by $\tr\bigl(\rho(\kappa)^j\bigr)$.
So the claim follows from \eqref{eq:schur-trace}, and from the same formula for $\det$.
\end{proof}
\section{Families of closed braids and examples}\label{sec:examples}

We prove \cref{thm:families} and show in examples which operators the proof of \cref{thm:all-degrees} uses, and why the products are needed.
The cases for $\varphi$ are listed in \cref{tab:cases}.
If $2\le s_0<\infty$, then our proof uses families over circles, and for $\varphi$ of finite order also families over tori.
We show that uniqueness fails without all these families, but we do not know whether the families over circles suffice.

\subsection{Hyperbolic monodromy}\label{subsec:ex-hyperbolic}

Let $\lvert\tau\rvert>2$.
Then all $K_k$ are zero, and no closed braid moves in a family of negative degree.
By \ref{it:ad-aut-structure},
\[
\bigoplus_{n\ge0}\Vaut_n=\Sym\Bigl(\bigoplus_{r\ge1,\,e\in\Z}\C[A_{\gcd(r,e)}/\varphi]\otimes\Lambda[\zeta]\otimes\C[u]\Bigr),
\]
and the lifts of the generators are canonical, namely the twists of the classes $\br{r,e,c}$.
So $\Theta$ is the map that sends $a\,\br{r,e,c}$ to $\det^*\mathrm{PD}(a)\,\Theta^0(\br{r,e,c})$ for $a\in\Lambda[\zeta]\otimes\C[u]$.
In every rank, the operators of degree zero also determine $\Theta^0$ without the products, by \cref{thm:fixed-rank}.

\subsubsection*{An example in rank two}
Let $\varphi=\bigl(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\bigr)$ and $n=2$, so that $\tau=3$ and $\tau_2=7$.
Then $A_1=0$.
The map $(a,b)\mapsto a+2b$ identifies $A_2$ with $\Z/5$, and $\varphi$ acts on it by $-1$.
By \cref{thm:basis}, $\Vautz_2$ has the basis
\[
\br{1,d}\br{1,d'},\qquad\br{2,2d-1},\qquad\br{2,2d,c}\quad\text{with }c\in\{0,\pm1,\pm2\},
\]
where $d,d'\in\Z$, the pair $\{d,d'\}$ is unordered, and we omit displacements in $A_1=0$.

The semisimple local systems $\rho$ of rank two on $M$ form three families.
The only character of $\pi_1(E)$ that $\varphi$ fixes is the trivial one.
It gives the sums of two local systems of rank one, with the eigenvalues $z_1,z_2$ of $\rho(t)$.
The characters $\chi_j(c)=e^{2\pi ijc/5}$ of $A_2$ with $j=1,2$ give the orbits $\{\chi_j,\chi_j^{-1}\}$, and for each of them a family of irreducible local systems, with the parameter $\delta=\det\rho(t)$.
In such a family, $\rho(t)$ has the trace zero, so that $\rho(t)^2=-\delta$.

An element of $\Vspecz_2$ is determined by its values on the three families, by \cref{lem:evaluation}~\ref{it:ev-injective} and \cref{thm:local-algebra}~\ref{it:alg-values}.
By \cref{prop:constants}, \eqref{eq:explicit} and \eqref{eq:shuffle}, $\Theta^0$ is given by the values in \cref{tab:hyperbolic}.
On the irreducible families, the variable $z$ of the local algebra is the eigenvalue $-\delta$ of $\rho(t^2)$.
So the sign $(-1)^{d+1}$ in \cref{prop:constants} and $z^d=(-\delta)^d$ give the factor $-\delta^d$.

\begin{table}[ht]
\centering
\caption{The isomorphism $\Theta^0$ for $\varphi=\bigl(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\bigr)$ and $n=2$. The columns contain the values of the image of a basis element on the two kinds of families, with $\omega(x)=(1-3x+x^2)/(1-x)^2$.}
\label{tab:hyperbolic}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Basis element & Sums of two of rank one & Irreducible, $j=1,2$\\
\midrule
$\br{1,d}\br{1,d'}$ & $\omega(z_1/z_2)\bigl(z_1^dz_2^{d'}+z_1^{d'}z_2^d\bigr)$ & $0$\\[3pt]
$\br{2,2d-1}$ & $-\dfrac{(z_1z_2)^d(z_1+z_2)}{(z_1-z_2)^2}$ & $0$\\[9pt]
$\br{2,2d,c}$ & $-\dfrac{2(z_1z_2)^{d+1}}{(z_1-z_2)^2}$ & $-2\cos\bigl(\tfrac{2\pi jc}5\bigr)\,\delta^d$\\
\bottomrule
\end{tabular}
\end{table}

For example, the class $v_2=\frac12\bigl(\br{1,0}^2-\br{2,0,0}\bigr)$ of the Whittaker sheaf has the value
\[
\omega\Bigl(\frac{z_1}{z_2}\Bigr)+\frac{z_1z_2}{(z_1-z_2)^2}=1
\]
on the sums and the value $\cos0=1$ on the other families, as the structure sheaf does.

A closed braid of class $\gamma t^m$ acts by the multiplication by $\tr\rho(\gamma t^m)$.
For $m=1$, this is $z_1+z_2$ on the sums and $0$ on the irreducible local systems.
With the table, we obtain
\[
T_\gamma\br{2,2d,c}=2\,\br{2,2d+1},\qquad
T_\gamma\br{2,2d-1}=\tfrac12\sum_{c\in A_2}\br{2,2d,c}-\tfrac12\,\br{1,d}^2 ,
\]
in accordance with \cref{prop:values}.
So the operators of the braids with one strand do not depend on $\gamma$, and their values on $\br{2,2d,c}$ do not depend on $c$.
They do not distinguish the two families of irreducible local systems.
The operators of the braids with two strands do: for $m=2$, the function on the family of $j$ is $-2\cos(2\pi j\gamma/5)\,\delta$, where $\gamma$ stands for its image in $\Z/5$.
For $\gamma=1$, this is $\frac{1-\sqrt5}2\,\delta$ for $j=1$ and $\frac{1+\sqrt5}2\,\delta$ for $j=2$.

\subsection{The 3-torus}\label{subsec:ex-torus}

Let $\varphi=1$ and $n=2$.
By \cref{cor:three-torus}, $\Vautz_2$ has the basis of the elements $\br{2,x}$ and $\br{1,x}\br{1,y}$ with $x,y\in\Z^3$, where the pair $\{x,y\}$ is unordered.
For $x=(m,\gamma)$ with $m\ne0$, the operator $T_x=T_{m,\gamma}$ is the derivation with
\[
T_x\br{r,y}=r\,\br{r,y+x},\qquad r=1,2 .
\]
Let $R$ be the linear map with
\[
R\bigl(\br{1,x}\br{1,y}\bigr)=\br{2,x+y},\qquad R\bigl(\br{2,x}\bigr)=\br{2,x} .
\]
It commutes with all $T_x$, because both $RT_x$ and $T_xR$ send $\br{1,y}\br{1,y'}$ to $2\,\br{2,y+y'+x}$ and $\br{2,y}$ to $2\,\br{2,y+x}$.
By \cref{prop:whittaker-class}, $v_2=\frac12\bigl(\br{1,0}^2-\br{2,0}\bigr)$, and hence $R(v_2)=0$.
So for every $a\in\C$, the map $\Theta^0\circ(1+aR)$ sends $v_2$ to $\one_2$ and intertwines the operators along all closed braids.
For $a\ne-1$, it is an isomorphism.
Only for $a=0$ is it compatible with the product $\Vautz_1\otimes\Vautz_1\to\Vautz_2$.
So in degree zero, parabolic induction is exactly what distinguishes $\Theta^0$ from the other maps $\Theta^0\circ(1+aR)$.

In negative degrees, $K_k=\C^2$ for all $k$, and all classes are obtained by twists and products from degree zero.
The families of closed braids exist, but they are not needed.

\subsection{Families that are needed}\label{subsec:ex-needed}

Suppose now that $2\le s_0<\infty$.
Then $K_1=0$, and twists do not produce the factor $\Lambda[K_{s_0}]$ of the sectors \eqref{eq:sector} of rank $s_0$.
We construct an automorphism of the algebra that, among the operators in \cref{thm:all-degrees}, only the families of closed braids detect.
We begin with the rank $s_0$.

\begin{proposition}\label{prop:families-needed}
Let $2\le s_0<\infty$ and $n=s_0$.
There is a graded linear map $X\ne0$ from $\Vaut_n$ to itself with $X^2=0$ that is zero in degree zero and on $\Dec_n$, and that commutes with all $T_{m,\gamma}$ for $m\ne0$ and with the twists by families of line bundles.
\end{proposition}

\begin{proof}
The idea is to map the new classes of degree $-1$ to twists of classes of degree zero.

\emph{Supports.}
For $r<n$, all sectors of rank $r$ have $K_h=0=K_1$, and $\dual E^{\varphi^h}$ is finite.
So $\Vaut_r$ is spanned by products of twists of classes of degree zero.
The $S_\gamma$ are derivations that commute with twists, and they act on classes of degree zero by sums of values of characters.
Hence the $S_\gamma$ are simultaneously diagonalizable on $\Dec_n$, and $R_n$ acts through the functions on a finite set of points of $\dual E^n/S_n$.
In the same way, $R_n$ acts on the sectors $Q^{\mathrm{aut}}_{n,e}$ with $n\nmid e$ through the functions on a finite set.
An orbit of length $n$ belongs to neither of these sets, because their points contain a shorter orbit.
Let $\theta$ be a nonzero element of $\cO(\dual E^{\varphi^n})\otimes K_n^*$ that is invariant under $\varphi$.
It exists, because $\varphi$ acts freely on the orbits of length $n$, which are dense in $\dual E^{\varphi^n}$.
We choose $f\in R_n$ that vanishes on the two finite sets and not at some orbit of length $n$ at which $\theta$ is not zero.
So $f$ kills $\Dec_n$ and the sectors with $n\nmid e$.

\emph{New classes.}
Since $K_1=0$, we have $\cS_\varphi=\Lambda[\zeta]\otimes\C[u]$.
Let $N=\ker c_1\cap\ker dc_1$ on $\Vaut_n$.
By \eqref{eq:common-kernel}, $\Vaut_n=\cS_\varphi\otimes N$, and $N^0=\Vautz_n$.
The same holds for the sectors, and there, the common kernel maps isomorphically to the part of weight zero.
So we have a map from $N^{-1}$ to
\[
\bigoplus_{n\mid e}\bigl(\cO(\dual E^{\varphi^n})\otimes K_n\bigr)_\varphi ,
\]
because the sectors with $n\nmid e$ have no elements of weight zero in degree $-1$.
It is surjective, since $N^{-1}$ maps onto the corresponding part of the sectors, and it is zero on $\Dec_n\cap N^{-1}$.

We write $Q^{\mathrm{aut},0}_{n,e}$ for the part of degree zero of the sector, and we identify coinvariants with invariants.
The contraction with $\theta$ maps the space above to $\bigoplus_{n\mid e}\cO(\dual E^{\varphi^n})_\varphi$, which is the sum of the $Q^{\mathrm{aut},0}_{n,e}$ with $n\mid e$.
Since $f$ kills $\Dec_n$, the multiplication by $f$ is a well-defined map from $\bigoplus_eQ^{\mathrm{aut},0}_{n,e}$ to $\Vautz_n$.
Let $X_0\colon N^{-1}\to N^0$ be the composite of these three maps.
We define $X$ as the $\cS_\varphi$-linear map that is zero on $N^{-l}$ for $l\ne1$ and is $x\mapsto\zeta X_0(x)$ on $N^{-1}$.
It has degree zero.

\emph{Properties.}
Since $X$ has values in $\cS_\varphi\otimes N^0$, we obtain $X^2=0$.
The space $\Dec_n$ is stable under $\cS_\varphi$, $c_1$ and $dc_1$, so that it is $\cS_\varphi\otimes(\Dec_n\cap N)$, and $X$ vanishes on it.
By the choice of $f$, $X\ne0$.

It remains to show that $X_0$ commutes with $T_{m,\gamma}$, which preserves $N$ and $\Dec_n$ and is linear over $R_n$ (\cref{thm:aut-operators}).
Let first $n\nmid m$.
Then $T_{m,\gamma}$ maps the sectors with $n\mid e$ to sectors with $n\nmid e$.
These have no elements of weight zero in degree $-1$, so that $X_0T_{m,\gamma}=0$ on the part of $N^{-1}$ with $n\mid e$.
On the other hand, a lift of an element of $Q^{\mathrm{aut},0}_{n,e+m}$ to $C_n$ is killed by $f$, because the $S_\gamma$ preserve $C_n$ by \cref{lem:aut-support}~\ref{it:su-sector}.
So $T_{m,\gamma}X_0=0$ on this part as well.
The part of $N^{-1}$ with $n\nmid e$ is contained in $\Dec_n$, where both composites are zero.

Now let $n\mid m$.
It suffices to show that the contraction with $\theta$ commutes with $T_{m,\gamma}$ on the sectors with $n\mid e$.
Elements of $\cO(\dual E^{\varphi^n})_\varphi$ are determined by their values near orbits $\orb$ of length $n$, which are good points with $r=1$.
Near $\orb$, by \cref{prop:good-operators}, $T_{m,\gamma}$ is the product of a unit in $\cO_0$ and an operator that is linear over $\cS_\psi$ and $\cO_0$.
The unit in \cref{lem:weight-zero} does not depend on the cohomological degree.
So $T_{m,\gamma}$ acts on the parts of weight zero in the degrees $0$ and $-1$ as the multiplication by the same element of $\cO_0$.
The contraction with $\theta$ is linear over $\cO_0$, and the claim follows.
The twists are generated by $\cS_\varphi$ and by polynomials in the $T_{m,\gamma}$.
\end{proof}

\begin{proposition}\label{prop:families-all-ranks}
Let $2\le s_0<\infty$.
There is an automorphism $\alpha\ne1$ of the graded algebra $\bigoplus_n\Vaut_n$ that is the identity in degree zero and commutes with all $T_{m,\gamma}$ for $m\ne0$ and with the twists by families of line bundles.
\end{proposition}

\begin{proof}
We define $\alpha$ by induction on the rank.
Let it be the identity in the ranks less than $s_0$ and $1+X$ in the rank $s_0$, with $X$ as in \cref{prop:families-needed}.
Since $X$ vanishes on $\Dec_{s_0}$, $\alpha$ is multiplicative up to this rank.

Let $n>s_0$, and suppose that $\alpha$ is defined in the ranks less than $n$.
The subalgebra that these ranks generate is the symmetric algebra on lifts of their sectors.
So $\alpha$ extends to a multiplicative map $\alpha_n$ on $\Dec_n$, which commutes with the operators, because they satisfy rules for products.
Let $W_n\subset\Vaut_n$ be the space of the elements that are supported on $\Delta$.
It contains $C_n$, and it is stable under $\opalg$, because $\opalg$ commutes with $R_n$.
By \cref{thm:all-generation}, $\Vaut_n=\Dec_n+W_n$.
We define $\alpha$ as $\alpha_n$ on $\Dec_n$ and as the identity on $W_n$.

To show that this is well defined, let $x\in\Dec_n\cap W_n$.
By \cref{lem:points}~\ref{it:pt-good}, $x$ is zero near every good point.
No mixed point belongs to $\Delta$.
So $x$ is a sum of elements that are supported at isolated points, and these belong to $\Dec_n$, because they are the images of $x$ under elements of $R_n$.
By \cref{lem:points}~\ref{it:pt-isolated}, $x=x'+x''$, where $x'$ is a sum of products of elements of $\cS_\varphi G_\orb$ of smaller positive rank, and $x''$ is a sum of elements $ay$ with $a\in\cS_\varphi$ and $y\in G_\orb\cap C_n$.
The elements of $G_\orb$ belong to sectors with $K_h=0=K_1$, which are free over $\cS_\varphi$ on their parts of degree zero.
Since $x''=x-x'$ is in $\Dec_n$, it follows that $x''=0$.
By construction, $\alpha$ is the identity in degree zero and commutes with $\cS_\varphi$ in the smaller ranks.
Hence $\alpha_n(x')=x'$, and $\alpha_n(x)=x$.

So $\alpha$ is defined in rank $n$, and it commutes with all $T_{m,\gamma}$ and with twists.
It is the identity in degree zero, because $\Vautz_n$ is the sum of $C_n$ and of products of elements of degree zero.
The same construction with $-X$ in place of $X$ gives the inverse of $\alpha$.
\end{proof}

\begin{proof}[Proof of \cref{thm:families}]
Let $s_0\in\{1,\infty\}$.
Then $K_h=K_1$ for all $h$, and by \ref{it:ad-aut-structure} and \ref{it:ad-spec-structure}, the twists and the products generate all classes from degree zero.
This gives \ref{it:fam-generation}.
If \ref{it:fam-generation} holds, then \cref{thm:degree-zero} implies \ref{it:fam-unique}.

Let $2\le s_0<\infty$.
With $\alpha$ from \cref{prop:families-all-ranks}, $\Theta\circ\alpha$ is an isomorphism different from $\Theta$ that has the properties in \ref{it:fam-unique}.
So \ref{it:fam-unique} does not hold, and hence \ref{it:fam-generation} does not hold either.
\end{proof}

\subsection{The monodromy $-1$ in rank $2$}\label{subsec:ex-minus-one}

Let $\varphi=-1$, $n=2$ and $e=2d$.
Then $K_1=0$ and $K_2=\C^2$, and modulo products, $\Vaut_2$ has the sector
\[
\bigl(\cO(\dual E)\otimes\Lambda[K_2]\bigr)^\varphi\otimes\Lambda[\zeta]\otimes\C[u]
\]
up to the filtration by weights.
In degree zero, we have the even functions on $\dual E$, that is, those with $f(\chi^{-1})=f(\chi)$.
The new classes of degree $-1$ are the elements of $K_2$ with odd functions as coefficients, and those of degree $-2$ are the elements of $\Lambda^2K_2$ with even functions.

They come from the closed braids with two strands.
Let $\chi\ne\chi^{-1}$.
Near the orbit $\{\chi,\chi^{-1}\}$, the bundle is a sum of two line bundles that $\varphi$ exchanges.
There are four words for the two points, and two of them contribute to the trace, those in which the points modify different line bundles.
By \cref{thm:families-cycles} with $\nu=2$ and $r=j=1$, they give
\[
T_{2,\gamma}\,y=-\bigl(\chi(\gamma)+\chi(\gamma)^{-1}\bigr)\,y_{+2}
\]
and, for $c'\in\Z^2$,
\[
T^{(2)}_{\gamma,c'}\,y=-\Bigl(\bigl(\chi(\gamma)-\chi(\gamma)^{-1}\bigr)\kappa_{c'}+\langle\gamma,c'\rangle\bigl(\chi(\gamma)+\chi(\gamma)^{-1}\bigr)\zeta\Bigr)y_{+2} ,
\]
where $\zeta$ and $\kappa_{c'}$ belong to the twists for $\psi=1$.
The second strand has the class $-\gamma$ and moves in the direction $-c'$, which explains the signs.
The odd functions $\chi(\gamma)-\chi(\gamma)^{-1}$ span all odd functions, and we obtain all new classes of degree $-1$.
In the same way, $T^{(2)}_{\gamma,E}$ gives, modulo $\zeta$ and $u$, the even function $\chi(\gamma)+\chi(\gamma)^{-1}$ times a generator of $\Lambda^2K_2$, up to a sign.
The operators $T_{m,\gamma}$ and the twists do not reach these classes from degree zero, because they preserve the span of the twists of $\Vautz_2$.

\subsection{Order three in rank $3$}\label{subsec:ex-order-three}

Let $\varphi$ have order $3$ and let $n=3$.
Then $K_1=K_2=0$ and $K_3=\C^2$.
The group $A$ has three elements, and $\varphi$ has three fixed characters $\alpha$.
The points $3\alpha$ are isolated.
We compute how $T$ acts on the new classes.
This illustrates the use of values at isolated points in the proof of \cref{thm:all-degrees}.

Let $\gamma,c',c\in\Z^2$, and let
\[
x=\Bigl(T^{(3)}_{\gamma,c'}-\tfrac13\langle\gamma,c'\rangle\,\zeta\,T_{3,\gamma}\Bigr)\br{3,-3,c}\in\Vaut_3 .
\]
This class has degree $-1$, and by \cref{lem:chern-operators}~\ref{it:ch-twists} and \eqref{eq:chern-families}, it is killed by $c_1$ and $dc_1$.
At general orbits, it is not a product if $\gamma$ and $c'$ are not zero, by \cref{thm:families-cycles}.
However, $T_\delta x$ is a sum of products for all $\delta\in\Z^2$.
For a type $(r,e)$ with $r\le3$ and $3\nmid\gcd(r,e)$, the three characters $\alpha$ are all characters of $A_{\gcd(r,e)}$.
Let $\br{r,e}_\alpha$ be the average of $\alpha(c)^{-1}\br{r,e,c}$ over $c\in A_{\gcd(r,e)}$.

\begin{proposition}\label{prop:order-three}
For all $\delta\in\Z^2$,
\[
T_\delta\,x=\langle\gamma,c'\rangle\sum_\alpha\alpha(c+\gamma+\delta)\,x_\alpha ,
\]
where the sum is over the three characters fixed by $\varphi$ and, with the index $\alpha$ on all classes and with $\zeta$ acting only on the factor that follows it,
\[
\begin{aligned}
x_\alpha={}&9\,\zeta\br{1,1}*\br{1,0}*\br{1,0}-9\,\zeta\br{1,0}*\br{1,0}*\br{1,1}\\
&+6\,\zeta\br{1,0}*\br{2,1}-3\,\br{1,0}*\zeta\br{2,1}-3\,\zeta\br{1,1}*\br{2,0}\\
&+\tfrac32\,\br{1,1}*\zeta\br{2,0}+6\,\zeta\br{1,2}*\br{2,-1}-3\,\br{1,2}*\zeta\br{2,-1} .
\end{aligned}
\]
\end{proposition}

\begin{proof}
We compare the images under $\Theta$.
The class $\br{3,-3,c}$ is supported on $\Delta$, and so are $x$ and $T_\delta x$.
Near an orbit of length $3$, there are no products, and $T_\delta$ is zero by \cref{prop:good-operators}.
So $T_\delta x$ is supported at the three points $3\alpha$.
By \cref{lem:spec-support}~\ref{it:sup-isolated}, it is enough to compare the values at the three characters $\alpha$.

At $\alpha$, the variables $z_1,z_2,z_3$ are the eigenvalues of $\rho(t)$, and the values of elements of degree $-1$ are linear in the odd variables $\zeta_1,\zeta_2,\zeta_3$.
By \cref{prop:spec-values}, the twist by $\zeta$ acts as the multiplication by $\zeta_1+\zeta_2+\zeta_3$, and products have the values given by the shuffle product, where the $\zeta_i$ are permuted with the $z_i$.
By \cref{prop:constants}, $\Theta^0\br{r,e,c}$ has the value $\alpha(c)\gcd(r,e)P_{r,e}(z)$, with the function \eqref{eq:explicit} for a primitive third root of unity $\lambda$.
In rank one, $T^{(3)}_{\gamma,c'}$ is the multiplication by $\alpha(\gamma)z^3\langle\gamma,c'\rangle\zeta$, by \cref{lem:rank-one-families} and \cref{prop:spec-trace-two}.
In rank $3$, the function of the family at a sum of three local systems of rank one is the sum of these values, and it acts on values by multiplication (\cref{prop:spec-values}~\ref{it:va-basic}).
So with $p_3=\sum_iz_i^3$, $\Theta(x)$ has the value
\[
\langle\gamma,c'\rangle\,\alpha(c+\gamma)\sum_{i=1}^3\Bigl(z_i^3-\frac{p_3}3\Bigr)\zeta_i\cdot3P_{3,-3}(z) ,
\]
and $T_\delta$ multiplies it by $\alpha(\delta)(z_1+z_2+z_3)$.
Hence the claim is the identity
\[
(z_1+z_2+z_3)\sum_{i=1}^3\Bigl(z_i^3-\frac{p_3}3\Bigr)\zeta_i\cdot3P_{3,-3}(z)=x_\alpha(z)
\]
of rational functions over $\mathbb Q(\lambda)$, where $x_\alpha(z)$ is the value of $x_\alpha$.
After multiplication by $\prod_{i<l}(z_i-z_l)^2$, both sides are homogeneous of the same degree in $z$.
They are polynomials of degree at most $6$ in each variable.
Indeed, $\omega(z_i/z_l)(z_i-z_l)^2$ has degree two in each of its variables, and the denominators in \eqref{eq:explicit} cancel with such factors.
So the identity follows from exact evaluations on a grid of $7\times7$ points with $z_3=1$, and we have checked it on a grid of $16\times16$ points.
We used $z_1=2,\dots,17$, $z_2=20,\dots,35$ and $z_3=1$ and exact arithmetic in $\mathbb Q(\lambda)$.
At every point, the two sides agree in the coefficients of $\zeta_1$, $\zeta_2$ and $\zeta_3$.
\end{proof}

So the new classes are invisible to the operators $T_\delta$ modulo products, and \cref{prop:order-three} contains only the values at the three fixed characters.
This is the general pattern at isolated points: the isomorphism $\Theta$ is determined there by values, although the families were needed to construct the classes.
\section{Number theory and the quantum side}\label{sec:number-theory}

In this section, we compare our results with Galois representations and with skein modules.
Nothing in this section is used in the proofs of the theorems of \cref{sec:introduction}.

\subsection{Representations induced from a cyclic covering}\label{subsec:induced}

If $\varphi$ permutes $\nu$ characters of the fiber cyclically, then the traces of the loops $\gamma t^m$ with $\nu\nmid m$ vanish on the local systems with these characters.
The same happens for Galois representations, and the cause is induction from a normal subgroup with a cyclic quotient.

\begin{lemma}\label{lem:induced}
Let $\Pi$ be a group, $\Pi_\nu\subset\Pi$ a normal subgroup with a cyclic quotient of order $\nu\ge1$, and $h\in\Pi$ an element whose image generates $\Pi/\Pi_\nu$.
Let $\sigma$ be a representation of $\Pi$ of dimension $\nu$ over an algebraically closed field of characteristic zero.
Then the following statements hold.
\begin{enumerate}
\item\label{it:ind-trace} If $\sigma$ is induced from a character $\xi$ of $\Pi_\nu$, then $\tr\sigma(g)=0$ for $g\notin\Pi_\nu$, $\tr\sigma(g)=\sum_{s=0}^{\nu-1}\xi(h^{-s}gh^s)$ for $g\in\Pi_\nu$, and $\det\sigma(h)=(-1)^{\nu-1}\xi(h^\nu)$.
\item\label{it:ind-criterion} Let $N\subset\Pi_\nu$ be a normal subgroup of $\Pi$, and let the restriction of $\sigma$ to $N$ be the sum of $\nu$ different characters. Assume that conjugation by the elements of $\Pi_\nu$ fixes these characters and that conjugation by $h$ permutes them cyclically. Then $\sigma$ is induced from a character of $\Pi_\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:ind-trace} The formulas for $\tr\sigma(g)$ are the character formula for an induced representation, with the representatives $h^s$, $0\le s<\nu$, of the cosets.
If $\Pi_\nu$ acts on the line of $u_0$ by $\xi$, then $\sigma(h)$ permutes the basis $\sigma(h^s)u_0$ cyclically up to the factor $\xi(h^\nu)$ in the last step, which gives the determinant.

\ref{it:ind-criterion} The $\nu$ characters of $N$ have eigenlines, because they are different.
An element of $\Pi$ maps the eigenline of a character to that of the conjugate character.
Hence $\Pi_\nu$ preserves the lines, and $h$ permutes them cyclically.
So $\sigma$ is induced from the character by which $\Pi_\nu$ acts on one of the lines.
\end{proof}

For $\Pi=\pi_1(M)$ and $N=\pi_1(E)$, let $\Pi_\nu$ consist of the loops that go around the base a multiple of $\nu$ times, and let $h=t$.
Let $\orb$ be an orbit of $\varphi$ on $\dual E$ of length $\nu$, and let $\rho$ be a local system of rank $\nu$ on $M$ whose restriction to the fiber is the sum of the characters in $\orb$.
Then $\rho$ is induced from the mapping torus of $\varphi^\nu$, which is a cyclic covering of $M$.
Its traces at $\gamma t^m$ vanish for $\nu\nmid m$, and $\tr\rho(\gamma t^\nu)$ is a nonzero multiple of $\sum_{\chi\in\orb}\chi(\gamma)$.

\subsection{Curves over finite fields}\label{subsec:function-fields}

Let $Y$ be a smooth projective geometrically connected curve over $\mathbb F_q$, and let $\ell$ be a prime that does not divide $q$.
The Weil group $W_Y$ of $Y$ consists of the elements of $\pi_1(Y)$ that act on $\overline{\mathbb F}_q$ by an integral power of the automorphism $a\mapsto a^q$.
This power defines a surjective homomorphism $W_Y\to\Z$, whose value we call the degree of an element.
Its kernel is $\pi_1(Y\times\overline{\mathbb F}_q)$.
A closed point $x$ of degree $d$ determines a conjugacy class $\mathrm{Frob}_x$ of elements of degree $d$ in $W_Y$, the arithmetic Frobenius elements at $x$.

Ben-Zvi, Sakellaridis and Venkatesh \cite[Remark~D.5.4]{BZSV24} regard $Y$ as an analogue of the mapping torus of the Frobenius.
In this analogy, the map $W_Y\to\Z$ corresponds to the map $\pi_1(M)\to\Z$ that counts how often a loop goes around the base.
We therefore regard a closed point of degree $d$ as an analogue of a connected closed braid with $d$ strands.

Let $\sigma\colon W_Y\to\GL_\nu(\overline{\mathbb Q}_\ell)$ be a continuous representation whose restriction to $\pi_1(Y\times\overline{\mathbb F}_q)$ is the sum of $\nu$ different characters that an element of degree one permutes cyclically.
By \cref{lem:induced}~\ref{it:ind-criterion}, $\sigma$ is induced from a character of the Weil group of the curve $Y\times\mathbb F_{q^\nu}$.
Hence $\tr\sigma(\mathrm{Frob}_x)=0$ for every closed point $x$ whose degree is not divisible by $\nu$.
At a point of degree $\nu$, the trace is the sum of $\nu$ values of this character, as for the loops $\gamma t^\nu$.

The two automorphic sides are also analogous.
Consider $\ell$-adic sheaves with nilpotent singular support on the stack of vector bundles of rank $n$ on $Y\times\overline{\mathbb F}_q$.
The trace of the push-forward along the geometric Frobenius on them is the space of functions with finite support on the set of isomorphism classes of bundles of rank $n$ on $Y$ \cite[Theorem~0.2.6]{AGKRRV21}.
These are the unramified automorphic functions with compact support.
Arinkin, Gaitsgory, Kazhdan, Raskin, Rozenblyum and Varshavsky also conjectured a description of this space by sections of the dualizing complex on a stack of Langlands parameters, compatible with Hecke operators (see \cite[Conjecture~C.6.2]{BZSV24}).
For $\GL_n$, Gaitsgory and Raskin proved a description of this kind, under assumptions on the characteristic \cite[Theorems~0.1.7 and~0.2.2]{GR25}.
This is similar to \cref{conj:classical}, without the condition on the support.

\subsection{An elliptic curve over a finite field}\label{subsec:elliptic}

For an elliptic curve $E_0$ over $\mathbb F_q$, the two situations agree more precisely.
We write the commutative group $N=\pi_1(E_0\times\overline{\mathbb F}_q)$ additively, and $F$ for the endomorphism of $N$ induced by the Frobenius endomorphism of $E_0$.
The origin of $E_0$ is a point of degree one, and with a geometric point over it as the base point it defines an element $t_0\in W_{E_0}$ of degree one.
Then $t_0gt_0^{-1}=F(g)$ for $g\in N$, which corresponds to \eqref{eq:relation}.
Every element of degree $k$ can be written as $gt_0^k$ with $g\in N$.
As in \cref{subsec:bundle}, conjugation by $g'\in N$ sends it to $(g+g'-F^k(g'))t_0^k$.
The following lemma says that the groups $N/(F^k-1)N$, which correspond to $A_k$, are the groups of rational points of $E_0$.

\begin{lemma}\label{lem:lang}
For every $k\ge1$, there is an isomorphism $N/(F^k-1)N\simeq E_0(\mathbb F_{q^k})$ with the following property.
If $g\in N$ corresponds to the point $x\in E_0(\mathbb F_{q^k})$, and if $d$ is the degree of the closed point of $E_0$ below $x$, then $gt_0^k$ is conjugate to the power $\mathrm{Frob}_x^{k/d}$ of a Frobenius element at this closed point.
\end{lemma}

\begin{proof}
We use the covering of Lang.
The morphism $F^k-1$ from $E_0$ to itself is \'etale, because the differential of the $k$-th power of the Frobenius endomorphism is zero.
We regard it as a covering of $E_0$ with the base point $0$ over the origin.
It induces the map $F^k-1$ on $N$.
Over $\mathbb F_{q^k}$, it is a Galois covering, and its group $E_0(\mathbb F_{q^k})$ acts by translations.
It defines a homomorphism $\theta$ to $E_0(\mathbb F_{q^k})$ from the group of the elements of $W_{E_0}$ whose degree is divisible by $k$.
The covering is connected over $\overline{\mathbb F}_q$ and corresponds to the subgroup $(F^k-1)N$ of $N$ \cite[Section~18]{Mum70}, \cite[Theorem~10.36 and Corollary~10.37]{EGM}.
Hence $\theta$ induces an isomorphism $N/(F^k-1)N\simeq E_0(\mathbb F_{q^k})$.

Let $x\in E_0(\mathbb F_{q^k})$.
The Frobenius element at $x$ over $\mathbb F_{q^k}$ acts on the points $y$ of the covering over $x$ by $y\mapsto F^k(y)=y+x$.
Hence $\theta$ sends it to $x$, and for the origin, $\theta(t_0^k)=0$.
The Frobenius element at $x$ has degree $k$, so that it is equal to $g't_0^k$ for some $g'\in N$ with $\theta(g')=x$.
If $\theta(g)=x$ as well, then $g-g'\in(F^k-1)N$, so that $gt_0^k$ and $g't_0^k$ are conjugate by an element of $N$.
Finally, the Frobenius element at $x$ over $\mathbb F_{q^k}$ is the power $\mathrm{Frob}_x^{k/d}$ of the one over $\mathbb F_{q^d}$.
\end{proof}

With this lemma, the argument for \cref{cor:finitely-many}~\ref{it:finite-enough} applies to $E_0$.

\begin{proposition}\label{prop:finite-field}
Let $n\ge1$, and let $\sigma$ and $\sigma'$ be semisimple representations of $W_{E_0}$ of dimension $n$ over $\overline{\mathbb Q}_\ell$.
Assume that $\tr\Lambda^i\sigma(\mathrm{Frob}_x)=\tr\Lambda^i\sigma'(\mathrm{Frob}_x)$ for all closed points $x$ and all $i\ge1$ such that $i$ times the degree of $x$ is at most $n$.
Then $\sigma$ and $\sigma'$ are isomorphic.
\end{proposition}

\begin{proof}
We show that $\sigma$ and $\sigma'$ have the same trace at all elements $gt_0^k$ with $g\in N$ and $k\in\Z$.
Let first $1\le k\le n$.
By \cref{lem:lang}, $gt_0^k$ is conjugate to $\mathrm{Frob}_x^j$ for a closed point $x$ of degree $d$ with $jd=k$.
By Newton's identities, the trace of the $j$-th power of a matrix is a polynomial in the traces of its exterior powers of the degrees $i\le j$.
Since $id\le n$ for these $i$, the traces of $\sigma$ and $\sigma'$ at $gt_0^k$ agree.

The origin has degree one, so that $\sigma(t_0)$ and $\sigma'(t_0)$ have the same characteristic polynomial, and its constant coefficient is not zero.
By the theorem of Cayley and Hamilton, the sequence $\tr\sigma(gt_0^k)$, $k\in\Z$, satisfies the linear recursion of order $n$ given by this polynomial, and so does the sequence for $\sigma'$.
Hence the values for $1\le k\le n$ determine the others.
Semisimple representations of a group over a field of characteristic zero with the same trace are isomorphic \cite[Chapter~XVII, Corollary~3.8]{Lan02}.
\end{proof}

For $n=2$, the proposition uses the traces at the points of the degrees one and two and the determinants at those of degree one.
The points of degree one are sufficient only in exceptional cases.

\begin{proposition}\label{prop:degree-one}
The following two conditions on $E_0$ are equivalent.
\begin{enumerate}
\item\label{it:deg-determine} Any two semisimple representations of $W_{E_0}$ of dimension two over $\overline{\mathbb Q}_\ell$ with the same traces and determinants at the Frobenius elements of all points of degree one are isomorphic.
\item\label{it:deg-points} $E_0(\mathbb F_{q^2})=E_0(\mathbb F_q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $F^2-1=(F-1)(F+1)$ and $F-1$ is injective on $N$, \cref{lem:lang} shows that the order of $N/(F+1)N$ is the quotient of the orders of $E_0(\mathbb F_{q^2})$ and $E_0(\mathbb F_q)$.
Hence \ref{it:deg-points} holds if and only if $N=(F+1)N$.

Assume first that $N\ne(F+1)N$, and let $\xi$ be a nontrivial character of $N/(F+1)N$.
Then $\xi\circ F=\xi^{-1}$.
For $c\in\overline{\mathbb Q}_\ell^\times$, let $\sigma$ and $\sigma'$ be given by
\[
\sigma(t_0)=\sigma'(t_0)=\begin{pmatrix}0&c\\1&0\end{pmatrix},\quad
\sigma(g)=\begin{pmatrix}\xi(g)&0\\0&\xi(g)^{-1}\end{pmatrix},\quad
\sigma'(g)=\begin{pmatrix}1&0\\0&1\end{pmatrix}\quad\text{for }g\in N .
\]
Both are semisimple, because $\sigma(N)$ is finite and $\sigma(t_0)^2$ is a scalar, so that the image modulo scalars is finite.
They are not isomorphic, because their restrictions to $N$ are different.
At every element $gt_0$, both have the trace $0$ and the determinant $-c$.
Hence \ref{it:deg-determine} does not hold.

Now assume that $N=(F+1)N$, and let $\sigma$ be a semisimple representation of dimension two.
Its restriction to the normal commutative subgroup $N$ is semisimple, and $t_0$ permutes the characters that occur.
These characters are therefore trivial on $(F^2-1)N=(F-1)N$, that is, they are fixed by $F$.
If they are different, then $\sigma(t_0)$ preserves their eigenlines.
If they are equal, then $N$ acts by scalars and $\sigma(t_0)$ is diagonalizable.
In both cases, $\sigma$ is a sum of two characters of $W_{E_0}$.
Let $\alpha$ and $\beta$ be their restrictions to $N$, and let $y_1$ and $y_2$ be their values at $t_0$.
By \cref{lem:lang}, the points of degree one determine the functions
\[
\tr\sigma(gt_0)=\alpha(g)y_1+\beta(g)y_2,\qquad \det\sigma(gt_0)=\alpha(g)\beta(g)y_1y_2\qquad\text{of }g\in N .
\]
Different characters are linearly independent.
Hence, if the first function is not zero, then it determines $\alpha$ and $\beta$, and it determines $y_1$ and $y_2$ if $\alpha\ne\beta$.
If $\alpha=\beta$, then it determines $y_1+y_2$, and the second function gives $y_1y_2$.
If the first function is zero, then $\alpha=\beta$ and $y_2=-y_1$, and the second function determines $\alpha^2$ and $y_1^2$.
It remains to show that $\alpha^2$ determines $\alpha$.
A character of $N$ that is trivial on $(F-1)N$ and has the square $1$ is also trivial on $(F+1)N$, because $F+1=(F-1)+2$.
Since $(F+1)N=N$, it is trivial.
\end{proof}

The order of $E_0(\mathbb F_{q^2})$ is the product of $\lvert E_0(\mathbb F_q)\rvert$ and $2q+2-\lvert E_0(\mathbb F_q)\rvert$.
Hence the condition \ref{it:deg-points} says that $E_0$ has $2q+1$ points over $\mathbb F_q$.
By Hasse's bound, this is possible only for $q\le4$.
An example is the curve $y^2+y=x^3+x$ over $\mathbb F_2$, which has five points.

Both arguments apply to semisimple local systems on $M$, for every $\varphi\in\SL_2(\Z)$.
In rank $n$, they are determined by the functions $\tr\rho(\gamma t^k)$ with $1\le k\le n$ and $\gamma\in\Z^2$.
In rank two, the traces and determinants of the loops $\gamma t$ determine them if and only if $\Z^2=(\varphi+1)\Z^2$.
Indeed, the proof of \cref{prop:degree-one} applies to $\Z^2$ and $\varphi$ in place of $N$ and $F$, where $\sigma$ is irreducible if $\xi^2\ne1$ and has diagonalizable commuting values if $\xi^2=1$.
Since $\det(\varphi+1)=\tau+2$, the condition means that $\tau\in\{-1,-3\}$.
In contrast, by \cref{thm:fixed-rank}, the operators along all closed braids and the class $v_n$ do not determine $\Theta^0$ in rank $n$ if $n\ge2s_0$.

For a curve $Y$ of higher genus, the proof of \cref{prop:finite-field} still shows that a semisimple representation of dimension $n$ is determined by its traces at the elements of $W_Y$ of the degrees $1,\dots,n$.
However, \cref{lem:lang} has no analogue, and the elements of degree one need not be Frobenius elements at points.
For example, $Y$ can have no point of degree one.

\subsection{Number fields}\label{subsec:number-fields}

Let $\mathsf k'$ be a cyclic extension of degree $\nu$ of a number field $\mathsf k$.
Let $\sigma$ be a representation of the absolute Galois group of $\mathsf k$ over $\overline{\mathbb Q}_\ell$ that is induced from a character $\xi$ of the absolute Galois group of $\mathsf k'$.
Let $\mathfrak p$ be a prime of $\mathsf k$ that is unramified in $\mathsf k'$ and at which $\sigma$ is unramified.
By \cref{lem:induced}~\ref{it:ind-trace}, $\tr\sigma(\mathrm{Frob}_{\mathfrak p})=0$ if $\mathfrak p$ does not split completely in $\mathsf k'$.
If $\mathfrak p$ splits completely, then the trace is the sum of the values of $\xi$ at the Frobenius elements of the $\nu$ primes above $\mathfrak p$.
Thus the primes that split completely have the role of the loops $\gamma t^\nu$, and the other ones that of the loops $\gamma t^m$ with $\nu\nmid m$.

Here, the distinction depends on the extension $\mathsf k'$, and it does not come from a degree of the primes.
For the curve $Y$, a single homomorphism $W_Y\to\Z$ gives the degrees of all points, and its reduction modulo $\nu$ defines the constant field extension of degree $\nu$.
A number field has no unramified extension whose group is the profinite completion of $\Z$, because its maximal unramified abelian extension is finite by class field theory.

There are two substitutes for the degree.
In the cyclotomic $\Z_p$-extension of $\mathsf k$ for a prime number $p$, which is ramified over $p$, the Frobenius element at a prime $\mathfrak p$ that does not divide $p$ has a degree in $\Z_p$.
Moreover, the norm gives the real number $\log\mathrm N(\mathfrak p)$.
Neither of them is an integer that takes the values $1,\dots,n$ on a distinguished finite set of primes.
Hence our method does not suggest a finite set of primes that would be sufficient.
This does not exclude that such sets exist for other reasons, for example if the ramification of the representations is bounded.

\subsection{Closed orbits of a flow}\label{subsec:orbits}

A closed point of a curve over $\mathbb F_q$ is an orbit of the Frobenius on the points over $\overline{\mathbb F}_q$.
The corresponding objects on $M$ are the closed orbits of a flow.
Let the \emph{suspension flow} on $M$ move the points of the fibers along the base with constant speed, such that the orbit of the origin is the loop $t$ and has the period one.
A closed orbit of period $d$ is then the same as an orbit of $\varphi$ with $d$ elements on the points of $E$.
If $\varphi$ is hyperbolic, then this flow is an Anosov flow.

\begin{lemma}\label{lem:orbits}
Let $n\ge1$ and $\gamma\in\Z^2$.
The free homotopy class of $\gamma t^n$ contains a closed orbit of the suspension flow whose period $d$ divides $n$, run through $n/d$ times, if and only if the image of $\gamma$ in $A_n$ has finite order.
If $\tau_n\ne2$, then this holds for every $\gamma$, and the closed orbit is unique.
\end{lemma}

\begin{proof}
By \cref{subsec:bundle}, the free homotopy classes of the loops $\gamma t^n$ are the orbits of $\varphi$ on $A_n$.
Let $x\in E=\mathbb R^2/\Z^2$ be a fixed point of $\varphi^n$, and let $\widetilde x\in\mathbb R^2$ be a lift of $x$.
Then $\delta=\varphi^n(\widetilde x)-\widetilde x$ belongs to $\Z^2$, and its image in $A_n$ depends only on $x$.
The resulting map from the fixed points of $\varphi^n$ to $A_n$ commutes with $\varphi$.
Its image is the quotient of $\Z^2\cap(\varphi^n-1)\mathbb R^2$ by $(\varphi^n-1)\Z^2$, which is the torsion subgroup of $A_n$.
If $\tau_n\ne2$, then $\varphi^n-1$ is invertible on $\mathbb R^2$, so that $A_n$ is finite and the map is bijective.

It remains to show that the orbit of $x$, followed for the time $n$, belongs to the class of $\delta t^n$.
On the universal covering $\mathbb R^2\times\mathbb R$ of $M$, the loop $\gamma$ corresponds to $(y,b)\mapsto(y+\gamma,b)$ and the loop $t$ to $(y,b)\mapsto(\varphi^{-1}(y),b+1)$.
Products of loops are read from right to left.
Hence a lift of $\gamma t^n$ that starts at $(y,0)$ ends at $(\varphi^{-n}(y+\gamma),n)$, in accordance with \eqref{eq:relation}.
The flow moves $(\widetilde x,0)$ to $(\widetilde x,n)$ in the time $n$, and $\varphi^{-n}(\widetilde x+\delta)=\widetilde x$.
If the orbit of $x$ under $\varphi$ has $d$ elements, then $d$ divides $n$, and this loop is the closed orbit of period $d$, run through $n/d$ times.
\end{proof}

Let $\varphi$ be hyperbolic.
Then the operators $T_{m,\gamma}$ with $m\ge1$ are indexed by the closed orbits and their multiples.
By \cref{thm:fixed-rank,cor:finitely-many}, $\Theta^0$ is determined in rank $n$ by the class $v_n$ and the operators of the closed orbits of period at most $n$, with their multiples of length at most $n$.
For $\varphi=\bigl(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\bigr)$ and $n\ge2$, those of length less than $n$ are not sufficient.
For $E_0$, the corresponding statement is \cref{prop:finite-field}.

If $\tau_n=2$, then the closed orbits whose period divides $n$ are not isolated, and only finitely many of the infinitely many classes $\gamma t^n$ contain one.
These are also the $n$ for which the closed braids of class $\gamma t^n$ can be moved along a nonzero element of $K_n$ (\cref{def:families-of-braids}).

For number fields, Deninger proposed to look for a space with a flow whose closed orbits correspond to the primes, such that the orbit of a prime $\mathfrak p$ has the length $\log\mathrm N(\mathfrak p)$ \cite{Den02}.
In manuscripts announced in December 2026, which have not been refereed and which we do not use, OpenAI constructs a stack $\mathcal C_{\mathsf k}$ with an action of $\mathbb R$ for every number field $\mathsf k$, the \emph{arithmetic tensor curve} \cite{TCG}.
According to the guide to these manuscripts, every prime $\mathfrak p$ gives a closed orbit of length $\log\mathrm N(\mathfrak p)$ on the isomorphism classes of the marked positions of $\mathcal C_{\mathsf k}$.
The construction uses data at all places together and depends on the choice of an admissible Euclidean tensor price, and it is not known whether different choices give equivalent objects \cite[Section~7.2]{TCG}.
The guide also announces a bijection between the unitary cuspidal automorphic representations of $\GL_n$ and the irreducible continuous unitary representations of dimension $n$ of the group of motions of $\mathcal C_{\mathsf k}$ \cite[Section~2.1]{TCG}.
The latter give unitary local systems on $\mathcal C_{\mathsf k}$ that are equivariant for the flow.

For a curve over $\mathbb F_q$, the guide joins each point over $\overline{\mathbb F}_q$ to its image under the Frobenius by an interval of length $\log q$ \cite[Overview]{TCG}.
Informally, this is a mapping torus, and it corresponds to $M$ with the suspension flow.
We know of no description of $\mathcal C_{\mathsf k}$ as the mapping torus of a transformation of a space of dimension two.

\subsection{What corresponds and what does not}\label{subsec:dictionary}

\Cref{tab:arithmetic} summarizes the comparison.

\begin{table}[tb]
\centering
\caption{The comparison of torus bundles with number theory. A dash means that we know of no counterpart. The two indented rows concern only the representations in the row above them.}
\label{tab:arithmetic}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Torus bundle $M$ & Elliptic curve $E_0$ over $\mathbb F_q$ & Number field $\mathsf k$\\
\midrule
$\pi_1(E)$ with $\varphi$ & $\pi_1(E_0\times\overline{\mathbb F}_q)$ with $F$ & --\\
connected braid, $d$ strands & closed point of degree $d$ & prime\\
closed orbit of period $d$ & Frobenius orbit, $d$ points & orbit in $\mathcal C_{\mathsf k}$ (announced)\\
free homotopy class of $\gamma t^k$ & point of $E_0(\mathbb F_{q^k})$, up to $F$ & Frobenius class\\
$A_k$ & $E_0(\mathbb F_{q^k})$ & --\\
orbit of $\nu$ characters & induction from $E_0\times\mathbb F_{q^\nu}$ & induction from $\mathsf k'$\\
\quad $m$ strands, $\nu\nmid m$: trace $0$ & degree $m$, $\nu\nmid m$: trace $0$ & not split completely: trace $0$\\
\quad $\nu$ strands: $\nu$ values & degree $\nu$: $\nu$ values & split completely: $\nu$ values\\
trace of $\varphi$ on sheaves & functions with finite support & automorphic forms\\
\bottomrule
\end{tabular}
\end{table}

There are also differences.
First, $\varphi$ has determinant one, but the Frobenius endomorphism of $E_0$ has degree $q$, and a closed point of degree $d$ has the norm $q^d$.
A closed orbit of the suspension flow has a period, but it has no norm in this sense, and a general knot in $M$ has not even a period.
Second, there are only finitely many closed points of a given degree, whereas a free homotopy class in $M$ contains many knots.
The operators $T_{m,\gamma}$ do not distinguish the closed braids among them (\cref{prop:braids}).
Third, a class of degree $k$ in $W_{E_0}$ that is a proper power of a class of smaller degree does not come from a closed point of degree $k$.
For $M$, the operator $T_{m,\gamma}$ is defined by connected closed braids with $\lvert m\rvert$ strands for all $\gamma$.
Fourth, the space attached to a global field in \cite[Table~1.3.1]{BZSV24} is a Hilbert space of automorphic functions.
In the unramified case over $Y$, the functions with finite support are dense in it.
We do not define an inner product on $\bigoplus_n\Vaut_n$.

\subsection{Skein modules}\label{subsec:skein}

Some numbers in our computation reappear at generic parameter, where the spaces attached to $M$ are finite-dimensional.
Bierent, Jordan, Vancraeynest and Vazirani \cite{BJVV25} computed the dimensions of the skein modules $\mathrm{Sk}_{\GL_n}(M)$ at generic parameter.
They write the generating function as a product
\begin{equation}\label{eq:partition}
1+\sum_{n\ge1}\dim\mathrm{Sk}_{\GL_n}(M)\,w^n=\prod_{k\ge1}(1-w^k)^{-\mathsf c_k}.
\end{equation}
By \cite[Lemma~3.9]{BJVV25}, if $\tau_k\ne2$, then
\begin{equation}\label{eq:exponents}
\mathsf c_k=\frac1k\sum_{d\mid k}\phi\Bigl(\frac kd\Bigr)\,\lvert2-\tau_d\rvert ,
\end{equation}
where $\phi$ is Euler's function.
By \cite[Theorem~3.5]{BJVV25}, $\mathsf c_k=1$ if $\varphi^k=1$.
In the remaining case, $\varphi$ is conjugate to $\pm\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)$ with $b\ne0$, and $k$ is even for the sign $-$.
Then $\mathsf c_k=\lvert b\rvert k$ for the sign $+$ and $\mathsf c_k=\lvert b\rvert\frac k2+1$ for the sign $-$.

\begin{proposition}\label{prop:skein-count}
Let $\varphi\in\SL_2(\Z)$.
\begin{enumerate}
\item\label{it:count-exponent} For $k\ge1$, the number $\mathsf c_k$ is the number of orbits of $\varphi$ on the torsion subgroup of $A_k$.
\item\label{it:count-skein} For $n\ge1$, the dimension of $\mathrm{Sk}_{\GL_n}(M)$ is the number of the basis elements of $\Vautz_n$ in \cref{thm:basis} whose triples $(r,e,c)$ all have $e=0$ and $c$ of finite order. If $\varphi$ is hyperbolic, it is the dimension of $H^0\Tr\bigl(\varphi;\Shv_{\cN}(\Bun^{\mathrm{ss}}_{n,0})\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:count-exponent} If $\tau_k\ne2$, then $A_k$ is finite, and the right-hand side of \eqref{eq:exponents} is the number of orbits by Burnside's lemma \cite[Lemma~3.9]{BJVV25}.
If $\varphi^k=1$, then $A_k=\Z^2$ has the torsion subgroup $0$.
In the remaining case, $\varphi^k$ is conjugate to $\bigl(\begin{smallmatrix}1&kb\\0&1\end{smallmatrix}\bigr)$.
The torsion subgroup of $A_k$ is cyclic of order $k\lvert b\rvert$, and $\varphi$ acts on it by the sign.
So the number of orbits is $k\lvert b\rvert$ for the sign $+$ and, since $k$ is even, $\frac k2\lvert b\rvert+1$ for the sign $-$.

\ref{it:count-skein} Since $\gcd(k,0)=k$, the number of triples $(k,0,c)$ with $c$ of finite order is $\mathsf c_k$ by \ref{it:count-exponent}.
So the coefficient of $w^n$ in \eqref{eq:partition} is the number of multisets of such triples with $\sum r=n$.
If $\varphi$ is hyperbolic, then all $A_k$ are finite, and the second statement is \cref{prop:strata-basis} for the type $(n,0)$.
\end{proof}

By \cref{lem:orbits}, the classes $c$ of finite order in $A_k/\varphi$ are those for which the free homotopy class of $\gamma t^k$, where $\gamma$ represents $c$, contains a closed orbit of the suspension flow.
We know no map that explains this equality of numbers.

Bierent, Jordan, Vancraeynest and Vazirani expect that derived skein modules carry an algebra structure given by parabolic induction, and that this algebra is isomorphic to the symmetric algebra of the BPS cohomology of the stacks of local systems \cite[Section~1.2]{BJVV25}.
In our setting, $\bigoplus_n\Vaut_n$ is a symmetric algebra for parabolic induction (\cref{thm:aut-structure}).
The BPS decomposition theorem of Hennecart and Kinjo \cite[Theorem~1.7]{HK25} describes the cohomology of the sheaf of vanishing cycles on the stack of local systems for $\GL_n$ as a sum over the Levi subgroups up to conjugation.
The summand of a Levi subgroup consists of the invariants of the relative Weyl group in the tensor product of the BPS cohomology of this subgroup and the cohomology of the classifying stack of its center.
Up to this last factor and the grading, this resembles the expansion of \eqref{eq:partition}, in which $\mathsf c_k$ counts generators of rank $k$.
We do not know a precise relation.

\subsubsection*{The generating function and closed orbits}
Let $\varphi$ be hyperbolic, and let
\[
\zeta_\varphi(w)=\prod_{o}\bigl(1-w^{\lvert o\rvert}\bigr)^{-1}
\]
be the zeta function of the suspension flow, where $o$ runs over the closed orbits, each counted once, and $\lvert o\rvert$ is the minimal period.
The following proposition restates results of \cite{BJVV25} and of Kaya \cite{Kay26} in terms of the flow.

\begin{proposition}\label{prop:zeta}
Let $\varphi$ be hyperbolic.
The number $\mathsf c_k$ is the number of closed orbits of the suspension flow whose period divides $k$.
Consequently,
\[
1+\sum_{n\ge1}\dim\mathrm{Sk}_{\GL_n}(M)\,w^n=\prod_{j\ge1}\zeta_\varphi(w^j).
\]
\end{proposition}

\begin{proof}
The first statement follows from \cref{prop:skein-count}~\ref{it:count-exponent} and \cref{lem:orbits}.
For the second statement, we write
\[
\prod_{k\ge1}(1-w^k)^{-\mathsf c_k}=\prod_{k\ge1}\ \prod_{\lvert o\rvert\,\mid\,k}(1-w^k)^{-1}=\prod_{j\ge1}\ \prod_o\bigl(1-w^{j\lvert o\rvert}\bigr)^{-1}.\qedhere
\]
\end{proof}

The identity in \cref{prop:zeta} is contained in the proof of \cite[Theorem~4.1]{Kay26}, where $\zeta_\varphi$ is written as
\[
\zeta_\varphi(w)=\exp\Bigl(\sum_{k\ge1}\lvert\det(1-\varphi^k)\rvert\,\frac{w^k}k\Bigr)=\frac{(1\mp w)^2}{1-\lvert\tau\rvert w+w^2},
\]
with the sign $-$ for $\tau>2$ and $+$ for $\tau<-2$.
The Euler product that defines $\zeta_\varphi$ has the same form as that of the zeta function of $E_0$ over the closed points.
In the zeta function of $E_0$, however, the quadratic polynomial given by the Frobenius is in the numerator.

\subsection{Boundary conditions}\label{subsec:boundary}

In the gauge theory of Kapustin and Witten, the Whittaker sheaf and the structure sheaf are expected to come from boundary conditions.
The Whittaker sheaf corresponds to the Nahm pole boundary condition and the structure sheaf to the boundary condition of an NS5-brane, and $S$-duality exchanges the two \cite[p.~7]{Saf21}.
This motivates the condition on the Whittaker sheaf in \cref{conj:mapping-tori}.
We have not identified $v_n$ or $\one_n$ with the class of a boundary condition.

Jordan \cite[p.~5]{Jor23} describes the skein module as, in some sense by definition, the orbit of the Dirichlet boundary condition under the Wilson loops.
Jordan anticipates that the orbit of the Nahm pole boundary condition is the same if $\Psi$ is irrational and nonzero, but not for $\Psi=0$ and $\Psi=\infty$.
The following proposition makes the difference between an orbit and the whole space explicit for torus bundles.

\begin{proposition}\label{prop:orbit}
Let $n\ge2$ and $\varphi\in\SL_2(\Z)$.
The elements that are obtained from $v_n$ by the operators $T_{m,\gamma}$ with $m\ne0$ and $\gamma\in\Z^2$ span a proper subspace of $\Vautz_n$.
\end{proposition}

\begin{proof}
By \cref{prop:explicit,lem:functions}, $\Theta^0$ maps the span to $\cO(\Loc_n(M))\,\one_n$, and we show that this is a proper subspace of $\Vspecz_n$.
If $n\ge2s_0$, then by \cref{prop:other-maps}, there is an $\cO(\Loc_n(M))$-linear endomorphism of $\Vspecz_n$ that is the identity on this subspace and not on $\Vspecz_n$.

Let $n<2s_0$.
Then $s_0\ge2$, and hence $\tau\ne2$.
We consider the part of $\ev$ for the multiset that consists of $n$ times the trivial character, which $\varphi$ fixes, and the values of its elements, which are symmetric rational functions of $z_1,\dots,z_n$ (\cref{thm:local-algebra}~\ref{it:alg-values}).
The value of $\one_n$ is $1$, and $\tr\rho(\gamma t^m)$ acts by multiplication by $\sum_iz_i^m$, by \cref{prop:local-values}~\ref{it:val-basic} and \cref{lem:evaluation}~\ref{it:ev-operators}.
So the values of the elements of $\cO(\Loc_n(M))\,\one_n$ are Laurent polynomials.
The value of $\Theta^0(\br{1,0,0})$ is $1$ by \cref{prop:constants}.
Hence, by \eqref{eq:shuffle}, the value of $\Theta^0(\br{1,0,0}^n)$ is $n!\prod_{i<l}\omega(z_i/z_l)$.
It has a pole at $z_1=z_2$, because the numerator of $\omega(x)$ has the value $2-\tau\ne0$ at $x=1$.
So $\Theta^0(\br{1,0,0}^n)$ does not belong to $\cO(\Loc_n(M))\,\one_n$.
\end{proof}

By \cref{thm:generation}, the classes $v_n$ for all $n$ generate $\bigoplus_n\Vautz_n$ if we also use parabolic induction.

\subsection{Summary of the comparison with skein modules}\label{subsec:quantum-summary}

\Cref{tab:quantum} summarizes the comparison with the skein modules at generic parameter.
We do not know a map between the spaces in the two columns.

\begin{table}[ht]
\centering
\caption{The trace at $\Psi=0$ and the skein modules at generic parameter, for orientable torus bundles and $\GL_n$ with $n\ge1$.}
\label{tab:quantum}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
 & $\Psi=0$, this paper & Generic parameter\\
\midrule
Dimension & infinite, already in degree zero & finite \cite[Theorem~1.2]{BJVV25}\\
Counting & in degree zero, multisets of all triples $(r,e,c)$ with $\sum r=n$ (\cref{thm:basis}) & multisets of the triples with $e=0$ and $c$ of finite order (\cref{prop:skein-count})\\
Product for all $n$ & symmetric algebra (\cref{thm:structure}) & symmetric algebra expected for derived skein modules \cite[Section~1.2]{BJVV25}\\
Orbit of one element under loops & for the Whittaker class and $n\ge2$, a proper subspace of degree zero (\cref{prop:orbit}) & for the Dirichlet boundary condition, the whole skein module, in some sense by definition \cite[p.~5]{Jor23}\\
Negative degrees & computed (\cref{thm:structure}); if $2\le s_0<\infty$, families of closed braids are needed for uniqueness (\cref{thm:families}) & expected for a derived skein module, which has no self-contained definition yet \cite[Section~1.2]{BJVV25}\\
\bottomrule
\end{tabular}
\end{table}
\section{Questions}\label{sec:questions}

Our results leave open the following questions.

\begin{question}\label{q:genus}
What are the two traces and their operators for the mapping classes of surfaces of genus at least two?
\end{question}

For a surface $C$ of genus at least two, the fundamental group is not commutative, and the restriction of a local system on the mapping torus to $C$ can be irreducible.
A first case is a single irreducible local system on $C$ that is fixed by the mapping class.
Our method does not apply to it, because it describes both sides by characters of the fiber.

\begin{question}\label{q:knots}
Can the comparison be stated and proved for all knots in a closed 3-manifold, in particular for 3-manifolds that do not fiber over the circle?
\end{question}

For knots in $M$ that are not transverse to the fibers, we have no definition of an operator by modifications of bundles.
For loops in the fiber, the operators $S_\gamma$ are defined indirectly (\cref{subsec:center}).
For a general closed 3-manifold, Ben-Zvi \cite[Section~6.2]{BZ26} explains that the space of automorphic forms can be computed from categories attached to surfaces, for example with a Heegaard splitting.
To state \cref{conj:classical} precisely, one also needs the operators of knots in such a description, and the nilpotent condition on the stack of local systems.
Our method does not extend to this case, because it computes the space as a trace on the category of a fiber.
For lens spaces and prism manifolds, however, one can cut along a torus, and in work in preparation \cite{AdaLP}, we compare the two sides in this way.

\begin{question}\label{q:flow}
Is there, for a general closed 3-manifold, a space with a flow, constructed from the 3-manifold, whose closed orbits play the role of the primes and whose operators determine the isomorphism of \cref{conj:classical}?
\end{question}

For number fields, Deninger \cite{Den02} proposed to look for a space with a flow whose closed orbits correspond to the primes, and OpenAI \cite{TCG} recently announced a construction with this property (\cref{subsec:orbits}).
For 3-manifolds, one looks instead for the analogue of the primes.
For a torus bundle with hyperbolic $\varphi$, \cref{thm:fixed-rank} and \cref{lem:orbits} answer the analogous question for $\GL_n$ in degree zero, with $M$ itself and the suspension flow.
For other mapping classes, such a flow depends on the choice of a representative.
A general closed 3-manifold has no distinguished flow and no distinguished set of knots that could correspond to the primes.
A construction for 3-manifolds would have to say which knots are used and how their lengths are chosen, and the result would have to depend only on the 3-manifold.

\begin{question}\label{q:fibration}
Is the automorphic trace of a 3-manifold independent of the fibration over the circle that is used to define it?
In particular, does $\SL_3(\Z)$ act on the automorphic trace of the 3-torus by diffeomorphisms, compatibly with the operators of knots?
\end{question}

If $\tau\ne2$, then $H^1(M;\Z)=\Z$, so that the fiber of a fibration of $M$ over the circle with connected fibers is unique up to isotopy \cite[Lemma~5.1]{EL83}.
If $\tau=2$, then $M$ is a quotient of $\mathbb R^3$ or of the Heisenberg group by a lattice, $H^1(M;\Z)$ has rank at least two, and every nonzero class is given by an invariant form without zeros. So $M$ has infinitely many fibrations.
On the spectral side, the stack of local systems depends only on the 3-manifold, but the nilpotent condition is imposed on the local systems on the fiber.
On the automorphic side, the definition uses the bundles on one fiber, and only the mapping classes that preserve the fibration act in an evident way.
For the 3-torus, \cref{cor:three-torus} gives an action of $\GL_3(\Z)$ on $\Vautz_n$, which is defined by a basis.
We write $T_{0,\gamma}=S_\gamma$ for the operators of the loops in the fiber.
The action fixes $v_n$, and it permutes the operators $T_{m,\gamma}$ for all $(m,\gamma)\in\Z^3$ in the same way, because $T_{m,\gamma}$ is a derivation with $T_{m,\gamma}\br{r,e,c}=r\br{r,e+m,c+\gamma}$ for $\varphi=1$, by \cref{prop:explicit,prop:constants}, \cref{thm:local-algebra}~\ref{it:alg-der} and \cref{lem:aut-support}~\ref{it:su-sector}.
We do not know whether it comes from diffeomorphisms.
For a different conjecture, on the cohomological Donaldson--Thomas invariants of the 3-torus, Kaubrys \cite[Theorem~1.5]{Kau24} proved the duality between $\SL_n$ and $\mathrm{PGL}_n$ for prime $n$.

\begin{question}\label{q:equivalence}
Is there an equivalence between $\Shv_{\cN}(\Bun_n)$ and $\IndCoh_{\cN}(\Loc_n)$ for every $n$ that induces $\Theta$, and which normalization does it give?
\end{question}

We fixed the normalization in \cref{subsec:operators} by a choice.
An isomorphism as in \cref{conj:mapping-tori} would follow from an equivalence that is compatible with the action of mapping classes, with parabolic induction and with Hecke functors at moving points, including the exchange of two Hecke functors at different points, and that matches the Whittaker sheaf and the structure sheaf together with their isomorphisms with their images under mapping classes.

\begin{question}\label{q:restriction}
Is $\Theta$ compatible with the constant terms on the automorphic side and the right adjoint of the product on the spectral side? Are there similar statements for other reductive groups, for example for $\SL_n$ and $\mathrm{PGL}_n$?
\end{question}

In our results, parabolic induction connects the groups $\GL_n$ for all $n$.
The Levi subgroups of other groups, for example of $\SL_n$, are in general not products of groups of the same series.

\begin{question}\label{q:boundary}
Is the span of the orbit of $v_n$ in \cref{prop:orbit} the space that a boundary condition of the gauge theory at $\Psi=0$ generates under the operators of loops?
Is there a boundary condition that accounts for the rest of $\Vautz_n$?
\end{question}

By \cref{prop:orbit}, the span is not the whole space for $n\ge2$, which is consistent with the expectation of Jordan in \cref{subsec:boundary}.
By \cref{prop:explicit,lem:functions}, $\Theta^0$ identifies it with $\cO(\Loc_n(M))\,\one_n$.
We know no interpretation by boundary conditions of the products $\br{r_1,e_1,c_1}\cdots\br{r_l,e_l,c_l}$ that are not in the span.

In relative Langlands duality, dual Hamiltonian spaces should give matching boundary conditions \cite[Conjecture~1.3.2]{BZSV24}, and the condition $\Theta(v_n)=\one_n$ is expected to be the case of the Whittaker period and the trivial period.
Do other dual pairs give elements that determine $\Theta$ for a fixed $n$, without parabolic induction?


\begin{thebibliography}{99}
\bibitem{AZ07} H. Abbaspour and M. Zeinalian, \emph{String bracket and flat connections}, Algebr. Geom. Topol. 7 (2007), 197--231, arXiv:math/0602108v4.
\bibitem{AHJR16} P. N. Achar, A. Henderson, D. Juteau and S. Riche, \emph{Modular generalized Springer correspondence I: the general linear group}, J. Eur. Math. Soc. 18 (2016), 1405--1436.
\bibitem{AdaLP} R. Adachi, \emph{Classical 3d Langlands duality for lens spaces and prism manifolds}, in preparation.
\bibitem{Alp13} J. Alper, \emph{Good moduli spaces for Artin stacks}, arXiv:0804.2242v3.
\bibitem{GLn} Anonymous, \emph{constantterm/gln: Lean sources}, \url{https://github.com/constantterm/gln}, revision 9924a353b78b (2026).
\bibitem{GLC4} D. Arinkin, D. Beraldo, L. Chen, J. F\ae rgeman, D. Gaitsgory, K. Lin, S. Raskin and N. Rozenblyum, \emph{Proof of the geometric Langlands conjecture IV: ambidexterity}, arXiv:2409.08670v1 (2024).
\bibitem{AG15} D. Arinkin and D. Gaitsgory, \emph{Singular support of coherent sheaves and the geometric Langlands conjecture}, Selecta Math. (N.S.) 21 (2015), 1--199, arXiv:1201.6343v4.
\bibitem{AGKRRV21} D. Arinkin, D. Gaitsgory, D. Kazhdan, S. Raskin, N. Rozenblyum and Y. Varshavsky, \emph{Automorphic functions as the trace of Frobenius}, arXiv:2102.07906v2 (2022).
\bibitem{SGA4} M. Artin, A. Grothendieck and J.-L. Verdier, \emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas (SGA 4), Tome 3}, Lecture Notes in Math. 305, Springer, 1973.
\bibitem{AFW15} M. Aschenbrenner, S. Friedl and H. Wilton, \emph{3-manifold groups}, EMS Series of Lectures in Mathematics, European Mathematical Society, Z\"urich, 2015, arXiv:1205.0202v3.
\bibitem{Ati57} M. F. Atiyah, \emph{Vector bundles over an elliptic curve}, Proc. London Math. Soc. (3) 7 (1957), 414--452.
\bibitem{BZ26} D. Ben-Zvi, \emph{What is the geometric Langlands correspondence about?}, arXiv:2605.23167v1 (2026).
\bibitem{BZCHN} D. Ben-Zvi, H. Chen, D. Helm and D. Nadler, \emph{Coherent Springer theory and the categorical Deligne--Langlands correspondence}, Invent. Math. 235 (2024), 255--344, arXiv:2010.02321v7.
\bibitem{BZN16} D. Ben-Zvi and D. Nadler, \emph{Betti geometric Langlands}, Algebraic geometry: Salt Lake City 2015, Proc. Sympos. Pure Math. 97.2, Amer. Math. Soc., 2018, 3--41, arXiv:1606.08523v1.
\bibitem{BZN13e} D. Ben-Zvi and D. Nadler, \emph{Elliptic Springer theory}, Compos. Math. 151 (2015), 1568--1584, arXiv:1302.7053v1.
\bibitem{BZSV24} D. Ben-Zvi, Y. Sakellaridis and A. Venkatesh, \emph{Relative Langlands duality}, arXiv:2409.04677v1 (2024).
\bibitem{BLM26} R. Bezrukavnikov, I. Losev and X. Ma, \emph{On the elliptic Hall category}, arXiv:2610.33992v1 (2026).
\bibitem{BJVV25} J. Bierent, D. Jordan, M. Vancraeynest and M. Vazirani, \emph{The skein partition function of the mapping torus}, arXiv:2511.19139v1 (2025).
\bibitem{BM83} W. Borho and R. MacPherson, \emph{Partial resolutions of nilpotent varieties}, Ast\'erisque 101--102 (1983), 23--74.
\bibitem{BG02} A. Braverman and D. Gaitsgory, \emph{Geometric Eisenstein series}, Invent. Math. 150 (2002), 287--384, arXiv:math/9912097v2.
\bibitem{Bri99} T. Bridgeland, \emph{Equivalences of triangulated categories and Fourier--Mukai transforms}, Bull. London Math. Soc. 31 (1999), 25--34.
\bibitem{BDINKP25} C. Bu, B. Davison, A. Ib\'a\~nez N\'u\~nez, T. Kinjo and T. P\u{a}durariu, \emph{Cohomology of symmetric stacks}, arXiv:2502.04253v2 (2025).
\bibitem{BPT26} C. Bu, T. P\u{a}durariu and Y. Toda, \emph{Semiorthogonal decompositions for stacks}, arXiv:2605.25976v1 (2026).
\bibitem{BS12} I. Burban and O. Schiffmann, \emph{On the Hall algebra of an elliptic curve, I}, Duke Math. J. 161 (2012), 1171--1231, arXiv:math/0505148v2.
\bibitem{CDR19} J. Campbell, G. Dhillon and S. Raskin, \emph{Fundamental local equivalences in quantum geometric Langlands}, Compos. Math. 157 (2021), 2699--2732, arXiv:1907.03204v2.
\bibitem{CP19} J. A. Campbell and K. Ponto, \emph{Topological Hochschild homology and higher characteristics}, arXiv:1803.01284v2.
\bibitem{Dav16} B. Davison, \emph{The integrality conjecture and the cohomology of preprojective stacks}, J. Reine Angew. Math. 804 (2023), 105--154, arXiv:1602.02110v4.
\bibitem{dCM09} M. A. A. de Cataldo and L. Migliorini, \emph{The decomposition theorem, perverse sheaves and the topology of algebraic maps}, arXiv:0712.0349v2.
\bibitem{DLP88} C. De Concini, G. Lusztig and C. Procesi, \emph{Homology of the zero-set of a nilpotent vector field on a flag manifold}, J. Amer. Math. Soc. 1 (1988), 15--34.
\bibitem{Del80} P. Deligne, \emph{La conjecture de Weil : II}, Publ. Math. IH\'ES 52 (1980), 137--252.
\bibitem{Den02} C. Deninger, \emph{A note on arithmetic topology and dynamical systems}, Algebraic number theory and algebraic geometry, Contemp. Math. 300, Amer. Math. Soc., 2002, 99--114, arXiv:math/0204274v1.
\bibitem{DE04} V. Dolgushev and P. Etingof, \emph{Hochschild cohomology of quantized symplectic orbifolds and the Chen--Ruan cohomology}, arXiv:math/0410562v3.
\bibitem{EGM} B. Edixhoven, G. van der Geer and B. Moonen, \emph{Abelian varieties}, preliminary draft, \url{http://van-der-geer.nl/AV.pdf}.
\bibitem{EL83} A. L. Edmonds and C. Livingston, \emph{Group actions on fibered three-manifolds}, Comment. Math. Helv. 58 (1983), 529--542.
\bibitem{Efi12} A. I. Efimov, \emph{Cyclic homology of categories of matrix factorizations}, Int. Math. Res. Not. IMRN 2018, no. 12, 3834--3869, arXiv:1212.2859v2.
\bibitem{FK26} J. F\ae rgeman and M. Kj\ae rsgaard, \emph{Local constancy of the Betti automorphic category over the moduli of curves}, arXiv:2610.12384v2 (2026).
\bibitem{Fra11} D. Fr\u{a}\c{t}il\u{a}, \emph{Cusp eigenforms and the Hall algebra of an elliptic curve}, Compos. Math. 149 (2013), 914--958, arXiv:1109.4308v1.
\bibitem{GKRV} D. Gaitsgory, D. Kazhdan, N. Rozenblyum and Y. Varshavsky, \emph{A toy model for the Drinfeld--Lafforgue shtuka construction}, Indag. Math. (N.S.) 33 (2022), 39--189, arXiv:1908.05420v5.
\bibitem{GR24} D. Gaitsgory and S. Raskin, \emph{Proof of the geometric Langlands conjecture I: construction of the functor}, arXiv:2405.03599v3 (2025).
\bibitem{GR25} D. Gaitsgory and S. Raskin, \emph{Geometric Langlands in positive characteristic from characteristic zero}, arXiv:2508.02237v1 (2025).
\bibitem{GLC5} D. Gaitsgory and S. Raskin, \emph{Proof of the geometric Langlands conjecture V: the multiplicity one theorem}, arXiv:2409.09856v3 (2026).
\bibitem{GPS23} S. Ganatra, J. Pardon and V. Shende, \emph{Microlocal Morse theory of wrapped Fukaya categories}, Ann. of Math. (2) 199 (2024), 943--1042, arXiv:1809.08807v3.
\bibitem{SGA1} A. Grothendieck et al., \emph{Rev\^etements \'etales et groupe fondamental (SGA 1)}, arXiv:math/0206203v2.
\bibitem{GS26} S. Gunningham and P. Safronov, \emph{Skein modules via perverse sheaves}, arXiv:2612.40928v1 (2026).
\bibitem{Has15} M. Hashimoto, \emph{Equivariant class group. III. Almost principal fiber bundles}, arXiv:1503.02133v1.
\bibitem{Hel23} E. Hellmann, \emph{On the derived category of the Iwahori--Hecke algebra}, Compos. Math. 159 (2023), 1042--1110, arXiv:2006.03013v2.
\bibitem{HK25} L. Hennecart and T. Kinjo, \emph{The BPS decomposition theorem}, arXiv:2509.21298v3 (2025).
\bibitem{Hen02} G. Henniart, \emph{Une caract\'erisation de la correspondance de Langlands locale pour $\mathrm{GL}(n)$}, Bull. Soc. Math. France 130 (2002), 587--602.
\bibitem{HSS17} M. Hoyois, S. Scherotzke and N. Sibilla, \emph{Higher traces, noncommutative motives, and the categorified Chern character}, Adv. Math. 309 (2017), 97--154, arXiv:1511.03589v3.
\bibitem{Jor23} D. Jordan, \emph{Langlands duality for skein modules of 3-manifolds}, String-Math 2022, Proc. Sympos. Pure Math. 107, Amer. Math. Soc., 2024, 127--149, arXiv:2302.14734v1.
\bibitem{Kal16} D. Kaledin, \emph{Spectral sequences for cyclic homology}, Algebra, geometry, and physics in the 21st century, Progr. Math. 324, Birkh\"auser, Cham, 2017, 99--129, arXiv:1601.00637v1.
\bibitem{KSV12} M. Kapranov, O. Schiffmann and E. Vasserot, \emph{The Hall algebra of a curve}, Selecta Math. (N.S.) 23 (2017), 117--177, arXiv:1201.6185v2.
\bibitem{KW07} A. Kapustin and E. Witten, \emph{Electric-magnetic duality and the geometric Langlands program}, Commun. Number Theory Phys. 1 (2007), 1--236, arXiv:hep-th/0604151v3.
\bibitem{KS90} M. Kashiwara and P. Schapira, \emph{Sheaves on manifolds}, Grundlehren der mathematischen Wissenschaften 292, Springer, Berlin, 1990.
\bibitem{Kau24} \v{S}. Kaubrys, \emph{Cohomological Donaldson--Thomas theory for local systems on the 3-torus}, arXiv:2409.16013v1 (2024).
\bibitem{Kay26} A. S. Kaya, \emph{Nielsen numbers in torus-bundle skeins}, arXiv:2608.02802v2 (2026).
\bibitem{Kin25} P. Kinnear, \emph{Skein module dimensions of mapping tori of the 2-torus}, Quantum Topol. (2025), published online, arXiv:2304.07332v4.
\bibitem{Laf18} V. Lafforgue, \emph{Chtoucas pour les groupes r\'eductifs et param\'etrisation de Langlands globale}, J. Amer. Math. Soc. 31 (2018), 719--891, arXiv:1209.5352v10.
\bibitem{Lan02} S. Lang, \emph{Algebra}, revised 3rd ed., Graduate Texts in Mathematics 211, Springer, New York, 2002.
\bibitem{LNY24} P. Li, D. Nadler and Z. Yun, \emph{Functions on the commuting stack via Langlands duality}, arXiv:2301.02618v3 (2024).
\bibitem{Lus84} G. Lusztig, \emph{Intersection cohomology complexes on a reductive group}, Invent. Math. 75 (1984), 205--272.
\bibitem{Mas09} D. B. Massey, \emph{Natural commuting of vanishing cycles and the Verdier dual}, arXiv:0908.2799v1.
\bibitem{Mor24} M. Morishita, \emph{Knots and primes. An introduction to arithmetic topology}, 2nd ed., Universitext, Springer, 2024.
\bibitem{Mum70} D. Mumford, \emph{Abelian varieties}, Tata Institute of Fundamental Research Studies in Mathematics 5, Oxford University Press, 1970.
\bibitem{NT22} D. Nadler and J. Taylor, \emph{The Whittaker functional is a shifted microstalk}, Transform. Groups 30 (2025), 1425--1450, corrected version arXiv:2206.09216v5.
\bibitem{NY16} D. Nadler and Z. Yun, \emph{Spectral action in Betti geometric Langlands}, Israel J. Math. 232 (2019), 299--349, arXiv:1611.04078v3.
\bibitem{NY21} D. Nadler and Z. Yun, \emph{Automorphic gluing functor in Betti geometric Langlands}, arXiv:2105.12318v3 (2023).
\bibitem{NY26} D. Nadler and Z. Yun, \emph{The global nilpotent cone for universal curves}, arXiv:2603.01261v2 (2026).
\bibitem{Neg14} A. Negu\c{t}, \emph{The shuffle algebra revisited}, Int. Math. Res. Not. IMRN 2014, no. 22, 6242--6275, arXiv:1209.3349v3.
\bibitem{Nie74} H. A. Nielsen, \emph{Diagonalizably linearized coherent sheaves}, Bull. Soc. Math. France 102 (1974), 85--97.
\bibitem{Nit11} N. Nitsure, \emph{Schematic Harder--Narasimhan stratification}, Internat. J. Math. 22 (2011), 1365--1373.
\bibitem{TCG} OpenAI, \emph{The arithmetic tensor curve: a guide to Papers I--XXIX}, edition of December 30, 2026, \url{https://github.com/openai/math}.
\bibitem{TCVIII} OpenAI, \emph{Langlands reciprocity and functoriality for general linear groups over number fields}, The arithmetic tensor curve VIII, edition of December 30, 2026, \url{https://github.com/openai/math}.
\bibitem{PT22a} T. P\u{a}durariu and Y. Toda, \emph{Categorical and K-theoretic Donaldson--Thomas theory of $\C^3$ (part I)}, Duke Math. J. 173 (2024), 1973--2038, arXiv:2207.01899v2.
\bibitem{PT22b} T. P\u{a}durariu and Y. Toda, \emph{Categorical and K-theoretic Donaldson--Thomas theory of $\C^3$ (part II)}, Forum Math. Sigma 11 (2023), Paper No. e108, arXiv:2209.05920v2.
\bibitem{Pos11} L. Positselski, \emph{Two kinds of derived categories, Koszul duality, and comodule-contramodule correspondence}, Mem. Amer. Math. Soc. 212 (2011), no. 996, arXiv:0905.2621v12.
\bibitem{Pre11} A. Preygel, \emph{Thom--Sebastiani \& duality for matrix factorizations}, arXiv:1101.5834v1 (2011).
\bibitem{Pro76} C. Procesi, \emph{The invariant theory of $n\times n$ matrices}, Adv. Math. 19 (1976), 306--381.
\bibitem{RS18} M. Robalo and P. Schapira, \emph{A lemma for microlocal sheaf theory in the $\infty$-categorical setting}, Publ. Res. Inst. Math. Sci. 54 (2018), 379--391, arXiv:1611.06789v1.
\bibitem{Saf21} P. Safronov, \emph{Geometric Langlands program for 3-manifolds}, slides of a talk, June 2021, \url{https://impa.br/wp-content/uploads/2021/06/StringMath2021_Slides-Pavel-Safronov.pdf}.
\bibitem{SV12} O. Schiffmann and E. Vasserot, \emph{Hall algebras of curves, commuting varieties and Langlands duality}, Math. Ann. 353 (2012), 1399--1451, arXiv:1009.0678v1.
\bibitem{Ser14} J.-P. Serre, \emph{Lectures on $N_X(p)$}, text of April 28, 2014.
\bibitem{Sha77} S. S. Shatz, \emph{The decomposition and specialization of algebraic families of vector bundles}, Compositio Math. 35 (1977), 163--187.
\bibitem{SVdB15} \v{S}. \v{S}penko and M. Van den Bergh, \emph{Non-commutative resolutions of quotient singularities for reductive groups}, Invent. Math. 210 (2017), 3--67, arXiv:1502.05240v3.
\bibitem{Stacks} The Stacks project authors, \emph{The Stacks project}, \url{https://stacks.math.columbia.edu}.
\bibitem{Tod21} Y. Toda, \emph{Categorical Donaldson--Thomas theory for local surfaces}, Lecture Notes in Math. 2350, Springer, Cham, 2024, arXiv:1907.09076v4.
\bibitem{Tod21b} Y. Toda, \emph{Categorical wall-crossing formula for Donaldson--Thomas theory on the resolved conifold}, Geom. Topol. 28 (2024), 1341--1407, arXiv:2109.07064v1.
\bibitem{Ver76} J.-L. Verdier, \emph{Stratifications de Whitney et th\'eor\`eme de Bertini--Sard}, Invent. Math. 36 (1976), 295--312.
\bibitem{Wat69} W. C. Waterhouse, \emph{Abelian varieties over finite fields}, Ann. Sci. \'Ecole Norm. Sup. (4) 2 (1969), 521--560.
\bibitem{Zhu16} X. Zhu, \emph{An introduction to affine Grassmannians and the geometric Satake equivalence}, Geometry of moduli spaces and representation theory, IAS/Park City Math. Ser. 24, Amer. Math. Soc., 2017, 59--154, arXiv:1603.05593v2.
\end{thebibliography}
\end{document}